\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[shortlabels]{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb Z_{\geq0}}
\newcommand{\HH}{\mathbb H}
\newcommand{\vac}{\mathrm{vac}}
\newcommand{\one}{\mathbf 1}
\newcommand{\rhoF}{\rho^{\mathrm F}}
\newcommand{\ev}[1]{#1^{\natural}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sinc}{sinc}
\newcommand{\papercontributor}{Tzu-Chen Huang}

\title{Integral torus partition functions just above $c=1$\\
have no fixed spectral gap}
\author{\papercontributor}
\date{November 2026}
\hypersetup{pdftitle={Integral torus partition functions just above c=1
 have no fixed spectral gap},pdfauthor={\papercontributor}}

\begin{document}
\maketitle
\begin{abstract}
We consider modular-invariant torus partition functions of central
charge $c>1$ that have a unique vacuum, an expansion in non-degenerate
Virasoro characters with positive integer multiplicities, integer spins,
no nonvacuum state at the unitarity bound, and parity symmetry. We prove
that for every $g>0$ there is $\epsilon(g)>0$ such that no such
partition function with $1<c<1+\epsilon(g)$ has all nonvacuum primary
dimensions at least $g$. Thus the spectral gap closes as $c\to1^+$ in
this class, as suggested by the numerical bootstrap study of Benjamin,
Langhoff, Li and Thaler. The proof is by contradiction and compactness.
Using the crystalline-measure reduction of Eberhardt and Levine, we
show that every limit at $c=1$ is an equal-weight average of two
compact-boson partition functions, at least one at a half-integer
radius. Positive Gaussian test functions adapted to the two circle
lattices then force every state of a nearby partition function, through
a logarithmically growing energy window, to lie within a power of $c-1$
of a lattice point. On the other hand, the central-charge shift of the
vacuum contributes a second-order term at zero momentum that no
distribution supported on circle lattices and compatible with modular
invariance can carry; a finite family of Gaussian tests detects this.
Limits with two half-integer radii, where lattice points collide,
require a separate analysis. The threshold $\epsilon(g)$ is not
effective; we describe the additional estimates that would make it so.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:introduction}

\subsection{The question}

The torus partition function of a compact unitary two-dimensional
conformal field theory is invariant under the modular group and expands
in characters of the Virasoro algebra with nonnegative integer
multiplicities. The modular bootstrap studies the constraints that
these two properties place on the spectrum; the most basic is an upper
bound on the dimension $\Delta_{\rm gap}$ of the lightest nonvacuum
primary \cite{Hellerman,FriedanKeller,CLY,HMR}. Most such bounds use
only positivity of the multiplicities, and therefore hold for a larger
class of ``partition functions'' with real nonnegative multiplicities.
Integrality is harder to exploit \cite{KaidiPerlmutter}, but it can be
decisive.

A striking instance was found recently by Benjamin, Langhoff, Li and
Thaler \cite{BLLT}. For central charge $c$ slightly above one, and for
parity-symmetric spectra without conserved currents beyond the Virasoro
algebra, the numerical bound from positivity alone is
$\Delta_{\rm gap}\leq c/6+1/3$ \cite{CLY}, close to $\frac12$. Requiring in addition that the number of
primaries in certain windows be an integer, they obtained numerical
bounds that are smaller by an order of magnitude at
$c-1=3\times10^{-3}$, and suggested that the gap might vanish as
$c\to1^+$. No compact unitary theory with $c$ slightly above one is
known, and whether one exists is open. At $c=1$, by contrast, the
compact boson has a positive gap at every radius. The purpose of this
paper is to prove that, in the class studied in \cite{BLLT}, a positive
gap cannot persist as $c\to1^+$.

\subsection{The result}

Write $c=1+12a$. We consider functions
\[
 Z(\tau)=|\chi_{\vac}(\tau)|^2+\sum_j\chi_{h_j}(\tau)\,
 \overline{\chi_{\bar h_j}(\tau)},
 \qquad\chi_h=\frac{q^{h-a/2}}{\eta},\quad
 \chi_{\vac}=\frac{q^{-a/2}(1-q)}{\eta},
\]
on the upper half-plane, where each pair of weights $(h_j,\bar h_j)$ is
repeated according to its multiplicity. We call $Z$ \emph{admissible of
gap $g$} if it is invariant under $\tau\mapsto-1/\tau$ and
$\tau\mapsto\tau+1$, the sum converges for all $\tau$, the spins
$h_j-\bar h_j$ are integers, the spectrum is invariant under
$(h,\bar h)\mapsto(\bar h,h)$, and
\[
 h_j>0,\qquad\bar h_j>0,\qquad\Delta_j=h_j+\bar h_j\geq g
\]
for every $j$; see Definition~\ref{def:admissible}. The first two
inequalities say that the vacuum is the only state at the unitarity
bound $\Delta=|s|$. No lower bound on the twist $\Delta_j-|s_j|$ is
assumed, so currents are allowed to emerge in a limit.

\begin{maintheorem}\label{thm:main}
For every $g>0$ there exists $\epsilon(g)>0$ such that no admissible
partition function of gap $g$ has central charge in
$(1,1+\epsilon(g))$. Equivalently, if $Z_n$ are admissible at central
charges $c_n\downarrow1$, then their gaps tend to zero.
\end{maintheorem}

The statement concerns partition functions and makes no reference to
correlation functions. It does not assert that admissible partition
functions with $c$ close to one exist. The threshold $\epsilon(g)$ is
obtained by contradiction from a compactness argument, and the proof
gives no numerical value for it.

\subsection{Outline of the proof}

Suppose that admissible partition functions of gap $g$ exist along a
sequence $a\downarrow0$. The argument has five steps.

\smallskip\noindent\emph{Limits} (Sections~\ref{sec:setup}
and~\ref{sec:classification}). Modular invariance and positivity bound
the number of states below any energy uniformly in $a$, so a
subsequence converges to a modular-invariant function at $c=1$ which is
still a nonnegative integer combination of the characters
$q^h\bar q^{\bar h}/|\eta|^2$ plus the vacuum term
$|1-q|^2/|\eta|^2$. This is a stronger positivity property than
positivity in the irreducible characters at $c=1$. The momenta of such
a function form a self-dual crystalline measure in the plane, and the
theorem of Eberhardt and Levine \cite{EL} reduces it to a finite
combination of compact-boson partition functions $Z_r$. Examining the
coefficients of a few monomials, we find that the limit is
\[
 \tfrac12(Z_R+Z_t),\qquad 1\leq R,t\leq(2g)^{-1/2},
\]
with at least one of $2R$, $2t$ an integer
(Theorem~\ref{thm:classification}). The half-integrality comes from
the scalar of dimension two that the vacuum character subtracts.

\smallskip\noindent\emph{An obstruction at zero momentum}
(Section~\ref{sec:rigidity}). In the variables $h=P^2$,
$\bar h=Q^2$ a character is a Gaussian in the momentum
$\sqrt{h-a/2}$, and modular invariance becomes invariance under a
Fourier transform. At $a=0$ the momenta of $\frac12(Z_R+Z_t)$ lie on
two circle lattices. At $a>0$ the vacuum sits at
$P^2=Q^2=-a/2$; expanded about the origin, this displacement is the
distribution $-\frac a4(\partial_P^2+\partial_Q^2)\delta_0$. We show
that a distribution supported on a finite union of circle lattices and
invariant under the Fourier transform and under the spin phase is a
polynomial in the boost generator applied to the lattice sums
(Theorems~\ref{thm:circle-union} and~\ref{thm:circle-jets}); such a
distribution has no derivative terms at the origin. A linear-algebra
argument, which is possible because the rigidity statement holds
without any growth condition, converts this into a finite family of
Gaussian test functions that detect an origin derivative
(Theorem~\ref{thm:origin-certificate}). The consequence is
Theorem~\ref{thm:moving-localization}: it is impossible that every
state with $\Delta\leq u_*\log(1/a)$, for some $u_*>1/(2\pi)$, lies
within $a^p$ in dimension, with the same spin, of a point of a fixed
finite union of circle lattices together with one circle lattice of
variable radius. The logarithmic window is what makes the tail of the
spectrum negligible against $a$.

\smallskip\noindent\emph{Localization by positive kernels}
(Section~\ref{sec:kernels}). To produce such a localization we use
functions $F\geq0$ that are Gaussians times trigonometric polynomials
vanishing on the two limiting lattices and at the vacuum; a functional
of this type for the self-dual boson, built from a triangular function
and its Fourier transform, appears in \cite[Section~3.2]{ACHT}. The
Fourier
transform of $F$ is a finite sum of narrow Gaussian peaks, and the
exact identity $\mathcal L_a(F)=\mathcal L_a(\mathbb SF)$ between the
spectral sums bounds $\sum_jF(X_j)$ by $O(a\log^2(1/a))$ once the
negative peaks are matched by states whose positions are known. For a
limit $\frac12(Z_R+Z_t)$ in which $t$ is not a half-integer, the
trigonometric polynomial can be chosen, depending on the arithmetic of
$t$, so that this is the case, and one obtains the forbidden
localization. Hence both radii of a limit are half-integers
(Theorem~\ref{thm:half-integer-limits}).

\smallskip\noindent\emph{The scale of the departure}
(Sections~\ref{sec:kernels} and~\ref{sec:collision}). The finitely many
remaining limits lie on a common rational grid. Four scalar states at
one fixed energy now play the role of the anchors, and their
displacement $\delta_a$ controls the distance of the whole spectrum
from the grid. By the obstruction, $\delta_a$ cannot be bounded by a
power of $a$ (Theorem~\ref{thm:four-scalar-slow}). A quantitative form
of the rigidity theorem then shows that, on each fixed finite set of
states, the spectrum agrees to a high power of $\delta_a$ with that of
$\frac12(Z_R+Z_{t_a})$ for a half-integer $R$ and a radius $t_a$ with
$|t_a-T|$ comparable to $\delta_a$, where $T$ is the half-integer limit
of $t_a$ (Theorem~\ref{thm:comparison} and
\eqref{eq:col-theta-delta}).

\smallskip\noindent\emph{Resolving the collision}
(Section~\ref{sec:collision}). Since $t_a$ is not a half-integer, the
kernels of the third step apply at the radius $t_a$, but their peaks
and zeros now collide as $t_a\to T$. Using Gaussians narrow enough to
resolve the collisions costs only powers of $|t_a-T|^{-1}$, which are
smaller than any negative power of $a$ by the fourth step. The result
is again a localization within a power of $a$ of fixed lattices and the
moving lattice $\Lambda_{t_a}$, contradicting
Theorem~\ref{thm:moving-localization}.

\smallskip
Section~\ref{sec:effective} discusses what is needed to make
$\epsilon(g)$ effective. All test functions used in the proof are
finite or compact superpositions of Gaussians, for which the modular
identity is exact; the argument does not use a finite number of
derivatives of the modular crossing equation at $\tau=i$, and no formal
power series in $c-1$ is summed.

\subsection{Remarks}

The hypotheses are those of a torus partition function, and the limits
that have to be excluded reflect this. The average of two compact-boson
partition functions at different radii is not the partition function of
a conformal field theory, but it satisfies every condition that
survives the limit, and we know of no argument that discards it using
the torus data alone. These averages are responsible for the moving
radius in the second step and for most of the work in the last two.

Parity symmetry is included in the definition because it is part of
the setting of \cite{BLLT}. No step of the proof uses it: the
classification of Section~\ref{sec:classification} does not assume it,
and states of opposite spin are treated separately throughout
(Remark~\ref{rem:col-parity}). The assumption that no nonvacuum state has
$h=0$ or $\bar h=0$ is essential to the method: it makes the long
multiplicities at $c>1$ nonnegative term by term, and this positivity
is inherited by the limit.

\subsection*{Notation}
Section~\ref{sec:setup} fixes the conventions. Throughout,
$a=(c-1)/12$, $L=\log(1/a)$, $X=(P,Q)$ are momenta and
$(u,v)=(P+Q,P-Q)$ light-cone coordinates, $\Lambda_r$ is the circle
lattice of radius $r$, and a radius is called a half-integer if twice
it is an integer.

\section{Setting and conventions}
\label{sec:setup}

Throughout, $\tau=x+iy$ lies in the upper half-plane $\HH$,
$q=e^{2\pi i\tau}$, $\bar q=e^{-2\pi i\bar\tau}$, and $\eta$ is the
Dedekind eta function. We write
\[
 c=1+12a,\qquad a\geq0 ,
\]
so that $a>0$ is the regime of interest and $a=0$ is the boundary
$c=1$. For small $a>0$ we put $L=\log(1/a)$. Constants called $C$, $c$,
$\kappa$ may change from line to line; their dependence is indicated when
it matters.

\subsection{The admissible class}

For $c>1$ the non-degenerate Virasoro characters and the vacuum
character are
\[
 \chi_h(\tau)=\frac{q^{h-a/2}}{\eta(\tau)}\quad(h>0),\qquad
 \chi_{\vac}(\tau)=\frac{q^{-a/2}(1-q)}{\eta(\tau)} .
\]

\begin{definition}[Admissible partition functions]\label{def:admissible}
Let $0<g\leq\frac12$ and $a>0$. An \emph{admissible partition function
of gap $g$ at $c=1+12a$} is a function on $\HH$ of the form
\begin{equation}\label{eq:admissible-Z}
 Z(\tau)=|\chi_{\vac}(\tau)|^2
 +\sum_{j\in\mathcal J}\chi_{h_j}(\tau)\,\overline{\chi_{\bar h_j}(\tau)},
\end{equation}
where $\mathcal J$ is a countable index set and the following hold.
\begin{enumerate}[(i)]
\item \emph{No currents, integral spin, gap.} For every $j$,
 $h_j>0$, $\bar h_j>0$, the spin $s_j=h_j-\bar h_j$ is an integer, and
 the dimension $\Delta_j=h_j+\bar h_j$ satisfies $\Delta_j\geq g$.
\item \emph{Convergence.} $\sum_j e^{-2\pi y\Delta_j}<\infty$ for every
 $y>0$.
\item \emph{Modular invariance.} $Z(-1/\tau)=Z(\tau)=Z(\tau+1)$ for all
 $\tau\in\HH$.
\item \emph{Parity.} The family $(h_j,\bar h_j)_{j\in\mathcal J}$ is
 invariant, with multiplicity, under $(h,\bar h)\mapsto(\bar h,h)$.
\end{enumerate}
We call the indices $j$ the (nonvacuum) \emph{states}, and
$(\Delta_j,s_j)_{j\in\mathcal J}$ the \emph{spectrum}.
\end{definition}

An index is repeated according to multiplicity, so the multiplicity of
each weight $(h,\bar h)$ is a positive integer; by (ii) it is finite, and
only finitely many states have dimension below any given bound. The
vacuum term is the unique shortened one and has coefficient one. The
inequalities $h_j,\bar h_j>0$ say that $\Delta_j>|s_j|$: there is no
nonvacuum state with $h=0$ or $\bar h=0$. Nothing is assumed about the
size of $\Delta_j-|s_j|$. The hypotheses concern the torus partition
function only; no operator product data enter.

\begin{remark}\label{rem:gap-range}
The restriction $g\leq\frac12$ is harmless: a partition function whose
states all have $\Delta_j\geq g>\frac12$ is admissible of gap $\frac12$.
\end{remark}

Put
\begin{equation}\label{eq:reduced-trace}
 H_a(\tau)=(1-q)(1-\bar q)+\sum_{j\in\mathcal J}q^{h_j}\bar q^{\bar h_j},
 \qquad
 \widehat Z_a(\tau)=\sqrt y\,|\eta(\tau)|^2Z(\tau)
 =\sqrt y\,e^{2\pi ay}H_a(\tau).
\end{equation}
Since $\sqrt y\,|\eta|^2$ is invariant under the modular group,
$\widehat Z_a(-1/\tau)=\widehat Z_a(\tau)=\widehat Z_a(\tau+1)$.
At $a=0$ the same formulas are used for the limiting objects of
Theorem~\ref{thm:compactness}, where $h_j,\bar h_j\geq0$ is allowed.

\subsection{Momentum variables and the spectral measures}

We use real \emph{momentum} coordinates $X=(P,Q)\in\RR^2$, related to the
weights by $h=P^2$, $\bar h=Q^2$, and the \emph{light-cone} coordinates
\[
 u=P+Q,\qquad v=P-Q,\qquad
 \Delta=P^2+Q^2=\tfrac12(u^2+v^2),\qquad s=P^2-Q^2=uv .
\]
A function or distribution on $\RR^2$ is called \emph{even} if it is
invariant under each of the reflections $P\mapsto-P$ and $Q\mapsto-Q$
separately. For $h\geq0$ let $A_h$ be the even probability measure on
$\RR$ carried by $\{\pm\sqrt h\}$,
\[
 A_h=\tfrac12\bigl(\delta_{\sqrt h}+\delta_{-\sqrt h}\bigr)\quad(h>0),
 \qquad A_0=\delta_0 .
\]
A state of weights $(h,\bar h)$ is represented by $A_h\otimes A_{\bar h}$.
For an admissible partition function we define
\begin{equation}\label{eq:physical-measures}
 \rho_a=\sum_{j\in\mathcal J}A_{h_j}\otimes A_{\bar h_j},\qquad
 \nu_{\vac}=\sum_{k,l\in\{0,1\}}(-1)^{k+l}A_k\otimes A_l,\qquad
 \mu_a=\nu_{\vac}+\rho_a .
\end{equation}
Thus $\rho_a$ is a positive even measure with $|X|^2=\Delta$ on its
support, each state carries total mass one, and atoms of $\rho_a$ have
masses in $\frac14\ZZ_{>0}$. We call $\rho_a$ the \emph{long measure} and
$\mu_a$ the \emph{Fock measure} of the partition function; both are built
from the physical weights $(h_j,\bar h_j)$ and do not involve $a$
otherwise. The \emph{counting function} and the thermal sum are
\[
 N_a(E)=\rho_a\bigl(\{|X|^2\leq E\}\bigr)=\#\{j:\Delta_j\leq E\},
 \qquad
 P_a(y)=\int e^{-2\pi y|X|^2}\dd\rho_a(X)=\sum_je^{-2\pi y\Delta_j}.
\]
With the Gaussians
\begin{equation}\label{eq:G-tau}
 G_\tau(P,Q)=\sqrt y\,e^{2\pi i\tau P^2-2\pi i\bar\tau Q^2},
\end{equation}
equation \eqref{eq:reduced-trace} reads
$\widehat Z_a(\tau)=e^{2\pi ay}\langle\mu_a,G_\tau\rangle$.

\subsection{The Lorentzian Fourier transform and circle lattices}

Let
\[
 B(X,X')=2(PP'-QQ')=uv'+vu'
\]
be the Lorentzian pairing, and define for Schwartz functions
\begin{equation}\label{eq:S-transform}
 (\mathbb Sf)(X)=2\int_{\RR^2}f(X')\,e^{2\pi iB(X,X')}\dd P'\dd Q'
 =\int_{\RR^2}f(X')\,e^{2\pi i(uv'+vu')}\dd u'\dd v' .
\end{equation}
In light-cone coordinates $\mathbb S$ is the unitary Fourier transform
followed by the exchange of the two variables; it preserves evenness, and
$\mathbb S^2f(X)=f(-X)$. It extends to tempered distributions by
duality. The \emph{phase operator} is multiplication by a unimodular
function,
\[
 \mathcal CT=e^{2\pi i(P^2-Q^2)}\,T ,
\]
and the \emph{boost generator} is the vector field
\begin{equation}\label{eq:boost}
 \mathcal K=P\partial_Q+Q\partial_P=u\partial_u-v\partial_v .
\end{equation}
A direct computation gives
\begin{equation}\label{eq:G-modular}
 \mathbb SG_\tau=G_{-1/\tau},\qquad \mathcal CG_\tau=G_{\tau+1},
\end{equation}
and, for $b>0$, $z\in\CC^2$ and $J=\operatorname{diag}(1,-1)$,
\begin{equation}\label{eq:S-gaussian}
 \phi_{b,z}(X)=e^{-b|X|^2+z\cdot X},\qquad
 \mathbb S\phi_{b,z}(X)=\frac{2\pi}b
 \exp\!\Bigl(\frac{(z+4\pi iJX)\cdot(z+4\pi iJX)}{4b}\Bigr).
\end{equation}
Here and below, in formulas for entire functions $|X|^2$ denotes the
polynomial $P^2+Q^2$ and $z\cdot X$ the bilinear product, without complex
conjugation. In particular $\mathbb S\phi_{b,z}$ is a constant times
$\phi_{4\pi^2/b,\,2\pi iJz/b}$.

For $r>0$ the \emph{circle lattice} of radius $r$ is
\begin{equation}\label{eq:circle-lattice}
 \Lambda_r=\Bigl\{(P,Q)=\Bigl(\frac{mr+n/r}2,\frac{mr-n/r}2\Bigr):
 m,n\in\ZZ\Bigr\}
 =\bigl\{(u,v)=(mr,\,n/r):m,n\in\ZZ\bigr\}.
\end{equation}
The reflection $Q\mapsto-Q$ exchanges $u$ and $v$ and maps $\Lambda_r$
onto $\Lambda_{1/r}$. On $\Lambda_r$ one has $B(\lambda,\lambda')=mn'+nm'$
and $s=mn$, so $\Lambda_r$ is an even unimodular lattice for $B$. Put
\begin{equation}\label{eq:circle-measures}
\begin{gathered}
 e_r=\sum_{\lambda\in\Lambda_r}\delta_\lambda,\qquad
 \rhoF_r=\tfrac12(e_r+e_{1/r}),\\
 \Theta_r(\tau)=\sum_{m,n\in\ZZ}
 q^{(mr+n/r)^2/4}\,\bar q^{(mr-n/r)^2/4},\qquad
 Z_r=\frac{\Theta_r}{|\eta|^2}.
\end{gathered}
\end{equation}
Poisson summation and integrality of the spin give
\begin{equation}\label{eq:circle-invariance}
 \mathbb Se_r=e_r,\qquad\mathcal Ce_r=e_r ,
\end{equation}
and $\rhoF_r$ is the even measure with
$\langle\rhoF_r,G_\tau\rangle=\sqrt y\,\Theta_r(\tau)$. The function
$Z_r=Z_{1/r}$ is the partition function of the compact boson at radius
$r$, with $r=1$ the self-dual radius; $\rhoF_r=\rhoF_{1/r}$ is its Fock
measure. A point of $\Lambda_r$ with charges $(m,n)$ has dimension
$\frac12(m^2r^2+n^2/r^2)$ and spin $mn$.

We call a radius $r$ a \emph{half-integer} if $2r\in\ZZ$; integers are
included. For radii $R,t\geq1$ we write
\begin{equation}\label{eq:sigma-R-t}
 \sigma(R,t)=\tfrac12\rhoF_R+\tfrac12\rhoF_t-\nu_{\vac}
\end{equation}
for the long measure of the average $\frac12(Z_R+Z_t)$, and
$\mathcal B_g$ for the set of all $\sigma(R,t)$ with
$1\leq R,t\leq(2g)^{-1/2}$ and at least one of $R,t$ a half-integer.
Theorem~\ref{thm:classification} shows that these are positive measures
and are exactly the possible limits.

\subsection{Analytic evaluations and the Gaussian identity}
\label{subsec:analytic-evaluation}

At $a>0$ the character $\chi_h$ is a Gaussian in the momentum
$\sqrt{h-a/2}$, which is imaginary for the vacuum and possibly for states
with $h<a/2$. We therefore evaluate entire test functions at shifted
squared momenta instead of introducing a measure on real momentum space.

For an entire function $f$ on $\CC^2$ let
$f^{\rm ev}(P,Q)=\frac14\sum_{\pm,\pm}f(\pm P,\pm Q)$ be its even part.
It is an entire function of $(P^2,Q^2)$: there is a unique entire
$\ev f$ on $\CC^2$ with
\begin{equation}\label{eq:natural}
 f^{\rm ev}(P,Q)=\ev f(P^2,Q^2).
\end{equation}
For $h,\bar h\geq0$, $\ev f(h,\bar h)=\langle A_h\otimes A_{\bar h},f\rangle$.
Given an admissible partition function at $c=1+12a$, define
\begin{equation}\label{eq:analytic-evaluation}
 \mathcal L_a(f)=\sum_{k,l\in\{0,1\}}(-1)^{k+l}
 \ev f\bigl(k-\tfrac a2,\,l-\tfrac a2\bigr)
 +\sum_{j\in\mathcal J}\ev f\bigl(h_j-\tfrac a2,\,\bar h_j-\tfrac a2\bigr)
\end{equation}
whenever the sum over $\mathcal J$ converges absolutely. The first sum
is the \emph{shifted vacuum}; the terms of the second are the
\emph{shifted} (or analytic) evaluations of the states, as opposed to
their \emph{physical} evaluations $\ev f(h_j,\bar h_j)$, whose sum with
the unshifted vacuum terms is $\langle\mu_a,f\rangle$. By construction
\begin{equation}\label{eq:L-a-of-G}
 \mathcal L_a(G_\tau)=\widehat Z_a(\tau),\qquad\tau\in\HH .
\end{equation}
The evaluation points of a state are $(\pm P,\pm Q)$ with
$P^2=h-\frac a2$, $Q^2=\bar h-\frac a2$. Hence $P^2+Q^2=\Delta-a$ is
real, $P^2-Q^2=s$ is the spin, at most one of $P,Q$ is imaginary when
$a<g$, and
\begin{equation}\label{eq:strip}
 |\operatorname{Im}P|,\ |\operatorname{Im}Q|\leq\sqrt{a/2},\qquad
 |\operatorname{Re}X|^2\geq\Delta-a .
\end{equation}

\begin{definition}[Gaussian mixtures]\label{def:gaussian-mixture}
For $b>0$ let $\mathcal G_b$ be the space of finite sums of functions
\[
 f(X)=\int_\Omega p(X,\omega)\,e^{-b|X|^2+z(\omega)\cdot X}\dd m(\omega),
\]
where $\Omega$ is a compact metric space, $m$ a finite complex Borel
measure on it, $z:\Omega\to\CC^2$ is continuous, and $p$ is a polynomial
in $X$ whose coefficients are continuous functions of $\omega$.
\end{definition}

Every $f\in\mathcal G_b$ is entire, and so are all its derivatives, with
$\partial^\alpha f\in\mathcal G_b$. Products of an element of
$\mathcal G_b$ with polynomials, with exponentials $e^{w\cdot X}$,
$w\in\CC^2$, and with functions such as
$\sinc(\ell(X))=\frac12\int_{-1}^1e^{i\sigma\ell(X)}\dd\sigma$ for a
real linear form $\ell$, remain in $\mathcal G_b$; so do real translates.
By \eqref{eq:S-gaussian}, $\mathbb S$ maps $\mathcal G_b$ onto
$\mathcal G_{4\pi^2/b}$. For every $0<b'<b$, every multi-index $\alpha$
and every $\varrho<\infty$ there is $C$ with
\begin{equation}\label{eq:mixture-envelope}
 |\partial^\alpha f(X)|\leq C\,e^{-b'|\operatorname{Re}X|^2}
 \qquad\text{for }|\operatorname{Im}X|\leq\varrho .
\end{equation}

\begin{lemma}[The exact Gaussian identity]\label{lem:gaussian-identity}
Let $Z$ be admissible at $c=1+12a$; or let $a=0$ and let
$Z_0=H_0/|\eta|^2$ be modular invariant with $H_0$ of the form
\eqref{eq:reduced-trace}, $h_j,\bar h_j\geq0$, convergent at every
$y>0$. For every $b>0$ and every
$f\in\mathcal G_b$ the sums defining $\mathcal L_a(f)$ and
$\mathcal L_a(\mathbb Sf)$ converge absolutely, and
\begin{equation}\label{eq:gaussian-identity}
 \mathcal L_a(f)=\mathcal L_a(\mathbb Sf).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:strip} and \eqref{eq:mixture-envelope}, each term of the sum
over states is bounded by $Ce^{-b'(\Delta_j-a)}$, which is summable by
hypothesis (ii) of Definition~\ref{def:admissible}. The same bound holds
uniformly for $\phi_{b,z}$ with $(b,z)$ in a compact subset of
$\{\operatorname{Re}b>0\}\times\CC^2$, and for its derivatives in the
parameters. Consequently
$F(b,z)=\mathcal L_a(\phi_{b,z})-\mathcal L_a(\mathbb S\phi_{b,z})$ is
holomorphic on $\{\operatorname{Re}b>0\}\times\CC^2$, and one may
differentiate under $\mathcal L_a$.

First let $b=2\pi$. By \eqref{eq:G-modular}, \eqref{eq:L-a-of-G} and
modular invariance, $\mathcal L_a(G_\tau)=\mathcal L_a(\mathbb SG_\tau)$
for all $\tau$. The two sides are $\widehat Z_a(\tau)$ and
$\widehat Z_a(-1/\tau)$, whose defining series may be differentiated
termwise in $x$ and $y$, by hypothesis (ii) and $|s_j|\leq\Delta_j$; and
$\mathbb S$ commutes with $\partial_x$, $\partial_y$ applied to $G_\tau$.
Differentiating in $x$ and $y$ at $\tau=i$ produces, on
the left, $\mathcal L_a$ of polynomials in $P^2-Q^2$ and $P^2+Q^2$ times
$e^{-2\pi|X|^2}$; the factor $\sqrt y$ contributes only terms of lower
degree. By induction on the degree, the identity
$\mathcal L_a(\psi)=\mathcal L_a(\mathbb S\psi)$ holds for every
$\psi=P^{2i}Q^{2k}e^{-2\pi|X|^2}$. It holds trivially for monomials that
are odd in $P$ or in $Q$, because $\mathcal L_a$ annihilates functions
with vanishing even part and $\mathbb S$ preserves the parity in each
variable. These functions are the Taylor coefficients of
$z\mapsto\phi_{2\pi,z}$ at $z=0$, so the entire function $F(2\pi,\cdot)$
vanishes identically.

Next, $\partial_b\phi_{b,z}=-(\partial_{z_1}^2+\partial_{z_2}^2)\phi_{b,z}$,
and the same relation holds after applying $\mathbb S$. Therefore every
$b$-derivative of $F$ at $b=2\pi$ is a $z$-derivative of
$F(2\pi,\cdot)$ and vanishes, and $F\equiv0$ by the identity theorem.
Differentiating in $z$ and integrating over $\Omega$, which is justified
by the uniform bounds, gives \eqref{eq:gaussian-identity} for
$f\in\mathcal G_b$.
\end{proof}

The lemma never takes a Fourier transform of a distribution supported at
complex points. It applies to test functions that are not even: both
sides see only the even part.

\subsection{Derivatives in the squared momenta}

Taylor expansions of an evaluation $\ev f(h,\bar h)$ in the weights are
controlled by the following formula, which is regular at $h=0$.

\begin{lemma}\label{lem:sq-momentum-derivative}
Let $\phi$ be an entire function of one variable and let
$\varphi(h)=\frac12\bigl(\phi(\sqrt h)+\phi(-\sqrt h)\bigr)$, an entire
function of $h$. For every integer $k\geq1$ and every $h\in\CC$,
\begin{equation}\label{eq:sq-momentum-derivative}
 \varphi^{(k)}(h)=\frac1{4^k(k-1)!}
 \int_{-1}^1(1-t^2)^{k-1}\,\phi^{(2k)}(t\sqrt h)\dd t .
\end{equation}
For $h>0$, $\varphi^{(k)}(h)$ is also a linear combination of
$h^{-(2k-l)/2}\bigl(\phi^{(l)}(\sqrt h)+(-1)^l\phi^{(l)}(-\sqrt h)\bigr)$,
$1\leq l\leq k$, with coefficients depending only on $k$ and $l$.
\end{lemma}
\begin{proof}
For $k=1$ and $h>0$ the right side of \eqref{eq:sq-momentum-derivative}
is $\frac1{4\sqrt h}\bigl(\phi'(\sqrt h)-\phi'(-\sqrt h)\bigr)
=\varphi'(h)$. If the formula holds for $k$, differentiate it in $h$,
use $\partial_h\phi^{(2k)}(t\sqrt h)=\frac t{2\sqrt h}\,
\phi^{(2k+1)}(t\sqrt h)$ and
$t(1-t^2)^{k-1}=-\frac1{2k}\frac{d}{dt}(1-t^2)^k$, and integrate by
parts once in $t$; the boundary terms vanish and one obtains the formula
for $k+1$, the constant changing by the factor $1/(4k)$. Both sides are
entire in $h$
(the integrand is even in $t$), so the identity extends from $h>0$ to
$\CC$. The second statement follows by differentiating
$\phi(\pm\sqrt h)$ directly.
\end{proof}

\begin{lemma}[Uniform bounds for weight derivatives]
\label{lem:weight-derivative-bound}
Let $f$ be entire on $\CC^2$, let $k\geq0$ be an integer, and suppose
that for some $M<\infty$ and $\beta>0$
\[
 |\partial^\alpha f(X)|\leq M\,e^{-\beta|\operatorname{Re}X|^2}
 \qquad\text{for }|\alpha|\leq2k,\ \ |\operatorname{Im}P|,|\operatorname{Im}Q|\leq1 .
\]
Then for all real $h,\bar h\geq-1$ and all $i+l\leq k$,
\begin{equation}\label{eq:weight-derivative-bound}
 \bigl|\partial_h^i\partial_{\bar h}^l\,\ev f(h,\bar h)\bigr|
 \leq C_k\,M\,e^{4\beta}\,e^{-\beta(h+\bar h)},
\end{equation}
where $C_k$ depends only on $k$.
\end{lemma}
\begin{proof}
Treat the two variables separately. In a variable whose weight is at
most $2$, use \eqref{eq:sq-momentum-derivative} when a derivative falls
on it and the definition otherwise: the function is evaluated at momenta
$t\sqrt h$, $|t|\leq1$, whose imaginary parts are at most one and whose
real parts are bounded, and $1\leq e^{2\beta}e^{-\beta h}$. In a variable
whose weight exceeds $2$, use the endpoint form of
Lemma~\ref{lem:sq-momentum-derivative}: the momentum is $\pm\sqrt h$,
real, the coefficients $h^{-(2i-l)/2}$ are bounded, and the Gaussian
factor is $e^{-\beta h}$. The integral formula in one variable commutes
with either operation in the other.
\end{proof}

We shall use Lemma~\ref{lem:weight-derivative-bound} in two ways. First,
moving a state of weights $(h,\bar h)$ along its fixed-spin curve changes
both weights at the same rate, and for
$\Phi(d)=\ev f\bigl(h+\frac d2,\bar h+\frac d2\bigr)$ one has
$|\Phi^{(k)}(d)|\leq C_kMe^{4\beta}e^{-\beta(\Delta+d)}$. Secondly,
taking $k=1$ and integrating over the central shift gives the following.

\begin{corollary}[Central-shift replacement]\label{cor:central-shift}
Under the hypotheses of Lemma~\ref{lem:weight-derivative-bound} with
$k=1$, for $0\leq a\leq1$ and all $h,\bar h\geq0$,
\[
 \bigl|\ev f\bigl(h-\tfrac a2,\bar h-\tfrac a2\bigr)-\ev f(h,\bar h)\bigr|
 \leq C\,a\,M\,e^{5\beta}\,e^{-\beta(h+\bar h)} .
\]
\end{corollary}

\subsection{Thermal bounds}

\begin{lemma}[Thermal cap, counting bound, tails]\label{lem:thermal}
Let $0<g\leq\frac12$, put $C_g=2e^{\pi/2}g^{-2}$ and
$A_g=e^{2\pi}(1+C_g)$, and let $Z$ be admissible of gap $g$ at
$c=1+12a$ with $0<a\leq g^2/4$. Then
\begin{align}
 P_a(g^2)&\leq C_g,\label{eq:thermal-cap}\\
 P_a(y)&\leq(1+C_g)\,y^{-1}e^{2\pi a/y}\qquad(0<y\leq1),
 \label{eq:thermal-high}\\
 N_a(E)&\leq A_g\,E\,e^{2\pi aE}\qquad(E\geq1),\label{eq:count-bound}
\end{align}
and, for $\beta>2\pi a$ and $E_0\geq1$,
\begin{equation}\label{eq:thermal-tail}
 \sum_{\Delta_j>E_0}e^{-\beta\Delta_j}
 \leq A_g\,\beta\Bigl(\frac{E_0}{\beta-2\pi a}
 +\frac1{(\beta-2\pi a)^2}\Bigr)e^{-(\beta-2\pi a)E_0}.
\end{equation}
The same bounds hold with $a=0$ for every modular-invariant function
$Z_0=H_0/|\eta|^2$ in which $H_0$ has the form
\eqref{eq:reduced-trace} with $h_j,\bar h_j\geq0$, integer spins,
$\Delta_j\geq g$, and convergence at every $y>0$. This includes the
limits of Theorem~\ref{thm:compactness} and, by
Theorem~\ref{thm:classification}, every element of $\mathcal B_g$.
\end{lemma}
\begin{proof}
Let $V(y)=(1-e^{-2\pi y})^2$. On the imaginary axis
\eqref{eq:reduced-trace} is
$\widehat Z_a(iy)=\sqrt y\,e^{2\pi ay}\bigl(V(y)+P_a(y)\bigr)$, and
invariance under $\tau\mapsto-1/\tau$ gives
\begin{equation}\label{eq:thermal-S}
 V(1/y)+P_a(1/y)=y\,e^{2\pi a(y-1/y)}\bigl(V(y)+P_a(y)\bigr),
 \qquad y>0 .
\end{equation}
Take $y=Y=g^{-2}\geq4$ and put $C_Y=Ye^{2\pi a(Y-1/Y)}$. Then
\[
 P_a(1/Y)-C_YP_a(Y)=C_YV(Y)-V(1/Y)\leq C_Y ,
\]
and the contribution of a state to the left side is
$e^{-2\pi\Delta/Y}\bigl(1-Ye^{-2\pi(Y-1/Y)(\Delta-a)}\bigr)$. Since
$\Delta\geq g$, $a\leq g/2$ and $Y-1/Y\geq3/(4g^2)$, the subtracted
term is at most $g^{-2}e^{-3\pi/(4g)}\leq z^2e^{-2z}$ with
$z=1/g\geq2$, hence at most $4e^{-4}<\frac12$. Therefore
$\frac12P_a(g^2)\leq C_Y\leq g^{-2}e^{\pi/2}$, which is
\eqref{eq:thermal-cap}.

For $0<y\leq1$, \eqref{eq:thermal-S} with $y$ replaced by $1/y$,
monotonicity of $P_a$, $0\leq V\leq1$ and $P_a(1)\leq P_a(g^2)$ give
\eqref{eq:thermal-high}. Then $N_a(E)\leq e^{2\pi yE}P_a(y)$ with
$y=1/E$ gives \eqref{eq:count-bound}. Finally, integrating by parts
against $e^{-\beta E}$ and discarding the nonpositive boundary term at
$E_0$,
\[
 \sum_{\Delta_j>E_0}e^{-\beta\Delta_j}
 \leq\beta\int_{E_0}^\infty N_a(E)e^{-\beta E}\dd E
 \leq A_g\beta\int_{E_0}^\infty E\,e^{-(\beta-2\pi a)E}\dd E ,
\]
which is \eqref{eq:thermal-tail}. For $a=0$ the argument is unchanged.
\end{proof}

In particular, for $0<\beta\leq1$ and $a\leq\min\{g^2/4,\beta/(4\pi)\}$,
\begin{equation}\label{eq:thermal-moment}
 \sum_je^{-\beta\Delta_j}\leq C_g'\,\beta^{-1},
\end{equation}
by \eqref{eq:thermal-high} with $y=\beta/(2\pi)$, and
$N_a(ML)\leq A_gMLe^{2\pi aML}=O_M(L)$ for every fixed $M$: a
logarithmic energy window contains $O(L)$ states.

\subsection{Compactness}

\begin{theorem}[Compactness]\label{thm:compactness}
Fix $0<g\leq\frac12$. Let $Z_n$ be admissible of gap $g$ at
$c_n=1+12a_n$ with $a_n\downarrow0$, with states
$(h^{(n)}_j,\bar h^{(n)}_j)_{j\in\mathcal J_n}$. After passing to a
subsequence there is a countable family
$(h_j,\bar h_j)_{j\in\mathcal J_0}$ with
\[
 h_j,\bar h_j\geq0,\qquad h_j-\bar h_j\in\ZZ,\qquad h_j+\bar h_j\geq g,
 \qquad \sum_{j\in\mathcal J_0}e^{-2\pi y(h_j+\bar h_j)}<\infty\ \ (y>0),
\]
such that:
\begin{enumerate}[(a)]
\item the long measures $\rho_{a_n}$ converge vaguely on $\RR^2$ to
 $\rho_0=\sum_{j\in\mathcal J_0}A_{h_j}\otimes A_{\bar h_j}$;
\item $H_{a_n}\to H_0=(1-q)(1-\bar q)
 +\sum_{j\in\mathcal J_0}q^{h_j}\bar q^{\bar h_j}$ locally uniformly on
 $\HH$, together with all derivatives in $x$ and $y$;
\item $Z_0=H_0/|\eta|^2$ satisfies $Z_0(-1/\tau)=Z_0(\tau)=Z_0(\tau+1)$,
 and the family $\mathcal J_0$ is parity invariant.
\end{enumerate}
\end{theorem}

The limit may contain states with $h_j=0$ or $\bar h_j=0$; these are
terms $q^{h}\bar q^{\bar h}/|\eta|^2$ and not shortened characters. The
vacuum term of $H_0$ is still $(1-q)(1-\bar q)$ with coefficient one.

\begin{proof}
By \eqref{eq:thermal-cap}, the number of states of $Z_n$ with
$\Delta\leq E$ is at most $C_ge^{2\pi g^2E}$, uniformly in $n$ once
$a_n\leq g^2/4$, and their spins are integers with $|s|\leq E$. A
diagonal argument over $E\in\NN$ yields a subsequence along which, for
every $E$ that is not a limiting dimension, the finitely many states
below $E$ converge together with their spins. The limits form a locally
finite family $\mathcal J_0$ in which coinciding limits are repeated;
the closed conditions $\Delta\geq g$ and $h,\bar h\geq0$ persist, spins
stay integral, and parity invariance is preserved. This is (a).

For (b) we need uniform tails. By \eqref{eq:thermal-cap} and
\eqref{eq:thermal-high}, $P_{a_n}(y)$ is bounded uniformly in $n$ for
each fixed $y>0$. Hence on a compact subset
of $\HH$ with $y\geq y_0$, the contribution to $H_{a_n}$ of states with
$\Delta>E$ is at most $P_{a_n}(y_0/2)\,e^{-\pi y_0E}$, uniformly in $n$;
a derivative of order $k$ in $(x,y)$ costs a factor at most
$(2\pi\Delta)^k$ because $|s|\leq\Delta$, and is absorbed by replacing
$y_0/2$ with $y_0/4$. Together with (a) this gives (b), and the
convergence of the sum for $\mathcal J_0$ at every $y>0$ follows from
Fatou's lemma. The modular identities for
$\sqrt y\,e^{2\pi a_ny}H_{a_n}$ pass to the limit, which is (c). Since
$\Delta\geq g$ on $\mathcal J_0$, no state of the limit has weights
$(0,0)$, so the coefficient of $q^0\bar q^0$ in $H_0$ is one.
\end{proof}

\begin{definition}\label{def:converges-to}
In the situation of Theorem~\ref{thm:compactness} we say that the
sequence \emph{converges to} $\rho_0$ if (a) holds for the sequence
itself. An \emph{admissible sequence of gap
$g$} is a sequence $Z_n$ as in that theorem; we often index its objects
by $a=a_n$ rather than by $n$, writing $\rho_a$, $\mu_a$,
$\mathcal L_a$.
\end{definition}

We shall use vague convergence in the following form. Atoms of all the
measures $\rho_a$ have masses in $\frac14\ZZ_{>0}$, and each state has
total mass one. A \emph{cluster} of $\rho_0$ is the set of its states
with a given dimension and signed spin.

\begin{corollary}[Stabilization of clusters]\label{cor:cluster-stabilization}
Let an admissible sequence converge to $\rho_0$, and let $U\subset\RR^2$
be a bounded open set, invariant under the two reflections, whose
boundary does not meet $\supp\rho_0$. For all sufficiently small $a$ in
the sequence, the number of states of $\rho_a$ with support in $U$
equals that of $\rho_0$, no state of $\rho_a$ meets $\partial U$, and the
dimensions of the states in $U$ converge, with multiplicity and with
their spins, to those of $\rho_0$ in $U$.
\end{corollary}
\begin{proof}
Choose $E>\sup_U|X|^2$ that is not a dimension of $\rho_0$. By vague
convergence and integrality of the masses, for small $a$ the states of
$\rho_a$ with $\Delta<E$ are in bijection with those of $\rho_0$, with
equal spins and converging weights. Since $U$ is invariant under the two
reflections, the support of a state lies in $U$ or is disjoint from it.
A state of $\rho_0$ has its support in the open set $U$ or in the open
set $\RR^2\setminus\overline U$, and so, for small $a$, has the
corresponding state of $\rho_a$. States with $\Delta\geq E$ do not meet
$\overline U$.
\end{proof}

Statements that hold ``for all sufficiently small admissible $a$'' are
always obtained from statements about sequences by contradiction, and
the resulting thresholds are not effective.

\section{Classification of the limits at \texorpdfstring{$c=1$}{c=1}}
\label{sec:classification}

Theorem~\ref{thm:compactness} produces limits of the following kind.
Fix $0<g\leq\frac12$. A \emph{boundary partition function of gap $g$} is
a function $Z_0=H_0/|\eta|^2$ on $\HH$ with
$Z_0(-1/\tau)=Z_0(\tau)=Z_0(\tau+1)$ and
\begin{equation}\label{eq:cls-boundary-long}
 H_0=(1-q)(1-\bar q)+\sum_{j\in\mathcal J_0}q^{h_j}\bar q^{\bar h_j},
 \qquad h_j,\bar h_j\geq0,\quad h_j-\bar h_j\in\ZZ,\quad
 h_j+\bar h_j\geq g ,
\end{equation}
where $\mathcal J_0$ is countable and the sum converges absolutely on
$\HH$. Its long measure is
$\rho_0=\sum_{j\in\mathcal J_0}A_{h_j}\otimes A_{\bar h_j}$ and its Fock
measure is $\mu_0=\nu_{\vac}+\rho_0$. Parity invariance is not assumed in
this section.
Collecting equal exponents, $H_0=\sum d_{h,\bar h}\,q^h\bar q^{\bar h}$
with integers $d_{h,\bar h}$, the \emph{Fock coefficients}; this
expansion is unique. They are nonnegative except possibly at
$(h,\bar h)=(1,0)$ and $(0,1)$, where the vacuum contributes $-1$, and
$d_{0,0}=1$.

\subsection{The crystalline reduction}

The classification of all modular-invariant partition functions at
$c=1$ with discrete spectrum, under axioms that include positivity in
the irreducible $c=1$ characters, is due to Eberhardt and Levine
\cite{EL}. We use the harmonic-analytic part of their argument, in the
following form.

\begin{proposition}[{\cite[Theorem 3.1 and Sections 3.3--3.5]{EL}}]
\label{prop:cls-reduction}
Let $\mu$ be an even, real, purely atomic measure on $\RR^2$ whose atoms
have masses in $\frac14\ZZ$. Suppose that
\begin{enumerate}[(a)]
\item $|\mu|(\{|X|\leq\varrho\})\leq C\varrho^2$ for all $\varrho\geq1$;
\item $\mathbb S\mu=\mu$ as tempered distributions;
\item $P^2-Q^2\in\ZZ$ on $\supp\mu$.
\end{enumerate}
Then there are a finite set $\mathcal R\subset[1,\infty)$ and complex
numbers $c_r$ with $\mu=\sum_{r\in\mathcal R}c_r\,\rhoF_r$.
\end{proposition}

\begin{remark}\label{rem:cls-source}
We record how this statement is extracted from \cite{EL}, since it is
not displayed there in this form. Theorem~3.1 of \cite{EL}, applied to
$4\mu$, requires a tempered atomic measure with integer masses whose
transform $\mathbb S\mu$ is a measure of upper bounded density,
$|\mathbb S\mu|(\{|X|\leq\varrho\})\leq C\varrho^2$ for $\varrho\geq1$;
hypothesis (a) gives temperedness and, by (b), this bound. The subsequent
reduction \cite[(127)--(150)]{EL} of the resulting finite union of
lattice cosets to combinations of circle (Narain) combs uses, in
addition, only spin quantization (c), evenness, and (b). The authors
note that positivity enters their argument up to that point only
through the density bound, and that uniqueness of the vacuum is not
used. Their proof of Theorem~3.1 relies on Cohen's idempotent theorem
\cite{Cohen} and related results on Fourier quasicrystals, which we do
not reprove. Alternatively, a function of the form
\eqref{eq:cls-boundary-long} satisfies the full list of axioms of
\cite{EL}, so their final classification applies to it directly; the
additional solutions found there have a negative Fock coefficient at
$(h,\bar h)=(p^2,0)$ for large primes $p$ and are excluded by
\eqref{eq:cls-boundary-long}. Both routes lead to
Lemma~\ref{lem:cls-mixture} below.
\end{remark}

\begin{lemma}\label{lem:cls-growth}
The Fock measure $\mu_0$ of a boundary partition function satisfies the
hypotheses of Proposition~\ref{prop:cls-reduction}.
\end{lemma}
\begin{proof}
The measure is even and atomic, and its atoms have masses in
$\frac14\ZZ$ by construction; (c) holds because the spins are integers
and the points of the four vacuum terms have spin $0$ or $\pm1$.

For (a), let $P_0(y)=\sum_{j\in\mathcal J_0}e^{-2\pi y(h_j+\bar h_j)}$.
Since $|\nu_{\vac}|$ consists of the four vacuum terms with positive
signs,
\[
 \int e^{-2\pi y|X|^2}\dd|\mu_0|(X)
 \leq P_0(y)+(1+e^{-2\pi y})^2=H_0(iy)+4e^{-2\pi y}.
\]
Modular invariance of $\sqrt y\,H_0$ gives $H_0(iy)=y^{-1}H_0(i/y)
\leq y^{-1}(1+P_0(1))$ for $0<y\leq1$. Taking $y=\varrho^{-2}$ and using
$e^{-2\pi y|X|^2}\geq e^{-2\pi}$ on $\{|X|\leq\varrho\}$,
\[
 |\mu_0|(\{|X|\leq\varrho\})\leq e^{2\pi}\bigl((1+P_0(1))\varrho^2+4\bigr).
\]
In particular $\mu_0$ is a tempered distribution. For (b), note that
$\mathcal L_0(f)=\langle\mu_0,f\rangle$, so
Lemma~\ref{lem:gaussian-identity} gives
$\langle\mu_0,f\rangle=\langle\mu_0,\mathbb Sf\rangle$ for all
$f\in\mathcal G_{2\pi}$. This class contains the Hermite functions,
which span a dense subspace of the Schwartz space, and both sides are
continuous there. Hence $\mathbb S\mu_0=\mu_0$.
\end{proof}

The proof of (a) uses positivity only through the observation that the
total variation of $\mu_0$ exceeds its thermal trace by at most four
vacuum units; the general density estimate of \cite[Section~2]{EL} is not
needed.

\subsection{The mixture weights}

By Proposition~\ref{prop:cls-reduction} and Lemma~\ref{lem:cls-growth},
$\mu_0=\sum_{r\in\mathcal R}c_r\rhoF_r$ for a finite set
$\mathcal R\subset[1,\infty)$ of distinct radii, and pairing with
$G_\tau$ gives
\begin{equation}\label{eq:cls-theta-mixture}
 H_0=\sum_{r\in\mathcal R}c_r\,\Theta_r .
\end{equation}
Recall from \eqref{eq:circle-measures} that the monomials of $\Theta_t$
are indexed by the points $(u,v)=(mt,n/t)$ of $\Lambda_t$, and that two
points give the same monomial $q^h\bar q^{\bar h}$ exactly when they
are related by $(u,v)\mapsto\pm(u,v)$ or $\pm(v,u)$.

\begin{lemma}\label{lem:cls-mixture}
In \eqref{eq:cls-theta-mixture}, $c_r\in\frac12\NN$ for every
$r\in\mathcal R$, and $\sum_{r\in\mathcal R}c_r=1$.
\end{lemma}
\begin{proof}
Fix $r\in\mathcal R$ with $r>1$ and choose a prime $p$ larger than the
squares of all radii in $\mathcal R$. Consider the point
$(u,v)=(r,p/r)\in\Lambda_r$, of spin $p$, and let $(h,\bar h)$ be its
weights. A point $(mt,n/t)$ of $\Lambda_t$, $t>0$, has the same weights
if and only if it is one of $\pm(r,p/r)$, $\pm(p/r,r)$. In the first
case $mn=p$ and $t=r/m$, so $t\in\{r,r/p\}$; in the second $mn=p$ and
$t=p/(rm)$, so $t\in\{p/r,1/r\}$. For $t\in\mathcal R$, $t\neq r$, all
four values are impossible: $r/p<1$, $1/r<1$, and $p/r=t$ would give
$p=rt<p$. For $t=r$ the first case contributes the two points
$\pm(r,p/r)$, and the second would require $r^2=p/m\in\{1,p\}$, which is
excluded. Hence the coefficient of $q^h\bar q^{\bar h}$ in
\eqref{eq:cls-theta-mixture} is exactly $2c_r$. Since the spin $p$
exceeds one, no vacuum monomial contributes at these weights, so
$2c_r=d_{h,\bar h}\in\NN$.

If $1\in\mathcal R$, choose a prime $p$ larger than every radius in
$\mathcal R$ and consider $(u,v)=(p,p)\in\Lambda_1$, of weights
$(p^2,0)$. A point $(mt,n/t)$ with these weights is $\pm(p,p)$, so
$mn=p^2$ and $t=p/m\in\{p,1,1/p\}$; only $t=1$ lies in $\mathcal R$, and
it contributes two points. Thus $2c_1=d_{p^2,0}\in\NN$, because
$(p^2,0)\neq(1,0)$.

Finally the coefficient of $q^0\bar q^0$ is one in $H_0$ and in every
$\Theta_r$, so $\sum_rc_r=1$.
\end{proof}

\subsection{The classification}

For $r\geq1$ put
\begin{equation}\label{eq:cls-m-r}
 m_r=\one_{\{2r\in\ZZ\}}+\one_{\{r\in\{1,2\}\}}\in\{0,1,2\}.
\end{equation}

\begin{theorem}[Classification of the limits]\label{thm:classification}
Let $0<g\leq\frac12$.
\begin{enumerate}[(i)]
\item Every boundary partition function of gap $g$, and in particular
 every limit in Theorem~\ref{thm:compactness}, has the form
\begin{equation}\label{eq:cls-two-circle}
 Z_0=\tfrac12(Z_R+Z_t),\qquad 1\leq R,t\leq(2g)^{-1/2},\qquad
 2R\in\ZZ\ \text{ or }\ 2t\in\ZZ ,
\end{equation}
 where $R=t$ is allowed. Equivalently $\rho_0=\sigma(R,t)\in\mathcal B_g$.
\item Conversely, for every pair $(R,t)$ as in \eqref{eq:cls-two-circle}
 the measure $\sigma(R,t)$ is positive, each of its weights
 $(h,\bar h)$ has a nonnegative integer multiplicity, all its states
 have integer spin and dimension at least $1/(2\max(R,t)^2)\geq g$, and
 $\frac12(Z_R+Z_t)$ is modular invariant.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By Lemma~\ref{lem:cls-mixture} either one radius occurs with weight
one or two radii occur with weight $\frac12$, so
$H_0=\frac12(\Theta_R+\Theta_t)$ with $R,t\geq1$, possibly equal. The
long part of $H_0$ is
\begin{equation}\label{eq:cls-long-numerator}
 \tfrac12(\Theta_R+\Theta_t)-(1-q)(1-\bar q)
 =\tfrac12(\Theta_R+\Theta_t)-1+q+\bar q-q\bar q ,
\end{equation}
and all its coefficients must be nonnegative. Only the coefficient at
$(h,\bar h)=(1,1)$ can fail to be. The points of $\Lambda_r$ with
weights $(1,1)$ are $(u,v)=(\pm2,0)$ and $(0,\pm2)$, which lie in
$\Lambda_r$ when $2/r\in\ZZ$, respectively $2r\in\ZZ$. For $r\geq1$ the
first condition holds only for $r\in\{1,2\}$, so the coefficient of
$q\bar q$ in $\Theta_r$ is $2m_r$, and the requirement is
\[
 m_R+m_t\geq1 ,
\]
that is, $2R\in\ZZ$ or $2t\in\ZZ$. The lowest nonzero dimension in
$\Theta_r$, $r\geq1$, is $1/(2r^2)$, attained at $(u,v)=(0,\pm1/r)$. The
corresponding scalar monomial has weights different from $(1,1)$, so it
survives in \eqref{eq:cls-long-numerator}, and the gap condition gives
$\max(R,t)\leq(2g)^{-1/2}$.

(ii) Every coefficient of $\Theta_r$ other than the constant term is
even, because $\lambda\mapsto-\lambda$ acts freely on
$\Lambda_r\setminus\{0\}$ and preserves the weights. Hence
$\frac12(\Theta_R+\Theta_t)$ has integer coefficients and constant term
one. In \eqref{eq:cls-long-numerator} the constant term cancels, the
coefficients at $(1,0)$ and $(0,1)$ are increased by one, and the
coefficient at $(1,1)$ is $m_R+m_t-1\geq0$. Thus all coefficients are
nonnegative integers. The remaining assertions follow from the
properties of $\Theta_r$ already used.
\end{proof}

\begin{remark}\label{rem:cls-averages}
The average of two different circle partition functions, for example
$\frac12(Z_1+Z_{\sqrt2})$ with gap $\frac14$, is not the partition
function of a conformal field theory: it is excluded in
\cite[Section~4.1]{EL} by an argument that uses current Ward identities
and nondegeneracy of two-point functions. Neither is available for a
limit of partition functions, so these averages must be retained here.
\end{remark}

We collect the elementary properties of the measures $\sigma(R,t)$ that
are used repeatedly.

\begin{lemma}\label{lem:boundary-clusters}
Let $\sigma(R,t)\in\mathcal B_g$ and $\mu_0=\frac12\rhoF_R+\frac12\rhoF_t$.
\begin{enumerate}[(i)]
\item $\mathbb S\mu_0=\mu_0$, $\mathcal C\mu_0=\mu_0$, and
 $\supp\mu_0\subset\Lambda_R\cup\Lambda_{1/R}\cup\Lambda_t\cup\Lambda_{1/t}$.
\item $\nu_{\vac}$ is supported on the nine points with
 $P,Q\in\{0,\pm1\}$, which lie in $\Lambda_1$; in light-cone coordinates
 they are $(0,0)$, $(\pm1,\pm1)$, $(\pm2,0)$ and $(0,\pm2)$.
\item Every cluster of $\sigma(R,t)$ consists of at most four states.
\item The scalar cluster of $\sigma(R,t)$ at dimension two consists of
 $m_R+m_t-1$ states, with $m_r$ as in \eqref{eq:cls-m-r}; the Fock
 measure $\mu_0$ has $m_R+m_t$ unit states there.
\item No state of $\sigma(R,t)$ has dimension below $1/(2\max(R,t)^2)$,
 and for every $E$ the number of its states of dimension at most $E$ is
 at most $A_g\max(E,1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) follows from \eqref{eq:circle-invariance} and (ii) from
\eqref{eq:physical-measures}. For (iii), the coefficient of a monomial
in $\Theta_r$ is the number of points of $\Lambda_r$ among the at most
four points $\pm(u,v)$, $\pm(v,u)$, hence at most four, and so is the
coefficient in the average; the vacuum subtraction increases a
coefficient only at $(1,0)$ and $(0,1)$, where the coefficient of
$\Theta_r$ is $2\cdot\one_{\{r=1\}}$ and the number of states is at most
three. (iv) was shown in the proof of
Theorem~\ref{thm:classification}, and (v) there and in
Lemma~\ref{lem:thermal}.
\end{proof}

\subsection{A first consequence: emergent near-currents}

Although it is not needed in the sequel, the classification already
shows that an admissible partition function with $c$ close to one must
contain spin-one states close to the unitarity bound. For $r\geq1$ put
$D_r=\frac12(r^2+r^{-2})$ and let $B_g=g+\frac1{4g}=D_{(2g)^{-1/2}}$.

\begin{corollary}\label{cor:cls-near-currents}
Fix $0<g\leq\frac12$, $b>B_g$ and $\delta>0$. For all sufficiently
small $a>0$, every admissible partition function of gap $g$ at
$c=1+12a$ has exactly three pairs of states of spin $\pm1$ with
$\Delta\leq b$, and at least one of them has $1<\Delta<1+\delta$.
\end{corollary}
\begin{proof}
In $\Theta_r$ the monomials of spin $+1$ come from the two points
$(u,v)=\pm(r,1/r)$ of $\Lambda_r$, at dimension $D_r$; with weight
$\frac12$ they contribute one state to $\sigma(R,t)$, and the term $q$
of \eqref{eq:cls-long-numerator} contributes one state at dimension one.
Spin $-1$ is symmetric. Hence the spin-one states of
$\sigma(R,t)\in\mathcal B_g$ have dimensions $1$, $D_R$, $D_t$, all in
$[1,B_g]$. If the statement failed along a sequence $a_n\downarrow0$,
Theorems~\ref{thm:compactness} and~\ref{thm:classification} and
Corollary~\ref{cor:cluster-stabilization}, applied to
$U=\{|X|^2<b'\}$ and $U=\{|X|^2<1+\delta'\}$ with $b'\geq b$ and
$0<\delta'\leq\delta$ chosen so that $b'$ and $1+\delta'$ are not
dimensions of $\rho_0$, would give a contradiction. The inequality $\Delta>1$ is part of
Definition~\ref{def:admissible}.
\end{proof}

\section{Rigidity of lattice-supported modular distributions and the
localization obstruction}
\label{sec:rigidity}

Expanding the spectrum of an admissible partition function to finite
order about points of circle lattices produces a distribution on
momentum space with discrete support. This section determines the
distributions of this kind that are invariant under $\mathbb S$ and
$\mathcal C$, and derives a quantitative consequence. The results are
of three kinds.
\begin{enumerate}[(a)]
\item A tempered distribution that is supported on a finite union of
 circle lattices and invariant under $\mathbb S$ and $\mathcal C$ is a
 finite sum of polynomials in the boost generator $\mathcal K$ applied
 to circle combs (Theorems~\ref{thm:grid-rigidity},
 \ref{thm:circle-union} and~\ref{thm:circle-jets}). In particular its
 local expansion at the origin is a multiple of $\delta_0$, and in the
 even sector it is a combination of radius derivatives of the circle
 Fock measures $\rhoF_r$.
\item The statement about the origin has a finite quantitative form:
 finitely many Gaussian-mixture test functions bound every derivative
 coefficient at the origin of a $\mathcal C$-invariant distribution by
 its $\mathbb S$-defect (Theorem~\ref{thm:origin-certificate}), with at
 most a finite-power loss when one radius moves
 (Proposition~\ref{prop:moving-certificate}).
\item The shifted vacuum of an admissible partition function
 contributes $-\frac a4(\partial_P^2+\partial_Q^2)\delta_0$ at the
 origin. Consequently the low spectrum cannot be localized, with a
 power-law error in a logarithmic window, on a fixed finite union of
 circle lattices together with one moving pair
 (Theorems~\ref{thm:fixed-localization}
 and~\ref{thm:moving-localization}).
\end{enumerate}

\subsection{Distributions with discrete support}
\label{subsec:rig-conventions}

In this section $T$ denotes a distribution on $\RR^2$. Multi-indices
refer to the momentum coordinates,
$\partial^\alpha=\partial_P^{\alpha_1}\partial_Q^{\alpha_2}$, and
$\mathcal A_q=\{\alpha\in\NN^2:|\alpha|\leq q\}$.

\paragraph{Local coefficients.}
Let $S\subset\RR^2$ be closed and discrete. A distribution $T$ with
$\supp T\subset S$ has a unique expansion
\begin{equation}\label{eq:rig-local-form}
 T=\sum_{x\in S}\sum_{\alpha}c_\alpha(x)\,\partial^\alpha\delta_x ,
\end{equation}
in which, for each $x$, only finitely many $c_\alpha(x)$ are nonzero;
conversely every such array of complex numbers defines a distribution,
the sum being locally finite. We say that $T$ has \emph{local order at
most $q$} if $c_\alpha(x)=0$ whenever $|\alpha|>q$. The numbers
$c_\alpha(0)$ with $|\alpha|\geq1$ are the \emph{positive-order origin
coefficients} of $T$. A tempered distribution has finite order, so a
tempered distribution with support in $S$ has local order at most $q$
for some $q<\infty$. A function \emph{vanishes to order at least
$q+1$} at a point if all its derivatives of order at most $q$ vanish
there.

\begin{lemma}\label{lem:rig-local-pairing}
Let $T$ be a tempered distribution with support in a closed discrete
set $S$ and of local order at most $q$, with coefficients as in
\eqref{eq:rig-local-form}.
\begin{enumerate}[(i)]
\item Let $F_0\subset S$ be finite and let $\psi$ be a Schwartz
 function that vanishes to order at least $q+1$ at every point of
 $S\setminus F_0$. Then
 \[
 \langle T,\psi\rangle=\sum_{x\in F_0}\sum_{|\alpha|\leq q}
 (-1)^{|\alpha|}c_\alpha(x)\,\partial^\alpha\psi(x).
 \]
\item Let $\omega$ be a smooth function, all of whose derivatives are
 polynomially bounded, that vanishes to order at least $q+1$ at every
 point of $S$. Then $\omega T=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\chi\in C_c^\infty(\RR^2)$ equal one near the origin and put
$\chi_\varrho(X)=\chi(X/\varrho)$. Then $\chi_\varrho\psi\to\psi$ in the
Schwartz space as $\varrho\to\infty$, so
$\langle T,\psi\rangle=\lim_\varrho\langle T,\chi_\varrho\psi\rangle$.
The support of $\chi_\varrho\psi$ meets finitely many points of $S$, and
by \eqref{eq:rig-local-form}
\[
 \langle T,\chi_\varrho\psi\rangle=\sum_{x\in S}\sum_{|\alpha|\leq q}
 (-1)^{|\alpha|}c_\alpha(x)\,\partial^\alpha(\chi_\varrho\psi)(x).
\]
By the Leibniz rule the derivatives of order at most $q$ of
$\chi_\varrho\psi$ vanish at every $x\in S\setminus F_0$, and for large
$\varrho$ they agree with those of $\psi$ at the points of $F_0$.

(ii) For a Schwartz function $f$, the function $\omega f$ is a Schwartz
function vanishing to order at least $q+1$ on $S$, so
$\langle\omega T,f\rangle=\langle T,\omega f\rangle=0$ by (i) with
$F_0=\emptyset$.
\end{proof}

\paragraph{Translations, characters, reflections.}
For $w\in\RR^2$ let $(\tau_wf)(X)=f(X+w)$ and
$\chi_w(X)=e^{2\pi iB(w,X)}$; on distributions,
$\langle\tau_wT,f\rangle=\langle T,\tau_{-w}f\rangle$, so that
$\tau_w\delta_x=\delta_{x-w}$. From \eqref{eq:S-transform},
$\mathbb S(\chi_wf)=\tau_w\mathbb Sf$ and
$\mathbb S(\tau_{-w}f)=\chi_w\mathbb Sf$ for Schwartz functions, and by
duality $\mathbb S(\chi_wT)=\tau_w\mathbb ST$ for tempered $T$.
Hence, for vectors $w_i$ and integers $m_i\geq0$,
\begin{equation}\label{eq:rig-intertwine}
 \prod_i(\tau_{w_i}-I)^{m_i}
 =\mathbb S\circ\Bigl(\prod_i(\chi_{w_i}-1)^{m_i}\Bigr)\circ\mathbb S^{-1}
\end{equation}
on tempered distributions, the middle factor acting by multiplication.
Let $\check T$ denote the image of $T$ under $X\mapsto-X$. Since
$\mathbb S^2f=\check f$, the distribution $\mathbb S^{-1}T$ is the
reflection of $\mathbb ST$; it has the same local orders as
$\mathbb ST$, and its support is the reflection of that of
$\mathbb ST$. If $T$ is even, then $\mathbb S^{-1}T=\mathbb ST$, and
$\langle T,f\rangle=\langle T,f^{\rm ev}\rangle$ for every test
function $f$.

\paragraph{Lattices, grids and combs.}
For a full-rank lattice $\Gamma\subset\RR^2$ the dual lattice with
respect to the Lorentzian pairing is
\[
 \Gamma^\vee=\{w\in\RR^2:B(w,\lambda)\in\ZZ\text{ for all }
 \lambda\in\Gamma\},\qquad(\Gamma^\vee)^\vee=\Gamma .
\]
If $w\in\Gamma^\vee$ then $\chi_w-1$ vanishes on $\Gamma$. We call
$\Gamma$ a \emph{grid} if $\Gamma^\vee\subset\Gamma$. The quotient
$\Gamma/\Gamma^\vee$ is then finite, and for
$\gamma\in\Gamma/\Gamma^\vee$ we define the \emph{coset comb} and the
space of comb measures
\[
 e_\gamma=\sum_{\lambda\in\gamma+\Gamma^\vee}\delta_\lambda,\qquad
 \mathcal E(\Gamma)=\operatorname{span}
 \{e_\gamma:\gamma\in\Gamma/\Gamma^\vee\}.
\]
Two families of grids occur. The \emph{rational momentum grid}
$(2k)^{-1}\ZZ^2$, in the coordinates $(P,Q)$ and for an integer
$k\geq1$, has dual $k\ZZ^2$. The \emph{hyperbolic grid}
\[
 d^{-1}\Lambda_r=\Bigl\{(u,v)=\Bigl(\frac{mr}d,\frac n{dr}\Bigr):
 m,n\in\ZZ\Bigr\},\qquad d\geq1\text{ an integer},\ r>0,
\]
has dual $d\Lambda_r$, which consists of the points with
$m,n\in d^2\ZZ$; its spin function is $s=mn/d^2$. For $d=1$ the grid
is the self-dual lattice $\Lambda_r$ and its only comb is $e_r$.

Poisson summation takes the following form. Let
$(\mathsf b_1,\mathsf b_2)$ be a basis of $\Gamma^\vee$ and
$(\mathsf b_1^*,\mathsf b_2^*)$ the basis of $\Gamma$ with
$B(\mathsf b_i,\mathsf b_k^*)=\one_{i=k}$. For a Schwartz function $f$
and $\gamma\in\Gamma$ put
$\phi(x)=f(x_1\mathsf b_1^*+x_2\mathsf b_2^*)\,
e^{2\pi iB(\gamma,x_1\mathsf b_1^*+x_2\mathsf b_2^*)}$, $x\in\RR^2$.
The substitution $X'=x_1\mathsf b_1^*+x_2\mathsf b_2^*$ in
\eqref{eq:S-transform} gives
$\mathbb Sf(\gamma+n_1\mathsf b_1+n_2\mathsf b_2)
=c_\Gamma\int\phi(x)e^{2\pi in\cdot x}\dd x$,
where $c_\Gamma$ is the absolute value of the determinant of
$(\mathsf b_1^*,\mathsf b_2^*)$ in light-cone coordinates, and the
classical Poisson formula
$\sum_{n\in\ZZ^2}\int\phi(x)e^{2\pi in\cdot x}\dd x
=\sum_{n\in\ZZ^2}\phi(n)$ yields
$\langle\mathbb Se_\gamma,f\rangle
=c_\Gamma\sum_{\mu\in\Gamma}e^{2\pi iB(\gamma,\mu)}f(\mu)$. The phase
depends only on the classes of $\gamma$ and $\mu$ modulo $\Gamma^\vee$,
so
\begin{equation}\label{eq:rig-poisson}
 \mathbb Se_\gamma=c_\Gamma\sum_{\delta\in\Gamma/\Gamma^\vee}
 e^{2\pi iB(\gamma,\delta)}\,e_\delta,\qquad
 c_\Gamma=[\Gamma:\Gamma^\vee]^{-1/2}.
\end{equation}
The value of $c_\Gamma$ follows because the matrix of $B$ in light-cone
coordinates has determinant $-1$, so that the covolumes of $\Gamma$ and
$\Gamma^\vee$ are reciprocal. For $\Gamma=d^{-1}\Lambda_r$ one has
$c_\Gamma=d^{-2}$, and \eqref{eq:rig-poisson} with $d=1$ is the first
identity in \eqref{eq:circle-invariance}. In particular
$\mathcal E(\Gamma)$ is mapped into itself by $\mathbb S$, and by
$\mathbb S^{-1}$ because $\check e_\gamma=e_{-\gamma}$.

\paragraph{Polynomial differential operators.}
Let $\mathcal W$ be the algebra of linear differential operators on
$\RR^2$ with polynomial coefficients. It acts on distributions and
preserves temperedness. Every $\mathsf A\in\mathcal W$ has a unique
\emph{normal form} $\mathsf A=\sum_\alpha\partial^\alpha\circ p_\alpha$
with polynomials $p_\alpha$, almost all zero, and for a closed discrete
set $S$
\begin{equation}\label{eq:rig-normal-action}
 \mathsf A\sum_{\lambda\in S}\delta_\lambda
 =\sum_\alpha\sum_{\lambda\in S}p_\alpha(\lambda)\,
 \partial^\alpha\delta_\lambda .
\end{equation}
We use the generators
\begin{equation}\label{eq:rig-generators}
 \mathsf x_1=P,\qquad\mathsf x_2=Q,\qquad
 \mathsf y_1=\frac{\partial_P}{4\pi i},\qquad
 \mathsf y_2=-\frac{\partial_Q}{4\pi i},
\end{equation}
whose only nonzero commutators are
\begin{equation}\label{eq:rig-commutators}
 [\mathsf y_1,\mathsf x_1]=\frac1{4\pi i},\qquad
 [\mathsf y_2,\mathsf x_2]=-\frac1{4\pi i}.
\end{equation}
For $\mathsf A\in\mathcal W$ and an integer $\nu$ put
$\sigma(\mathsf A)=\mathbb S\mathsf A\mathbb S^{-1}$ and
$\kappa_\nu(\mathsf A)=\mathcal C^\nu\mathsf A\mathcal C^{-\nu}$.
Differentiating \eqref{eq:S-transform} under the integral sign and
integrating by parts gives, for Schwartz functions,
$\mathbb S(Pf)=(4\pi i)^{-1}\partial_P\mathbb Sf$,
$\mathbb S(\partial_Pf)=-4\pi iP\,\mathbb Sf$,
$\mathbb S(Qf)=-(4\pi i)^{-1}\partial_Q\mathbb Sf$ and
$\mathbb S(\partial_Qf)=4\pi iQ\,\mathbb Sf$; these identities extend to
tempered distributions by duality. Together with
$\mathcal C^\nu\partial_P\mathcal C^{-\nu}=\partial_P-4\pi i\nu P$ and
$\mathcal C^\nu\partial_Q\mathcal C^{-\nu}=\partial_Q+4\pi i\nu Q$ they
show that $\sigma$ and $\kappa_\nu$ are automorphisms of $\mathcal W$,
given on the generators by
\begin{equation}\label{eq:rig-sigma-kappa}
 \sigma:(\mathsf x_j,\mathsf y_j)\mapsto(\mathsf y_j,-\mathsf x_j),
 \qquad
 \kappa_\nu:(\mathsf x_j,\mathsf y_j)\mapsto
 (\mathsf x_j,\,\mathsf y_j-\nu\mathsf x_j),\qquad j=1,2 .
\end{equation}
The boost generator \eqref{eq:boost} is
$\mathcal K=-4\pi i\,(\mathsf x_1\mathsf y_2-\mathsf x_2\mathsf y_1)$.
Since $\mathsf x_1,\mathsf y_1$ commute with $\mathsf x_2,\mathsf y_2$,
the element $\mathsf x_1\mathsf y_2-\mathsf x_2\mathsf y_1$ is fixed by
both substitutions in \eqref{eq:rig-sigma-kappa}. Therefore
\begin{equation}\label{eq:rig-K-facts}
 \mathbb S\mathcal K=\mathcal K\mathbb S,\qquad
 \mathcal C\mathcal K=\mathcal K\mathcal C,\qquad
 \mathcal K\delta_0=0 ,
\end{equation}
the last identity because $P\partial_Q\delta_0=\partial_Q(P\delta_0)=0$
and likewise for $Q\partial_P\delta_0$. Thus
$p(\mathcal K)\delta_0=p(0)\delta_0$ for every polynomial $p$. Away
from the origin the opposite holds. For $x=(P_x,Q_x)$ the identity
$f\,\partial^\alpha\delta_x=\sum_{\beta\leq\alpha}(-1)^{|\alpha-\beta|}
\binom\alpha\beta(\partial^{\alpha-\beta}f)(x)\,\partial^\beta\delta_x$
shows that $\mathcal K\partial^\alpha\delta_x
=(Q_x\partial_P+P_x\partial_Q)\partial^\alpha\delta_x$ plus terms of
order at most $|\alpha|$, and by induction
\begin{equation}\label{eq:rig-K-nonzero}
 p(\mathcal K)\delta_x=\hat p\,(Q_x\partial_P+P_x\partial_Q)^j\delta_x
 +(\text{terms of order}<j)
\end{equation}
for a polynomial $p$ of degree $j$ with leading coefficient $\hat p$.
If $x\neq0$ this distribution is nonzero and has local order exactly
$j$. In particular the powers of $\mathcal K$ are linearly independent
in $\mathcal W$.

\subsection{Polynomial comb representations}
\label{subsec:rig-combs}

\begin{lemma}[Two difference equations modulo finite support]
\label{lem:difference-newton}
Let $c:\ZZ^2\to\CC$ be an arbitrary function and $m\geq1$ an integer.
Let $\mathsf D_1,\mathsf D_2$ be the forward differences in the two
coordinate directions,
$(\mathsf D_1c)(n_1,n_2)=c(n_1+1,n_2)-c(n_1,n_2)$ and similarly for
$\mathsf D_2$. If $\mathsf D_1^mc$ and $\mathsf D_2^mc$ have finite
support, then $c=p+c_0$, where $c_0$ has finite support and $p$ is the
restriction to $\ZZ^2$ of a polynomial of degree at most $m-1$ in each
variable separately. No growth condition on $c$ is assumed.
\end{lemma}
\begin{proof}
Identify a finitely supported function $f$ on $\ZZ^2$ with the Laurent
polynomial $\sum_nf(n)z_1^{n_1}z_2^{n_2}$. Under this identification
$\mathsf D_i$ becomes multiplication by $z_i^{-1}-1$. Put
$f_i=\mathsf D_i^mc$ and $\pi_i=(z_i^{-1}-1)^m$. Since $\mathsf D_1$
and $\mathsf D_2$ commute,
$\mathsf D_2^mf_1=\mathsf D_1^mf_2$, that is, $\pi_2f_1=\pi_1f_2$ in
the ring $\CC[z_1^{\pm1},z_2^{\pm1}]$. This ring is a unique
factorization domain in which $1-z_1$ and $1-z_2$ are non-associate
primes, so $\pi_1$ divides $f_1$: there is a Laurent polynomial $c_0$
with $f_1=\pi_1c_0$. Cancelling $\pi_1$ in
$\pi_2\pi_1c_0=\pi_1f_2$ gives $f_2=\pi_2c_0$. Regarding $c_0$ as a
finitely supported function, we obtain
$\mathsf D_1^m(c-c_0)=\mathsf D_2^m(c-c_0)=0$.

Put $p=c-c_0$. For fixed $n_2$, the function $n_1\mapsto p(n_1,n_2)$
on $\ZZ$ has vanishing $m$-th difference. Such a function is
determined, in both directions, by its values at $0,\dots,m-1$, and the
Newton polynomial
$\sum_{k<m}\binom{n_1}k(\mathsf D_1^kp)(0,n_2)$ has the same values
and also vanishing $m$-th difference; hence
$p(n_1,n_2)=\sum_{k<m}\binom{n_1}k(\mathsf D_1^kp)(0,n_2)$ for all
$n_1\in\ZZ$. Each coefficient $n_2\mapsto(\mathsf D_1^kp)(0,n_2)$ has
vanishing $m$-th difference in $n_2$ and is, by the same argument, a
polynomial of degree at most $m-1$ in $n_2$.
\end{proof}

The corresponding statement in one variable is false: the indicator
function of $\NN$ has a finitely supported first difference. Two
independent directions are essential.

\begin{lemma}[Differences along one class]
\label{lem:rig-transverse-differences}
Let $(\Gamma_i)_{i\in\mathsf I}$ be finitely many full-rank lattices in
$\RR^2$ with $\Gamma_i\cap\Gamma_{i'}=\{0\}$ for $i\neq i'$, let
$S=\bigcup_i\Gamma_i$, let $m\geq1$ be an integer and
$j\in\mathsf I$.
\begin{enumerate}[(i)]
\item For any subgroups $G_i\subset\Gamma_i$ of finite index,
 $i\neq j$, there are vectors $w_i\in G_i$ such that
 \begin{equation}\label{eq:rig-avoid}
 \sum_{i\neq j}k_iw_i\notin\Gamma_j\qquad
 \text{whenever }0\leq k_i\leq m\text{ and not all }k_i\text{ vanish}.
 \end{equation}
 In particular $w_i\neq0$.
\item Let $w_i\in\Gamma_i$, $i\neq j$, satisfy \eqref{eq:rig-avoid},
 let $w\in\Gamma_j$, and put
 $\mathsf D=(\tau_w-I)^m\prod_{i\neq j}(\tau_{w_i}-I)^m$. There is a
 finite set $F_0\subset\Gamma_j$ with the following property. If $T$ is
 any distribution of the form \eqref{eq:rig-local-form} on $S$, with
 arbitrary coefficients, and $\mathsf DT=0$, then for every $\alpha$
 \begin{equation}\label{eq:rig-class-difference}
 \sum_{k=0}^m(-1)^{m-k}\binom mk\,c_\alpha(y+kw)=0
 \qquad\text{for all }y\in\Gamma_j\setminus F_0 .
 \end{equation}
\end{enumerate}
If $\mathsf I=\{j\}$, then $\mathsf D=(\tau_w-I)^m$ and
$F_0=\emptyset$.
\end{lemma}
\begin{proof}
(i) We choose the vectors one at a time. Suppose that $w_i$ has been
chosen for $i$ in a subset $\mathsf I'\subset\mathsf I\setminus\{j\}$,
in such a way that \eqref{eq:rig-avoid} holds for all tuples with
$k_i=0$ for $i\notin\mathsf I'$, and let
$i_0\in\mathsf I\setminus(\mathsf I'\cup\{j\})$. The additional
conditions for $\mathsf I'\cup\{i_0\}$ are those with $k_{i_0}\geq1$
and $k_i=0$ for $i\notin\mathsf I'\cup\{i_0\}$. Each of these finitely
many conditions is violated by at most one vector of $G_{i_0}$: if $w$
and $w'$ both violate it, then
$k_{i_0}(w-w')\in\Gamma_j\cap\Gamma_{i_0}=\{0\}$. Since $G_{i_0}$ is
infinite, an admissible $w_{i_0}$ exists. The condition with $k_i=1$
and all other coefficients zero says $w_i\notin\Gamma_j$, so
$w_i\neq0$.

(ii) Extend $c_\alpha$ by zero outside $S$. Expanding the product,
$\mathsf D=\sum_{\mathbf k}\varkappa_{\mathbf k}\,
\tau_{\mathsf w_{\mathbf k}}$, where
$\mathbf k=(k_i)_{i\in\mathsf I}$ runs over
$\{0,\dots,m\}^{\mathsf I}$,
$\varkappa_{\mathbf k}=\prod_i(-1)^{m-k_i}\binom m{k_i}$ and
$\mathsf w_{\mathbf k}=k_jw+\sum_{i\neq j}k_iw_i$. Since
$\tau_{w'}\delta_x=\delta_{x-w'}$, the coefficient of
$\partial^\alpha\delta_y$ in $\mathsf DT$ is
$\sum_{\mathbf k}\varkappa_{\mathbf k}\,
c_\alpha(y+\mathsf w_{\mathbf k})$. Let $y\in\Gamma_j$. If $k_i=0$ for
all $i\neq j$, then $\mathsf w_{\mathbf k}=k_jw$, and these terms add
up to $(-1)^{m(|\mathsf I|-1)}$ times the left side of
\eqref{eq:rig-class-difference}. For every other $\mathbf k$ we have
$y+\mathsf w_{\mathbf k}\notin\Gamma_j$ by \eqref{eq:rig-avoid}, so
$c_\alpha(y+\mathsf w_{\mathbf k})$ can be nonzero only if
$y+\mathsf w_{\mathbf k}\in\Gamma_i$ for some $i\neq j$. For fixed
$\mathbf k$ and $i$ at most one $y\in\Gamma_j$ has this property,
because the difference of two such points lies in
$\Gamma_j\cap\Gamma_i$. Let $F_0$ be the finite set of all
$y\in\Gamma_j$ obtained in this way. For $y\in\Gamma_j\setminus F_0$
the vanishing of the coefficient of $\partial^\alpha\delta_y$ in
$\mathsf DT$ is \eqref{eq:rig-class-difference}.
\end{proof}

\begin{lemma}[Polynomial combs for transverse grids]
\label{lem:transverse-combs}
Let $(\Gamma_i)_{i\in\mathsf I}$ be finitely many grids in $\RR^2$ with
$\Gamma_i\cap\Gamma_{i'}=\{0\}$ for $i\neq i'$, and let
$e_{i,\gamma}$, $\gamma\in\Gamma_i/\Gamma_i^\vee$, be the coset combs
of $\Gamma_i$.
\begin{enumerate}[(i)]
\item \emph{Faithfulness.} If operators
 $\mathsf A_{i,\gamma}\in\mathcal W$ satisfy
 $\sum_{i,\gamma}\mathsf A_{i,\gamma}e_{i,\gamma}=0$, then
 $\mathsf A_{i,\gamma}=0$ for all $i$ and $\gamma$.
\item \emph{Representation.} If $T$ is a tempered distribution such
 that $T$ and $\mathbb ST$ are supported in $\bigcup_i\Gamma_i$, then
 there are operators $\mathsf A_{i,\gamma}\in\mathcal W$, unique by
 the first part, with
 \begin{equation}\label{eq:rig-comb-form}
 T=\sum_{i\in\mathsf I}\ \sum_{\gamma\in\Gamma_i/\Gamma_i^\vee}
 \mathsf A_{i,\gamma}\,e_{i,\gamma}.
 \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Write $\mathsf A_{i,\gamma}=\sum_\alpha\partial^\alpha\circ
p_{i,\gamma,\alpha}$ in normal form. A point $\lambda\neq0$ of
$\bigcup_i\Gamma_i$ lies in exactly one $\Gamma_i$ and in exactly one
coset $\gamma+\Gamma_i^\vee$, and by \eqref{eq:rig-normal-action} the
coefficient of $\partial^\alpha\delta_\lambda$ in the sum is
$p_{i,\gamma,\alpha}(\lambda)$. Hence each $p_{i,\gamma,\alpha}$
vanishes on the coset $\gamma+\Gamma_i^\vee$ with at most the origin
removed. In lattice coordinates $(n_1,n_2)$ on this coset, the
polynomial vanishes identically on every line $n_2=\mathrm{const}$ that
does not contain the removed point, hence on infinitely many parallel
lines, hence identically.

(ii) Let $S=\bigcup_i\Gamma_i$ and let $m$ be a common bound for the
local orders of $T$ and $\mathbb ST$; write $T$ as in
\eqref{eq:rig-local-form}. Fix $j\in\mathsf I$ and a basis
$(\mathsf b_1,\mathsf b_2)$ of $\Gamma_j^\vee$. For $\iota\in\{1,2\}$
choose vectors $w_i^{(\iota)}\in\Gamma_i^\vee$, $i\neq j$, as in
Lemma~\ref{lem:rig-transverse-differences}(i) with $m+1$ in place of
$m$, and put
\[
 \mathsf D^{(\iota)}=(\tau_{\mathsf b_\iota}-I)^{m+1}\prod_{i\neq j}
 (\tau_{w_i^{(\iota)}}-I)^{m+1},\qquad
 \omega^{(\iota)}=(\chi_{\mathsf b_\iota}-1)^{m+1}\prod_{i\neq j}
 (\chi_{w_i^{(\iota)}}-1)^{m+1}.
\]
Every point of $S$ lies in some $\Gamma_i$, on which the $i$-th factor
of $\omega^{(\iota)}$ vanishes to order $m+1$, because the vector of
that factor lies in $\Gamma_i^\vee$. The distribution
$\mathbb S^{-1}T$ is supported in $S$ and has local order at most $m$,
so $\omega^{(\iota)}\mathbb S^{-1}T=0$ by
Lemma~\ref{lem:rig-local-pairing}(ii), and
$\mathsf D^{(\iota)}T=0$ by \eqref{eq:rig-intertwine}.
Lemma~\ref{lem:rig-transverse-differences}(ii) shows that, for
every $\alpha$ and every coset $\gamma+\Gamma_j^\vee$, the function
$(n_1,n_2)\mapsto c_\alpha(\gamma+n_1\mathsf b_1+n_2\mathsf b_2)$ on
$\ZZ^2$ has finitely supported differences of order $m+1$ in both
directions. By Lemma~\ref{lem:difference-newton} it differs from a
polynomial in $(n_1,n_2)$ at finitely many points only. Thus there are
polynomials $p_{j,\gamma,\alpha}$ on $\RR^2$, zero for $|\alpha|>m$,
with $c_\alpha(\lambda)=p_{j,\gamma,\alpha}(\lambda)$ for all but
finitely many $\lambda\in\gamma+\Gamma_j^\vee$.

Carry this out for every $j$, put
$\mathsf A_{j,\gamma}=\sum_\alpha\partial^\alpha\circ
p_{j,\gamma,\alpha}$ and
$F=T-\sum_{j,\gamma}\mathsf A_{j,\gamma}e_{j,\gamma}$. By
\eqref{eq:rig-normal-action} and the previous paragraph, $F$ has finite
support. Each $\mathsf A_{j,\gamma}e_{j,\gamma}$ is tempered, and
$\mathbb S(\mathsf A_{j,\gamma}e_{j,\gamma})
=\sigma(\mathsf A_{j,\gamma})\,\mathbb Se_{j,\gamma}$ is supported in
$\Gamma_j$ by \eqref{eq:rig-poisson}. Hence $\mathbb SF$ is supported
in the closed discrete set $S$. But $F$ is a finite combination of
derivatives of point masses, so $\mathbb SF$ is a real-analytic
function, a finite sum of polynomials times characters. A continuous
function supported in a discrete set vanishes; hence $\mathbb SF=0$
and $F=0$.
\end{proof}

\begin{lemma}[Operators invariant under two shears]
\label{lem:boost-invariants}
Let $\mathsf A\in\mathcal W$ and let $\nu$ be a nonzero integer. If
$\mathsf A$ is invariant under conjugation by $\mathcal C^\nu$ and by
$\mathbb S\mathcal C^\nu\mathbb S^{-1}$, that is,
\[
 \kappa_\nu(\mathsf A)=\mathsf A\qquad\text{and}\qquad
 \sigma\kappa_\nu\sigma^{-1}(\mathsf A)=\mathsf A ,
\]
then $\mathsf A=p(\mathcal K)$ for a polynomial $p$.
\end{lemma}
\begin{proof}
For a matrix
$\mathsf g=\bigl(\begin{smallmatrix}\mathsf g_{11}&\mathsf g_{12}\\
\mathsf g_{21}&\mathsf g_{22}\end{smallmatrix}\bigr)
\in\mathrm{SL}_2(\CC)$ the substitution
\[
 \Phi_{\mathsf g}:\ (\mathsf x_j,\mathsf y_j)\mapsto
 (\mathsf g_{11}\mathsf x_j+\mathsf g_{12}\mathsf y_j,\
 \mathsf g_{21}\mathsf x_j+\mathsf g_{22}\mathsf y_j),\qquad j=1,2,
\]
preserves the relations \eqref{eq:rig-commutators}, because
$[\mathsf g_{21}\mathsf x_j+\mathsf g_{22}\mathsf y_j,\,
\mathsf g_{11}\mathsf x_j+\mathsf g_{12}\mathsf y_j]
=\det\mathsf g\,[\mathsf y_j,\mathsf x_j]$ and the generators with
different indices commute. Hence $\Phi_{\mathsf g}$ is an automorphism
of $\mathcal W$, and
$\Phi_{\mathsf g}\Phi_{\mathsf g'}=\Phi_{\mathsf g'\mathsf g}$. By
\eqref{eq:rig-sigma-kappa},
\[
 \kappa_\nu=\Phi_{\mathsf g}\ \text{with}\
 \mathsf g=\begin{pmatrix}1&0\\-\nu&1\end{pmatrix},\qquad
 \sigma\kappa_\nu\sigma^{-1}=\Phi_{\mathsf g}\ \text{with}\
 \mathsf g=\begin{pmatrix}1&\nu\\0&1\end{pmatrix};
\]
for the second, $\sigma^{-1}$ maps $(\mathsf x_j,\mathsf y_j)$ to
$(-\mathsf y_j,\mathsf x_j)$, so
$\sigma\kappa_\nu\sigma^{-1}(\mathsf x_j)
=\sigma(-\mathsf y_j+\nu\mathsf x_j)=\mathsf x_j+\nu\mathsf y_j$ and
$\sigma\kappa_\nu\sigma^{-1}(\mathsf y_j)=\sigma(\mathsf x_j)
=\mathsf y_j$.

Let $\mathcal W_n\subset\mathcal W$ be the finite-dimensional span of
all products of at most $n$ generators; every $\Phi_{\mathsf g}$
preserves $\mathcal W_n$. Choose $n$ with $\mathsf A\in\mathcal W_n$.
For $z\in\CC$ let $\alpha_z=\Phi_{\mathsf g}$ with
$\mathsf g=\bigl(\begin{smallmatrix}1&0\\z&1\end{smallmatrix}\bigr)$.
Then $\alpha_z\alpha_{z'}=\alpha_{z+z'}$, and
$z\mapsto\alpha_z(\mathsf A)$ is a polynomial map from $\CC$ to
$\mathcal W_n$. By hypothesis $\alpha_{-\nu}(\mathsf A)=\mathsf A$,
hence $\alpha_{k\nu}(\mathsf A)=\mathsf A$ for all $k\in\ZZ$, and the
polynomial $\alpha_z(\mathsf A)-\mathsf A$ has infinitely many zeros.
Thus $\alpha_z(\mathsf A)=\mathsf A$ for all $z\in\CC$. Likewise, with
$\beta_z=\Phi_{\mathsf g}$ for
$\mathsf g=\bigl(\begin{smallmatrix}1&z\\0&1\end{smallmatrix}\bigr)$,
the hypothesis $\beta_\nu(\mathsf A)=\mathsf A$ and the polynomial
dependence on $z$ give $\beta_z(\mathsf A)=\mathsf A$ for all
$z\in\CC$. The set of
$\mathsf g$ with $\Phi_{\mathsf g}(\mathsf A)=\mathsf A$ is a subgroup
of $\mathrm{SL}_2(\CC)$ that contains all elementary matrices, which
generate $\mathrm{SL}_2(\CC)$. Therefore
$\Phi_{\mathsf g}(\mathsf A)=\mathsf A$ for every
$\mathsf g\in\mathrm{SL}_2(\CC)$.

We conclude by induction on $n$; the case $n=0$ is trivial since
$\mathcal W_0=\CC$. By \eqref{eq:rig-commutators} the associated graded
algebra of the filtration $(\mathcal W_n)$ is the polynomial ring
$\CC[\mathsf x_1,\mathsf y_1,\mathsf x_2,\mathsf y_2]$, and
$\Phi_{\mathsf g}$ acts on it by the same linear substitution. Let
$\mathsf a^{\rm top}$ be the class of $\mathsf A$ in
$\mathcal W_n/\mathcal W_{n-1}$, a homogeneous polynomial of degree $n$
in the two vectors $w_1=(\mathsf x_1,\mathsf y_1)$ and
$w_2=(\mathsf x_2,\mathsf y_2)$ with
$\mathsf a^{\rm top}(\mathsf gw_1,\mathsf gw_2)
=\mathsf a^{\rm top}(w_1,w_2)$ for all
$\mathsf g\in\mathrm{SL}_2(\CC)$. If the determinant
$\mathsf k=\det(w_1,w_2)=\mathsf x_1\mathsf y_2-\mathsf x_2\mathsf y_1$
is nonzero, the matrix $\mathsf g$ with columns $w_1/\mathsf k$ and
$w_2$ has determinant one and maps $(\mathsf k,0)$ to $w_1$ and
$(0,1)$ to $w_2$; hence
$\mathsf a^{\rm top}(w_1,w_2)
=\mathsf a^{\rm top}\bigl((\mathsf k,0),(0,1)\bigr)$ is a polynomial
in $\mathsf k$ on the dense set $\{\mathsf k\neq0\}$, and therefore
everywhere. By homogeneity
$\mathsf a^{\rm top}=\vartheta\,
(\mathsf x_1\mathsf y_2-\mathsf x_2\mathsf y_1)^{n/2}$ for a constant
$\vartheta$, with $\vartheta=0$ if $n$ is odd. The element
$\mathsf x_1\mathsf y_2-\mathsf x_2\mathsf y_1=-\mathcal K/(4\pi i)$
of $\mathcal W$ is fixed by every $\Phi_{\mathsf g}$, since
$\mathsf x_1,\mathsf y_1$ commute with $\mathsf x_2,\mathsf y_2$ and
$\det\mathsf g=1$. Consequently
$\mathsf A-\vartheta\bigl(-\mathcal K/(4\pi i)\bigr)^{n/2}$ lies in
$\mathcal W_{n-1}$ and is fixed by every $\Phi_{\mathsf g}$. By the
induction hypothesis it is a polynomial in $\mathcal K$, and so is
$\mathsf A$.
\end{proof}

\begin{lemma}[Combs on one grid]\label{lem:grid-combs}
Let $\Gamma$ be a grid.
\begin{enumerate}[(i)]
\item If $T$ is a tempered distribution such that $T$ and
 $\mathbb ST$ are supported in $\Gamma$, then
 $T=\sum_{\gamma\in\Gamma/\Gamma^\vee}\mathsf A_\gamma e_\gamma$ with
 uniquely determined operators $\mathsf A_\gamma\in\mathcal W$.
\item There is an integer $\nu\geq1$ such that
 $\nu s(\lambda)\in\ZZ$ for all $\lambda\in\Gamma$, where
 $s=P^2-Q^2$; one may take $\nu=4k^2$ for $\Gamma=(2k)^{-1}\ZZ^2$ and
 $\nu=d^2$ for $\Gamma=d^{-1}\Lambda_r$. For every such $\nu$, both
 $\mathcal C^\nu$ and $\mathbb S\mathcal C^\nu\mathbb S^{-1}$ fix every
 element of $\mathcal E(\Gamma)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (i) is Lemma~\ref{lem:transverse-combs} for a single grid. For
(ii), let $n_0$ be the exponent of the finite group
$\Gamma/\Gamma^\vee$. For $\lambda\in\Gamma$ we have
$n_0\lambda\in\Gamma^\vee$, so
$2n_0s(\lambda)=B(n_0\lambda,\lambda)\in\ZZ$, and $\nu=2n_0$ has the
required property; the two special values are read off from
$s=P^2-Q^2$ and $s=mn/d^2$. If $\nu s$ is integral on $\Gamma$, then
$\mathcal C^\nu$ fixes every measure carried by $\Gamma$, in particular
every element of $\mathcal E(\Gamma)$. Since $\mathbb S^{-1}$ maps
$\mathcal E(\Gamma)$ into itself by \eqref{eq:rig-poisson},
$\mathbb S\mathcal C^\nu\mathbb S^{-1}e=\mathbb S\mathbb S^{-1}e=e$
for $e\in\mathcal E(\Gamma)$.
\end{proof}

\begin{theorem}[Rigidity on a grid]\label{thm:grid-rigidity}
Let $\Gamma$ be a grid, for instance a rational momentum grid
$(2k)^{-1}\ZZ^2$ or a hyperbolic grid $d^{-1}\Lambda_r$, and let $T$ be
a tempered distribution with $\supp T\subset\Gamma$ and
\[
 \mathbb ST=T,\qquad\mathcal CT=T .
\]
Then there are unique polynomials $p_\gamma$,
$\gamma\in\Gamma/\Gamma^\vee$, such that
\begin{equation}\label{eq:rig-grid-form}
 T=\sum_{\gamma\in\Gamma/\Gamma^\vee}p_\gamma(\mathcal K)\,e_\gamma .
\end{equation}
In particular the local expansion of $T$ at the origin is
$p_0(0)\,\delta_0$: all positive-order origin coefficients of $T$
vanish.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:grid-combs}(i),
$T=\sum_\gamma\mathsf A_\gamma e_\gamma$. Let $\nu$ be as in
Lemma~\ref{lem:grid-combs}(ii). Since $\mathcal C^\nu T=T$ and
$\mathcal C^\nu e_\gamma=e_\gamma$,
\[
 \sum_\gamma\mathsf A_\gamma e_\gamma=\mathcal C^\nu T
 =\sum_\gamma\kappa_\nu(\mathsf A_\gamma)\,\mathcal C^\nu e_\gamma
 =\sum_\gamma\kappa_\nu(\mathsf A_\gamma)\,e_\gamma ,
\]
and the uniqueness in Lemma~\ref{lem:grid-combs}(i) gives
$\kappa_\nu(\mathsf A_\gamma)=\mathsf A_\gamma$. The operator
$\mathbb S\mathcal C^\nu\mathbb S^{-1}$ also fixes $T$ and every
$e_\gamma$, and the same computation gives
$\sigma\kappa_\nu\sigma^{-1}(\mathsf A_\gamma)=\mathsf A_\gamma$. By
Lemma~\ref{lem:boost-invariants},
$\mathsf A_\gamma=p_\gamma(\mathcal K)$. The polynomials are unique by
the uniqueness of the $\mathsf A_\gamma$ and the linear independence of
the powers of $\mathcal K$. Only the coset $\gamma=0$ contains the
origin, near which $e_0=\delta_0$, and
$p_0(\mathcal K)\delta_0=p_0(0)\delta_0$ by \eqref{eq:rig-K-facts}.
\end{proof}

Neither positivity nor integrality of the coefficients of $T$, nor any
bound on its local order, enters Theorem~\ref{thm:grid-rigidity}.

\subsection{Finite unions of circle lattices}
\label{subsec:rig-circles}

Two radii $r,r'>0$ are \emph{commensurable} if $r/r'\in\QQ$. If they
are not, then $\Lambda_r\cap\Lambda_{r'}=\{0\}$, and the same holds
for $d^{-1}\Lambda_r$ and $d'^{-1}\Lambda_{r'}$: at a common point the
light-cone coordinate $u$ lies in $\QQ r\cap\QQ r'=\{0\}$ and $v$ in
$\QQ r^{-1}\cap\QQ r'^{-1}=\{0\}$.

\begin{definition}\label{def:rig-transverse-family}
A \emph{transverse family of hyperbolic grids} is a finite family
$\Gamma_i=d_i^{-1}\Lambda_{r_i}$, $i\in\mathsf I$, with integers
$d_i\geq1$ and pairwise incommensurable radii $r_i>0$. Its
\emph{support} is $S=\bigcup_i\Gamma_i$, its \emph{phase exponent} is
$\nu=\operatorname{lcm}\{d_i^2:i\in\mathsf I\}$, and its combs are the
coset combs $e_{i,\gamma}$, $\gamma\in\Gamma_i/\Gamma_i^\vee$. The
family is \emph{adapted} to a finite set $\mathcal R\subset(0,\infty)$
if $\bigcup_{r\in\mathcal R}\Lambda_r\subset S$.
\end{definition}

For such a family,
\begin{equation}\label{eq:rig-classes}
 \Gamma_i^\vee=d_i\Lambda_{r_i}\subset\Gamma_i,\qquad
 \Gamma_i\cap\Gamma_{i'}=\{0\}\ \ (i\neq i'),\qquad
 \nu s(\lambda)\in\ZZ\ \ (\lambda\in S),
\end{equation}
so that Lemmas~\ref{lem:rig-transverse-differences}
and~\ref{lem:transverse-combs} apply to it, and $\mathcal C^\nu$ fixes
every comb $e_{i,\gamma}$. Every finite set $\mathcal R$ has an adapted
family: choose one representative $r_i$ in each commensurability class
of $\mathcal R$; if $r=(k/k')r_i$ with positive integers $k,k'$, then
$\Lambda_r\subset(kk')^{-1}\Lambda_{r_i}$, and $d_i$ may be taken to be
a common multiple of the products $kk'$ occurring in the class.

\begin{theorem}[No origin jets on a finite union of circle lattices]
\label{thm:circle-union}
Let $(\Gamma_i)_{i\in\mathsf I}$ be a transverse family of hyperbolic
grids with support $S$; for instance a family adapted to a finite set
of radii $\mathcal R$, in which case
$S\supset\bigcup_{r\in\mathcal R}\Lambda_r$. Let $T$ be a tempered
distribution with $\supp T\subset S$ and
\[
 \mathbb ST=T,\qquad\mathcal CT=T .
\]
Then there are unique polynomials $p_{i,\gamma}$ with
\begin{equation}\label{eq:rig-union-form}
 T=\sum_{i\in\mathsf I}\ \sum_{\gamma\in\Gamma_i/\Gamma_i^\vee}
 p_{i,\gamma}(\mathcal K)\,e_{i,\gamma}.
\end{equation}
In particular, a tempered distribution that is invariant under
$\mathbb S$ and $\mathcal C$ and supported on a finite union of circle
lattices has a local expansion at the origin equal to a multiple of
$\delta_0$: all its positive-order origin coefficients vanish.
\end{theorem}
\begin{proof}
By \eqref{eq:rig-classes} and Lemma~\ref{lem:transverse-combs}(ii),
$T=\sum_{i,\gamma}\mathsf A_{i,\gamma}e_{i,\gamma}$. Let $\nu$ be the
phase exponent. By Lemma~\ref{lem:grid-combs}(ii), applied to each
$\Gamma_i$ with this common $\nu$, the operators $\mathcal C^\nu$ and
$\mathbb S\mathcal C^\nu\mathbb S^{-1}$ fix every $e_{i,\gamma}$; they
also fix $T$. As in the proof of Theorem~\ref{thm:grid-rigidity},
\[
 \sum_{i,\gamma}\mathsf A_{i,\gamma}e_{i,\gamma}
 =\sum_{i,\gamma}\kappa_\nu(\mathsf A_{i,\gamma})\,e_{i,\gamma}
 =\sum_{i,\gamma}\sigma\kappa_\nu\sigma^{-1}(\mathsf A_{i,\gamma})\,
 e_{i,\gamma},
\]
and the faithfulness statement of
Lemma~\ref{lem:transverse-combs}(i) shows that each
$\mathsf A_{i,\gamma}$ is fixed by $\kappa_\nu$ and by
$\sigma\kappa_\nu\sigma^{-1}$. Lemma~\ref{lem:boost-invariants} gives
$\mathsf A_{i,\gamma}=p_{i,\gamma}(\mathcal K)$. The polynomials are
unique by Lemma~\ref{lem:transverse-combs}(i) and the linear
independence of the powers of $\mathcal K$. Near the origin only the
combs $e_{i,0}$ contribute, each
equal to $\delta_0$ there, and
$p_{i,0}(\mathcal K)\delta_0=p_{i,0}(0)\delta_0$ by
\eqref{eq:rig-K-facts}.
\end{proof}

The finite-dimensional problem that remains is to find the invariant
elements of $\mathcal E(\Gamma)$ for a hyperbolic grid. The next lemma
is the special case, for such a grid, of the finite Fourier analysis in
\cite[Section~3.5]{EL}; we include the proof because the coefficients
are arbitrary complex numbers here.

\begin{lemma}[Invariant comb measures on a hyperbolic grid]
\label{lem:grid-invariants}
Let $\Gamma=d^{-1}\Lambda_r$ with an integer $d\geq1$ and $r>0$. The
elements of $\mathcal E(\Gamma)$ that are invariant under both
$\mathbb S$ and $\mathcal C$ are exactly the complex linear
combinations of the circle combs
\[
 e_{rk/d},\qquad k\ \text{a positive divisor of}\ d^2 ,
\]
and these combs are linearly independent.
\end{lemma}
\begin{proof}
Index the cosets of $\Gamma^\vee$ by
$(m,n)\in(\ZZ/d^2\ZZ)^2$, the coset $e_{m,n}$ containing the point
$(u,v)=(mr/d,\,n/(dr))$. On $\Gamma$ the spin is $mn/d^2$ and the
pairing is $B=(mn'+nm')/d^2$. By \eqref{eq:rig-poisson} and
$c_\Gamma=d^{-2}$,
\[
 \mathbb Se_{m,n}=\frac1{d^2}\sum_{m',n'}
 e^{2\pi i(mn'+nm')/d^2}\,e_{m',n'},\qquad
 \mathcal Ce_{m,n}=e^{2\pi imn/d^2}\,e_{m,n}.
\]
A measure $\sum\phi(m,n)e_{m,n}$ is therefore invariant if and only if
\begin{equation}\label{eq:rig-finite-invariance}
 \phi(m,n)=\frac1{d^2}\sum_{m',n'}\phi(m',n')\,
 e^{2\pi i(m'n+n'm)/d^2},
 \qquad\bigl(e^{2\pi imn/d^2}-1\bigr)\phi(m,n)=0 .
\end{equation}
Let $\widehat\phi(m,n)=\sum_{n'}\phi(m,n')e^{2\pi inn'/d^2}$ be the
Fourier transform in the second variable, which determines $\phi$. The
second condition in \eqref{eq:rig-finite-invariance} holds if and only
if $\widehat\phi(m,n+m)=\widehat\phi(m,n)$ for all $m,n$. The right
side of the first condition equals
$d^{-2}\sum_{m'}e^{2\pi im'n/d^2}\widehat\phi(m',m)$, whose transform
in $n$ at the point $(m,n)$ is $\widehat\phi(-n,m)$; so the first
condition holds if and only if
$\widehat\phi(m,n)=\widehat\phi(-n,m)$ for all $m,n$. The maps
$(m,n)\mapsto(m,n+m)$ and $(m,n)\mapsto(-n,m)$ are right
multiplication of the row vector $(m,n)$ by
$\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$ and
$\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$, which
generate $\mathrm{SL}_2(\ZZ)$. Hence $\phi$ is invariant if and only if
$\widehat\phi$ is constant on the orbits of $\mathrm{SL}_2(\ZZ)$ on
$(\ZZ/d^2\ZZ)^2$.

These orbits are the level sets of $k=\gcd(m,n,d^2)$. Indeed, the
ideal of $\ZZ$ generated by $m,n,d^2$ is unchanged by the action.
Conversely, let $\gcd(m,n,d^2)=k$ and write $(m,n)=k(m_1,n_1)$ with
integers satisfying $\gcd(m_1,n_1,d^2/k)=1$. We may take
$1\leq n_1\leq d^2/k$. By the Chinese remainder theorem there is an
integer $k'$ such that $m_2=m_1+k'd^2/k$ is not divisible by any prime
that divides $n_1$ but not $d^2/k$; the primes dividing both $n_1$ and
$d^2/k$ do not divide $m_1$, hence not $m_2$. Thus
$\gcd(m_2,n_1)=1$, and there is a matrix in $\mathrm{SL}_2(\ZZ)$ with
first row $(m_2,n_1)$. It maps $(k,0)$ to
$(km_2,kn_1)\equiv(m,n)$ modulo $d^2$, so $(m,n)$ lies in the orbit of
$(k,0)$.

Consequently the invariant $\widehat\phi$ are the functions of
$\gcd(m,n,d^2)$. A basis of this space is given by the functions
$\one_{k\mid m}\one_{k\mid n}$, $k\mid d^2$, since these are obtained
from the indicators of the level sets by a triangular change of basis
with respect to divisibility. Inverting the transform,
\[
 \widehat\phi=\one_{k\mid m}\one_{k\mid n}\quad\Longleftrightarrow\quad
 \phi(m,n)=\frac1{d^2}\sum_{n':\,k\mid n'}\one_{k\mid m}\,
 e^{-2\pi inn'/d^2}=\frac1k\,\one_{k\mid m}\,\one_{(d^2/k)\mid n}.
\]
The corresponding measure is $k^{-1}$ times the comb of the lattice of
points $(u,v)=(m_1kr/d,\,n_1d/(kr))$, $m_1,n_1\in\ZZ$, which is
$\Lambda_{rk/d}$.
\end{proof}

\begin{theorem}[Classification of the invariant distributions]
\label{thm:circle-jets}
Let $\mathcal R\subset(0,\infty)$ be finite, let $F\subset\Lambda_1$ be
finite, and let $T$ be a tempered distribution with
\[
 \mathbb ST=T,\qquad\mathcal CT=T,\qquad
 \supp T\subset\bigcup_{r\in\mathcal R}\Lambda_r\cup F .
\]
\begin{enumerate}[(i)]
\item There are polynomials $p_r$, $r\in\mathcal R$, such that
 \begin{equation}\label{eq:rig-circle-jets}
 T=\sum_{r\in\mathcal R}p_r(\mathcal K)\,e_r .
 \end{equation}
\item The polynomials $p_r$ are uniquely determined by $T$, and
 $\deg p_r\leq q$ if $T$ has local order at most $q$. Conversely,
 every distribution of the form \eqref{eq:rig-circle-jets} is tempered
 and invariant under $\mathbb S$ and $\mathcal C$.
\item Suppose that $\mathcal R$ is closed under $r\mapsto1/r$. Then
 $T$ is even if and only if $p_{1/r}(z)=p_r(-z)$ for all
 $r\in\mathcal R$, and if and only if $T$ is a finite linear
 combination of the radius derivatives
 \begin{equation}\label{eq:rig-radius-derivative}
 (r\partial_r)^j\rhoF_r
 =\frac{(-1)^j}2\,\mathcal K^j\bigl(e_r+(-1)^je_{1/r}\bigr),
 \qquad r\in\mathcal R,\ r\geq1,\ j\geq0 .
 \end{equation}
 Here $(r\partial_r)^j\rhoF_r$ denotes the tempered distribution
 $f\mapsto(t\partial_t)^j\langle\rhoF_t,f\rangle\big|_{t=r}$.
 For $r=1$ the derivatives of odd order vanish. The coefficients of
 the combination are unique if only even $j$ are used at $r=1$, and
 only orders $j\leq q$ occur if $T$ has local order at most $q$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Private points.} We first record a fact about circle lattices.
Let $\mathcal R'\subset(0,\infty)$ be finite, $r\in\mathcal R'$, and
let $\varpi$ be a prime with $\varpi>r/r'$ for all
$r'\in\mathcal R'$. The point $x_\varpi$ with light-cone coordinates
$(u,v)=(r,\varpi/r)$ lies in $\Lambda_r$. If it lies in
$\Lambda_{r'}$, say $(r,\varpi/r)=(m'r',n'/r')$, then $m',n'$ are
positive integers with $m'n'=\varpi$, so $m'=1$ and $r'=r$, or
$m'=\varpi$ and $r'=r/\varpi$. The second case is excluded for
$r'\in\mathcal R'$ by the choice of $\varpi$. Thus $x_\varpi$ belongs
to $\Lambda_{r'}$ for no $r'\in\mathcal R'\setminus\{r\}$; we call it
a \emph{private point} of $r$ relative to $\mathcal R'$. There are
infinitely many of them, and they are different from the origin.

\emph{Uniqueness and degrees.} Suppose \eqref{eq:rig-circle-jets}
holds, and let $x$ be a private point of $r$ relative to $\mathcal R$.
Near $x$ we have $T=p_r(\mathcal K)\delta_x$. By
\eqref{eq:rig-K-nonzero} this determines $p_r$, and its local order is
$\deg p_r$. This proves the first two assertions of (ii). The converse
follows from \eqref{eq:circle-invariance} and \eqref{eq:rig-K-facts}.

\emph{Existence.} Let $(\Gamma_i)_{i\in\mathsf I}$, with
$\Gamma_i=d_i^{-1}\Lambda_{r_i}$, be a transverse family adapted to
$\mathcal R\cup\{1\}$. Its support contains $\supp T$, and
Theorem~\ref{thm:circle-union} gives
$T=\sum_{i,\gamma}p_{i,\gamma}(\mathcal K)e_{i,\gamma}$. Collecting
powers of $\mathcal K$, write
\[
 T=\sum_{j\geq0}\mathcal K^j\eta_j,\qquad
 \eta_j=\sum_i\eta_{j,i},\quad
 \eta_{j,i}\in\mathcal E(\Gamma_i),
\]
with only finitely many $\eta_j\neq0$. Each $\mathcal E(\Gamma_i)$ is
mapped into itself by $\mathbb S$, by \eqref{eq:rig-poisson}, and by
$\mathcal C$, which multiplies $e_{i,\gamma}$ by the constant
$e^{2\pi is(\gamma)}$. Since $\mathcal K$ commutes with $\mathbb S$ and
$\mathcal C$,
\[
 0=\mathbb ST-T=\sum_j\mathcal K^j(\mathbb S\eta_j-\eta_j),\qquad
 0=\mathcal CT-T=\sum_j\mathcal K^j(\mathcal C\eta_j-\eta_j).
\]
Expanding $\mathbb S\eta_{j,i}-\eta_{j,i}$ in the combs $e_{i,\gamma}$,
the first identity has the form
$\sum_{i,\gamma}\bigl(\sum_j\vartheta_{i,\gamma,j}\mathcal K^j\bigr)
e_{i,\gamma}=0$ with complex numbers $\vartheta_{i,\gamma,j}$. By
Lemma~\ref{lem:transverse-combs}(i) each operator
$\sum_j\vartheta_{i,\gamma,j}\mathcal K^j$ vanishes, and by the linear
independence of the powers of $\mathcal K$ all
$\vartheta_{i,\gamma,j}$ vanish. Hence
$\mathbb S\eta_{j,i}=\eta_{j,i}$, and in the same way
$\mathcal C\eta_{j,i}=\eta_{j,i}$. By Lemma~\ref{lem:grid-invariants},
$\eta_{j,i}$ is a combination of circle combs $e_{r'}$ with radii
$r'=r_ik/d_i$, $k\mid d_i^2$. Therefore
\[
 T=\sum_{r'\in\mathcal R'}p_{r'}(\mathcal K)\,e_{r'}
\]
for a finite set $\mathcal R'\supset\mathcal R\cup\{1\}$ and
polynomials $p_{r'}$. Let $r'\in\mathcal R'\setminus\mathcal R$ and
suppose $p_{r'}\neq0$. Choose a private point $x$ of $r'$ relative to
$\mathcal R'$ that does not lie in the finite set $F$. Near $x$ we
have $T=p_{r'}(\mathcal K)\delta_x\neq0$ by \eqref{eq:rig-K-nonzero},
so $x\in\supp T$; but $x\notin F$, and $x\notin\Lambda_r$ for
$r\in\mathcal R$ because $\mathcal R\subset\mathcal R'\setminus\{r'\}$.
This contradicts the hypothesis on the support, so $p_{r'}=0$ for
$r'\notin\mathcal R$, which proves (i).

\emph{The even sector.} Let $\mathfrak r$ be the reflection
$Q\mapsto-Q$. It maps $e_r$ to $e_{1/r}$ and conjugates
$\mathcal K=P\partial_Q+Q\partial_P$ to $-\mathcal K$, so
$\mathfrak r_*\bigl(p(\mathcal K)e_r\bigr)=p(-\mathcal K)e_{1/r}$. The
reflection $X\mapsto-X$ fixes every $e_r$ and commutes with
$\mathcal K$, hence fixes $T$. Thus $T$ is even if and only if
$\mathfrak r_*T=T$, which by the uniqueness in (ii) means
$p_{1/r}(z)=p_r(-z)$ for all $r\in\mathcal R$. In that case $p_1$ is an
even polynomial and, writing $p_r(z)=\sum_jp_{r,j}z^j$,
\[
 T=\sum_{r\in\mathcal R,\,r>1}\ \sum_jp_{r,j}\,
 \mathcal K^j\bigl(e_r+(-1)^je_{1/r}\bigr)
 +\sum_{j\ \mathrm{even}}p_{1,j}\,\mathcal K^je_1 ,
\]
the last sum being present only if $1\in\mathcal R$. It remains to
prove \eqref{eq:rig-radius-derivative}; the uniqueness and degree
statements then follow from (ii), and each radius derivative is even
because $\rhoF_r$ is. For a Schwartz function $f$,
$\langle e_r,f\rangle=\sum_{m,n}f(mr,n/r)$ in light-cone coordinates.
Since $r\partial_r\bigl[f(mr,n/r)\bigr]
=\bigl((u\partial_u-v\partial_v)f\bigr)(mr,n/r)$ and $\mathcal Kf$ is
again a Schwartz function, the series may be differentiated termwise
any number of times, locally uniformly in $r$, and
\[
 (r\partial_r)^j\langle e_r,f\rangle
 =\langle e_r,\mathcal K^jf\rangle
 =\bigl\langle(-\mathcal K)^je_r,f\bigr\rangle ,
\]
because the transpose of $\mathcal K$ is $-\mathcal K$. Replacing $r$
by $1/r$ changes the sign of $r\partial_r$, so
$(r\partial_r)^je_{1/r}=\mathcal K^je_{1/r}$. Adding the two and
dividing by two gives \eqref{eq:rig-radius-derivative}, in view of
$\rhoF_r=\frac12(e_r+e_{1/r})$.
\end{proof}

Theorem~\ref{thm:circle-jets} applies in particular to distributions
supported on a rational grid. The link is the following elementary
fact, which is also used in Section~\ref{subsec:rig-localization}.

\begin{lemma}[Integral-spin points of a rational light-cone grid]
\label{lem:grid-circles}
Let $d\geq1$ be an integer. Every point with light-cone coordinates
$(u,v)=(m/d,n/d)$, $m,n\in\ZZ$, and integral spin $uv\in\ZZ$ lies in
\[
 \bigcup_{k\mid d^2}\Lambda_{k/d},
\]
the union over the positive divisors $k$ of $d^2$. The set
$\mathcal R_d=\{k/d:k\mid d^2\}$ of these radii contains $1$ and is
closed under $r\mapsto1/r$, and
$\Lambda_r\subset d^{-1}\Lambda_1$ for $r\in\mathcal R_d$.
\end{lemma}
\begin{proof}
Let $k=d^2/\gcd(n,d^2)$, with the convention $\gcd(0,d^2)=d^2$. Then
$d^2$ divides $nk$. Moreover $d^2\mid mn$ implies that $k$ divides
$m\cdot n/\gcd(n,d^2)$, and $k$ is coprime to $n/\gcd(n,d^2)$, so
$k\mid m$. Hence
\[
 u=\frac mk\cdot\frac kd,\qquad
 v=\frac{nk}{d^2}\Bigm/\frac kd
\]
with integers $m/k$ and $nk/d^2$, that is,
$(u,v)\in\Lambda_{k/d}$. The radius $k/d$ equals $1$ for $k=d$, and
$(k/d)^{-1}=(d^2/k)/d$. Finally a point $(m_1k/d,\,n_1d/k)$ of
$\Lambda_{k/d}$ has $v=n_1(d^2/k)/d\in d^{-1}\ZZ$.
\end{proof}

\begin{corollary}[Invariant distributions on a rational grid]
\label{cor:rig-grid-invariants}
Let $d\geq1$ and $q\geq0$ be integers, and let $\mathcal R_d$ be as in
Lemma~\ref{lem:grid-circles}. Let $T$ be a tempered distribution of
local order at most $q$, supported in the light-cone grid
$d^{-1}\Lambda_1=\{(u,v)\in d^{-1}\ZZ^2\}$, with $\mathbb ST=T$ and
$\mathcal CT=T$. Then
\[
 T=\sum_{r\in\mathcal R_d}p_r(\mathcal K)\,e_r
\]
with unique polynomials $p_r$ of degree at most $q$. If in addition
$T$ is even, then $T$ is a linear combination, with unique
coefficients, of the distributions
\begin{equation}\label{eq:rig-grid-basis}
 (r\partial_r)^j\rhoF_r,\qquad r\in\mathcal R_d,\ r\geq1,\
 0\leq j\leq q,\ \ j\ \text{even if}\ r=1 .
\end{equation}
Conversely, each distribution in \eqref{eq:rig-grid-basis} is tempered,
even, invariant under $\mathbb S$ and $\mathcal C$, supported in
$d^{-1}\Lambda_1$, and of local order at most $q$. Hence the space of
even tempered distributions of local order at most $q$ that are
supported in $d^{-1}\Lambda_1$ and invariant under $\mathbb S$ and
$\mathcal C$ has the basis \eqref{eq:rig-grid-basis}. The same
description holds, with $d=2k$, for the invariant distributions
supported in a rational momentum grid $(2k)^{-1}\ZZ^2$: they are the
elements of this space whose support lies in that grid.
\end{corollary}
\begin{proof}
The smooth function $e^{2\pi is}-1$ annihilates $T$, so $T$ vanishes
near every point at which this function is nonzero; that is, the spin
is integral on $\supp T$. By Lemma~\ref{lem:grid-circles},
$\supp T\subset\bigcup_{r\in\mathcal R_d}\Lambda_r$, and
Theorem~\ref{thm:circle-jets} applies with $\mathcal R=\mathcal R_d$
and $F=\emptyset$. The converse statements follow from
\eqref{eq:rig-radius-derivative}, Theorem~\ref{thm:circle-jets}(ii)
and the inclusion $\Lambda_r\subset d^{-1}\Lambda_1$. For the last
assertion note that $(2k)^{-1}\ZZ^2$ is contained in the light-cone
grid $(2k)^{-1}\Lambda_1$, because $u=P+Q$ and $v=P-Q$.
\end{proof}

\subsection{A finite certificate for the origin coefficients}
\label{subsec:rig-certificate}

Theorem~\ref{thm:circle-union} shows that $\mathbb S$- and
$\mathcal C$-invariance forbid positive-order origin coefficients. For
distributions of bounded local order, finitely many test functions
detect this obstruction, as we show in this subsection. The first step replaces
Lemma~\ref{lem:boost-invariants} by a statement that uses the phase
operator only.

\begin{lemma}[Operators commuting with the spin]
\label{lem:spin-centralizer}
Let $\mathsf A\in\mathcal W$ commute with multiplication by the spin
function $s=P^2-Q^2=uv$. Then
\[
 \mathsf A=\sum_{j=0}^m\mathsf q_j\,\mathcal K^j
\]
with polynomials $\mathsf q_j=\mathsf q_j(P,Q)$, and consequently
$\mathsf A\delta_0=\mathsf q_0(0)\,\delta_0$. The same conclusions hold
if $\kappa_\nu(\mathsf A)=\mathsf A$ for some nonzero integer $\nu$.
\end{lemma}
\begin{proof}
We use light-cone coordinates and induct on the differential order $m$
of $\mathsf A$; operators of order zero are polynomials. Let $m\geq1$,
write
$\mathsf A=\sum_{i+k\leq m}\mathsf a_{ik}(u,v)\,
\partial_u^i\partial_v^k$,
and let
$\mathsf a^{\rm top}=\sum_{i+k=m}\mathsf a_{ik}\,\xi_u^i\xi_v^k$ be its
principal symbol. Since $[\partial_u^i\partial_v^k,uv]
=iv\,\partial_u^{i-1}\partial_v^k+ku\,\partial_u^i\partial_v^{k-1}
+ik\,\partial_u^{i-1}\partial_v^{k-1}$, the commutator
$[\mathsf A,s]$ has order at most $m-1$, and its part of order $m-1$
has symbol
$(v\partial_{\xi_u}+u\partial_{\xi_v})\mathsf a^{\rm top}$. Hence
\[
 (v\partial_{\xi_u}+u\partial_{\xi_v})\mathsf a^{\rm top}=0 .
\]
Fix $(u,v)$ with $uv\neq0$. In the linear coordinates
$\ell=u\xi_u-v\xi_v$ and $\ell'=\xi_u/v$ on the $\xi$-plane the
derivation $v\partial_{\xi_u}+u\partial_{\xi_v}$ is
$\partial_{\ell'}$. So $\mathsf a^{\rm top}$, a homogeneous polynomial
of degree $m$ in $\xi$, depends on $\ell$ only:
$\mathsf a^{\rm top}=\mathsf q\,(u\xi_u-v\xi_v)^m$ with
$\mathsf q=\mathsf q(u,v)$. Comparing the coefficients of $\xi_u^m$
and $\xi_v^m$ gives $\mathsf a_{m0}=\mathsf q\,u^m$ and
$\mathsf a_{0m}=\mathsf q\,(-v)^m$, hence the polynomial identity
$(-v)^m\mathsf a_{m0}=u^m\mathsf a_{0m}$. As $u^m$ and $v^m$ are
coprime, $u^m$ divides $\mathsf a_{m0}$, so
$\mathsf q=\mathsf a_{m0}/u^m$ is a polynomial, and
$\mathsf a^{\rm top}=\mathsf q\,(u\xi_u-v\xi_v)^m$ holds identically.

The operator $\mathsf q\,\mathcal K^m$, with
$\mathcal K=u\partial_u-v\partial_v$, has principal symbol
$\mathsf a^{\rm top}$, and it commutes with $s$ because
$[\mathcal K,s]=\mathcal K(uv)=0$. Thus
$\mathsf A-\mathsf q\,\mathcal K^m$ commutes with $s$ and has order
less than $m$, and the induction hypothesis applies. The statement
about $\delta_0$ follows from \eqref{eq:rig-K-facts}.

Finally let $\kappa_\nu(\mathsf A)=\mathsf A$ with $\nu\neq0$. For
$z\in\CC$,
\[
 e^{2\pi izs}\,\mathsf A\,e^{-2\pi izs}
 =\sum_{k=0}^m\frac{(2\pi iz)^k}{k!}\,
 \operatorname{ad}_s^k(\mathsf A),\qquad
 \operatorname{ad}_s(\mathsf A)=[s,\mathsf A],
\]
the sum being finite because $\operatorname{ad}_s$ lowers the order.
This polynomial in $z$ takes the value $\mathsf A$ at all integer
multiples of $\nu$, hence is constant, and the coefficient of $z$
gives $[s,\mathsf A]=0$.
\end{proof}

\begin{lemma}[Formal rigidity without growth conditions]
\label{lem:formal-rigidity}
Let $(\Gamma_i)_{i\in\mathsf I}$ be a transverse family of hyperbolic
grids with support $S$ and phase exponent $\nu$, and let $q\geq1$.
There is a finite list $\mathsf D_1,\dots,\mathsf D_{n_0}$ of
translation operators
\[
 \mathsf D_l=\prod_{i\in\mathsf I}(\tau_{w_{i,l}}-I)^{m_l},\qquad
 w_{i,l}\in\Gamma_i^\vee\setminus\{0\},\qquad
 m_l\in\{q+1,\,2q+1\},
\]
with the following property. Let $(c_\alpha(x))_{x\in S,\,
\alpha\in\mathcal A_q}$ be an arbitrary array of complex numbers,
subject to no growth condition, and let
\[
 T=\sum_{x\in S}\sum_{|\alpha|\leq q}c_\alpha(x)\,
 \partial^\alpha\delta_x .
\]
If $\mathsf D_lT=0$ for all $l$ and $\mathcal C^\nu T=T$, then
$c_\alpha(0)=0$ for all $\alpha$ with $1\leq|\alpha|\leq q$.
\end{lemma}
\begin{proof}
\emph{The list.} For each $j\in\mathsf I$ fix a basis
$(\mathsf b_{j,1},\mathsf b_{j,2})$ of $\Gamma_j^\vee$. For each $j$
and $\iota\in\{1,2\}$ the list contains the operator
\[
 \mathsf D_{j,\iota}=(\tau_{\mathsf b_{j,\iota}}-I)^{q+1}
 \prod_{i\neq j}(\tau_{w_i}-I)^{q+1},
\]
where the vectors $w_i=w_i^{(j,\iota)}\in\Gamma_i^\vee$ are chosen by
Lemma~\ref{lem:rig-transverse-differences}(i) with $m=q+1$ and
$G_i=\Gamma_i^\vee$. In addition the list contains one operator
$\mathsf D_*=\prod_{i\in\mathsf I}(\tau_{w_i^*}-I)^{2q+1}$ with
arbitrary nonzero $w_i^*\in\Gamma_i^\vee$.

\emph{Polynomial structure.} Let $T$ be as in the statement. By
Lemma~\ref{lem:rig-transverse-differences}(ii), applied to
$\mathsf D_{j,1}$ and $\mathsf D_{j,2}$, for every $j$, every coset
$\gamma+\Gamma_j^\vee$ and every $\alpha$ the function
$(n_1,n_2)\mapsto
c_\alpha(\gamma+n_1\mathsf b_{j,1}+n_2\mathsf b_{j,2})$ has finitely
supported differences of order $q+1$ in both directions.
Lemma~\ref{lem:difference-newton}, which requires no growth condition,
shows that it agrees outside a finite set with a polynomial of degree
at most $q$ in each of $n_1,n_2$. As in the proof of
Lemma~\ref{lem:transverse-combs}(ii) we obtain
\[
 T=T_0+F,\qquad
 T_0=\sum_{i,\gamma}\mathsf A_{i,\gamma}e_{i,\gamma},\qquad
 \mathsf A_{i,\gamma}=\sum_{|\alpha|\leq q}\partial^\alpha\circ
 p_{i,\gamma,\alpha},
\]
where $F$ has finite support and the polynomials $p_{i,\gamma,\alpha}$
have total degree at most $2q$.

\emph{The finite part vanishes.} For $w\in\Gamma_i^\vee$ translation by
$w$ preserves $e_{i,\gamma}$, so
$(\tau_w-I)^{2q+1}\bigl(\partial^\alpha(p\,e_{i,\gamma})\bigr)
=\partial^\alpha\bigl(((\tau_w-I)^{2q+1}p)\,e_{i,\gamma}\bigr)=0$ for
every polynomial $p$ of degree at most $2q$. Since translations
commute, $\mathsf D_*T_0=0$, and therefore
$\mathsf D_*F=\mathsf D_*T-\mathsf D_*T_0=0$. The distribution $F$ is
tempered, and by \eqref{eq:rig-intertwine}
$\omega_*\,\mathbb S^{-1}F=0$ with
$\omega_*=\prod_i(\chi_{w_i^*}-1)^{2q+1}$. Since $F$ has finite
support, $\mathbb S^{-1}F$ is a real-analytic function, and $\omega_*$ vanishes only on the locally
finite family of lines $B(w_i^*,X)\in\ZZ$. Hence $\mathbb S^{-1}F$
vanishes on a dense open set, so $\mathbb S^{-1}F=0$ and $F=0$.

\emph{Conclusion.} Thus $T=T_0$ is a polynomial comb. Since
$\mathcal C^\nu$ fixes $T$ and every $e_{i,\gamma}$,
$\sum_{i,\gamma}\mathsf A_{i,\gamma}e_{i,\gamma}
=\sum_{i,\gamma}\kappa_\nu(\mathsf A_{i,\gamma})e_{i,\gamma}$, and
Lemma~\ref{lem:transverse-combs}(i) gives
$\kappa_\nu(\mathsf A_{i,\gamma})=\mathsf A_{i,\gamma}$. Near the
origin $T=\sum_i\mathsf A_{i,0}\delta_0$, and by
Lemma~\ref{lem:spin-centralizer} each term is a multiple of
$\delta_0$.
\end{proof}

\begin{lemma}[A finite consequence of finitely supported equations]
\label{lem:finite-rows}
Let $\mathcal I$ be a set. Call an element $\mathsf r$ of the space
$\CC^{(\mathcal I)}$ of finitely supported functions on $\mathcal I$ a
\emph{row}, and let it act on arbitrary arrays $c\in\CC^{\mathcal I}$
by $\mathsf r(c)=\sum_{\imath\in\mathcal I}\mathsf r_\imath c_\imath$.
Let $\mathsf R$ be a family of rows and $\lambda$ a row. If
$\lambda(c)=0$ for every $c\in\CC^{\mathcal I}$ such that
$\mathsf r(c)=0$ for all $\mathsf r\in\mathsf R$, then $\lambda$ is a
finite linear combination of elements of $\mathsf R$.
\end{lemma}
\begin{proof}
Let $U\subset\CC^{(\mathcal I)}$ be the linear span of $\mathsf R$. If
$\lambda\notin U$, there is a linear functional $\Lambda$ on
$\CC^{(\mathcal I)}$ that vanishes on $U$ and satisfies
$\Lambda(\lambda)=1$. Let $c_\imath$ be the value of $\Lambda$ on the
indicator function of $\{\imath\}$. Then
$\mathsf r(c)=\Lambda(\mathsf r)$ for every row $\mathsf r$, so $c$
satisfies all equations of $\mathsf R$ while $\lambda(c)=1$, a
contradiction. Hence $\lambda\in U$.
\end{proof}

The array $c$ produced in this proof satisfies no growth condition.
This is the reason for stating Lemma~\ref{lem:formal-rigidity} for
arbitrary arrays: a rigidity statement for tempered arrays only would
not yield a finite combination of rows.

\paragraph{Uniform families of Gaussian mixtures.}
To control the test functions, also in families, we fix the following
notation. Let $n\geq0$ be an integer; for $n=0$ the cube $[-1,1]^n$ is
a point of unit mass. For a continuous map $z:[-1,1]^n\to\CC^2$ and a
polynomial $p(X,\xi)=\sum_{|\gamma|\leq n'}p_\gamma(\xi)X^\gamma$ whose
coefficients are continuous functions of $\xi\in[-1,1]^n$, put
\begin{gather*}
 \mathfrak m[p,z](X)=\int_{[-1,1]^n}p(X,\xi)\,
 e^{-2\pi|X|^2+z(\xi)\cdot X}\dd\xi,\\
 \|p\|=\max_\gamma\sup_\xi|p_\gamma(\xi)|,\qquad
 \|z\|=\sup_\xi|z(\xi)| .
\end{gather*}

\begin{lemma}\label{lem:rig-mixture-family}
Let $n,n'\geq0$ be integers and $\mathsf z_0<\infty$, and let $p,z$ be
as above, with $p$ of degree at most $n'$ in $X$ and
$\|z\|\leq\mathsf z_0$.
\begin{enumerate}[(i)]
\item $\mathfrak m[p,z]\in\mathcal G_{2\pi}$, and
 $e^{w\cdot X}\mathfrak m[p,z]=\mathfrak m[p,z+w]$ for $w\in\CC^2$.
\item $\mathbb S\,\mathfrak m[p,z]=\mathfrak m[\tilde p,iJz]$, where
 $J=\operatorname{diag}(1,-1)$ and $\tilde p$ is a polynomial of
 degree at most $n'$ in $X$ with
 $\|\tilde p\|\leq C\|p\|$, $C=C(n',\mathsf z_0)$.
\item For every integer $k_0\geq0$, every $\varrho<\infty$ and every
 $0<b<2\pi$ there is $C=C(n,n',\mathsf z_0,k_0,\varrho,b)$ with
 \[
 |\partial^\alpha\mathfrak m[p,z](X)|\leq C\,\|p\|\,
 e^{-b|\operatorname{Re}X|^2}\qquad
 \text{for }|\alpha|\leq k_0,\ |\operatorname{Im}X|\leq\varrho .
 \]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is immediate from Definition~\ref{def:gaussian-mixture}. For (ii),
\eqref{eq:S-gaussian} with $b=2\pi$ reads
$\mathbb S\phi_{2\pi,z}=e^{z\cdot z/(8\pi)}\phi_{2\pi,iJz}$. We have
$X^\gamma\phi_{2\pi,z}=\partial_z^\gamma\phi_{2\pi,z}$, and
$\mathbb S$ commutes with differentiation in the parameter $z$, by
differentiation under the integral \eqref{eq:S-transform}. Hence
\[
 \mathbb S\bigl(X^\gamma\phi_{2\pi,z}\bigr)
 =\partial_z^\gamma\bigl[e^{z\cdot z/(8\pi)}\phi_{2\pi,iJz}\bigr]
 =\mathsf H_\gamma(X,z)\,e^{z\cdot z/(8\pi)}\,\phi_{2\pi,iJz},
\]
where $\mathsf H_\gamma$ is a polynomial in $(X,z)$ of degree at most
$|\gamma|$ with universal coefficients. Integrating over $[-1,1]^n$,
which is permitted by Fubini's theorem, gives (ii) with
$\tilde p(X,\xi)=\sum_\gamma p_\gamma(\xi)\,
\mathsf H_\gamma(X,z(\xi))\,e^{z(\xi)\cdot z(\xi)/(8\pi)}$.
For (iii), $\partial^\alpha\bigl(X^\gamma e^{-2\pi|X|^2+z\cdot X}\bigr)$
is a polynomial in $(X,z)$ of degree at most $n'+k_0$ in $X$ times
$e^{-2\pi|X|^2+z\cdot X}$, and for $|\operatorname{Im}X|\leq\varrho$
and $|z|\leq\mathsf z_0$
\[
 \bigl|e^{-2\pi|X|^2+z\cdot X}\bigr|
 \leq e^{2\pi\varrho^2+\mathsf z_0\varrho}\,
 e^{-2\pi|\operatorname{Re}X|^2+\mathsf z_0|\operatorname{Re}X|}.
\]
The factor $e^{-(2\pi-b)|\operatorname{Re}X|^2}$ absorbs the polynomial
and $e^{\mathsf z_0|\operatorname{Re}X|}$.
\end{proof}

\begin{lemma}[Cardinal test functions]\label{lem:rig-cardinal-tests}
Let $\mathfrak c_1,\dots,\mathfrak c_{n_1}$ be cosets of lattices in
$\RR^2$, given as
\[
 \mathfrak c_i=\bigl\{X\in\RR^2:\ell_{i,1}(X-x_i)\in\ZZ,\
 \ell_{i,2}(X-x_i)\in\ZZ\bigr\}
\]
with points $x_i\in\RR^2$ and linearly independent real linear forms
$\ell_{i,1},\ell_{i,2}$. Let $y\in\RR^2$, let $q\geq0$ be an integer and
$\beta\in\mathcal A_q$. For each $i$ with $y\notin\mathfrak c_i$ choose
$\ell_i^\star\in\{\ell_{i,1},\ell_{i,2}\}$ with
$\ell_i^\star(y-x_i)\notin\ZZ$. Put
\[
\begin{aligned}
 \psi_0(X)=e^{-2\pi|X-y|^2}
 &\prod_{i:\,y\in\mathfrak c_i}
 \Bigl[\sinc\bigl(\pi\ell_{i,1}(X-y)\bigr)
 \sinc\bigl(\pi\ell_{i,2}(X-y)\bigr)\Bigr]^{q+1}\\
 &\times\prod_{i:\,y\notin\mathfrak c_i}\biggl[
 \frac{e^{2\pi i\ell_i^\star(X-x_i)}-1}
 {e^{2\pi i\ell_i^\star(y-x_i)}-1}\biggr]^{q+1},
\end{aligned}
\]
and $\psi=\mathsf t\,\psi_0$, where $\mathsf t$ is the Taylor
polynomial of degree $q$ at $y$ of the function
$(-1)^{|\beta|}(X-y)^\beta/(\beta!\,\psi_0(X))$, which is analytic near
$y$ because $\psi_0(y)=1$.
\begin{enumerate}[(i)]
\item $\psi$ vanishes to order at least $q+1$ at every point of
 $\bigcup_i\mathfrak c_i$ other than $y$, and
 $\partial^\alpha\psi(y)=(-1)^{|\beta|}\one_{\alpha=\beta}$ for
 $|\alpha|\leq q$. Consequently, for every tempered distribution $U$
 supported in $\bigcup_i\mathfrak c_i$ and of local order at most $q$,
 $\langle U,\psi\rangle$ is the coefficient of
 $\partial^\beta\delta_y$ in $U$.
\item $\psi$ is a finite sum of functions $\mathfrak m[p,z]$ as in
 Lemma~\ref{lem:rig-mixture-family}; in particular
 $\psi\in\mathcal G_{2\pi}$. If $|y|$, $|x_i|$ and the norms of the
 forms $\ell_{i,1},\ell_{i,2}$ are bounded by $\mathsf z_1$, then the
 number of terms, the integers $n$, $n'$ and a bound for $\|z\|$ can
 be chosen in terms of $q$, $n_1$ and $\mathsf z_1$ only, and
 \[
 \|p\|\leq C(q,n_1,\mathsf z_1)\,\mathfrak d^{-(q+1)^2},\qquad
 \mathfrak d=\prod_{i:\,y\notin\mathfrak c_i}
 \bigl|e^{2\pi i\ell_i^\star(y-x_i)}-1\bigr| .
 \]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $x\in\mathfrak c_i$, $x\neq y$. If $y\in\mathfrak c_i$, then
$\ell_{i,1}(x-y)$ and $\ell_{i,2}(x-y)$ are integers, not both zero, so
one of the two $\sinc$ factors with index $i$ vanishes at $x$ and its
$(q+1)$-st power vanishes to order $q+1$. If $y\notin\mathfrak c_i$,
the numerator of the exponential factor with index $i$ vanishes on
$\mathfrak c_i$. All factors are entire, so $\psi_0$ and $\psi$ vanish
to order at least $q+1$ at $x$. At $y$ every factor equals one, and by
the choice of $\mathsf t$,
$\psi(X)=(-1)^{|\beta|}(X-y)^\beta/\beta!+O(|X-y|^{q+1})$. The last
assertion follows from Lemma~\ref{lem:rig-local-pairing}(i) with
$F_0=\{y\}$.

(ii) Write $\ell(X)=\vec\ell\cdot X$ for a linear form $\ell$, and
$\psi_0=\mathfrak d_0^{-1}\psi_0^\circ$, where
$\mathfrak d_0=\prod_{i:\,y\notin\mathfrak c_i}
(e^{2\pi i\ell_i^\star(y-x_i)}-1)^{q+1}$ and $\psi_0^\circ$ is
$\psi_0$ with the denominators removed; thus
$|\mathfrak d_0|=\mathfrak d^{q+1}$. We have
\begin{align*}
 e^{-2\pi|X-y|^2}&=e^{-2\pi y\cdot y}\,e^{-2\pi|X|^2+4\pi y\cdot X},\\
 \sinc\bigl(\pi\ell(X-y)\bigr)&=\frac12\int_{-1}^1
 e^{-i\pi\xi\ell(y)}\,e^{i\pi\xi\vec\ell\cdot X}\dd\xi,\\
 \bigl(e^{2\pi i\ell(X-x)}-1\bigr)^{q+1}&=\sum_{k=0}^{q+1}
 (-1)^{q+1-k}\binom{q+1}k\,e^{-2\pi ik\ell(x)}\,
 e^{2\pi ik\vec\ell\cdot X}.
\end{align*}
Multiplying out, $\psi_0^\circ$ is a sum of at most $(q+2)^{n_1}$
functions $\mathfrak m[p,z]$ with $n\leq2(q+1)n_1$, with polynomials
$p$ of degree zero in $X$ and $\|p\|\leq2^{(q+1)n_1}$, and with
$\|z\|$ bounded in terms of $q,n_1,\mathsf z_1$. By
Lemma~\ref{lem:rig-mixture-family}(iii) the derivatives of
$\psi_0^\circ$ of order at most $q$ at $y$ are bounded in terms of the
same quantities. Since $\psi_0^\circ(y)=\mathfrak d_0$ and
$|\mathfrak d_0|\leq2^{(q+1)n_1}$, the Taylor coefficients at $y$, up
to order $q$, of
\[
 \frac{\mathfrak d_0}{\psi_0^\circ}
 =\sum_{k\geq0}\Bigl(-\frac{\psi_0^\circ-\mathfrak d_0}
 {\mathfrak d_0}\Bigr)^k
\]
are bounded by a constant times $|\mathfrak d_0|^{-q}$; only the terms
with $k\leq q$ contribute to them, because
$\psi_0^\circ-\mathfrak d_0$ vanishes at $y$. Hence the coefficients of
$\mathsf t$, in powers of $X-y$ and therefore also in powers of $X$,
are bounded by $C|\mathfrak d_0|^{-q}$, and
$\psi=(\mathfrak d_0^{-1}\mathsf t)\,\psi_0^\circ$ has the asserted
form with $n'=q$ and
$\|p\|\leq C|\mathfrak d_0|^{-q-1}=C\mathfrak d^{-(q+1)^2}$.
\end{proof}

\paragraph{Rows.}
Fix a transverse family $(\Gamma_i)_{i\in\mathsf I}$ of hyperbolic
grids with support $S$ and phase exponent $\nu$, an integer $q\geq1$,
and the operators $\mathsf D_1,\dots,\mathsf D_{n_0}$ of
Lemma~\ref{lem:formal-rigidity}. Expanding the products,
\begin{equation}\label{eq:rig-D-expansion}
 \mathsf D_l=\sum_{\mathbf k}\varkappa_{l,\mathbf k}\,
 \tau_{\mathsf w_{l,\mathbf k}},
 \qquad
 \omega_l:=\prod_{i\in\mathsf I}(\chi_{w_{i,l}}-1)^{m_l}
 =\sum_{\mathbf k}\varkappa_{l,\mathbf k}\,
 \chi_{\mathsf w_{l,\mathbf k}},
\end{equation}
where $\mathbf k=(k_i)_{i\in\mathsf I}$ runs over
$\{0,\dots,m_l\}^{\mathsf I}$,
$\varkappa_{l,\mathbf k}=\prod_i(-1)^{m_l-k_i}\binom{m_l}{k_i}$ and
$\mathsf w_{l,\mathbf k}=\sum_ik_iw_{i,l}$. By
\eqref{eq:rig-intertwine},
$\mathsf D_l=\mathbb S\,\omega_l\,\mathbb S^{-1}$. For an array
$c\in\CC^{S\times\mathcal A_q}$ let
$T_c=\sum_{x\in S}\sum_{|\alpha|\leq q}c_\alpha(x)\partial^\alpha\delta_x$,
and put $c_\alpha(x)=0$ for $x\notin S$. The coefficient of
$\partial^\beta\delta_y$ in $\mathsf D_lT_c$ is the
\emph{translation row}
\begin{equation}\label{eq:rig-translation-row}
 \mathsf r_{l,y,\beta}(c)=\sum_{\mathbf k}\varkappa_{l,\mathbf k}\,
 c_\beta(y+\mathsf w_{l,\mathbf k}),\qquad
 1\leq l\leq n_0,\ y\in\RR^2,\ \beta\in\mathcal A_q .
\end{equation}
Write $\partial^\gamma e^{2\pi i\nu s}=\mathsf h_\gamma\,
e^{2\pi i\nu s}$ with polynomials
$\mathsf h_\gamma\in\QQ(\pi i)[P,Q]$, $\mathsf h_0=1$. Since
$e^{2\pi i\nu s}=1$ on $S$, the coefficient of
$\partial^\beta\delta_x$ in $\mathcal C^\nu T_c-T_c$ is the
\emph{phase row}
\begin{equation}\label{eq:rig-phase-row}
 \mathsf p_{x,\beta}(c)=\sum_{\substack{\alpha\in\mathcal A_q\\
 \alpha\geq\beta,\ \alpha\neq\beta}}(-1)^{|\alpha-\beta|}
 \binom\alpha\beta\,\mathsf h_{\alpha-\beta}(x)\,c_\alpha(x),\qquad
 x\in S,\ \beta\in\mathcal A_q .
\end{equation}
Both kinds of rows are finitely supported, and an array $c$ satisfies
$\mathsf D_lT_c=0$ for all $l$ and $\mathcal C^\nu T_c=T_c$ if and only
if all translation rows and all phase rows vanish on $c$.

\begin{theorem}[A finite Gaussian-mixture certificate]
\label{thm:origin-certificate}
Let $\Sigma$ be a finite union of circle lattices and let $q\geq1$ be
an integer. There are finitely many functions $f_1,\dots,f_n$ on
$\CC^2$ and a constant $C_{\Sigma,q}$ with the following properties.
\begin{enumerate}[(i)]
\item For every $l$, both $f_l$ and $\mathbb Sf_l$ belong to the class
 $\mathcal G_{2\pi}$ of Definition~\ref{def:gaussian-mixture}. In
 particular they are entire, their restrictions to $\RR^2$ are
 Schwartz functions, they satisfy the bounds
 \eqref{eq:mixture-envelope} for every $b'<2\pi$, and
 Lemma~\ref{lem:gaussian-identity} applies to each $f_l$.
\item Every even tempered distribution $T$ with
 $\supp T\subset\Sigma$, of local order at most $q$ and with
 $\mathcal CT=T$, satisfies
 \begin{equation}\label{eq:rig-certificate}
 \max_{1\leq|\alpha|\leq q}|c_\alpha(0)|\leq C_{\Sigma,q}\,
 \max_{1\leq l\leq n}\bigl|\langle(\mathbb S-I)T,f_l\rangle\bigr| ,
 \end{equation}
 where $c_\alpha(0)$ are the origin coefficients of $T$ in
 \eqref{eq:rig-local-form}.
\end{enumerate}
The functions $f_l$ and the constant depend only on $\Sigma$ and $q$.
\end{theorem}
\begin{proof}
Let $\Sigma=\bigcup_{r\in\mathcal R}\Lambda_r$, let
$(\Gamma_i)_{i\in\mathsf I}$ be a transverse family adapted to
$\mathcal R$, and use the notation of the preceding paragraph.

\emph{Row identities.} Let $\mathsf R$ be the family of all rows
\eqref{eq:rig-translation-row} and \eqref{eq:rig-phase-row} on
$\mathcal I=S\times\mathcal A_q$. By Lemma~\ref{lem:formal-rigidity},
every array on which all rows of $\mathsf R$ vanish satisfies
$c_\alpha(0)=0$ for $1\leq|\alpha|\leq q$. By
Lemma~\ref{lem:finite-rows}, for each such $\alpha$ there are finitely
many translation rows $\mathsf r_\mu=\mathsf r_{l_\mu,y_\mu,\beta_\mu}$,
$\mu\in\mathsf M_\alpha$, finitely many phase rows $\mathsf p_{\mu'}$,
$\mu'\in\mathsf M'_\alpha$, and complex numbers
$\vartheta_\mu,\vartheta'_{\mu'}$ with
\begin{equation}\label{eq:rig-row-identity}
 c_\alpha(0)=\sum_{\mu\in\mathsf M_\alpha}\vartheta_\mu\,
 \mathsf r_\mu(c)
 +\sum_{\mu'\in\mathsf M'_\alpha}\vartheta'_{\mu'}\,
 \mathsf p_{\mu'}(c)
 \qquad\text{for all }c\in\CC^{S\times\mathcal A_q}.
\end{equation}

\emph{Extraction.} Fix $\mu\in\mathsf M_\alpha$ and write
$(l,y,\beta)=(l_\mu,y_\mu,\beta_\mu)$. For every array $c$ the
distribution $\mathsf D_lT_c$ is supported in the union of the cosets
$\Gamma_i-\mathsf w_{l,\mathbf k}$, $i\in\mathsf I$,
$\mathbf k\in\{0,\dots,m_l\}^{\mathsf I}$, and has local order at most
$q$. Each of these cosets has the form required in
Lemma~\ref{lem:rig-cardinal-tests}, with the point
$-\mathsf w_{l,\mathbf k}$ and the coordinate forms $d_iu/r_i$,
$d_ir_iv$ of $\Gamma_i$. Let $\psi_\mu$ be the function $\psi$ of that
lemma for these cosets, the point $y$, the order $q$ and the index
$\beta$. If $T_c$ is tempered, then
\begin{equation}\label{eq:rig-extraction}
 \langle\mathsf D_lT_c,\psi_\mu\rangle=\mathsf r_\mu(c)
\end{equation}
by Lemma~\ref{lem:rig-cardinal-tests}(i) and
\eqref{eq:rig-translation-row}.

\emph{The tests.} Put
\[
 f_\mu=\omega_{l_\mu}\,\mathbb S\psi_\mu ,\qquad
 \mu\in\mathsf M_\alpha,\ 1\leq|\alpha|\leq q .
\]
By Lemma~\ref{lem:rig-cardinal-tests}(ii), $\psi_\mu$ is a finite sum
of functions $\mathfrak m[p,z]$. By
Lemma~\ref{lem:rig-mixture-family}(ii) so is $\mathbb S\psi_\mu$; by
\eqref{eq:rig-D-expansion} and
Lemma~\ref{lem:rig-mixture-family}(i) so is $f_\mu$, the multiplier
$\omega_l$ being a finite sum of exponentials
$\chi_{\mathsf w}(X)=e^{2\pi iB(\mathsf w,X)}$; and by
Lemma~\ref{lem:rig-mixture-family}(ii) again so is $\mathbb Sf_\mu$.
This proves (i).

\emph{The estimate.} Let $T$ be as in (ii) and let $c$ be its
coefficient array, extended by zero to $S\supset\Sigma$, so that
$T=T_c$. Since $\mathcal CT=T$ we have $\mathcal C^\nu T=T$, and all
phase rows vanish on $c$. Every point of $S$ lies in some $\Gamma_i$,
on which the factor $(\chi_{w_{i,l}}-1)^{m_l}$ of $\omega_l$ vanishes
to order $m_l\geq q+1$, because $w_{i,l}\in\Gamma_i^\vee$. Hence
$\omega_lT=0$ by Lemma~\ref{lem:rig-local-pairing}(ii). As $T$ is
even, $\mathbb S^{-1}T=\mathbb ST$, and therefore
\[
 \mathsf D_lT=\mathbb S\,\omega_l\,\mathbb S^{-1}T
 =\mathbb S\,\omega_l\,\mathbb ST
 =\mathbb S\,\omega_l\,(\mathbb S-I)T .
\]
Pairing with $\psi_\mu$ and using \eqref{eq:rig-extraction},
\[
 \mathsf r_\mu(c)=\langle\mathsf D_{l_\mu}T,\psi_\mu\rangle
 =\bigl\langle\omega_{l_\mu}(\mathbb S-I)T,\mathbb S\psi_\mu\bigr\rangle
 =\langle(\mathbb S-I)T,f_\mu\rangle .
\]
Consequently \eqref{eq:rig-row-identity} gives
$c_\alpha(0)=\sum_{\mu\in\mathsf M_\alpha}\vartheta_\mu
\langle(\mathbb S-I)T,f_\mu\rangle$, and \eqref{eq:rig-certificate}
follows with
$C_{\Sigma,q}=\max_\alpha\sum_{\mu\in\mathsf M_\alpha}|\vartheta_\mu|$.
\end{proof}

The tests $f_l$ are not even. In \eqref{eq:rig-certificate} the
distributions $T$ and $\mathbb ST$ are even, so the pairings involve
only the even parts of $f_l$ and $\mathbb Sf_l$, that is, the functions
$\ev{f_l}$ and $\ev{(\mathbb Sf_l)}$ of \eqref{eq:natural}. The
analytic evaluation $\mathcal L_a$ and
Lemma~\ref{lem:gaussian-identity} likewise involve only these even
parts. The constant $C_{\Sigma,q}$ is not explicit, since the row
identities \eqref{eq:rig-row-identity} are obtained from
Lemma~\ref{lem:finite-rows}.

\subsection{One moving radius}
\label{subsec:rig-moving}

The constant in Theorem~\ref{thm:origin-certificate} depends on the
union of lattices. When one radius varies, it can be controlled up to
a finite power of the distance to a limiting radius.

\begin{proposition}[A certificate for one moving radius]
\label{prop:moving-certificate}
Let $\mathcal R_0\subset(0,\infty)$ be finite, let
$\Sigma_0=\bigcup_{r\in\mathcal R_0}\Lambda_r$, and for $t>0$ put
\[
 \Sigma(t)=\Sigma_0\cup\Lambda_t\cup\Lambda_{1/t}.
\]
Fix $t_0>0$ and an integer $q\geq1$. There exist
$\varepsilon_0\in(0,t_0)$, integers $n\geq1$ and $K\geq0$, and, for
every $t$ with $0<|t-t_0|<\varepsilon_0$, functions
$f_{1,t},\dots,f_{n,t}$ on $\CC^2$ such that the following hold.
\begin{enumerate}[(i)]
\item $f_{l,t}\in\mathcal G_{2\pi}$ and
 $\mathbb Sf_{l,t}\in\mathcal G_{2\pi}$ for all $l$ and $t$.
\item For every $t$ with $0<|t-t_0|<\varepsilon_0$, every even
 tempered distribution $T$ with $\supp T\subset\Sigma(t)$, of local
 order at most $q$ and with $\mathcal CT=T$, satisfies
 \begin{equation}\label{eq:rig-moving-certificate}
 \max_{1\leq|\alpha|\leq q}|c_\alpha(0)|\leq\sum_{l=1}^n
 \bigl|\langle(\mathbb S-I)T,f_{l,t}\rangle\bigr| .
 \end{equation}
\item For every integer $k_0\geq0$, every $\varrho<\infty$ and every
 $0<b<2\pi$ there is a constant $C$ such that, for all $l$, all
 $|\alpha|\leq k_0$, all $X\in\CC^2$ with
 $|\operatorname{Im}X|\leq\varrho$ and all $t$ with
 $0<|t-t_0|<\varepsilon_0$,
 \begin{equation}\label{eq:rig-moving-envelope}
 |\partial^\alpha f_{l,t}(X)|+|\partial^\alpha\mathbb Sf_{l,t}(X)|
 \leq C\,|t-t_0|^{-K}\,e^{-b|\operatorname{Re}X|^2}.
 \end{equation}
\end{enumerate}
The numbers $\varepsilon_0$, $n$, $K$ and the functions $f_{l,t}$ can
be chosen depending only on $\mathcal R_0$, $t_0$ and $q$; the constant
$C$ depends in addition on $k_0$, $\varrho$ and $b$.
\end{proposition}

The bound \eqref{eq:rig-moving-envelope} may degenerate as $t\to t_0$;
only its rate is controlled. In the applications the order of the
choices matters: the local order $q$, and with it $K$, is fixed before
any quantity that is to be balanced against the loss $|t-t_0|^{-K}$.

\begin{proof}
\emph{Step 1: the family of grids.} Let $(\Gamma_i)_{i\in\mathsf I}$,
$\Gamma_i=d_i^{-1}\Lambda_{r_i}$, be a transverse family adapted to
$\mathcal R_0$, with phase exponent $\nu$. Put
$\mathsf I^\pm=\mathsf I\sqcup\{+,-\}$, $d_\pm=1$, and for $t>0$
\[
 \Gamma_+(t)=\Lambda_t,\qquad\Gamma_-(t)=\Lambda_{1/t},\qquad
 \Gamma_i(t)=\Gamma_i\ \ (i\in\mathsf I),\qquad
 S(t)=\bigcup_{i\in\mathsf I^\pm}\Gamma_i(t)\supset\Sigma(t).
\]
For each $i\in\mathsf I^\pm$ let
$\ell^t_{i,1},\ell^t_{i,2}$ be the linear forms
\[
 \Bigl(\frac{d_iu}{r_i},\,d_ir_iv\Bigr)\ \ (i\in\mathsf I),\qquad
 \Bigl(\frac ut,\,tv\Bigr)\ \ (i=+),\qquad
 \Bigl(tu,\,\frac vt\Bigr)\ \ (i=-),
\]
so that $\Gamma_i(t)$ is the set where both forms are integral, and let
$x_{i,m,n}(t)$ be the point of $\Gamma_i(t)$ at which they take the
values $(m,n)\in\ZZ^2$. The dual lattice $\Gamma_i(t)^\vee$ consists of
the points $x_{i,m,n}(t)$ with $m,n\in d_i^2\ZZ$, and
$\nu s\in\ZZ$ on $S(t)$, for every $t>0$.

Let $\mathbb F=\QQ(\pi i,\,r_i:i\in\mathsf I)\subset\CC$, a countable
field. A \emph{Laurent vector} is a map $y:(0,\infty)\to\RR^2$ whose
coordinates are given by elements of $\mathbb F[t,t^{-1}]$ (real-valued
for $t>0$). The maps
$t\mapsto x_{i,m,n}(t)$ are Laurent vectors, Laurent vectors form a
group under addition, and $t\mapsto\ell^t_{i,\iota}(y(t))$ is given
by an element of $\mathbb F[t,t^{-1}]$ for every Laurent vector $y$
and $\iota\in\{1,2\}$. Fix a number $t_*>0$ that is transcendental
over $\mathbb F$. Evaluation at $t_*$ is an injective ring homomorphism
$\mathbb F[t,t^{-1}]\to\CC$ and extends to an embedding of the field
$\mathbb F(t)$ of rational functions. Hence:
\begin{equation}\label{eq:rig-generic}
 \parbox{0.8\linewidth}{two elements of $\mathbb F[t,t^{-1}]$, or two
 Laurent vectors, that agree at $t_*$ agree identically.}
\end{equation}
The radii $r_i$ $(i\in\mathsf I)$, $t_*$ and $1/t_*$ are pairwise
incommensurable. Thus $(\Gamma_i(t_*))_{i\in\mathsf I^\pm}$ is a
transverse family of hyperbolic grids with phase exponent $\nu$, to
which Lemma~\ref{lem:formal-rigidity} and the constructions of
Section~\ref{subsec:rig-certificate} apply. For other values of $t$ the
lattices $\Gamma_i(t)$ may be commensurable and may share nonzero
points.

\emph{Step 2: labels.} Let
$\Xi=\{0\}\sqcup\bigl(\mathsf I^\pm\times(\ZZ^2\setminus\{0\})\bigr)$
and put $x_0(t)=0$, $x_\lambda(t)=x_{i,m,n}(t)$ for
$\lambda=(i,m,n)$. The label $0$ is regarded as the label
$(i,0,0)$ of every class $i$. For each $t$ the map
$\lambda\mapsto x_\lambda(t)$ maps $\Xi$ onto $S(t)$ and is injective
on the labels of any one class; at $t=t_*$ it is a bijection. A
\emph{label array} is an element
$\hat c\in\CC^{\Xi\times\mathcal A_q}$, and we put
\[
 T^t[\hat c]=\sum_{\lambda\in\Xi}\sum_{|\alpha|\leq q}
 \hat c_\alpha(\lambda)\,\partial^\alpha\delta_{x_\lambda(t)} ,
\]
a locally finite sum. Conversely, let $T$ be a distribution supported
in $S(t)$ of local order at most $q$, with coefficients $c_\alpha(x)$.
For each $x\in S(t)$ choose one label $\lambda(x)$ with
$x_{\lambda(x)}(t)=x$, and define
\begin{equation}\label{eq:rig-label-array}
 \hat c_\alpha(\lambda(x))=c_\alpha(x)\quad(x\in S(t)),\qquad
 \hat c_\alpha(\lambda)=0\quad
 \text{if }\lambda\neq\lambda(x_\lambda(t)).
\end{equation}
Then $T^t[\hat c]=T$ and $\hat c_\alpha(0)=c_\alpha(0)$. When several
labels are mapped to the same point, the coefficients of $T$ at that
point are thus attributed to one of them and the others receive zero.

\emph{Step 3: rows depending on the parameter.} Apply
Lemma~\ref{lem:formal-rigidity} to the family
$(\Gamma_i(t_*))_{i\in\mathsf I^\pm}$ and the order $q$. Its
translation vectors are $w_{i,l}(t_*)$ for Laurent vectors
$w_{i,l}=x_{i,m_{i,l},n_{i,l}}$ with
$(m_{i,l},n_{i,l})\in d_i^2\ZZ^2\setminus\{0\}$. For every $t>0$ we
have $w_{i,l}(t)\in\Gamma_i(t)^\vee\setminus\{0\}$, and we define
$\mathsf D_l(t)$, $\omega_l(t)$, $\varkappa_{l,\mathbf k}$ and the
Laurent vectors $\mathsf w_{l,\mathbf k}$ as in
\eqref{eq:rig-D-expansion}. For a Laurent vector $y$,
$\beta\in\mathcal A_q$ and $t>0$ define the functional on label arrays
\[
 \mathsf r^t_{l,y,\beta}(\hat c)=\sum_{\mathbf k}
 \varkappa_{l,\mathbf k}
 \sum_{\substack{\lambda\in\Xi\\
 x_\lambda(t)=y(t)+\mathsf w_{l,\mathbf k}(t)}}\hat c_\beta(\lambda) .
\]
The inner sum has at most one term from each class. Since
$\tau_w\delta_x=\delta_{x-w}$,
\begin{equation}\label{eq:rig-moving-row-meaning}
 \mathsf r^t_{l,y,\beta}(\hat c)=\text{the coefficient of }
 \partial^\beta\delta_{y(t)}\text{ in }\mathsf D_l(t)\,T^t[\hat c]
\end{equation}
for every $t>0$ and every label array, whether or not labels coincide
at $t$. For $\lambda\in\Xi$ and $\beta\in\mathcal A_q$ define
\[
 \mathsf p^t_{\lambda,\beta}(\hat c)=\sum_{\substack{\alpha\in
 \mathcal A_q\\ \alpha\geq\beta,\ \alpha\neq\beta}}
 (-1)^{|\alpha-\beta|}\binom\alpha\beta\,
 \mathsf h_{\alpha-\beta}(x_\lambda(t))\,\hat c_\alpha(\lambda),
\]
with $\mathsf h_\gamma$ as in \eqref{eq:rig-phase-row}. Its
coefficients are elements of $\mathbb F[t,t^{-1}]$. If $T$ is
supported in $S(t)$, has local order at most $q$ and satisfies
$\mathcal C^\nu T=T$, and $\hat c$ is a label array of $T$ as in
\eqref{eq:rig-label-array}, then
\begin{equation}\label{eq:rig-moving-phase-rows}
 \mathsf p^t_{\lambda,\beta}(\hat c)=0\qquad
 \text{for all }\lambda\in\Xi,\ \beta\in\mathcal A_q .
\end{equation}
Indeed, for $\lambda=\lambda(x)$ the left side is the coefficient of
$\partial^\beta\delta_x$ in $\mathcal C^\nu T-T$, because
$e^{2\pi i\nu s(x)}=1$; for all other labels
$\hat c_\alpha(\lambda)=0$.

Finally let the \emph{generic row} be
\[
 \mathsf r^{\rm gen}_{l,y,\beta}(\hat c)=\sum_{\mathbf k}
 \varkappa_{l,\mathbf k}
 \sum_{\substack{\lambda\in\Xi\\
 x_\lambda\equiv y+\mathsf w_{l,\mathbf k}}}\hat c_\beta(\lambda),
\]
where $\equiv$ denotes equality of Laurent vectors; the inner sum has
at most one term. Its coefficients are integers that do not depend on
$t$, and $\mathsf r^{t_*}_{l,y,\beta}=\mathsf r^{\rm gen}_{l,y,\beta}$
by \eqref{eq:rig-generic}.

\emph{Step 4: the row identity at $t_*$.} At $t=t_*$ label arrays are
the same as arrays on $S(t_*)\times\mathcal A_q$, the functionals
$\mathsf p^{t_*}_{\lambda,\beta}$ are the phase rows
\eqref{eq:rig-phase-row}, and the translation row
\eqref{eq:rig-translation-row} at a point of $\RR^2$ is either zero or
equal to $\mathsf r^{t_*}_{l,y,\beta}$ for a Laurent vector $y$ whose
value at $t_*$ is that point: if the row is nonzero, the point is
$x_\lambda(t_*)-\mathsf w_{l,\mathbf k}(t_*)$ for some $\lambda$ and
$\mathbf k$. Exactly as for \eqref{eq:rig-row-identity},
Lemmas~\ref{lem:formal-rigidity} and~\ref{lem:finite-rows} give, for
each $\alpha$ with $1\leq|\alpha|\leq q$, finitely many triples
$\mu=(l_\mu,y_\mu,\beta_\mu)$, $\mu\in\mathsf M_\alpha$, with Laurent
vectors $y_\mu$, finitely many pairs
$\mu'=(\lambda_{\mu'},\beta_{\mu'})$, $\mu'\in\mathsf M'_\alpha$, and
complex numbers $\vartheta^*_\mu$, $\vartheta^*_{\mu'}$ such that for
all label arrays
\[
 \hat c_\alpha(0)=\sum_{\mu\in\mathsf M_\alpha}\vartheta^*_\mu\,
 \mathsf r^{\rm gen}_\mu(\hat c)
 +\sum_{\mu'\in\mathsf M'_\alpha}\vartheta^*_{\mu'}\,
 \mathsf p^{t_*}_{\mu'}(\hat c),
\]
where $\mathsf r^{\rm gen}_\mu=\mathsf r^{\rm gen}_{l_\mu,y_\mu,
\beta_\mu}$ and $\mathsf p^t_{\mu'}=\mathsf p^t_{\lambda_{\mu'},
\beta_{\mu'}}$.

\emph{Step 5: the row identity for all parameters.} All the rows in
the last identity, and the coordinate functional
$\hat c\mapsto\hat c_\alpha(0)$, are supported in one finite subset of
$\Xi\times\mathcal A_q$ that does not depend on $t$. Restricted to
these columns, the rows $\mathsf r^{\rm gen}_\mu$ and
$\mathsf p^t_{\mu'}$ form a matrix with entries in
$\mathbb F[t,t^{-1}]$. The identity says that, after evaluation at
$t_*$, a coordinate vector lies in the row space of this matrix.
Evaluation at $t_*$ is an embedding of the field $\mathbb F(t)$ into
$\CC$, and the solvability of a linear system is not affected by an
extension of the field of scalars. Hence there are rational functions
$\vartheta_\mu,\vartheta_{\mu'}\in\mathbb F(t)$ with
\begin{equation}\label{eq:rig-moving-row-identity}
 \hat c_\alpha(0)=\sum_{\mu\in\mathsf M_\alpha}\vartheta_\mu(t)\,
 \mathsf r^{\rm gen}_\mu(\hat c)
 +\sum_{\mu'\in\mathsf M'_\alpha}\vartheta_{\mu'}(t)\,
 \mathsf p^t_{\mu'}(\hat c)
\end{equation}
as an identity over $\mathbb F(t)$, and therefore for all label arrays
and all real $t>0$ outside the finite set $\mathsf E'$ of poles of the
functions $\vartheta_\mu,\vartheta_{\mu'}$, $\mu\in\mathsf M_\alpha$,
$\mu'\in\mathsf M'_\alpha$, $1\leq|\alpha|\leq q$.

\emph{Step 6: incidences and denominators.} Fix
$\mu\in\mathsf M_\alpha$ and write $(l,y,\beta)=(l_\mu,y_\mu,
\beta_\mu)$. For $i\in\mathsf I^\pm$,
$\mathbf k\in\{0,\dots,m_l\}^{\mathsf I^\pm}$ and
$\iota\in\{1,2\}$ let
\[
 \mathsf v_{i,\mathbf k,\iota}(t)=\ell^t_{i,\iota}\bigl(y(t)
 +\mathsf w_{l,\mathbf k}(t)\bigr)\in\mathbb F[t,t^{-1}],
\]
so that $y(t)$ lies in the coset
$\Gamma_i(t)-\mathsf w_{l,\mathbf k}(t)$ if and only if
$\mathsf v_{i,\mathbf k,1}(t)$ and $\mathsf v_{i,\mathbf k,2}(t)$ are
integers. Call the pair $(i,\mathbf k)$ of \emph{type one} if both
functions are constant with integer values, and of \emph{type two}
otherwise. For a pair of type two choose
$\iota=\iota(i,\mathbf k)$ such that
$\mathsf v^\star_{i,\mathbf k}:=\mathsf v_{i,\mathbf k,\iota}$ is not
an integer constant. By \eqref{eq:rig-generic},
$\mathsf v^\star_{i,\mathbf k}(t_*)\notin\ZZ$. Consequently the
function
\[
 \mathfrak d_\mu(t)=\prod_{(i,\mathbf k)\ \text{of type two}}
 \bigl(e^{2\pi i\mathsf v^\star_{i,\mathbf k}(t)}-1\bigr)
\]
is real-analytic on $(0,\infty)$ and does not vanish at $t_*$. Its
zeros, and the zeros of the finitely many functions $\mathfrak d_\mu$
together, form a closed discrete subset $\mathsf E''$ of $(0,\infty)$.
We claim that
\begin{equation}\label{eq:rig-no-extra-incidence}
 \mathsf r^t_\mu=\mathsf r^{\rm gen}_\mu\qquad
 \text{for all }t\in(0,\infty)\setminus\mathsf E'' .
\end{equation}
Every term of $\mathsf r^{\rm gen}_\mu$ occurs in $\mathsf r^t_\mu$,
and the two functionals differ only by terms $\hat c_\beta(\lambda)$
with $x_\lambda(t)=y(t)+\mathsf w_{l,\mathbf k}(t)$ for some
$\mathbf k$. Let $\lambda$ and $\mathbf k$ satisfy this equation at
some $t\notin\mathsf E''$, and let $i$ be a class of $\lambda$. Then
$y(t)$ lies in $\Gamma_i(t)-\mathsf w_{l,\mathbf k}(t)$, so both
$\mathsf v_{i,\mathbf k,\iota}(t)$ are integers. Since
$t\notin\mathsf E''$, the pair $(i,\mathbf k)$ is of type one:
$\mathsf v_{i,\mathbf k,1}\equiv m$ and
$\mathsf v_{i,\mathbf k,2}\equiv n$ with integers $m,n$. Hence
$y+\mathsf w_{l,\mathbf k}\equiv x_{i,m,n}$ as Laurent vectors, and
$x_\lambda(t)=x_{i,m,n}(t)$. As the labels of the class $i$ are mapped
injectively, $\lambda=(i,m,n)$, and the term $\hat c_\beta(\lambda)$
occurs in $\mathsf r^{\rm gen}_\mu$ as well. This proves
\eqref{eq:rig-no-extra-incidence}.

\emph{Step 7: the tests.} Choose $\varepsilon_0\in(0,t_0)$ so small
that the set $\{t:0<|t-t_0|\leq\varepsilon_0\}$ contains no point of
$\mathsf E'\cup\mathsf E''$; this is possible because both sets are
closed and discrete in $(0,\infty)$. For $0<|t-t_0|<\varepsilon_0$ and
$\mu\in\mathsf M_\alpha$, $1\leq|\alpha|\leq q$, let $\psi_{\mu,t}$ be
the function $\psi$ of Lemma~\ref{lem:rig-cardinal-tests} for the
cosets $\Gamma_i(t)-\mathsf w_{l_\mu,\mathbf k}(t)$, written with the
forms $\ell^t_{i,1},\ell^t_{i,2}$ and the points
$-\mathsf w_{l_\mu,\mathbf k}(t)$, for the point $y_\mu(t)$, the order
$q$, the index $\beta_\mu$, and the choices
$\ell^\star=\ell^t_{i,\iota(i,\mathbf k)}$ of Step~6. These choices are
legitimate: for a pair of type one, $y_\mu(t)$ lies in the coset for
every $t$; for a pair of type two and $t\notin\mathsf E''$, the chosen
form is not integral at $y_\mu(t)+\mathsf w_{l_\mu,\mathbf k}(t)$, so
$y_\mu(t)$ does not lie in the coset. The quantity $\mathfrak d$ of
Lemma~\ref{lem:rig-cardinal-tests}(ii) is $|\mathfrak d_\mu(t)|$.
Define
\[
 f_{\mu,t}=\vartheta_\mu(t)\,\omega_{l_\mu}(t)\,\mathbb S\psi_{\mu,t} .
\]
The functions $f_{l,t}$ of the proposition are the $f_{\mu,t}$,
$\mu\in\mathsf M_\alpha$, $1\leq|\alpha|\leq q$, in some enumeration.
Assertion (i) follows as in the proof of
Theorem~\ref{thm:origin-certificate}, from
Lemmas~\ref{lem:rig-cardinal-tests}(ii)
and~\ref{lem:rig-mixture-family}.

\emph{Step 8: proof of (ii).} Let $0<|t-t_0|<\varepsilon_0$ and let
$T$ be as in (ii). Then $\supp T\subset\Sigma(t)\subset S(t)$. Every
point of $S(t)$ lies in some $\Gamma_i(t)$, $i\in\mathsf I^\pm$, and
the factor $(\chi_{w_{i,l}(t)}-1)^{m_l}$ of $\omega_l(t)$ vanishes on
$\Gamma_i(t)$ to order $m_l\geq q+1$, because
$w_{i,l}(t)\in\Gamma_i(t)^\vee$. This holds for every $t$, also when
the lattices $\Gamma_i(t)$ are not transverse, since it uses only a
class to which the point belongs and the factor of that class. Hence
$\omega_l(t)T=0$ by Lemma~\ref{lem:rig-local-pairing}(ii), and as in
the proof of Theorem~\ref{thm:origin-certificate}, using that $T$ is
even,
\[
 \mathsf D_l(t)T=\mathbb S\,\omega_l(t)\,(\mathbb S-I)T .
\]
Let $\hat c$ be a label array of $T$ as in
\eqref{eq:rig-label-array}. By \eqref{eq:rig-no-extra-incidence},
\eqref{eq:rig-moving-row-meaning} and
Lemma~\ref{lem:rig-cardinal-tests}(i),
\[
 \mathsf r^{\rm gen}_\mu(\hat c)=\mathsf r^t_\mu(\hat c)
 =\langle\mathsf D_{l_\mu}(t)T,\psi_{\mu,t}\rangle
 =\bigl\langle(\mathbb S-I)T,\,
 \omega_{l_\mu}(t)\,\mathbb S\psi_{\mu,t}\bigr\rangle .
\]
Since $\mathcal C^\nu T=T$, the phase rows vanish on $\hat c$ by
\eqref{eq:rig-moving-phase-rows}. Inserting this into
\eqref{eq:rig-moving-row-identity}, which is valid because
$t\notin\mathsf E'$, and using $\hat c_\alpha(0)=c_\alpha(0)$,
\[
 c_\alpha(0)=\sum_{\mu\in\mathsf M_\alpha}
 \langle(\mathbb S-I)T,f_{\mu,t}\rangle ,
\]
which implies \eqref{eq:rig-moving-certificate}.

\emph{Step 9: proof of (iii).} For $|t-t_0|\leq\varepsilon_0$ the
points $y_\mu(t)$, the vectors $\mathsf w_{l,\mathbf k}(t)$ and the
forms $\ell^t_{i,\iota}$ are bounded, since $t$ stays in a compact
subset of $(0,\infty)$. By Lemma~\ref{lem:rig-cardinal-tests}(ii),
each $\psi_{\mu,t}$ is a sum of a bounded number of functions
$\mathfrak m[p,z]$ with fixed $n$ and $n'$, with $\|z\|$ bounded
uniformly in $t$, and with
$\|p\|\leq C|\mathfrak d_\mu(t)|^{-(q+1)^2}$. By
Lemma~\ref{lem:rig-mixture-family}(i) and (ii) the same holds for
$\mathbb S\psi_{\mu,t}$, for
$f_{\mu,t}=\vartheta_\mu(t)\omega_{l_\mu}(t)\mathbb S\psi_{\mu,t}$ and
for $\mathbb Sf_{\mu,t}$, with
\[
 \|p\|\leq C\,|\vartheta_\mu(t)|\,|\mathfrak d_\mu(t)|^{-(q+1)^2};
\]
here we use that $\omega_l(t)$ is a sum of exponentials
$e^{2\pi iB(\mathsf w_{l,\mathbf k}(t),X)}$ with fixed integer
coefficients and bounded $\mathsf w_{l,\mathbf k}(t)$. The function
$\mathfrak d_\mu$ is real-analytic near $t_0$ and not identically
zero, so it vanishes at $t_0$ to some finite order $k_\mu\geq0$. Since
it has no other zero in $[t_0-\varepsilon_0,t_0+\varepsilon_0]$, the
quotient $\mathfrak d_\mu(t)/(t-t_0)^{k_\mu}$ is continuous and
nonvanishing on this interval, and
$|\mathfrak d_\mu(t)|\geq C^{-1}|t-t_0|^{k_\mu}$ there. Similarly the
rational function $\vartheta_\mu$ has at most a pole of finite order
$k'_\mu$ at $t_0$ and no other pole in the interval, so
$|\vartheta_\mu(t)|\leq C|t-t_0|^{-k'_\mu}$. With
$K=\max_\mu\bigl((q+1)^2k_\mu+k'_\mu\bigr)$ we obtain
$\|p\|\leq C|t-t_0|^{-K}$, and
Lemma~\ref{lem:rig-mixture-family}(iii) gives
\eqref{eq:rig-moving-envelope}. The exponent $K$ is determined by the
chosen row identities and the denominators, which were fixed in terms of
$\mathcal R_0$, $t_0$ and $q$ alone; the numbers $k_0$, $\varrho$ and $b$ affect only $C$.
\end{proof}

\subsection{The localization obstruction}
\label{subsec:rig-localization}

In this subsection the certificates are applied to the spectrum of an
admissible partition function. The distribution to which they are applied is a
finite Taylor expansion of the analytic evaluation
\eqref{eq:analytic-evaluation} about real lattice points.

\paragraph{Weight derivatives of the state measures.}
For $h>0$, an integer $k\geq0$ and a smooth function $\phi$ on $\RR$,
the function $h\mapsto\langle A_h,\phi\rangle
=\frac12(\phi(\sqrt h)+\phi(-\sqrt h))$ is smooth on $(0,\infty)$, and
by the chain rule its $k$-th derivative is a linear combination of the
numbers $\phi^{(l)}(\pm\sqrt h)$, $l\leq k$. This defines a
distribution $A_h^{(k)}$ on $\RR$ which is even, supported in
$\{\pm\sqrt h\}$ and of order at most $k$. For $h=0$ we put
\[
 A_0^{(k)}=\frac{k!}{(2k)!}\,\delta_0^{(2k)} .
\]
If $\phi$ is entire, then
$\frac12(\phi(\sqrt h)+\phi(-\sqrt h))
=\sum_k\phi^{(2k)}(0)h^k/(2k)!$ is an entire function of $h$, and
$\langle A_h^{(k)},\phi\rangle$ is its $k$-th derivative for every
$h\geq0$. Applying this in each variable, for every entire function
$f$ on $\CC^2$ and all $h,\bar h\geq0$,
\begin{equation}\label{eq:rig-jet-pairing}
 \bigl\langle A_h^{(i)}\otimes A_{\bar h}^{(l)},f\bigr\rangle
 =\partial_h^i\partial_{\bar h}^l\,\ev f(h,\bar h).
\end{equation}
For a real point $X=(P,Q)$ and $k\geq0$ let
\begin{equation}\label{eq:rig-fixed-spin-jet}
 \Upsilon_X^{(k)}=2^{-k}\sum_{i+l=k}\binom ki\,
 A_{P^2}^{(i)}\otimes A_{Q^2}^{(l)} .
\end{equation}
By \eqref{eq:rig-jet-pairing}, for entire $f$,
\begin{equation}\label{eq:rig-jet-derivative}
 \bigl\langle\Upsilon_X^{(k)},f\bigr\rangle
 =\frac{d^k}{d\zeta^k}\Big|_{\zeta=0}
 \ev f\bigl(P^2+\tfrac\zeta2,\,Q^2+\tfrac\zeta2\bigr).
\end{equation}
Thus $\Upsilon_X^{(k)}$ is the $k$-th derivative of the state measure
$A_h\otimes A_{\bar h}$ along the curve of constant spin through
$(h,\bar h)=(P^2,Q^2)$, parametrized by the dimension; the variable
$\zeta$ is the displacement called $d$ in the remark following
Lemma~\ref{lem:weight-derivative-bound}. It is an even distribution
supported in $\{(\pm P,\pm Q)\}$ and of local order at most $2k$.

\begin{lemma}[The Taylor distribution]\label{lem:rig-taylor-distribution}
Let $Z$ be an admissible partition function of gap $g$ at $c=1+12a$
with $0<a\leq1$. Let $N\geq1$ be an integer, $E_*>0$ and
$0\leq\varepsilon<g$. Let $\Sigma\subset\RR^2$ be invariant under the
reflections $P\mapsto-P$ and $Q\mapsto-Q$ and contain the nine points
with $P,Q\in\{0,\pm1\}$. Suppose that to every state $j$ with
$\Delta_j\leq E_*$ there is assigned a real point
$X_j=(P_j,Q_j)\in\Sigma$ with
\[
 P_j^2-Q_j^2=s_j,\qquad\bigl|\Delta_j-|X_j|^2\bigr|\leq\varepsilon .
\]
Put $\zeta_j=\Delta_j-|X_j|^2-a$ and define
\begin{equation}\label{eq:rig-taylor-distribution}
 T_a=\sum_{k,l\in\{0,1\}}(-1)^{k+l}\sum_{n=0}^N\frac{(-a)^n}{n!}\,
 \Upsilon^{(n)}_{(\sqrt k,\sqrt l)}
 +\sum_{j:\,\Delta_j\leq E_*}\ \sum_{n=0}^N\frac{\zeta_j^n}{n!}\,
 \Upsilon^{(n)}_{X_j}.
\end{equation}
\begin{enumerate}[(i)]
\item $T_a$ is an even distribution with finite support contained in
 $\Sigma$, of local order at most $2N$, and $\mathcal CT_a=T_a$.
\item The local expansion of $T_a$ at the origin is
 $\delta_0-\frac a4(\partial_P^2+\partial_Q^2)\delta_0$ plus terms of
 order at least four. In particular the coefficient of
 $\partial_P^2\delta_0$ in $T_a$ is $-a/4$, and no state contributes
 at the origin.
\item Let $f\in\mathcal G_{b_0}$ for some $b_0>0$, let $b>0$ and
 $M<\infty$, and suppose that
 \begin{equation}\label{eq:rig-test-envelope}
 |\partial^\alpha F(X)|\leq M\,e^{-b|\operatorname{Re}X|^2}\qquad
 \text{for }F\in\{f,\mathbb Sf\},\ |\alpha|\leq2N+2,\
 |\operatorname{Im}P|,|\operatorname{Im}Q|\leq1 .
 \end{equation}
 Then, with a constant $C_N$ depending only on $N$,
 \begin{equation}\label{eq:rig-defect-bound}
 \begin{split}
 \bigl|\langle(\mathbb S-I)T_a,f\rangle\bigr|\leq C_N\,e^{5b}M
 \Bigl[&\#\{j:\Delta_j\leq E_*\}\,(\varepsilon+a)^{N+1}+a^{N+1}\\
 &+\sum_{j:\,\Delta_j>E_*}e^{-b\Delta_j}\Bigr].
 \end{split}
 \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Finitely many states have $\Delta_j\leq E_*$, so the sum is
finite. Each $\Upsilon^{(n)}_X$ with $n\leq N$ is even, of local order
at most $2N$, and supported in $\{(\pm P,\pm Q)\}$, which is contained
in $\Sigma$ for $X=X_j$ and for the vacuum points. For the phase, let
$X=(P,Q)$ be real with $P^2-Q^2\in\ZZ$ and let $f$ be entire. The
function $e^{2\pi i(P^2-Q^2)}f$ has the even evaluation
$e^{2\pi i(h-\bar h)}\ev f(h,\bar h)$, and along the curve
$(h,\bar h)=(P^2+\frac\zeta2,Q^2+\frac\zeta2)$ the factor
$e^{2\pi i(h-\bar h)}$ is identically one. By
\eqref{eq:rig-jet-derivative},
$\langle\mathcal C\Upsilon^{(n)}_X,f\rangle
=\langle\Upsilon^{(n)}_X,f\rangle$ for all entire $f$. Both sides are
distributions of finite order with support in the same finite set, and
polynomials realize arbitrary jets at finitely many points; hence
$\mathcal C\Upsilon^{(n)}_X=\Upsilon^{(n)}_X$. This applies to $X_j$,
because $P_j^2-Q_j^2=s_j\in\ZZ$, and to the vacuum points.

(ii) For a state, $|X_j|^2\geq\Delta_j-\varepsilon\geq g-\varepsilon>0$,
so none of the points $(\pm P_j,\pm Q_j)$ is the origin. The vacuum
terms with $(k,l)\neq(0,0)$ are supported away from the origin. For
$(k,l)=(0,0)$, by the definition of $A_0^{(i)}$,
\[
 \Upsilon^{(n)}_{(0,0)}=2^{-n}\sum_{i+l=n}\binom ni
 \frac{i!\,l!}{(2i)!\,(2l)!}\,
 \partial_P^{2i}\partial_Q^{2l}\delta_0 ,
\]
which is $\delta_0$ for $n=0$, equals
$\frac14(\partial_P^2+\partial_Q^2)\delta_0$ for $n=1$, and has order
$2n\geq4$ for $n\geq2$. The term $n=1$ carries the factor $-a$.

(iii) Let $F\in\{f,\mathbb Sf\}$; recall that
$\mathbb Sf\in\mathcal G_{4\pi^2/b_0}$. For a state with
$\Delta_j\leq E_*$ put
$\Phi_j(\zeta)=\ev F(P_j^2+\frac\zeta2,Q_j^2+\frac\zeta2)$, and for
$k,l\in\{0,1\}$ put
$\Psi_{k,l}(\zeta)=\ev F(k+\frac\zeta2,l+\frac\zeta2)$. These are
entire functions of $\zeta$. Since
$P_j^2=\frac12(|X_j|^2+s_j)$ and $h_j=\frac12(\Delta_j+s_j)$, and
similarly for $Q_j^2$ and $\bar h_j$,
\[
 \Phi_j(\zeta_j)=\ev F\bigl(h_j-\tfrac a2,\bar h_j-\tfrac a2\bigr),
 \qquad
 \Psi_{k,l}(-a)=\ev F\bigl(k-\tfrac a2,l-\tfrac a2\bigr),
\]
which are the shifted evaluations in \eqref{eq:analytic-evaluation}.
By \eqref{eq:rig-jet-derivative} and
\eqref{eq:rig-taylor-distribution}, $\langle T_a,F\rangle$ is the sum
of the Taylor polynomials of degree $N$ at $\zeta=0$ of these
functions, evaluated at $\zeta_j$ and at $-a$ respectively. Therefore
\begin{equation}\label{eq:rig-taylor-split}
 \begin{split}
 \mathcal L_a(F)-\langle T_a,F\rangle
 ={}&\sum_{k,l\in\{0,1\}}(-1)^{k+l}\,\mathrm{Rem}_N[\Psi_{k,l}](-a)
 +\sum_{j:\,\Delta_j\leq E_*}\mathrm{Rem}_N[\Phi_j](\zeta_j)\\
 &+\sum_{j:\,\Delta_j>E_*}
 \ev F\bigl(h_j-\tfrac a2,\bar h_j-\tfrac a2\bigr),
 \end{split}
\end{equation}
where $\mathrm{Rem}_N[\Phi](\zeta)$ denotes the Taylor remainder of
order $N$, and where the sums defining $\mathcal L_a(F)$ converge
absolutely by Lemma~\ref{lem:gaussian-identity}. For real $\zeta$,
\[
 \bigl|\mathrm{Rem}_N[\Phi](\zeta)\bigr|\leq
 \frac{|\zeta|^{N+1}}{(N+1)!}\,
 \max_{\zeta'\ \text{between}\ 0\ \text{and}\ \zeta}
 |\Phi^{(N+1)}(\zeta')| ,
\]
and $\Phi_j^{(N+1)}(\zeta')$ is the average, with weights
$2^{-N-1}\binom{N+1}i$, of the derivatives
$\partial_h^i\partial_{\bar h}^{N+1-i}\ev F$ at the point
$(P_j^2+\frac{\zeta'}2,Q_j^2+\frac{\zeta'}2)$. For $\zeta'$ between
$0$ and $\zeta_j$, the first coordinate of this point lies between
$P_j^2\geq0$ and $h_j-\frac a2\geq-\frac a2$, the second between
$Q_j^2\geq0$ and $\bar h_j-\frac a2\geq-\frac a2$, and their sum
$|X_j|^2+\zeta'$ is at least $-a$. Thus both arguments are real and at
least $-1$, whatever their size, and
Lemma~\ref{lem:weight-derivative-bound} applies with $k=N+1$ and
$\beta=b$, by \eqref{eq:rig-test-envelope}. That lemma is uniform over
all real arguments $h,\bar h\geq-1$. Hence no separate treatment is
needed for paths along which a squared momentum is small, vanishes,
becomes slightly negative, or passes from the range in which the proof
of that lemma uses the integral formula
\eqref{eq:sq-momentum-derivative} to the range in which it uses the
endpoint formula. We obtain
$|\Phi_j^{(N+1)}(\zeta')|\leq C_{N+1}Me^{4b}e^{b}$ and, since
$|\zeta_j|\leq\varepsilon+a$,
\[
 \bigl|\mathrm{Rem}_N[\Phi_j](\zeta_j)\bigr|
 \leq C_{N+1}Me^{5b}(\varepsilon+a)^{N+1}.
\]
The same argument for $\Psi_{k,l}$ on $[-a,0]$, where the arguments are
at least $-\frac a2$ and their sum is at least $-a$, gives
$|\mathrm{Rem}_N[\Psi_{k,l}](-a)|\leq C_{N+1}Me^{5b}a^{N+1}$. For the
states with $\Delta_j>E_*$,
Lemma~\ref{lem:weight-derivative-bound} without derivatives gives
\[
 \bigl|\ev F\bigl(h_j-\tfrac a2,\bar h_j-\tfrac a2\bigr)\bigr|
 \leq C_{N+1}Me^{4b}e^{-b(\Delta_j-a)}\leq C_{N+1}Me^{5b}e^{-b\Delta_j}.
\]
Hence $|\mathcal L_a(F)-\langle T_a,F\rangle|$ is bounded by
$4C_{N+1}e^{5b}M$ times the bracket in \eqref{eq:rig-defect-bound}.
Finally, by Lemma~\ref{lem:gaussian-identity},
$\mathcal L_a(\mathbb Sf)=\mathcal L_a(f)$, so
\[
 \langle(\mathbb S-I)T_a,f\rangle
 =\langle T_a,\mathbb Sf\rangle-\langle T_a,f\rangle
 =\bigl[\mathcal L_a(f)-\langle T_a,f\rangle\bigr]
 -\bigl[\mathcal L_a(\mathbb Sf)-\langle T_a,\mathbb Sf\rangle\bigr],
\]
and \eqref{eq:rig-defect-bound} follows with $C_N=8C_{N+1}$.
\end{proof}

The individual coefficients of $T_a$ in \eqref{eq:rig-local-form} need
not be bounded: they can be large when a nonzero squared momentum
$P_j^2$ or $Q_j^2$ is small. The proof does not use them;
Lemma~\ref{lem:weight-derivative-bound} controls their combined action
on entire test functions.

\begin{theorem}[No localization on a fixed union of circle lattices]
\label{thm:fixed-localization}
Let $0<g\leq\frac12$. Let $\mathcal R_0\subset(0,\infty)$ be a finite
set of radii with $1\in\mathcal R_0$ and $1/r\in\mathcal R_0$ for all
$r\in\mathcal R_0$, so that
$\Sigma_0=\bigcup_{r\in\mathcal R_0}\Lambda_r$ contains $\Lambda_1$ and
is invariant under the reflection exchanging $u$ and $v$. Let $p>0$,
$C<\infty$, $A<\infty$ and $u_*>1/(2\pi)$. There is no admissible
sequence of gap $g$, with parameters $a\to0$ and $L=\log(1/a)$, such
that for every $a$ in the sequence every state $j$ with
$\Delta_j\leq u_*L$ has a real point $X_j=(P_j,Q_j)\in\Sigma_0$ with
\begin{equation}\label{eq:rig-localization-hypothesis}
 P_j^2-Q_j^2=s_j\qquad\text{and}\qquad
 \bigl|\Delta_j-|X_j|^2\bigr|\leq C\,a^pL^A .
\end{equation}
The assignment $j\mapsto X_j$ is not required to be injective, and no
relation between the number of states assigned to a point and any
multiplicity is assumed.
\end{theorem}
\begin{proof}
Suppose that such a sequence exists. Fix $b$ with $1/u_*<b<2\pi$ and
an integer $N\geq1$ with $(N+1)\min(p,1)>1$, and put $q=2N$. Let
$f_1,\dots,f_n$ and $C_{\Sigma_0,q}$ be given by
Theorem~\ref{thm:origin-certificate} for $\Sigma=\Sigma_0$. Since
$f_l$ and $\mathbb Sf_l$ lie in $\mathcal G_{2\pi}$, the bound
\eqref{eq:mixture-envelope} with $b'=b$ provides a constant $M$ such
that \eqref{eq:rig-test-envelope} holds for every $f=f_l$.

Let $a$ be an element of the sequence, so small that $a\leq g^2/4$,
$2\pi a<b$, $u_*L\geq1$ and $\varepsilon_a:=Ca^pL^A<g$. The set
$\Sigma_0$ is invariant under $Q\mapsto-Q$, which exchanges $u$ and
$v$, and under $X\mapsto-X$, hence under both reflections, and it
contains the points with $P,Q\in\{0,\pm1\}$, which lie in
$\Lambda_1$. Let $T_a$ be the distribution
\eqref{eq:rig-taylor-distribution} for $\Sigma=\Sigma_0$,
$E_*=u_*L$, $\varepsilon=\varepsilon_a$ and the points $X_j$ of the
hypothesis. By Lemma~\ref{lem:rig-taylor-distribution}(i), $T_a$ is an
even tempered distribution supported in $\Sigma_0$, of local order at
most $q$, with $\mathcal CT_a=T_a$. By
Lemma~\ref{lem:rig-taylor-distribution}(ii) and
\eqref{eq:rig-certificate},
\[
 \frac a4\leq C_{\Sigma_0,q}\max_l
 \bigl|\langle(\mathbb S-I)T_a,f_l\rangle\bigr| .
\]
We bound the right side by \eqref{eq:rig-defect-bound}. By
\eqref{eq:count-bound}, the number of states with
$\Delta_j\leq u_*L$ is at most
$A_gu_*L\,e^{2\pi au_*L}\leq2A_gu_*L$ for small $a$. With
$A_+=\max(A,0)$ we have
$\varepsilon_a+a\leq(C+1)a^{\min(p,1)}L^{A_+}$. By
\eqref{eq:thermal-tail} with $\beta=b$ and $E_0=u_*L$,
\[
 \sum_{\Delta_j>u_*L}e^{-b\Delta_j}\leq A_gb\Bigl(
 \frac{u_*L}{b-2\pi a}+\frac1{(b-2\pi a)^2}\Bigr)
 e^{-(b-2\pi a)u_*L}=O\bigl(L\,a^{bu_*}\bigr),
\]
because $e^{2\pi au_*L}\to1$. Altogether
\begin{equation}\label{eq:rig-fixed-defect}
 \max_l\bigl|\langle(\mathbb S-I)T_a,f_l\rangle\bigr|
 \leq C'\Bigl[L^{1+(N+1)A_+}\,a^{(N+1)\min(p,1)}+a^{N+1}
 +L\,a^{bu_*}\Bigr]
\end{equation}
with $C'$ independent of $a$. Since $(N+1)\min(p,1)>1$, $N+1>1$ and
$bu_*>1$, the right side is $o(a)$. This contradicts the lower bound
$a/4$ for small $a$.
\end{proof}

\begin{theorem}[No localization with one moving radius]
\label{thm:moving-localization}
Let $0<g\leq\frac12$. Let $\mathcal R_0\subset(0,\infty)$ be a finite
set of radii with $1\in\mathcal R_0$ and $1/r\in\mathcal R_0$ for all
$r\in\mathcal R_0$, and let
$\Sigma_0=\bigcup_{r\in\mathcal R_0}\Lambda_r$. Let
$I\subset(0,\infty)$ be a compact interval, and let $p>0$,
$C<\infty$, $A<\infty$ and $u_*>1/(2\pi)$. There is no admissible
sequence of gap $g$, with parameters $a\to0$ and $L=\log(1/a)$,
together with radii $t_a\in I$, such that for every $a$ in the
sequence every state $j$ with $\Delta_j\leq u_*L$ has a real point
\[
 X_j=(P_j,Q_j)\in\Sigma_0\cup\Lambda_{t_a}\cup\Lambda_{1/t_a}
\]
with
\[
 P_j^2-Q_j^2=s_j\qquad\text{and}\qquad
 \bigl|\Delta_j-|X_j|^2\bigr|\leq C\,a^pL^A .
\]
The assignment $j\mapsto X_j$ is not required to be injective, no
relation between the number of states assigned to a point and any
multiplicity is assumed, and
$\Sigma_0\cup\Lambda_{t_a}\cup\Lambda_{1/t_a}$ is not required to be
the support of an element of $\mathcal B_g$.
\end{theorem}
\begin{proof}
Suppose that such a sequence exists. Passing to a subsequence we may
assume $t_a\to t_0\in I$. We use the notation $\Sigma(t)$ of
Proposition~\ref{prop:moving-certificate}.

\emph{Choice of parameters.} Fix $b$ with $1/u_*<b<2\pi$ and an
integer $N\geq1$ with $(N+1)\min(p,1)>1$, and put $q=2N$. Apply
Proposition~\ref{prop:moving-certificate} to $\mathcal R_0$, $t_0$ and
$q$; this provides $\varepsilon_0$, $n$, the exponent $K$ and the
tests $f_{l,t}$. Then apply part (iii) of the proposition with
$k_0=2N+2$, the strip $|\operatorname{Im}X|\leq\sqrt2$ and the chosen
$b$; this provides the constant $C_1$ in
\eqref{eq:rig-moving-envelope}. Finally fix $\eta>0$ so small that
\begin{equation}\label{eq:rig-eta}
 K\eta<\tfrac12\min\bigl\{(N+1)\min(p,1)-1,\ bu_*-1\bigr\}.
\end{equation}
Thus $N$, $q$, the number of derivatives and $K$ are fixed before
$\eta$. Either $|t_a-t_0|\geq a^\eta$ for infinitely many $a$ in the
sequence, or $|t_a-t_0|<a^\eta$ for all sufficiently small $a$.

\emph{First case: $|t_a-t_0|\geq a^\eta$ along a subsequence.}
Restrict to this subsequence and to $a$ so small that
$|t_a-t_0|<\varepsilon_0$, $a\leq g^2/4$, $2\pi a<b$, $u_*L\geq1$ and
$\varepsilon_a:=Ca^pL^A<g$. The set $\Sigma(t_a)$ is invariant under
both reflections and contains $\Lambda_1$. Let $T_a$ be the
distribution \eqref{eq:rig-taylor-distribution} for
$\Sigma=\Sigma(t_a)$, $E_*=u_*L$, $\varepsilon=\varepsilon_a$ and the
given points $X_j$. By Lemma~\ref{lem:rig-taylor-distribution}(i) and
(ii) and by \eqref{eq:rig-moving-certificate} with $t=t_a$,
\[
 \frac a4\leq\sum_{l=1}^n
 \bigl|\langle(\mathbb S-I)T_a,f_{l,t_a}\rangle\bigr| .
\]
By \eqref{eq:rig-moving-envelope}, each $f=f_{l,t_a}$ satisfies
\eqref{eq:rig-test-envelope} with
$M=C_1|t_a-t_0|^{-K}\leq C_1a^{-K\eta}$; here
$|\operatorname{Im}P|,|\operatorname{Im}Q|\leq1$ implies
$|\operatorname{Im}X|\leq\sqrt2$. The bracket in
\eqref{eq:rig-defect-bound} is estimated exactly as in the proof of
\eqref{eq:rig-fixed-defect}, which used only \eqref{eq:count-bound},
\eqref{eq:thermal-tail} and the bound on $\varepsilon_a$. Hence
\[
 \frac a4\leq C'\,a^{-K\eta}\Bigl[L^{1+(N+1)A_+}\,a^{(N+1)\min(p,1)}
 +a^{N+1}+L\,a^{bu_*}\Bigr],\qquad A_+=\max(A,0),
\]
with $C'$ independent of $a$. By \eqref{eq:rig-eta} and
$N+1\geq(N+1)\min(p,1)$, each of the exponents
$(N+1)\min(p,1)-K\eta$, $N+1-K\eta$ and $bu_*-K\eta$ is greater than
one, so the right side is $o(a)$, a contradiction.

\emph{Second case: $|t_a-t_0|<a^\eta$ for all small $a$.} We move the
points on the variable lattices to the limiting radius. Let $j$ be a
state with $\Delta_j\leq u_*L$. If $X_j\in\Sigma_0$ put $X_j'=X_j$. If
$X_j\notin\Sigma_0$ and $X_j\in\Lambda_{t_a}$, with light-cone
coordinates $(mt_a,n/t_a)$, let $X_j'\in\Lambda_{t_0}$ be the point
$(mt_0,n/t_0)$; otherwise $X_j\in\Lambda_{1/t_a}$ has coordinates
$(m/t_a,nt_a)$, and we let $X_j'\in\Lambda_{1/t_0}$ be the point
$(m/t_0,nt_0)$. In each case $X_j'$ has the same spin $mn=s_j$ as
$X_j$, and $(m,n)\neq(0,0)$ in the last two cases. The dimension of
the point with charges $(m,n)$ at radius $t$ is
$E(t)=\frac12(m^2t^2+n^2/t^2)$, and
$|\partial_tE(t)|=|m^2t-n^2/t^3|\leq(2/t)\,E(t)$. Integrating
$\partial_t\log E$ over the interval between $t_a$ and $t_0$, which is
contained in $I$, gives
\[
 \bigl||X_j'|^2-|X_j|^2\bigr|\leq|X_j|^2
 \bigl(e^{2|t_a-t_0|/\min I}-1\bigr)\leq C_2\,|X_j|^2\,a^\eta
 \leq C_2\,(u_*L+1)\,a^\eta
\]
for small $a$, where we used
$|X_j|^2\leq\Delta_j+Ca^pL^A\leq u_*L+1$; the same bound holds for the
points of $\Lambda_{1/t}$, with $m$ and $n$ exchanged. Therefore every
state with $\Delta_j\leq u_*L$ has a real point
$X_j'=(P_j',Q_j')$ with
\[
 X_j'\in\Sigma_0':=\Sigma_0\cup\Lambda_{t_0}\cup\Lambda_{1/t_0},
 \qquad P_j'^2-Q_j'^2=s_j,\qquad
 \bigl|\Delta_j-|X_j'|^2\bigr|\leq C_3\,a^{\min(p,\eta)}L^{\max(A,1)} .
\]
The set $\mathcal R_0\cup\{t_0,1/t_0\}$ is finite, contains $1$ and is
closed under inversion. The elements of the sequence with $a$ below a
suitable threshold form an admissible sequence of gap $g$, and for it
the last display contradicts Theorem~\ref{thm:fixed-localization},
applied with $\mathcal R_0\cup\{t_0,1/t_0\}$, the exponent
$\min(p,\eta)>0$, the constants $C_3$ and $\max(A,1)$, and the same
$g$ and $u_*$.
\end{proof}

By Lemma~\ref{lem:grid-circles}, the hypothesis on $\mathcal R_0$ in
Theorems~\ref{thm:fixed-localization}
and~\ref{thm:moving-localization} is satisfied by the set
$\mathcal R_d$ of radii that carries the integral-spin points of the
light-cone grid $d^{-1}\Lambda_1$. The two theorems are equivalent to
a statement about individual partition functions.

\begin{corollary}[Uniform form]\label{cor:rig-threshold}
Let $g$, $\mathcal R_0$, $\Sigma_0$, $I$, $p$, $C$, $A$ and $u_*$ be
as in Theorem~\ref{thm:moving-localization}. There is $a_*>0$ with the
following property. If $Z$ is an admissible partition function of gap
$g$ at $c=1+12a$ with $0<a<a_*$, $L=\log(1/a)$, and $t\in I$, then
there is a state $j$ with $\Delta_j\leq u_*L$ for which no real point
$X_j=(P_j,Q_j)\in\Sigma_0\cup\Lambda_t\cup\Lambda_{1/t}$ satisfies
\[
 P_j^2-Q_j^2=s_j\qquad\text{and}\qquad
 \bigl|\Delta_j-|X_j|^2\bigr|\leq C\,a^pL^A .
\]
The same holds, with a threshold depending only on $g$,
$\mathcal R_0$, $p$, $C$, $A$ and $u_*$, when the lattices $\Lambda_t$
and $\Lambda_{1/t}$ are omitted.
\end{corollary}
\begin{proof}
If no such $a_*$ existed, there would be admissible partition
functions $Z_n$ of gap $g$ at $c_n=1+12a_n$, with $a_n$ strictly
decreasing to zero, and radii $t_n\in I$, for which every state with
$\Delta_j\leq u_*\log(1/a_n)$ has a point as described. This is an
admissible sequence excluded by Theorem~\ref{thm:moving-localization}.
The statement without the variable lattices follows in the same way
from Theorem~\ref{thm:fixed-localization}. Conversely, the corollary
implies the two theorems, because an admissible sequence contains
partition functions with $a<a_*$.
\end{proof}

\section{Positive kernels and the reduction to half-integer radii}
\label{sec:kernels}

By Theorem~\ref{thm:classification}, every limit of an admissible sequence
of gap $g$ is a measure $\sigma(R,t_0)$ in which at least one radius, which
we call $R$, is a half-integer. In this section we prove that the other
radius is a half-integer as well (Theorem~\ref{thm:half-integer-limits}),
and that near the remaining limits four scalar states at one fixed energy
must move more slowly than every power of $a$
(Theorem~\ref{thm:four-scalar-slow}). Both results are obtained from
Gaussian kernels that are nonnegative on the physical spectrum and whose
Lorentzian Fourier transforms are finite sums of narrow Gaussians. The
exact Gaussian identity of Lemma~\ref{lem:gaussian-identity} turns
information on finitely many low states into a bound for the sum of the
kernel over all states; the bound localizes every state of a logarithmic
energy window near finitely many circle lattices, with its exact spin, and
this is excluded by Theorems~\ref{thm:fixed-localization}
and~\ref{thm:moving-localization}.

\subsection{Conventions}\label{subsec:ker-conventions}

We write $[u,v]$ for the point of $\RR^2$ whose light-cone coordinates
are $u$ and $v$, that is, the point $(P,Q)=\bigl(\frac{u+v}2,
\frac{u-v}2\bigr)$. All vectors entering kernels are given in this form.
Recall that $|X|^2=P^2+Q^2=\frac12(u^2+v^2)$, that the spin of a real point
is $uv=P^2-Q^2$, and that $B(X,Y)=uv_Y+vu_Y=2(PP_Y-QQ_Y)$ for
$Y=[u_Y,v_Y]=(P_Y,Q_Y)$. For such $Y$ put
\[
 Y^\sharp=[v_Y,u_Y]=(P_Y,-Q_Y),\qquad
 B(X,Y^\sharp)=uu_Y+vv_Y=2(PP_Y+QQ_Y).
\]
The map $Y\mapsto Y^\sharp$ is linear and maps $\Lambda_r$ onto
$\Lambda_{1/r}$. A real point is \emph{off both axes} if $PQ\neq0$,
equivalently $u^2\neq v^2$. The open disc of radius $\varrho$ about
$x\in\RR^2$, for the Euclidean norm of $(P,Q)$, is denoted
$D(x,\varrho)$. The \emph{vacuum support} is
\[
 V=\supp\nu_{\vac}=\bigl\{(P,Q):P,Q\in\{0,\pm1\}\bigr\}
 =\bigl\{[0,0],\ \pm[1,1],\ \pm[1,-1],\ \pm[2,0],\ \pm[0,2]\bigr\}
 \subset\Lambda_1 ,
\]
and by \eqref{eq:physical-measures}
\begin{equation}\label{eq:ker-vacuum-masses}
 \nu_{\vac}(\{(0,0)\})=1,\qquad
 \nu_{\vac}(\{(\pm1,0)\})=\nu_{\vac}(\{(0,\pm1)\})=-\tfrac12,\qquad
 \nu_{\vac}(\{(\pm1,\pm1)\})=\tfrac14 .
\end{equation}

Let $Z$ be admissible at $c=1+12a$. For a state $j$ and
$\sigma\in\{\pm1\}^2$ we write
\[
 X_j^\sigma=\bigl(\sigma_1\sqrt{h_j},\,\sigma_2\sqrt{\bar h_j}\bigr),
 \qquad
 X_{j,a}^\sigma=\bigl(\sigma_1\sqrt{h_j-\tfrac a2},\,
 \sigma_2\sqrt{\bar h_j-\tfrac a2}\bigr)
\]
for its \emph{physical points} and its \emph{shifted points}, with one
determination of each square root fixed. Thus
$\rho_a=\sum_j\frac14\sum_\sigma\delta_{X_j^\sigma}$, and for every entire
$f$
\begin{equation}\label{eq:ker-point-evaluations}
 \ev f(h_j,\bar h_j)=\tfrac14\sum_\sigma f(X_j^\sigma),\qquad
 \ev f\bigl(h_j-\tfrac a2,\bar h_j-\tfrac a2\bigr)
 =\tfrac14\sum_\sigma f(X_{j,a}^\sigma).
\end{equation}
Each coordinate of $X^\sigma_{j,a}$ is real or purely imaginary, and
\begin{equation}\label{eq:ker-shifted-points}
 \bigl|\operatorname{Re}X^\sigma_{j,a}-X^\sigma_j\bigr|\leq\sqrt a,
 \qquad
 \bigl|\operatorname{Im}X^\sigma_{j,a}\bigr|^2\leq a ,
\end{equation}
because $|\sqrt{h-a/2}-\sqrt h|\leq\sqrt{a/2}$ for $h\geq a/2$, while for
$0\leq h<a/2$ the shifted coordinate is imaginary of modulus at most
$\sqrt{a/2}$ and $\sqrt h<\sqrt{a/2}$. The same notation and the same
bounds are used for the four vacuum weights $(k,l)\in\{0,1\}^2$, whose
physical points form $V$. For a function $f$ that is not even, the
physical pairing is by definition the pairing with the even measure
$\mu_a$,
\begin{equation}\label{eq:ker-physical-pairing}
 \langle\mu_a,f\rangle=\sum_{k,l\in\{0,1\}}(-1)^{k+l}\ev f(k,l)
 +\sum_j\ev f(h_j,\bar h_j),
\end{equation}
so that every state enters through all four of its physical points, each
with weight $\frac14$. The analytic evaluation $\mathcal L_a(f)$ of
\eqref{eq:analytic-evaluation} is the same expression with all weights
shifted by $-\frac a2$.

\subsection{Trigonometric kernels and their Fourier transforms}

A \emph{trigonometric polynomial} is a function
\begin{equation}\label{eq:ker-trig-polynomial}
 \Phi(X)=\sum_{i\in\Xi}c_i\,e^{2\pi iB(X,\xi_i)},
\end{equation}
where $\Xi$ is a finite index set, $\xi_i\in\RR^2$ and $c_i\in\RR$. We
always assume that the family $(\xi_i,c_i)_{i\in\Xi}$ is invariant under
$\xi\mapsto-\xi$, so that $\Phi$ is real on $\RR^2$. The points $\xi_i$
are called the \emph{centres} of $\Phi$; they need not be distinct, and
each index is treated separately. For $\epsilon>0$ and $\xi\in\RR^2$ put
\begin{equation}\label{eq:ker-broad-narrow}
 \Phi_\epsilon(X)=e^{-2\pi\epsilon^2|X|^2}\,\Phi(X)
 =e^{-\pi\epsilon^2(u^2+v^2)}\,\Phi(X),
 \qquad
 \gamma_{\epsilon,\xi}(X)=\epsilon^{-2}e^{-2\pi|X-\xi|^2/\epsilon^2}.
\end{equation}
We call $\Phi_\epsilon$ a \emph{kernel}; its first factor is the broad
Gaussian and $\gamma_{\epsilon,\xi}$ is a narrow Gaussian. As in
Section~\ref{sec:setup}, $|X-\xi|^2$ denotes the polynomial
$(P-P_\xi)^2+(Q-Q_\xi)^2$ when $X$ is complex, so that
\begin{equation}\label{eq:ker-narrow-modulus}
 |\gamma_{\epsilon,\xi}(X)|
 =\epsilon^{-2}\exp\!\Bigl(-\frac{2\pi}{\epsilon^2}
 \bigl(|\operatorname{Re}X-\xi|^2-|\operatorname{Im}X|^2\bigr)\Bigr).
\end{equation}

The building blocks are, for real $Y$ and an integer $D\geq1$,
\begin{equation}\label{eq:ker-sine-square}
 S_Y(X)=\sin^2\bigl(\pi B(X,Y)\bigr),\qquad
 \Omega_D(X)=\sin^2(\pi Du)+\sin^2(\pi Dv)=S_{[0,D]}(X)+S_{[D,0]}(X),
\end{equation}
and we write
\[
 C=[2,0],\qquad C^\sharp=[0,2],\qquad
 \Omega=\Omega_2=S_C+S_{C^\sharp}=\sin^2(2\pi u)+\sin^2(2\pi v).
\]
A \emph{product kernel} is built from a product of four sine-square
factors $S_{Y_1}S_{Y_1^\sharp}S_{Y_2}S_{Y_2^\sharp}$, and a \emph{sum
kernel} from $\Omega_DS_YS_{Y^\sharp}$ or from $\Omega_D$ alone. If
$Y\in\Lambda_r$, then $B(\cdot,Y)$ is integral on $\Lambda_r$ and
$B(\cdot,Y^\sharp)$ is integral on $\Lambda_{1/r}$; hence
\begin{equation}\label{eq:ker-vanishing}
 S_YS_{Y^\sharp}=0\ \text{ on }\Lambda_r\cup\Lambda_{1/r}
 \quad(Y\in\Lambda_r),
 \qquad
 \Omega_D=0\ \text{ on }\{[u,v]:Du,Dv\in\ZZ\}.
\end{equation}

\begin{lemma}[Fourier expansion of kernels]\label{lem:kernel-fourier}
Let $\Phi$ be a trigonometric polynomial as in
\eqref{eq:ker-trig-polynomial} and let $\epsilon>0$. Then
$\Phi_\epsilon\in\mathcal G_{2\pi\epsilon^2}$,
\begin{equation}\label{eq:ker-fourier}
 \mathbb S\Phi_\epsilon=\sum_{i\in\Xi}c_i\,\gamma_{\epsilon,\xi_i}
 ,\qquad\text{that is,}\qquad
 \mathbb S\Phi_\epsilon(X)=\epsilon^{-2}\sum_{i\in\Xi}c_i
 \exp\!\Bigl(-\frac{\pi}{\epsilon^2}
 \bigl((u-u_{\xi_i})^2+(v-v_{\xi_i})^2\bigr)\Bigr),
\end{equation}
and for every admissible partition function at $c=1+12a$
\begin{equation}\label{eq:ker-sum-rule}
 \mathcal L_a(\Phi_\epsilon)
 =\sum_{i\in\Xi}c_i\,\mathcal L_a(\gamma_{\epsilon,\xi_i}),
\end{equation}
all evaluations being absolutely convergent. The centres and
coefficients of the building blocks are as follows.
\begin{enumerate}[(i)]
\item For $\Phi=S_{Y_1}S_{Y_2}S_{Y_3}S_{Y_4}$: $\Xi=\{-1,0,1\}^4$,
 $\xi_\eta=\sum_{i=1}^4\eta_iY_i$ and
 \[
 c_\eta=\frac1{16}\Bigl(-\frac12\Bigr)^{|\eta|},\qquad
 |\eta|=\#\{i:\eta_i\neq0\}.
 \]
 The coefficient is negative exactly at the centres with $|\eta|\in\{1,3\}$.
\item For $\Phi=\Omega_DS_YS_{Y^\sharp}$: the $45$ centres are
 $\zeta+\eta_1Y+\eta_2Y^\sharp$ with
 $\zeta\in\{0,\pm[D,0],\pm[0,D]\}$ and $\eta\in\{-1,0,1\}^2$, and
 \[
 \begin{array}{c|ccc}
 & \eta=0 & |\eta|=1 & |\eta|=2\\\hline
 \zeta=0 & \tfrac14 & -\tfrac18 & \tfrac1{16}\\[2pt]
 \zeta\neq0 & -\tfrac1{16} & \tfrac1{32} & -\tfrac1{64}
 \end{array}
 \]
 are the coefficients. There are $1$, $4$, $4$ centres in the first row
 and $4$, $16$, $16$ in the second.
\item For $\Phi=\Omega_D$: the centres are $0$ with coefficient $1$ and
 $\pm[D,0]$, $\pm[0,D]$ with coefficient $-\frac14$.
\end{enumerate}
\end{lemma}
\begin{proof}
In momentum coordinates $e^{2\pi iB(X,\xi)}=e^{z\cdot X}$ with
$z=4\pi i(P_\xi,-Q_\xi)$, so
$\Phi_\epsilon$ is a finite sum of functions $\phi_{b,z}$ with
$b=2\pi\epsilon^2$ and belongs to $\mathcal G_b$. By
\eqref{eq:S-gaussian}, with $J=\operatorname{diag}(1,-1)$ and
$z=4\pi iJ\xi$,
\[
 \mathbb S\bigl(e^{-2\pi\epsilon^2|X|^2}e^{2\pi iB(X,\xi)}\bigr)
 =\frac1{\epsilon^2}\exp\!\Bigl(
 \frac{(4\pi i)^2\,J(\xi+X)\cdot J(\xi+X)}{8\pi\epsilon^2}\Bigr)
 =\gamma_{\epsilon,-\xi}(X).
\]
Summing over $i$ and using the invariance of the family under
$\xi\mapsto-\xi$ gives \eqref{eq:ker-fourier}; the second form is the
same formula in light-cone coordinates, since
$2|X-\xi|^2=(u-u_\xi)^2+(v-v_\xi)^2$. Lemma~\ref{lem:gaussian-identity}
gives $\mathcal L_a(\Phi_\epsilon)=\mathcal L_a(\mathbb S\Phi_\epsilon)$
with absolute convergence, and each $\gamma_{\epsilon,\xi}$ lies in
$\mathcal G_{2\pi/\epsilon^2}$, which gives \eqref{eq:ker-sum-rule}.

The tables follow from
\[
 S_Y(X)=\tfrac12-\tfrac14e^{2\pi iB(X,Y)}-\tfrac14e^{-2\pi iB(X,Y)},
 \qquad
 \Omega_D(X)=1-\tfrac14\sum_{\zeta\in\{\pm[D,0],\pm[0,D]\}}
 e^{2\pi iB(X,\zeta)},
\]
the second because $B(X,[0,D])=Du$ and $B(X,[D,0])=Dv$. Multiplying four
factors of the first kind gives the coefficient
$(\frac12)^{4-|\eta|}(-\frac14)^{|\eta|}$ of (i). In (ii) the coefficient
is the product of $1$ or $-\frac14$, according as $\zeta=0$ or not, with
$(\frac12)^{2-|\eta|}(-\frac14)^{|\eta|}\in\{\frac14,-\frac18,\frac1{16}\}$.
In each case the family is invariant under $\xi\mapsto-\xi$.
\end{proof}

\begin{lemma}[Evenness and positivity]\label{lem:kernel-positivity}
Let $Y\in\RR^2$ and let $D\geq1$ be an integer.
\begin{enumerate}[(i)]
\item As entire functions on $\CC^2$,
 \begin{equation}\label{eq:ker-pair-square}
 \begin{aligned}
 S_Y(X)S_{Y^\sharp}(X)&=\tfrac14\bigl(\cos(4\pi Q_YQ)-\cos(4\pi P_YP)
 \bigr)^2,\\
 \Omega_D(X)&=1-\cos(2\pi DP)\cos(2\pi DQ).
 \end{aligned}
 \end{equation}
 In particular $S_YS_{Y^\sharp}$ and $\Omega_D$ are even.
\item If $\Phi$ is a product of functions $S_YS_{Y^\sharp}$, then
 $\ev{\Phi_\epsilon}(h,\bar h)\geq0$ for all real $h,\bar h$ of either
 sign. Consequently, for an admissible partition function at $c=1+12a$,
 the physical and the shifted evaluations of a product kernel at every
 state are nonnegative, also when one shifted momentum is imaginary.
\item If $\Phi$ is $\Omega_D$ times a product of functions
 $S_YS_{Y^\sharp}$, then $\Phi_\epsilon\geq0$ on $\RR^2$, so the physical
 evaluations $\ev{\Phi_\epsilon}(h_j,\bar h_j)=\Phi_\epsilon(X_j^\sigma)$
 are nonnegative. The shifted evaluation of $\Omega_D$ at a point with
 $P$ real and $Q=i\tau$ imaginary equals
 $1-\cos(2\pi DP)\cosh(2\pi D\tau)$ and may be negative.
\end{enumerate}
\end{lemma}
\begin{proof}
With $\alpha=2\pi P_YP$ and $\beta=2\pi Q_YQ$ one has
$\pi B(X,Y)=\alpha-\beta$ and $\pi B(X,Y^\sharp)=\alpha+\beta$, and
$\sin(\alpha-\beta)\sin(\alpha+\beta)=\frac12(\cos2\beta-\cos2\alpha)$.
Similarly $\sin^2(\pi Du)+\sin^2(\pi Dv)
=1-\frac12\bigl(\cos(2\pi Du)+\cos(2\pi Dv)\bigr)$ and $u=P+Q$, $v=P-Q$.
This is (i). The function $x\mapsto\cos(4\pi P_Y\sqrt x)$ is entire with
real Taylor coefficients, hence real for real $x$ of either sign.
Therefore $\ev{(S_YS_{Y^\sharp})}(h,\bar h)$ is the square of a real
number for real $h,\bar h$; the broad Gaussian contributes the positive
factor $e^{-2\pi\epsilon^2(h+\bar h)}$, and (ii) follows. Part (iii) is
immediate from \eqref{eq:ker-sine-square} and
\eqref{eq:ker-pair-square}.
\end{proof}

Only physical evaluations enter the budgets below; part (ii) is
recorded because it shows that product kernels give positive sum rules
directly on the analytic evaluations.

\subsection{Central-shift and tail estimates}

\begin{lemma}[Central shift for kernels]\label{lem:kernel-shift}
Let $0<g\leq\frac12$, and let $\Phi$ be a trigonometric polynomial with
$|\xi_i|\leq\varrho_*$ for all $i$ and $\sum_i|c_i|\leq c_*$. There is
$C=C(g,\varrho_*,c_*)$ such that, for $0<\epsilon\leq\frac12$, every
admissible partition function of gap $g$ at $c=1+12a$ with
$0<a\leq\min\{g^2/4,\epsilon^2/4\}$ satisfies
\begin{align}
 \bigl|\ev{\Phi_\epsilon}\bigl(h-\tfrac a2,\bar h-\tfrac a2\bigr)
 -\ev{\Phi_\epsilon}(h,\bar h)\bigr|
 &\leq C\,a\,e^{-\pi\epsilon^2(h+\bar h)}
 \qquad(h,\bar h\geq0),\label{eq:ker-shift-single}\\
 \sum_j\bigl|\ev{\Phi_\epsilon}\bigl(h_j-\tfrac a2,\bar h_j-\tfrac a2\bigr)
 -\ev{\Phi_\epsilon}(h_j,\bar h_j)\bigr|
 &\leq C\,a\,\epsilon^{-2},\label{eq:ker-shift-sum}\\
 \Bigl|\sum_{k,l\in\{0,1\}}(-1)^{k+l}
 \ev{\Phi_\epsilon}\bigl(k-\tfrac a2,l-\tfrac a2\bigr)
 -\langle\nu_{\vac},\Phi_\epsilon\rangle\Bigr|
 &\leq C\,a .\label{eq:ker-shift-vacuum}
\end{align}
In particular, if $\Phi$ vanishes on $V$, the shifted vacuum value of
$\Phi_\epsilon$ is at most $Ca$ in absolute value.
\end{lemma}
\begin{proof}
Let $|\operatorname{Im}P|,|\operatorname{Im}Q|\leq1$ and $|\alpha|\leq2$.
Since $|\operatorname{Im}B(X,\xi)|\leq2|\operatorname{Im}X||\xi|$, each
exponential $e^{2\pi iB(X,\xi_i)}$ and its derivatives of order at most
two are bounded by $(1+4\pi\varrho_*)^2e^{4\sqrt2\pi\varrho_*}$. The
broad Gaussian has modulus
$e^{-2\pi\epsilon^2(|\operatorname{Re}X|^2-|\operatorname{Im}X|^2)}
\leq e^{4\pi}e^{-2\pi\epsilon^2|\operatorname{Re}X|^2}$, and its
derivatives of order at most two are this function times polynomials of
degree at most two in $\epsilon^2P$, $\epsilon^2Q$ and $\epsilon^2$, hence
bounded by a constant times
$(1+\epsilon^2|\operatorname{Re}X|)^2e^{-2\pi\epsilon^2|\operatorname{Re}X|^2}
\leq C'e^{-\pi\epsilon^2|\operatorname{Re}X|^2}$. Therefore
\begin{equation}\label{eq:ker-kernel-derivatives}
 |\partial^\alpha\Phi_\epsilon(X)|\leq M\,e^{-\pi\epsilon^2|\operatorname{Re}X|^2},
 \qquad M=C''(\varrho_*)\,c_* ,
\end{equation}
on this strip. Corollary~\ref{cor:central-shift} with $\beta=\pi\epsilon^2
\leq1$ gives \eqref{eq:ker-shift-single}, and applying it to the four
vacuum weights gives \eqref{eq:ker-shift-vacuum}. Since
$a\leq\beta/(4\pi)$, summing \eqref{eq:ker-shift-single} over the states
with \eqref{eq:thermal-moment} gives \eqref{eq:ker-shift-sum}.
\end{proof}

Narrow test functions are not uniformly bounded on a strip of fixed
width. For them we use the following variant of
Corollary~\ref{cor:central-shift}, in which only the strip actually
visited by the central shift enters.

\begin{lemma}[Central shift on the thin strip]\label{lem:thin-shift}
Let $0<a\leq1$, let $f$ be entire on $\CC^2$, and suppose that for some
$M<\infty$ and $\beta>0$
\[
 |\partial^\alpha f(X)|\leq M\,e^{-\beta|\operatorname{Re}X|^2}
 \qquad\text{for }|\alpha|\leq2,\ \
 |\operatorname{Im}P|,|\operatorname{Im}Q|\leq\sqrt{a/2}.
\]
Then for all $h,\bar h\geq0$
\[
 \bigl|\ev f\bigl(h-\tfrac a2,\bar h-\tfrac a2\bigr)-\ev f(h,\bar h)\bigr|
 \leq a\,M\,e^{3\beta}\,e^{-\beta(h+\bar h)} .
\]
\end{lemma}
\begin{proof}
It suffices to show that
$|\partial_h\ev f(h',\bar h')|\leq\frac12Me^{2\beta}e^{-\beta(h'+\bar h')}$
for real $h',\bar h'\geq-\frac a2$, and the same for $\partial_{\bar h}$;
integrating $\frac{d}{ds}\ev f(h-\frac s2,\bar h-\frac s2)$ over
$0\leq s\leq a$ then gives the claim, with $e^{\beta a}\leq e^{\beta}$.
Fix $\bar h'$ and a sign of $\sqrt{\bar h'}$, and let $\phi$ be the
function $P\mapsto f(P,\pm\sqrt{\bar h'})$. If $h'\leq2$,
Lemma~\ref{lem:sq-momentum-derivative} with $k=1$ expresses the
derivative as $\frac14\int_{-1}^1\phi''(t\sqrt{h'})\dd t$; the points
$(t\sqrt{h'},\pm\sqrt{\bar h'})$ lie in the thin strip and the square of
their real part is at least $\max\{\bar h',0\}\geq h'+\bar h'-2$. If
$h'>2$, the derivative is
$\bigl(\phi'(\sqrt{h'})-\phi'(-\sqrt{h'})\bigr)/(4\sqrt{h'})$, the
points are in the thin strip, and the square of their real part is at
least $h'+\bar h'$. Averaging over the sign of $\sqrt{\bar h'}$ gives the
bound in both cases.
\end{proof}

\begin{lemma}[Tails of narrow Gaussians]\label{lem:narrow-tail}
Let $0<g\leq\frac12$ and $\varrho_*\geq1$. There is
$C_1=C_1(g,\varrho_*)$ such that for every admissible partition function
of gap $g$ at $c=1+12a$ with $0<a\leq g^2/4$, every $x\in\RR^2$ with
$|x|\leq\varrho_*$, every $0<\varrho\leq\frac14$ and every
$0<\epsilon\leq\frac12$,
\begin{equation}\label{eq:ker-narrow-tail}
 \sum_j\frac14\sum_{\sigma:\,|X_j^\sigma-x|\geq\varrho}
 \exp\!\Bigl(-\frac{\pi|X_j^\sigma-x|^2}{2\epsilon^2}\Bigr)
 \leq C_1\,e^{-\pi\varrho^2/(2\epsilon^2)} .
\end{equation}
If moreover $a\leq\varrho^2/4$, then for every state and every $\sigma$
with $|X_j^\sigma-x|\geq\varrho$,
\begin{equation}\label{eq:ker-far-point}
 |\gamma_{\epsilon,x}(X^\sigma_{j,a})|\leq\epsilon^{-2}e^{2\pi a/\epsilon^2}
 \exp\!\Bigl(-\frac{\pi|X_j^\sigma-x|^2}{2\epsilon^2}\Bigr),
\end{equation}
and the same holds for the shifted points of the four vacuum weights.
\end{lemma}
\begin{proof}
Put $E_1=4\varrho_*^2\geq4$. By \eqref{eq:count-bound} there are at most
$A_gE_1e^{\pi E_1/8}$ states with $\Delta_j\leq E_1$, and each of their
terms is at most $e^{-\pi\varrho^2/(2\epsilon^2)}$. If $\Delta_j>E_1$,
then $|X_j^\sigma|=\sqrt{\Delta_j}>2|x|$, so
$|X_j^\sigma-x|\geq\frac12|X_j^\sigma|$ and the term is at most
$e^{-\beta\Delta_j}$ with $\beta=\pi/(8\epsilon^2)\geq\pi/2$. Since
$2\pi a\leq\pi/8\leq\beta/2$, \eqref{eq:thermal-tail} bounds the sum of
these terms by
\[
 A_g\beta\Bigl(\frac{2E_1}{\beta}+\frac4{\beta^2}\Bigr)e^{-\beta E_1/2}
 \leq A_g\bigl(2E_1+\tfrac8\pi\bigr)e^{-\pi/(4\epsilon^2)}
 \leq A_g\bigl(2E_1+\tfrac8\pi\bigr)e^{-\pi\varrho^2/(2\epsilon^2)} .
\]
This proves \eqref{eq:ker-narrow-tail}. If $a\leq\varrho^2/4$ and
$|X_j^\sigma-x|\geq\varrho$, then by \eqref{eq:ker-shifted-points}
$|\operatorname{Re}X^\sigma_{j,a}-x|\geq|X_j^\sigma-x|-\sqrt a
\geq\frac12|X_j^\sigma-x|$ and $|\operatorname{Im}X^\sigma_{j,a}|^2\leq a$,
and \eqref{eq:ker-far-point} follows from \eqref{eq:ker-narrow-modulus}.
\end{proof}

\subsection{The peak budget}

By \eqref{eq:ker-sum-rule}, the analytic evaluation of a kernel is a
signed sum of narrow Gaussian peaks. The next lemma bounds this sum from
above. Peaks with positive coefficient need only an upper bound for the
number of states near the centre; peaks with negative coefficient need a
lower bound, which is available when enough states are known to sit close
to the centre, away from the momentum axes. The leading terms cancel by
a relation among the limiting masses. The lemma is stated for a single
partition function; all its hypotheses are explicit, and the limiting
measure enters only through the numbers $m_i$.

\begin{lemma}[Peak budget]\label{lem:peak-budget}
Let $0<g\leq\frac12$, $\varrho_*\geq1$, $c_*,m_*<\infty$ and
$0<\varrho\leq\min\{\frac14,\frac12\sqrt g\}$. Let $\Phi$ be a
trigonometric polynomial \eqref{eq:ker-trig-polynomial} with
$|\xi_i|\leq\varrho_*$ and $\sum_i|c_i|\leq c_*$, and let
$(m_i)_{i\in\Xi}$ be real numbers with $0\leq m_i\leq m_*$ and
\begin{equation}\label{eq:ker-mass-balance}
 \sum_{i\in\Xi}c_i\,m_i=0 .
\end{equation}
Let $Z$ be admissible of gap $g$ at $c=1+12a$, let $\varepsilon\geq0$,
and assume the following.
\begin{enumerate}[(B1)]
\item[(B0)] $\Phi$ vanishes on the vacuum support $V$.
\item[(B1)] \emph{Origin.} If $\xi_i=0$, then $c_i>0$ and $m_i=1$.
\item[(B2)] \emph{Positive centres.} If $c_i>0$ and $\xi_i\neq0$, then
 $\dist(\xi_i,V)\geq\varrho$ and
 $\rho_a\bigl(D(\xi_i,\varrho)\bigr)\leq m_i$.
\item[(B3)] \emph{Negative centres.} If $c_i<0$, then one of the
 following holds.
 \begin{enumerate}[(a)]
 \item \emph{Anchored centre.} $|P_{\xi_i}|\geq2\varrho$ and
 $|Q_{\xi_i}|\geq2\varrho$; the disc $D(\xi_i,\varrho)$ contains no
 point of $V$ other than possibly $\xi_i$ itself, and in that case
 $\xi_i\in\{(\pm1,\pm1)\}$; and, with
 $w_i=\nu_{\vac}(\{\xi_i\})\in\{0,\frac14\}$, there are $n_i\geq0$
 distinct states $j$ with
 \[
 s_j=P_{\xi_i}^2-Q_{\xi_i}^2,\qquad
 \bigl|\Delta_j-|\xi_i|^2\bigr|\leq\varepsilon ,
 \qquad\text{and}\qquad w_i+\tfrac14n_i\geq m_i .
 \]
 \item \emph{Empty centre.} $m_i=0$, $\dist(\xi_i,V)\geq\varrho$ and
 $\rho_a\bigl(D(\xi_i,\varrho)\bigr)=0$.
 \end{enumerate}
\end{enumerate}
Then there is $C=C(g,\varrho_*,c_*,m_*)$, independent of $\varrho$, $Z$,
$a$, $\epsilon$ and $\varepsilon$, such that
\begin{equation}\label{eq:ker-peak-budget}
 \sum_j\ev{\Phi_\epsilon}(h_j,\bar h_j)
 \leq\frac{C}{\varrho^{2}}\Bigl(\bigl(a+\varepsilon^2\bigr)\epsilon^{-4}
 +e^{-\pi\varrho^2/(4\epsilon^2)}\Bigr)
\end{equation}
whenever
\begin{equation}\label{eq:ker-budget-range}
 0<\epsilon\leq\tfrac12,\qquad
 0<a\leq\min\bigl\{\tfrac14g^2,\ \tfrac14\epsilon^2,\
 \tfrac14\varrho^2\bigr\},\qquad
 \varepsilon\leq\varrho^2 .
\end{equation}
In particular, for fixed $\varrho$ the right side of
\eqref{eq:ker-peak-budget} is at most
$C'\bigl((a+\varepsilon^2)\epsilon^{-4}+e^{-\kappa/\epsilon^2}\bigr)$
with $\kappa=\pi\varrho^2/4$ and $C'=C\varrho^{-2}$.
\end{lemma}

No lower bound on the mass near a positive centre is assumed, positive
centres are allowed to carry limiting mass, and the states near a
positive centre need not be close to it on the scale $\epsilon$. No
bound of this kind could hold at a positive centre placed at one of the
negative atoms $(\pm1,0)$, $(0,\pm1)$ of $\nu_{\vac}$, which is why (B2)
and (B3) keep all centres other than the origin and $(\pm1,\pm1)$ away
from $V$.

\begin{proof}
Write $\gamma_i=\gamma_{\epsilon,\xi_i}$ and
$\mathsf N=\epsilon^{-2}e^{-\pi\varrho^2/(2\epsilon^2)}$. Since $\Phi$ is
real on $\RR^2$, the entire function $\ev{\Phi_\epsilon}$ is real at real
arguments and $\mathcal L_a(\Phi_\epsilon)$ is real, so by
\eqref{eq:ker-sum-rule}
\begin{equation}\label{eq:ker-real-parts}
 \mathcal L_a(\Phi_\epsilon)
 =\sum_{i\in\Xi}c_i\operatorname{Re}\mathcal L_a(\gamma_i).
\end{equation}
Fix $i$ and write $\xi=\xi_i$. By \eqref{eq:ker-point-evaluations},
$\mathcal L_a(\gamma_i)$ is a sum over the pairs $(j,\sigma)$ and over
the shifted points of the four vacuum weights. Call a pair, or a vacuum
point, \emph{far} if the corresponding physical point is at distance at
least $\varrho$ from $\xi$, and \emph{near} otherwise. By
\eqref{eq:ker-far-point}, \eqref{eq:ker-narrow-tail} and
$e^{2\pi a/\epsilon^2}\leq e^{\pi/2}$, the far terms satisfy
\begin{equation}\label{eq:ker-far-total}
 \sum_{(j,\sigma)\ \mathrm{far}}\tfrac14\bigl|\gamma_i(X^\sigma_{j,a})\bigr|
 +\sum_{\mathrm{far\ vacuum\ points}}\tfrac14\bigl|\gamma_i\bigr|
 \leq e^{\pi/2}(C_1+4)\,\mathsf N=:\mathsf F .
\end{equation}
We also use $e^{x}\leq1+e^{\pi/2}x$ for $0\leq x\leq\frac\pi2$, with
$x=2\pi a/\epsilon^2$.

\emph{The origin.} Let $\xi=0$. Every state is far, because
$|X_j^\sigma|=\sqrt{\Delta_j}\geq\sqrt g\geq2\varrho$, and so are the
vacuum weights other than $(0,0)$. The shifted point of the weight
$(0,0)$ is $(i\sqrt{a/2},i\sqrt{a/2})$ up to signs, where $\gamma_i$
equals $\epsilon^{-2}e^{2\pi a/\epsilon^2}$. Hence
\[
 \operatorname{Re}\mathcal L_a(\gamma_i)
 \leq\epsilon^{-2}+2\pi e^{\pi/2}a\,\epsilon^{-4}+\mathsf F
 =m_i\epsilon^{-2}+2\pi e^{\pi/2}a\,\epsilon^{-4}+\mathsf F .
\]

\emph{Positive centres.} Let $c_i>0$ and $\xi\neq0$. All vacuum points
are far. At a near pair, \eqref{eq:ker-narrow-modulus} and
\eqref{eq:ker-shifted-points} give
$|\gamma_i(X^\sigma_{j,a})|\leq\epsilon^{-2}e^{2\pi a/\epsilon^2}$, and
the near pairs have total weight
$\sum\frac14=\rho_a(D(\xi,\varrho))\leq m_i$. Hence
\[
 \operatorname{Re}\mathcal L_a(\gamma_i)
 \leq m_i\epsilon^{-2}+2\pi e^{\pi/2}m_*a\,\epsilon^{-4}+\mathsf F .
\]

\emph{Empty centres.} In case (B3)(b) every pair and every vacuum point
is far, so $|\mathcal L_a(\gamma_i)|\leq\mathsf F$, and $m_i=0$.

\emph{Anchored centres.} Assume (B3)(a). If a state $j$ has a near
physical point, then $\sqrt{h_j}\geq|P_\xi|-\varrho\geq\varrho$ and
likewise $\sqrt{\bar h_j}\geq\varrho$, so
$h_j-\frac a2$ and $\bar h_j-\frac a2$ are positive, all four shifted
points of $j$ are real, and $\gamma_i$ is positive at each of them. If
$j$ has no near point, all its pairs are far. Consequently the real part
of the sum over the states is at least the sum of
$\frac14\gamma_i(X^\sigma_{j,a})$ over any chosen set of pairs with
near physical points, minus the far terms. Let $j$ be one of the $n_i$
states of (B3)(a), and let $\sigma$ be the sign pattern of $\xi$. Since
$s_j=P_\xi^2-Q_\xi^2$, we have
$|h_j-P_\xi^2|=|\bar h_j-Q_\xi^2|=\frac12|\Delta_j-|\xi|^2|
\leq\frac12\varepsilon$. As $P_\xi^2\geq4\varrho^2$,
$\varepsilon\leq\varrho^2$ and $a\leq\varrho^2$, the number
$h_j-\frac a2$ is positive, and
\[
 \Bigl|\sqrt{h_j-\tfrac a2}-|P_\xi|\Bigr|
 \leq\frac{|h_j-\frac a2-P_\xi^2|}{|P_\xi|}
 \leq\frac{\varepsilon+a}{4\varrho} ,
\]
and the same for the second coordinate. The same computation with $a=0$
shows that $X_j^\sigma$ is near. Therefore
$|X^\sigma_{j,a}-\xi|^2\leq(\varepsilon+a)^2/(8\varrho^2)$ and
\[
 \gamma_i(X^\sigma_{j,a})\geq\epsilon^{-2}\max\{0,1-x\},\qquad
 x=\frac{\pi(\varepsilon+a)^2}{4\varrho^2\epsilon^2}.
\]
If $\xi\in\{(\pm1,\pm1)\}$, the vacuum weight $(1,1)$ enters
$\mathcal L_a$ with sign $+1$; its four shifted points
$\sqrt{1-a/2}\,(\pm1,\pm1)$ are real, the one with the signs of $\xi$ is
at squared distance $2(1-\sqrt{1-a/2})^2\leq a^2/2$ from $\xi$, and
$\gamma_i$ is at least $\epsilon^{-2}(1-\pi a^2/\epsilon^2)
\geq\epsilon^{-2}(1-x)$ there. The physical points of the other vacuum
weights are at distance at least one from $\xi$ and are far. If
$\xi\notin V$, all vacuum points are far. Altogether
\[
 \operatorname{Re}\mathcal L_a(\gamma_i)
 \geq\bigl(w_i+\tfrac14n_i\bigr)\epsilon^{-2}\max\{0,1-x\}-\mathsf F
 \geq m_i\epsilon^{-2}
 -\frac{\pi m_*(\varepsilon^2+a)}{2\varrho^2\epsilon^{4}}-\mathsf F ,
\]
where we used $w_i+\frac14n_i\geq m_i\geq0$ and
$(\varepsilon+a)^2\leq2\varepsilon^2+2a$.

\emph{Conclusion.} Multiplying each of the four bounds by $c_i$, with the
appropriate sign, and inserting them into \eqref{eq:ker-real-parts} we
obtain, by \eqref{eq:ker-mass-balance},
\[
 \mathcal L_a(\Phi_\epsilon)
 \leq\epsilon^{-2}\sum_ic_im_i
 +c_*\Bigl(2\pi e^{\pi/2}m_*\frac{a}{\epsilon^4}
 +\frac{\pi m_*(\varepsilon^2+a)}{2\varrho^2\epsilon^4}+\mathsf F\Bigr)
 \leq\frac{C}{\varrho^2}\Bigl(\frac{a+\varepsilon^2}{\epsilon^4}
 +e^{-\pi\varrho^2/(4\epsilon^2)}\Bigr),
\]
because $\mathsf N\leq4(\pi e\varrho^2)^{-1}e^{-\pi\varrho^2/(4\epsilon^2)}$.
Finally, by (B0) and Lemma~\ref{lem:kernel-shift},
\[
 \sum_j\ev{\Phi_\epsilon}(h_j,\bar h_j)
 \leq\mathcal L_a(\Phi_\epsilon)+Ca+Ca\epsilon^{-2},
\]
and the last two terms are bounded by $Ca\epsilon^{-4}\varrho^{-2}$.
\end{proof}

Along a convergent sequence, all hypotheses of
Lemma~\ref{lem:peak-budget} except the displacement bound in (B3)(a)
follow from vague convergence.

\begin{lemma}[The hypotheses along a convergent sequence]
\label{lem:budget-hypotheses}
Let an admissible sequence of gap $g$ converge to $\rho_0$, and put
$\mu_0=\nu_{\vac}+\rho_0$. For each $a$ in the sequence let
$\Phi^{(a)}=\sum_{i\in\Xi}c_ie^{2\pi iB(\cdot,\xi_i(a))}$ be a
trigonometric polynomial with a fixed index set and fixed coefficients,
such that $\xi_i(a)\to\xi_i^0$ as $a\to0$ for every $i$, and
$\xi_i(a)=\xi_i^0$ for all $a$ whenever $\xi_i^0\in V$. Let $\Phi^{(0)}$
be the trigonometric polynomial with centres $\xi_i^0$, assume that
$\Phi^{(0)}$ vanishes on $\supp\mu_0$, and put
$m_i=\mu_0(\{\xi_i^0\})$.
\begin{enumerate}[(i)]
\item The masses satisfy \eqref{eq:ker-mass-balance}:
 $\sum_ic_i\,\mu_0(\{\xi_i^0\})=0$.
\item There is $\varrho_0>0$ such that for every
 $0<\varrho\leq\varrho_0$ and all sufficiently small $a$ in the
 sequence: condition \textup{(B2)} holds for $\Phi^{(a)}$ at every index
 with $\xi_i^0\notin V$, and condition \textup{(B3)(b)} holds at every
 index with $\xi_i^0\notin V\cup\supp\rho_0$.
\item Let $\xi_i^0$ be off both axes, with
 $\xi_i^0\notin V\setminus\{(\pm1,\pm1)\}$, and put
 $n_i=4\rho_0(\{\xi_i^0\})$. For $0<\varrho\leq\varrho_0$ and all
 sufficiently small $a$, exactly $n_i$ states of $\rho_a$ have a
 physical point in $D(\xi_i^0,\varrho)$; they have the spin
 $s(\xi_i^0)$ of $\xi_i^0$, and their dimensions converge to
 $|\xi_i^0|^2$. If $s(\xi_i(a))=s(\xi_i^0)$ and these dimensions are
 within $\varepsilon$ of $|\xi_i(a)|^2$, then \textup{(B3)(a)} holds
 for $\Phi^{(a)}$ at the index $i$ with these $n_i$ states, and
 $w_i+\frac14n_i=m_i$.
\end{enumerate}
The thresholds in $a$ depend on the sequence and are not effective.
\end{lemma}
\begin{proof}
(i) For $a=0$ the evaluation $\mathcal L_0(f)$ is the pairing
$\langle\mu_0,f\rangle$, and Lemma~\ref{lem:gaussian-identity} (in the
case $a=0$) together with \eqref{eq:ker-fourier} gives
$\langle\mu_0,\Phi^{(0)}_\epsilon\rangle
=\sum_ic_i\langle\mu_0,\gamma_{\epsilon,\xi_i^0}\rangle$. Since $\Phi^{(0)}$
vanishes on $\supp\mu_0$,
\[
 0=\epsilon^2\langle\mu_0,\Phi^{(0)}_\epsilon\rangle
 =\sum_ic_i\int e^{-2\pi|X-\xi_i^0|^2/\epsilon^2}\dd\mu_0(X)
 \qquad(0<\epsilon\leq1).
\]
The integrands are dominated by $e^{-2\pi|X-\xi_i^0|^2}$, which is
integrable for $|\nu_{\vac}|+\rho_0$ by \eqref{eq:count-bound} with
$a=0$, and converge pointwise to the indicator of $\{\xi_i^0\}$ as
$\epsilon\to0$. Dominated convergence gives (i).

(ii) The set $V\cup\supp\rho_0$ is locally finite. Choose
$\varrho_0\leq\min\{\frac14,\frac12\sqrt g\}$ so small that, for every $i$, the closed disc of radius
$2\varrho_0$ about $\xi_i^0$ contains no point of $V\cup\supp\rho_0$
other than possibly $\xi_i^0$, and $|P_{\xi_i^0}|,|Q_{\xi_i^0}|\geq
3\varrho_0$ whenever $\xi_i^0$ is off both axes. Let
$0<\varrho\leq\varrho_0$ and let $a$ be so small that
$|\xi_i(a)-\xi_i^0|<\frac12\varrho$ for all $i$. Then
$D(\xi_i(a),\varrho)\subset D'=D(\xi_i^0,\frac32\varrho)$. Since
$\rho_0(\partial D')=0$, vague convergence gives
$\rho_a(D')\to\rho_0(D')=\rho_0(\{\xi_i^0\})$, and since all these
numbers lie in $\frac14\ZZ$, equality holds for small $a$. If
$\xi_i^0\notin V$, then $\rho_0(\{\xi_i^0\})=m_i$ and
$\dist(\xi_i(a),V)\geq2\varrho_0-\frac12\varrho\geq\varrho$, which is
(B2); if moreover $\xi_i^0\notin\supp\rho_0$, then $m_i=0$ and
$\rho_a(D(\xi_i(a),\varrho))=0$, which is (B3)(b).

(iii) Let $U'$ be the union of the four discs of radius
$\frac32\varrho$ about the points $(\pm P_{\xi_i^0},\pm Q_{\xi_i^0})$.
It is bounded, open and invariant under the two reflections, and its
boundary does not meet $\supp\rho_0$ because $\rho_0$ is even. A state
of $\rho_0$ supported in $U'$ has weights
$(P_{\xi_i^0}^2,Q_{\xi_i^0}^2)$, both positive, and gives mass $\frac14$
to $\xi_i^0$; so there are $n_i$ such states. By
Corollary~\ref{cor:cluster-stabilization}, for small $a$ exactly $n_i$
states of $\rho_a$ are supported in $U'$, their spins (which are
integers and converge) equal $s(\xi_i^0)$, and their dimensions converge
to $|\xi_i^0|^2$. A state of $\rho_a$ with a physical point in
$D(\xi_i^0,\varrho)$ is supported in $U'$; conversely, by the
convergence of dimensions and spins, each of the $n_i$ states supported
in $U'$ has, for small $a$, a physical point in $D(\xi_i^0,\varrho)$.
For small $a$ the geometric requirements of (B3)(a) hold at
$\xi_i(a)$ by the choice of $\varrho_0$, and
$m_i=\nu_{\vac}(\{\xi_i^0\})+\rho_0(\{\xi_i^0\})=w_i+\frac14n_i$,
because $\xi_i(a)=\xi_i^0$ when $\xi_i^0\in V$.
\end{proof}

\subsection{Local zeros and the three-projection lemma}

A budget \eqref{eq:ker-peak-budget} bounds the value of the
trigonometric polynomial at every state of a logarithmic window, since
all terms are nonnegative. Two deterministic lemmas convert such a
bound into information on the state. The first concerns a state close
to a known zero of the kernel; the second concerns an arbitrary state
and several kernels.

Let $X_0=[u_0,v_0]=(P_0,Q_0)$ be a real point off both axes. A state
with the spin $u_0v_0$ of $X_0$ and with dimension $|X_0|^2+\delta$ has
weights $(P_0^2+\frac\delta2,Q_0^2+\frac\delta2)$; for
$|\delta|<2\min\{P_0^2,Q_0^2\}$ we denote by
\begin{equation}\label{eq:ker-fixed-spin-curve}
 X(\delta)=\Bigl(\operatorname{sgn}(P_0)\sqrt{P_0^2+\tfrac\delta2},\
 \operatorname{sgn}(Q_0)\sqrt{Q_0^2+\tfrac\delta2}\Bigr)
\end{equation}
its physical point with the signs of $X_0$. This is the
\emph{fixed-spin curve} through $X_0$, parametrized by the dimension. For
$Y=[u_Y,v_Y]$ put
\begin{equation}\label{eq:ker-rate}
 \lambda(X_0,Y)=\frac{|u_0v_Y-v_0u_Y|}{|u_0^2-v_0^2|}.
\end{equation}

\begin{lemma}[Local zeros along a fixed-spin curve]\label{lem:local-zero}
Let $\varrho_*\geq1$ and $\varpi>0$, let $X_0=(P_0,Q_0)$ be a real point
with $|P_0|,|Q_0|\geq\varpi$ and $|X_0|\leq\varrho_*$, and let
$|\delta|\leq\varpi^2$. Let $Y\in\RR^2$ with $|Y|\leq\varrho_*$.
\begin{enumerate}[(i)]
\item $\bigl|S_Y(X(\delta))-S_Y(X_0)\bigr|\leq\pi\varrho_*|\delta|/\varpi$.
\item If $B(X_0,Y)\in\ZZ$ and $\lambda=\lambda(X_0,Y)>0$, then
 $S_Y(X(\delta))\geq\lambda^2\delta^2$ whenever
 $|\delta|\leq\min\{2\lambda\varpi^3/\varrho_*,\ 1/(3\lambda)\}$.
\item Let $\Phi$ be a function on $\RR^2$ with
 $\Phi\geq\prod_{i=1}^kS_{Y_i}\prod_{i=1}^{k'}S_{Y_i'}$, where
 $k\geq1$, all $|Y_i|,|Y_i'|\leq\varrho_*$, and, for some $\lambda>0$
 and $\varkappa>0$,
 \[
 B(X_0,Y_i)\in\ZZ,\quad\lambda(X_0,Y_i)\geq\lambda\quad(1\leq i\leq k),
 \qquad S_{Y_i'}(X_0)\geq\varkappa\quad(1\leq i\leq k').
 \]
 Put
 $\delta_1=\min\bigl\{\varpi^2,\ 2\lambda\varpi^3/\varrho_*,\
 \varpi/(3\varrho_*),\ \varkappa\varpi/(2\pi\varrho_*)\bigr\}$.
 Then for $|\delta|\leq\delta_1$
 \[
 \Phi(X(\delta))\geq\Bigl(\frac\varkappa2\Bigr)^{k'}\lambda^{2k}\delta^{2k};
 \qquad\text{so}\qquad
 |\delta|\leq\frac1\lambda\Bigl(\Bigl(\frac2\varkappa\Bigr)^{k'}
 \Gamma\Bigr)^{1/(2k)}\quad\text{if }\ \Phi(X(\delta))\leq\Gamma .
 \]
\end{enumerate}
\end{lemma}
\begin{proof}
Write $X(\delta)=(P,Q)$. For $|\delta|\leq\varpi^2$ we have
$|P|,|Q|\geq\varpi/\sqrt2$, and $dP/d\delta=1/(4P)$,
$d^2P/d\delta^2=-1/(16P^3)$, and likewise for $Q$. The phase
$\beta(\delta)=B(X(\delta),Y)=2(PP_Y-QQ_Y)$ therefore satisfies
\[
 \beta'=\frac12\Bigl(\frac{P_Y}{P}-\frac{Q_Y}{Q}\Bigr),\qquad
 |\beta'|\leq\frac{\varrho_*}{\varpi},\qquad
 |\beta''|\leq\frac{|P_Y|+|Q_Y|}{8(\varpi/\sqrt2)^3}
 \leq\frac{\varrho_*}{2\varpi^3},
\]
and $\beta'(0)=(P_YQ_0-Q_YP_0)/(2P_0Q_0)
=(u_0v_Y-v_0u_Y)/(u_0^2-v_0^2)$, so that $|\beta'(0)|=\lambda(X_0,Y)
\leq\varrho_*/\varpi$. Since $x\mapsto\sin^2(\pi x)$ has derivative
bounded by $\pi$, (i) follows. In (ii),
$|\beta(\delta)-\beta(0)-\beta'(0)\delta|\leq\varrho_*\delta^2/(4\varpi^3)
\leq\frac12\lambda|\delta|$, so the distance from $\beta(\delta)$ to the
integer $\beta(0)$ lies between $\frac12\lambda|\delta|$ and
$\frac32\lambda|\delta|\leq\frac12$, and
$\sin^2(\pi x)\geq4x^2$ for $|x|\leq\frac12$ gives the claim. In (iii),
each factor $S_{Y_i}$ is at least $\lambda(X_0,Y_i)^2\delta^2\geq
\lambda^2\delta^2$ by (ii), whose conditions hold because
$2\lambda(X_0,Y_i)\varpi^3/\varrho_*\geq2\lambda\varpi^3/\varrho_*$ and
$1/(3\lambda(X_0,Y_i))\geq\varpi/(3\varrho_*)$; each factor $S_{Y'_i}$ is
at least $\frac12\varkappa$ by (i).
\end{proof}

We use the elementary inequality
\begin{equation}\label{eq:ker-sine-distance}
 \sin^2(\pi x)\geq4\dist(x,\ZZ)^2\qquad(x\in\RR).
\end{equation}

\begin{lemma}[Three projections]\label{lem:three-projection}
Let $\ell\geq1$ and $p\geq1$ be integers with $\gcd(p,2\ell)=1$, put
$p_k=p+k\ell$, let $0<t_-\leq t\leq t_+$ and
$\tau_*=\max\{t_+,1/t_-\}$, and let
\[
 B_k(t)=[t,\,p_k/t]\in\Lambda_t,\qquad k=0,1,2 .
\]
Let $U,V_0,\Delta V\geq1$ be integers, $V_j=V_0+j\Delta V$,
$A_j=[U,V_j]$ for $j=0,1,2$, and $D=2U\Delta V$. Let $X=[u,v]$ be a real
point with $uv=s\in\ZZ$ and $|u|,|v|\leq\Upsilon$, where
$\Upsilon\geq1$, and let $0<\zeta\leq1$.
\begin{enumerate}[(a)]
\item \emph{Free vectors.} Suppose that for every $k\in\{0,1,2\}$
 \begin{equation}\label{eq:ker-free-alternative}
 \dist\bigl(B(X,B_k(t)),\ZZ\bigr)\leq\zeta\quad\text{or}\quad
 \dist\bigl(B(X,B_k(t)^\sharp),\ZZ\bigr)\leq\zeta ,
 \end{equation}
 and that $(11+6p)\,\tau_*\Upsilon\zeta<1/(4\ell^2)$. Then there is
 $\lambda=[u_\lambda,v_\lambda]\in\Lambda_t\cup\Lambda_{1/t}$ with
 \[
 u_\lambda v_\lambda=s,\qquad
 |u-u_\lambda|,\ |v-v_\lambda|\leq(3+2p)\tau_*\zeta,\qquad
 \bigl||X|^2-|\lambda|^2\bigr|\leq3(3+2p)\tau_*\zeta\Upsilon .
 \]
\item \emph{Fixed vectors.} Put $C_A=3+2V_2$. Suppose that for every
 $j\in\{0,1,2\}$
 \begin{equation}\label{eq:ker-fixed-alternative}
 \dist\bigl(B(X,A_j),\ZZ\bigr)\leq\zeta\quad\text{or}\quad
 \dist\bigl(B(X,A_j^\sharp),\ZZ\bigr)\leq\zeta ,
 \end{equation}
 and that $3C_A\zeta\Upsilon<D^{-2}$. Then there are integers $m,n$ with
 \[
 \frac{mn}{D^2}=s,\qquad
 \Bigl|u-\frac mD\Bigr|,\ \Bigl|v-\frac nD\Bigr|\leq C_A\zeta,\qquad
 \Bigl||X|^2-\frac{m^2+n^2}{2D^2}\Bigr|\leq3C_A\zeta\Upsilon .
 \]
\item \emph{Product kernels.} If\/ $0\leq\Gamma\leq1$ and
 \[
 S_{A_j}(X)S_{A_j^\sharp}(X)\,S_{B_k(t)}(X)S_{B_k(t)^\sharp}(X)\leq\Gamma
 \qquad\text{for all }0\leq j,k\leq2,
 \]
 then \eqref{eq:ker-free-alternative} holds for all $k$ or
 \eqref{eq:ker-fixed-alternative} holds for all $j$, with
 $\zeta=\frac12\Gamma^{1/8}$.
\item \emph{Sum kernels.} If\/ $0\leq\Gamma\leq1$ and
 $\Omega(X)\,S_{B_k(t)}(X)S_{B_k(t)^\sharp}(X)\leq\Gamma$ for
 $k=0,1,2$, put $\zeta=\frac12\Gamma^{1/6}$. Then
 \eqref{eq:ker-free-alternative} holds for all $k$, or there are
 integers $m,n$ with $|u-\frac m2|,|v-\frac n2|\leq\frac12\zeta$. In the
 second case, if $6\zeta\Upsilon<1$, then $\frac{mn}4=s$ and
 $\bigl||X|^2-\frac18(m^2+n^2)\bigr|\leq\frac32\zeta\Upsilon$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Call $k$ of the first kind if the first alternative in
\eqref{eq:ker-free-alternative} holds, and of the second kind otherwise.
Two of the three indices, $k_1<k_2$, are of the same kind. If they are
of the first kind put $(\hat u,\hat v)=(u/t,tv)$, otherwise
$(\hat u,\hat v)=(v/t,tu)$. In both cases
$\hat u\hat v=s$, $|\hat u|,|\hat v|\leq\tau_*\Upsilon$, and, since
$B(X,B_k(t))=p_ku/t+tv$ and $B(X,B_k(t)^\sharp)=tu+p_kv/t$,
\[
 p_{k_i}\hat u+\hat v=n_i+e_i,\qquad n_i\in\ZZ,\quad|e_i|\leq\zeta
 \qquad(i=1,2).
\]
Let $D'=(k_2-k_1)\ell\in\{\ell,2\ell\}$, $m'=n_2-n_1$ and
$n'=D'n_1-p_{k_1}m'$. Subtracting the two relations and substituting back,
\[
 \hat u=\frac{m'}{D'}+e_{\hat u},\quad|e_{\hat u}|\leq\frac{2\zeta}{D'}
 \leq2\zeta;\qquad
 \hat v=\frac{n'}{D'}+e_{\hat v},\quad
 |e_{\hat v}|\leq\zeta+\frac{2p_{k_1}\zeta}{D'}\leq(3+2p)\zeta ,
\]
because $p_{k_1}/D'\leq p+1$: if $k_1=1$ then $k_2=2$ and $D'=\ell$.
Hence
\[
 \Bigl|s-\frac{m'n'}{D'^2}\Bigr|
 =\bigl|e_{\hat u}\hat v+(\hat u-e_{\hat u})e_{\hat v}\bigr|
 \leq(5+2p)\tau_*\Upsilon\zeta+2(3+2p)\zeta^2
 \leq(11+6p)\tau_*\Upsilon\zeta<\frac1{D'^2}.
\]
Both $s$ and $m'n'/D'^2$ lie in $D'^{-2}\ZZ$, so $m'n'=sD'^2$ and
$D'^2\mid m'n'$. We claim that $D'\mid m'$. The integer $p_{k_1}$ is coprime
to $D'$: for $k_1=0$ because $\gcd(p,2\ell)=1$, and for $k_1=1$ because
$D'=\ell$ and $\gcd(p+\ell,\ell)=1$. Suppose that a prime has exponent
$e\geq1$ in $D'$ and exponent $r<e$ in $m'$. It does not divide
$p_{k_1}$, so its exponent in $n'=D'n_1-p_{k_1}m'$ is exactly $r$, and its
exponent in $m'n'$ is $2r<2e$, contradicting $D'^2\mid m'n'$. Hence
$D'\mid m'$, and then $D'\mid n'$. With $m=m'/D'$ and $n=n'/D'$ we get
$mn=s$, $|\hat u-m|\leq2\zeta$ and $|\hat v-n|\leq(3+2p)\zeta$. In the
first kind, $\lambda=[mt,n/t]\in\Lambda_t$ satisfies
$|u-mt|\leq2\tau_*\zeta$ and $|v-n/t|\leq(3+2p)\tau_*\zeta$; in the
second kind, $\lambda=[n/t,mt]\in\Lambda_{1/t}$ satisfies the same bounds
with $u$ and $v$ exchanged. In both cases $u_\lambda v_\lambda=mn=s$.
Finally, with $c=(3+2p)\tau_*\zeta\leq1\leq\Upsilon$,
\[
 \bigl||X|^2-|\lambda|^2\bigr|
 \leq\tfrac12|u-u_\lambda|\bigl(2|u|+|u-u_\lambda|\bigr)
 +\tfrac12|v-v_\lambda|\bigl(2|v|+|v-v_\lambda|\bigr)
 \leq c(2\Upsilon+c)\leq3c\Upsilon .
\]

(b) Since $B(X,A_j)=V_ju+Uv$ and $B(X,A_j^\sharp)=Uu+V_jv$, two indices
$j_1<j_2$ satisfy, with $(x_1,x_2)=(u,v)$ or $(x_1,x_2)=(v,u)$,
\[
 V_{j_i}x_1+Ux_2=n_i+e_i,\qquad n_i\in\ZZ,\quad|e_i|\leq\zeta\qquad(i=1,2).
\]
Let $D''=(j_2-j_1)\Delta V\in\{\Delta V,2\Delta V\}$. Subtracting,
$x_1=(n_2-n_1)/D''+e'$ with $|e'|\leq2\zeta$, and then
\[
 x_2=\frac{D''n_1-V_{j_1}(n_2-n_1)}{D''U}+e'',\qquad
 |e''|\leq\frac{\zeta+2V_{j_1}\zeta}{U}\leq(1+2V_2)\zeta .
\]
Both $D''$ and $D''U$ divide $D=2U\Delta V$, so $x_1$ and $x_2$, hence
$u$ and $v$, are within $C_A\zeta$ of $D^{-1}\ZZ$; let $m/D$ and $n/D$ be
the corresponding grid values. Then
$|s-mn/D^2|\leq C_A\zeta(2\Upsilon+C_A\zeta)\leq3C_A\zeta\Upsilon<D^{-2}$,
and both numbers lie in $D^{-2}\ZZ$, so they are equal. The bound for
$|X|^2$ is obtained as in (a).

(c) If $S_{A_j}S_{A_j^\sharp}(X)>\Gamma^{1/2}$ for some $j$, then
$S_{B_k}S_{B_k^\sharp}(X)\leq\Gamma^{1/2}$ for every $k$; otherwise
$S_{A_j}S_{A_j^\sharp}(X)\leq\Gamma^{1/2}$ for every $j$. If a product of
two numbers of $[0,1]$ is at most $\Gamma^{1/2}$, one of them is at most
$\Gamma^{1/4}$, and by \eqref{eq:ker-sine-distance} the corresponding
phase is within $\frac12\Gamma^{1/8}$ of an integer.

(d) If $\Omega(X)>\Gamma^{1/3}$, then
$S_{B_k}S_{B_k^\sharp}(X)\leq\Gamma^{2/3}$ for every $k$, one factor is at
most $\Gamma^{1/3}$, and its phase is within $\frac12\Gamma^{1/6}$ of an
integer. Otherwise $\sin^2(2\pi u)$ and $\sin^2(2\pi v)$ are at most
$\Gamma^{1/3}$, so $2u$ and $2v$ are within $\zeta$ of integers $m,n$.
Then $|s-\frac{mn}4|\leq\frac12\zeta(2\Upsilon+\frac12\zeta)
\leq\frac32\zeta\Upsilon<\frac14$, and both numbers lie in
$\frac14\ZZ$; the bound for $|X|^2$ follows as in (a).
\end{proof}

In (b) and (d) the associated point $[m/D,n/D]$, respectively
$[m/2,n/2]$, has integral spin, so by Lemma~\ref{lem:grid-circles} it
lies in the finite union of circle lattices
\begin{equation}\label{eq:ker-grid-circles}
 \Sigma_D=\bigcup_{k\mid D^2}\Lambda_{k/D},
\end{equation}
respectively in $\Sigma_2=\Lambda_{1/2}\cup\Lambda_1\cup\Lambda_2$. The
set $\Sigma_D$ contains $\Lambda_1$ and is invariant under the
reflection $[u,v]\mapsto[v,u]$, because $k\mapsto D^2/k$ permutes the
divisors of $D^2$.

\subsection{Two kernel families and their finite hypotheses}
\label{subsec:ker-families}

Throughout, $I\subset(0,\infty)$ is a compact interval, $\ell\geq1$ is an
integer, and $p$ is an integer with
\begin{equation}\label{eq:ker-p-conditions}
 \gcd(p,2\ell)=1,\qquad p>\sup_{t\in I}t^2+2 .
\end{equation}
For an integer $n\geq1$ and $t>0$ put
\begin{gather*}
 Y_n(t)=[t,\,n/t]\in\Lambda_t,\qquad Y_n(t)^\sharp=[n/t,\,t]\in\Lambda_{1/t},\\
 p_k=p+k\ell,\qquad B_k(t)=Y_{p_k}(t)\quad(k=0,1,2).
\end{gather*}
The point $Y_n(t)$ has spin $n$ and squared norm
$E_n(t)=\frac12(t^2+n^2/t^2)$. For $t\in I$ the points $B_k(t)$ are off
both axes, because $p_k>t^2$, and lie outside $V$, because
$p_k/t>t+2/t>2$; and $E_p$ is strictly decreasing on $I$, because
$E_p'(t)=t-p^2/t^3<0$. For a half-integer $R$ we put
\begin{equation}\label{eq:ker-Sigma-t}
 \Sigma(t)=V\cup\Lambda_R\cup\Lambda_{1/R}\cup\Lambda_t\cup\Lambda_{1/t}.
\end{equation}
If $\rho_0=\sigma(R,t_0)$ and $\mu_0=\nu_{\vac}+\rho_0=\frac12\rhoF_R
+\frac12\rhoF_{t_0}$, then by \eqref{eq:circle-measures}
\begin{equation}\label{eq:ker-limit-masses}
 \mu_0(\{x\})=\tfrac14\bigl(e_R+e_{1/R}+e_{t_0}+e_{1/t_0}\bigr)(\{x\}),
 \qquad\supp\mu_0\subset\Sigma(t_0),\qquad\supp\rho_0\subset\Sigma(t_0).
\end{equation}

\subsubsection*{The product family}
\emph{Product data} consist of $I$, $\ell$, $p$ as above, a half-integer
$R=K/2$ with $K\geq3$ and $K\neq4$, and integers $U,V_0,\Delta V\geq1$
such that, with $V_j=V_0+j\Delta V$ and $A_j=[U,V_j]$ for $j=0,1,2$,
\begin{equation}\label{eq:ker-A-conditions}
 A_j\in\Lambda_R,\qquad U\geq3,\qquad V_j\geq3,\qquad|U-V_j|\geq3 .
\end{equation}
Thus $A_j\in\Lambda_R\cap\Lambda_1$ is off both axes, and
$A_j^\sharp\in\Lambda_{1/R}\cap\Lambda_1$. The ten trigonometric
polynomials of the family are
\begin{equation}\label{eq:ker-product-family}
 \Phi^{*}_t=S_CS_{C^\sharp}\,S_{B_0(t)}S_{B_0(t)^\sharp},\qquad
 \Phi^{j,k}_t=S_{A_j}S_{A_j^\sharp}\,S_{B_k(t)}S_{B_k(t)^\sharp}
 \quad(0\leq j,k\leq2).
\end{equation}
Since $C^\sharp=[0,2]=[0\cdot R,\,K/R]\in\Lambda_R$ and
$C,A_j\in\Lambda_1$, \eqref{eq:ker-vanishing} shows that each of them
vanishes on $\Sigma(t)$. By Lemma~\ref{lem:kernel-fourier}(i) their
centres are
\begin{equation}\label{eq:ker-product-centres}
 \xi_\eta(t)=\eta_1Y+\eta_2Y^\sharp+\eta_3B_k(t)+\eta_4B_k(t)^\sharp,
 \qquad\eta\in\{-1,0,1\}^4,
\end{equation}
with $Y=C$, $k=0$ for $\Phi^*_t$ and $Y=A_j$ for $\Phi^{j,k}_t$. The
\emph{product hypotheses} at $t_0\in I$ are:
\begin{enumerate}[(H1)]
\item Neither $2t_0$ nor $2/t_0$ is an integer, and
 $B_k(t_0)\notin\Lambda_{1/t_0}\cup\Lambda_R\cup\Lambda_{1/R}$ for
 $k=0,1,2$.
\item For each of the ten polynomials, every centre $\xi_\eta(t_0)$ with
 $|\eta|=3$ lies outside $\Sigma(t_0)$.
\item For each of the ten polynomials, every centre $\xi_\eta(t_0)$ with
 $|\eta|\in\{2,4\}$ lies outside $V$.
\item $S_{B_0(t_0)}(A_j)\,S_{B_0(t_0)^\sharp}(A_j)\neq0$ for $j=0,1,2$,
 and $S_C\,S_{C^\sharp}\,S_{B_0(t_0)^\sharp}$ does not vanish at
 $B_k(t_0)$ for $k=1,2$.
\end{enumerate}
The centres with $|\eta|=1$ are $\pm C,\pm C^\sharp\in V$ for $\Phi^*_t$,
and $\pm A_j$, $\pm A_j^\sharp$, $\pm B_k(t)$, $\pm B_k(t)^\sharp$, which
lie outside $V$ by \eqref{eq:ker-A-conditions} and the remark above.
No condition is imposed on coincidences among the centres.

\subsubsection*{The sum family}
\emph{Sum data} consist of $I$, $\ell$, $p$ as above, a radius
$R\in\{1,2\}$, and an integer $w$ with $1\leq w<p$. We write
\[
 W(t)=Y_w(t)=[t,\,w/t],\qquad\mathcal N=\{p_0,p_1,p_2,w\},\qquad
 \Phi^{(n)}_t=\Omega\,S_{Y_n(t)}S_{Y_n(t)^\sharp}\quad(n\in\mathcal N).
\]
Since $\Lambda_1\cup\Lambda_2\cup\Lambda_{1/2}\subset\frac12\ZZ^2$ in
light-cone coordinates, \eqref{eq:ker-vanishing} shows that
$\Phi^{(n)}_t$ vanishes on $\Sigma(t)$. By
Lemma~\ref{lem:kernel-fourier}(ii) its centres are
$\zeta+\eta_1Y_n(t)+\eta_2Y_n(t)^\sharp$ with
$\zeta\in\{0,\pm C,\pm C^\sharp\}$ and $\eta\in\{-1,0,1\}^2$. We also
need the $27$ points
\begin{equation}\label{eq:ker-row-preimages}
 x_{l,k,j}(t)=[2,2]-lC^\sharp-kW(t)-jW(t)^\sharp
 =\bigl[\,2-kt-jw/t,\ 2-2l-kw/t-jt\,\bigr],\qquad0\leq l,k,j\leq2 .
\end{equation}
The \emph{sum hypotheses} at $t_0\in I$ are:
\begin{enumerate}[(S1)]
\item Neither $2t_0$ nor $2/t_0$ is an integer, and
 $Y_n(t_0)\notin\Lambda_{1/t_0}$ for $n\in\mathcal N$.
\item For $n\in\mathcal N$, $\zeta\in\{\pm C,\pm C^\sharp\}$ and
 $\eta\in\{\pm1\}^2$, the centre
 $\zeta+\eta_1Y_n(t_0)+\eta_2Y_n(t_0)^\sharp$ lies outside $\Sigma(t_0)$.
\item For $n\in\mathcal N$, $\zeta\in\{\pm C,\pm C^\sharp\}$ and
 $\eta\in\{\pm1\}^2$, the centres
 $\eta_1Y_n(t_0)+\eta_2Y_n(t_0)^\sharp$, $\zeta+\eta_1Y_n(t_0)$ and
 $\zeta+\eta_1Y_n(t_0)^\sharp$ lie outside $V$.
\item $S_{B_0(t_0)^\sharp}\bigl(Y_n(t_0)\bigr)\neq0$ for
 $n\in\{p_1,p_2,w\}$, and neither $2(t_0+p/t_0)$ nor $2(t_0-p/t_0)$ is an
 integer.
\item $x_{l,k,j}(t_0)\notin\Sigma(t_0)$ whenever $(k,j)\neq(0,0)$.
\end{enumerate}
Under (S1) each $Y_n(t_0)$, $n\in\mathcal N$, is off both axes (if
$t_0^2=n$ then $Y_n(t_0)=[n/t_0,t_0]\in\Lambda_{1/t_0}$), lies outside
$\frac12\ZZ^2\supset V\cup\Lambda_R\cup\Lambda_{1/R}$, and satisfies
$\Omega(Y_n(t_0))\geq\sin^2(2\pi t_0)>0$.

\begin{lemma}[The exceptional set is finite]\label{lem:exceptional-set}
For given product data, the set of $t_0\in I$ at which one of
\textup{(H1)--(H4)} fails is finite. For given sum data, the set of
$t_0\in I$ at which one of \textup{(S1)--(S5)} fails is finite.
\end{lemma}
\begin{proof}
All points considered below have the form
\begin{equation}\label{eq:ker-general-centre}
 \xi(t)=\bigl[a_1+b_1t+b_2n/t,\ a_2+b_2t+b_1n/t\bigr],
 \qquad a_1,a_2,b_1,b_2\in\ZZ,\quad n\geq1,
\end{equation}
with data from a finite list: for \eqref{eq:ker-product-centres},
$[a_1,a_2]=\eta_1Y+\eta_2Y^\sharp$, $(b_1,b_2)=(\eta_3,\eta_4)$ and
$n=p_k$; for the centres of $\Phi^{(n)}_t$, $[a_1,a_2]=\zeta$ and
$(b_1,b_2)=\eta$; for \eqref{eq:ker-row-preimages},
$[a_1,a_2]=[2,2-2l]$, $(b_1,b_2)=(-k,-j)$ and $n=w$. For $t\in I$ these
points stay in a fixed ball, and a point of $\Lambda_t$ or
$\Lambda_{1/t}$ in that ball has charges in a fixed finite set, as has a
point of $V\cup\Lambda_R\cup\Lambda_{1/R}$. Thus $\xi(t)\in\Sigma(t)$ for
some $t\in I$ means that one of finitely many systems
\[
 \xi(t)=[mt,\,n'/t],\qquad\xi(t)=[m/t,\,n't],\qquad\xi(t)=[x_1,x_2]
\]
holds, with integers $m,n'$ and a fixed point $[x_1,x_2]$. After
multiplication by $t$, each coordinate equation is a polynomial equation
of degree at most two in $t$, so a system has finitely many solutions
unless both of its polynomials vanish identically. Comparing
coefficients, and using $n\neq0$, this happens only as follows:
\begin{equation}\label{eq:ker-identities}
\begin{aligned}
 &\xi(t)\in\Lambda_t\ \text{identically}&&\Longrightarrow\quad
 a_1=a_2=0,\ b_2=0;\\
 &\xi(t)\in\Lambda_{1/t}\ \text{identically}&&\Longrightarrow\quad
 a_1=a_2=0,\ b_1=0;\\
 &\xi(t)=[x_1,x_2]\ \text{identically}&&\Longrightarrow\quad
 b_1=b_2=0 .
\end{aligned}
\end{equation}
Indeed, the first system reads $a_1t+(b_1-m)t^2+b_2n=0$ and
$a_2t+b_2t^2+b_1n-n'=0$, the second reads $a_1t+b_1t^2+b_2n-m=0$ and
$a_2t+(b_2-n')t^2+b_1n=0$, and the third has first equation
$(a_1-x_1)t+b_1t^2+b_2n=0$.

\emph{Product data.} For $Y=[u_Y,v_Y]\in\{C,A_0,A_1,A_2\}$ we have
$u_Y^2\neq v_Y^2$, so
$\eta_1Y+\eta_2Y^\sharp=[\eta_1u_Y+\eta_2v_Y,\eta_1v_Y+\eta_2u_Y]$
vanishes only for $\eta_1=\eta_2=0$. If $|\eta|=3$, none of the three
cases of \eqref{eq:ker-identities} can occur, since they would force
$|\eta|\leq1$, $|\eta|\leq1$ and $|\eta|\leq2$ respectively; hence (H2)
fails only on a finite set. If $|\eta|\in\{2,4\}$ and
$(\eta_3,\eta_4)\neq(0,0)$, the third case cannot occur, so
$\xi_\eta(t)\in V$ for finitely many $t$ only; if $\eta_3=\eta_4=0$ the
centre is one of $\pm[u_Y+v_Y,u_Y+v_Y]$, $\pm[u_Y-v_Y,v_Y-u_Y]$, which is
never in $V$: for $Y=C$ these are $\pm[2,2]$, $\pm[2,-2]$, and for
$Y=A_j$ both coordinates have modulus at least $3$ by
\eqref{eq:ker-A-conditions}. Hence (H3) fails only on a finite set. In
(H1), $2t_0\in\ZZ$ or $2/t_0\in\ZZ$ holds at finitely many points of
$I$;
$B_k(t)\in\Lambda_{1/t}$ requires $t^2=m$ with a bounded integer $m$; and
$B_k(t)\in\Lambda_R\cup\Lambda_{1/R}$ requires $t$ to be the first
coordinate of one of finitely many fixed points. In (H4) the phases are
\begin{gather*}
 B(A_j,B_0(t))=\frac{Up}t+V_jt,\qquad
 B(A_j,B_0(t)^\sharp)=Ut+\frac{V_jp}t,\\
 B(B_k(t),C)=\frac{2p_k}t,\qquad
 B(B_k(t),C^\sharp)=2t,
\end{gather*}
and $B(B_k(t),B_0(t)^\sharp)=t^2+pp_k/t^2$. Each is a nonconstant
rational function of $t$, bounded on $I$, and therefore integer-valued at
finitely many points of $I$.

\emph{Sum data.} In (S2) we have $[a_1,a_2]=\zeta\neq0$ and
$b_1b_2\neq0$, and in (S3) we have $(b_1,b_2)\neq(0,0)$ and the target
is a fixed point; no case of \eqref{eq:ker-identities} occurs. In (S5),
$a_1=2\neq0$ excludes the first two cases and $(k,j)\neq(0,0)$ the third.
(S1) is treated like (H1), and the phases in (S4) are
$B(Y_n(t),B_0(t)^\sharp)=t^2+pn/t^2$ and $2(t\pm p/t)$, again nonconstant
rational functions.
\end{proof}

\subsection{The case $R\notin\{1,2\}$}

\begin{proposition}[Localization and exclusion for product data]
\label{prop:generic-localization}
Let $0<g\leq\frac12$, let product data be given, and let $t_0$ be an
interior point of $I$ at which \textup{(H1)--(H4)} hold. Then no
admissible sequence of gap $g$ converges to $\sigma(R,t_0)$.
\end{proposition}
\begin{proof}
Suppose that an admissible sequence of gap $g$ converges to
$\rho_0=\sigma(R,t_0)$, and let $\mu_0=\nu_{\vac}+\rho_0$. All constants
below depend on the data, on $g$ and on $t_0$; statements hold for all
sufficiently small $a$ in the sequence.

\emph{Step 0: limiting masses.} By \eqref{eq:ker-limit-masses}, a point
$[2,0]=(1,1)$ lies in $\Lambda_r$ if and only if $2/r\in\ZZ$, and in
$\Lambda_{1/r}$ if and only if $2r\in\ZZ$. Since $2R=K\in\ZZ$,
$2/R=4/K\notin\ZZ$, and neither $2t_0$ nor $2/t_0$ is an integer, we
get
$\mu_0(\{C\})=\frac14=\nu_{\vac}(\{C\})$, and the same at $-C$,
$\pm C^\sharp$. By (H1), $\mu_0(\{B_k(t_0)\})=\frac14$. By (H4),
$A_j\notin\Lambda_{t_0}\cup\Lambda_{1/t_0}$: otherwise $B(A_j,B_0(t_0))$
or $B(A_j,B_0(t_0)^\sharp)$ would be an integer. Hence
$\mu_0(\{A_j\})=\frac14n_j^0$ with $n_j^0\in\{1,2\}$, according as
$A_j\notin\Lambda_{1/R}$ or $A_j\in\Lambda_{1/R}$. These points are
outside $V$, except $\pm C,\pm C^\sharp$, so the same values hold for
$\rho_0$ at $B_k(t_0)$ and $A_j$, and $\rho_0(\{\pm C\})=
\rho_0(\{\pm C^\sharp\})=0$.

\emph{Step 1: the moving radius.} By
Lemma~\ref{lem:budget-hypotheses}(iii), applied to the constant family
$\Phi^*_{t_0}$ and its centre $B_0(t_0)$, exactly one state of $\rho_a$
has a physical point near $B_0(t_0)$; it has spin $p$, and its dimension
$\Delta_{0,a}$ converges to $E_p(t_0)$. Since $E_p$ is strictly
decreasing on $I$ and $t_0$ is interior, there is a unique $t_a\in I$
with
\begin{equation}\label{eq:ker-t-a}
 E_p(t_a)=\Delta_{0,a},\qquad t_a\to t_0 .
\end{equation}
In the same way, using the constant families $\Phi^{j,k}_{t_0}$ and
their centres $B_k(t_0)$ and $A_j$: for $k=1,2$ exactly one state has a
physical point near $B_k(t_0)$; it has spin $p_k$, and we write its dimension as
$E_{p_k}(t_a)+\delta_{k,a}$, where $\delta_{k,a}\to0$. Exactly $n_j^0$
states have a physical point near $A_j$; they have spin $UV_j$, and
their dimensions $|A_j|^2+\delta$ satisfy $\delta\to0$.

\emph{Step 2: the budget of\/ $\Phi^*$.} We apply
Lemmas~\ref{lem:budget-hypotheses} and~\ref{lem:peak-budget} to
$\Phi^{(a)}=\Phi^*_{t_a}$, whose centres $\xi_\eta(t_a)$ converge to
$\xi_\eta(t_0)$, with $m_\eta=\mu_0(\{\xi_\eta(t_0)\})$. By (H2), (H3)
and the remark after (H4), the only centres with $\xi_\eta(t_0)\in V$ are
the origin, for $\eta=0$, and $\pm C$, $\pm C^\sharp$; these do not
depend on $a$. The polynomial $\Phi^*_{t_0}$ vanishes on $\supp\mu_0$,
so \eqref{eq:ker-mass-balance} holds. Condition (B0) holds, and (B1)
holds because the coefficient at $\eta=0$ is $\frac1{16}$ and
$\mu_0(\{0\})=1$. The centres with
$|\eta|\in\{2,4\}$ have positive coefficients and satisfy (B2) by (H3).
The centres with $|\eta|=3$ satisfy (B3)(b) by (H2) and
\eqref{eq:ker-limit-masses}. The remaining centres have $|\eta|=1$ and
negative coefficients. At $\pm C$, $\pm C^\sharp$ condition (B3)(a)
holds with $n_i=0$ and $w_i=\frac14=m_i$. At $\pm B_0(t_a)$ and
$\pm B_0(t_a)^\sharp$, which are the four physical points of a state of
spin $p$ and dimension $E_p(t_a)$, condition (B3)(a) holds with
$n_i=1$, the state of Step~1, and with $\varepsilon=0$, by
\eqref{eq:ker-t-a}. Fix $0<\varrho\leq\frac12\sqrt g$ as
in Lemma~\ref{lem:budget-hypotheses}, for $\Phi^*_{t_a}$ and for the nine
families $\Phi^{j,k}_{t_a}$, put $\kappa=\pi\varrho^2/4$ and choose
\begin{equation}\label{eq:ker-width-L}
 \epsilon^2=\kappa/L,\qquad\text{so that}\qquad e^{-\kappa/\epsilon^2}=a .
\end{equation}
The range \eqref{eq:ker-budget-range} holds for small $a$, and
\eqref{eq:ker-peak-budget} gives
\begin{equation}\label{eq:ker-initial-budget}
 \sum_j\Phi^*_{t_a,\epsilon}(X_j^\sigma)\leq C_0\,a\,L^2 .
\end{equation}
Here the kernel is even, so its value at a state does not depend on
$\sigma$, and all terms are nonnegative by
Lemma~\ref{lem:kernel-positivity}. For a state with $\Delta_j\leq E_*$,
where $E_*$ is any fixed bound, the broad Gaussian is at least $\frac12$
for small $a$, and therefore
\begin{equation}\label{eq:ker-initial-single}
 \Phi^*_{t_a}(X_j^\sigma)\leq2C_0\,a\,L^2\qquad(\Delta_j\leq E_*).
\end{equation}

\emph{Step 3: anchoring.} Consider one of the $n_j^0$ states near
$A_j$, with dimension $|A_j|^2+\delta$. Its physical point with the signs of
$A_j$ is $X(\delta)$ in the notation
\eqref{eq:ker-fixed-spin-curve}, with $X_0=A_j$. We apply
Lemma~\ref{lem:local-zero}(iii) to $\Phi=\Phi^*_{t_a}$ with the two
vanishing factors $S_C$, $S_{C^\sharp}$ and the two nonvanishing factors
$S_{B_0(t_a)}$, $S_{B_0(t_a)^\sharp}$. Indeed $B(A_j,C)=2V_j$ and
$B(A_j,C^\sharp)=2U$ are integers, and by \eqref{eq:ker-rate}
\[
 \lambda(A_j,C)=\frac{2V_j}{|U^2-V_j^2|}>0,\qquad
 \lambda(A_j,C^\sharp)=\frac{2U}{|U^2-V_j^2|}>0 ,
\]
while $S_{B_0(t_a)}(A_j)$ and $S_{B_0(t_a)^\sharp}(A_j)$ converge to the
positive numbers of (H4). Since $\delta\to0$, the lemma applies for
small $a$, and with \eqref{eq:ker-initial-single} and $k=2$ it gives
\begin{equation}\label{eq:ker-anchor-A}
 |\delta|\leq C\,(aL^2)^{1/4}=C\,a^{1/4}L^{1/2}
 \qquad\text{for every state near }A_j .
\end{equation}
Next let $k\in\{1,2\}$ and consider the state near $B_k(t_0)$. Take
$X_0=B_k(t_a)$, which stays uniformly off both axes, the vanishing
factor $S_{B_0(t_a)}$ and the nonvanishing factors $S_C$, $S_{C^\sharp}$,
$S_{B_0(t_a)^\sharp}$. Here $B(B_k(t),B_0(t))=p+p_k$ is an integer, and
\[
 \lambda\bigl(B_k(t),B_0(t)\bigr)
 =\frac{|t\cdot p/t-(p_k/t)\cdot t|}{|t^2-p_k^2/t^2|}
 =\frac{k\ell}{p_k^2/t^2-t^2}
\]
is bounded below on $I$; the three nonvanishing factors at $B_k(t_a)$
converge to the positive numbers of (H4). Lemma~\ref{lem:local-zero}(iii)
with $k=1$ gives
\begin{equation}\label{eq:ker-anchor-B}
 |\delta_{k,a}|\leq C\,(aL^2)^{1/2}=C\,a^{1/2}L\qquad(k=1,2),
\end{equation}
and $\delta_{0,a}=0$ by \eqref{eq:ker-t-a}.

\emph{Step 4: the nine budgets.} Fix $j,k$ and apply
Lemmas~\ref{lem:budget-hypotheses} and~\ref{lem:peak-budget} to
$\Phi^{(a)}=\Phi^{j,k}_{t_a}$. The only centre with $\xi_\eta(t_0)\in V$
is the origin. Conditions (B0)--(B2) and (B3)(b) for $|\eta|=3$ hold as
in Step~2. The centres with $|\eta|=1$ are $\pm A_j$, $\pm A_j^\sharp$,
which are the physical points of a state of spin $UV_j$ and dimension
$|A_j|^2$, and $\pm B_k(t_a)$, $\pm B_k(t_a)^\sharp$. By Step~1 and
Lemma~\ref{lem:budget-hypotheses}(iii), condition (B3)(a) holds at the
former with the $n_j^0$ states near $A_j$ and at the latter with the
single state near $B_k(t_0)$, and by \eqref{eq:ker-anchor-A} and
\eqref{eq:ker-anchor-B} with
\[
 \varepsilon=\varepsilon_a=C\,a^{1/4}L^{1/2} .
\]
With the width \eqref{eq:ker-width-L}, \eqref{eq:ker-peak-budget} gives
\begin{equation}\label{eq:ker-nine-budgets}
 \sum_j\Phi^{j,k}_{t_a,\epsilon}(X_j^\sigma)
 \leq C\bigl((a+a^{1/2}L)L^2+a\bigr)\leq C\,a^{1/2}L^3,
 \qquad0\leq j,k\leq2 .
\end{equation}

\emph{Step 5: localization.} Let $j$ be a state with $\Delta_j\leq L$,
and let $X=[u,v]$ be one of its physical points. The broad Gaussian at
$X$ is at least $e^{-2\pi\kappa}$, all terms of
\eqref{eq:ker-nine-budgets} are nonnegative, and so
\[
 \Phi^{j',k}_{t_a}(X)\leq\Gamma_a:=C\,a^{1/2}L^3
 \qquad\text{for all }0\leq j',k\leq2 .
\]
Moreover $uv=s_j\in\ZZ$ and $|u|,|v|\leq\sqrt{2\Delta_j}\leq
\Upsilon:=\sqrt{2L}$. We apply Lemma~\ref{lem:three-projection}(c) with
$t=t_a$, $t_\pm$ the endpoints of $I$, and
\[
 \zeta=\tfrac12\Gamma_a^{1/8}=C\,a^{1/16}L^{3/8} .
\]
Since $\zeta\Upsilon\to0$, the smallness conditions of parts (a) and (b)
of that lemma hold for small $a$. Consequently there is a real point
$X_j'$, equal either to a point of $\Lambda_{t_a}\cup\Lambda_{1/t_a}$ or
to a point $[m/D,n/D]$ with $D=2U\Delta V$, whose spin is exactly $s_j$,
and
\begin{equation}\label{eq:ker-generic-localization}
 \bigl|\Delta_j-|X_j'|^2\bigr|\leq C\,\zeta\,\Upsilon
 \leq C\,a^{1/16}L^{7/8}.
\end{equation}
In the second case $X_j'\in\Sigma_D$ by \eqref{eq:ker-grid-circles}.

\emph{Step 6: contradiction.} The set $\Sigma_D$ is a fixed finite union
of circle lattices, invariant under $[u,v]\mapsto[v,u]$ and containing
$\Lambda_1$; the radii $t_a$ lie in the compact interval $I$; and by
Step~5 every state with $\Delta_j\leq u_*L$, $u_*=1>1/(2\pi)$, has a real
point $X_j'\in\Sigma_D\cup\Lambda_{t_a}\cup\Lambda_{1/t_a}$ whose spin is
exactly $s_j$ and which satisfies
$|\Delta_j-|X_j'|^2|\leq Ca^{1/16}L^{7/8}$, for all sufficiently small
$a$ in the sequence. Discarding finitely many terms leaves an admissible
sequence of gap $g$, and for it this contradicts
Theorem~\ref{thm:moving-localization}.
\end{proof}

\subsection{The case $R\in\{1,2\}$: the scalar row}

For $R\in\{1,2\}$ the limit $\sigma(R,t_0)$ has a long scalar state of
dimension two, at the points $(\pm1,\pm1)$ where $\nu_{\vac}$ has
positive atoms. Its displacement enters every budget through the
centres $\pm C$, $\pm C^\sharp$, and must be bounded first. This is done
with one explicit combination of translates of a narrow test function,
whose Fourier transform is dominated by a sum kernel.

For $x\in\RR^2$ and $\epsilon>0$ put
\begin{equation}\label{eq:ker-psi}
\begin{gathered}
 \psi_{\epsilon,x}(X)=(P-P_x)\,e^{-2\pi|X-x|^2/\epsilon^2},\qquad
 \psi_\epsilon=\psi_{\epsilon,[2,2]},\\
 \text{that is,}\quad
 \psi_\epsilon(P,Q)=(P-2)\,e^{-2\pi((P-2)^2+Q^2)/\epsilon^2}.
\end{gathered}
\end{equation}
These functions are not even. For sum data and $t\in I$ we define the
\emph{row} as the following third-order iterated second difference,
acting on functions:
\begin{equation}\label{eq:ker-row}
 (\mathsf D_tf)(X)=\sum_{l,k,j=0}^{2}b_lb_kb_j\,
 f\bigl(X+lC^\sharp+kW(t)+jW(t)^\sharp\bigr),\qquad
 (b_0,b_1,b_2)=(1,-2,1).
\end{equation}
Pairing $\mathsf D_tf$ with $\mu_a$ is the same as pairing $f$ with the
measure obtained from $\mu_a$ by the operator
$(\tau_{C^\sharp}-1)^2(\tau_{W(t)}-1)^2(\tau_{W(t)^\sharp}-1)^2$, where
$\tau_Y\delta_X=\delta_{X+Y}$; we shall only use the function side.

\begin{lemma}[Preimages of the row]\label{lem:row-preimages}
Let $t>0$, let $w\geq1$ be an integer and $0<\epsilon\leq1$.
\begin{enumerate}[(i)]
\item With the points $x_{l,k,j}(t)$ of \eqref{eq:ker-row-preimages},
 \[
 \mathsf D_t\psi_\epsilon
 =\sum_{l,k,j=0}^2b_lb_kb_j\,\psi_{\epsilon,x_{l,k,j}(t)} .
 \]
 The three points with $k=j=0$ do not depend on $t$: they are
 $x_{0,0,0}=[2,2]=(2,0)$, $x_{1,0,0}=[2,0]=(1,1)$ and
 $x_{2,0,0}=[2,-2]=(0,2)$, with coefficients $1,-2,1$.
\item For real $X$ and $x$,
 $|\psi_{\epsilon,x}(X)|\leq e^{-\pi|X-x|^2/(2\epsilon^2)}$.
\item \emph{The middle preimage.} $\psi_{\epsilon,(1,1)}$ vanishes at
 $(1,1)$. If $|z|\leq1$ and $h=1+\frac z2$, then
 \[
 \Bigl|\tfrac14\psi_{\epsilon,(1,1)}\bigl(\sqrt h,\sqrt h\bigr)
 -\frac z{16}\Bigr|\leq\frac{z^2}{32}+\frac{|z|^3}{2\epsilon^2}.
 \]
\item \emph{The axis preimages.} If $0\leq\delta\leq1$,
 $h=4+\frac\delta2$ and $\bar h=\frac\delta2$, then
 $|\psi_{\epsilon,(2,0)}(\sqrt h,\pm\sqrt{\bar h})|\leq\frac\delta8$. If
 $h=\frac\delta2$ and $\bar h=4+\frac\delta2$, then
 $\psi_{\epsilon,(0,2)}(\sqrt h,\sqrt{\bar h})
 +\psi_{\epsilon,(0,2)}(-\sqrt h,\sqrt{\bar h})=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $y\in\RR^2$,
$\psi_\epsilon(X+y)=(P+P_y-2)e^{-2\pi|X+y-(2,0)|^2/\epsilon^2}
=\psi_{\epsilon,(2,0)-y}(X)$, and $(2,0)-y=[2,2]-y$ equals $x_{l,k,j}(t)$
for $y=lC^\sharp+kW(t)+jW(t)^\sharp$.
(ii) With $\nu=|X-x|$ we have
$|\psi_{\epsilon,x}(X)|\leq\nu e^{-\pi\nu^2/\epsilon^2}
e^{-\pi\nu^2/\epsilon^2}$ and
$\nu e^{-\pi\nu^2/\epsilon^2}\leq\epsilon(2\pi e)^{-1/2}\leq1$.
(iii) Let $q=\sqrt{1+z/2}-1$. Then $|q|\leq\frac12|z|$ and
$q-\frac z4=-\frac12q^2$, so $|q-\frac z4|\leq\frac18z^2$. The value in
question is $\frac14q\,e^{-4\pi q^2/\epsilon^2}$, and
$|q|(1-e^{-4\pi q^2/\epsilon^2})\leq4\pi|q|^3/\epsilon^2
\leq\pi|z|^3/(2\epsilon^2)$.
(iv) In the first case $0\leq\sqrt h-2=\frac\delta2/(\sqrt h+2)
\leq\frac\delta8$ and the Gaussian is at most one. In the second case
$\psi_{\epsilon,(0,2)}(P,Q)=Pe^{-2\pi(P^2+(Q-2)^2)/\epsilon^2}$ is odd in
$P$.
\end{proof}

\begin{lemma}[The multiplier of the row]\label{lem:row-multiplier}
Let $0<g\leq\frac12$, let $I\subset(0,\infty)$ be a compact interval,
$w\geq1$ an integer, $t\in I$, $W(t)=[t,w/t]$ and
$0<\epsilon\leq\frac12$.
\begin{enumerate}[(i)]
\item For $x\in\RR^2$,
 \[
 \mathbb S\psi_{\epsilon,x}(X)
 =i\epsilon^4P\,e^{-2\pi\epsilon^2|X|^2}e^{2\pi iB(X,x)};
 \qquad\text{in particular}\quad
 \mathbb S\psi_\epsilon(X)=i\epsilon^4P\,e^{-2\pi\epsilon^2|X|^2}e^{8\pi iP}.
 \]
\item $\mathbb S(\mathsf D_t\psi_\epsilon)=\omega_t\cdot\mathbb S\psi_\epsilon$
 with the multiplier
 \[
 \omega_t(X)=\prod_{Y\in\{C^\sharp,\,W(t),\,W(t)^\sharp\}}
 \bigl(e^{-2\pi iB(X,Y)}-1\bigr)^2 ,
 \]
 which vanishes on $\{[u,v]:2u\in\ZZ\}\supset V$ and satisfies, on
 $\RR^2$,
 \begin{equation}\label{eq:ker-multiplier-bound}
 \begin{aligned}
 |\omega_t|&=64\,S_{C^\sharp}S_{W(t)}S_{W(t)^\sharp}
 \leq64\,\Omega\,S_{W(t)}S_{W(t)^\sharp},\\
 \bigl|\mathbb S(\mathsf D_t\psi_\epsilon)(X)\bigr|
 &\leq16\,\epsilon^3\,e^{-\pi\epsilon^2|X|^2}\,
 \Omega(X)S_{W(t)}(X)S_{W(t)^\sharp}(X).
 \end{aligned}
 \end{equation}
\item There is $C=C(g,I,w)$ such that for every admissible partition
 function of gap $g$ at $c=1+12a$ with
 $0<a\leq\min\{g^2/4,\epsilon^2/4\}$,
 \begin{equation}\label{eq:ker-row-shifts}
 \bigl|\mathcal L_a(\mathsf D_t\psi_\epsilon)
 -\langle\mu_a,\mathsf D_t\psi_\epsilon\rangle\bigr|\leq Ca\epsilon^{-1},
 \qquad
 \bigl|\mathcal L_a\bigl(\mathbb S\mathsf D_t\psi_\epsilon\bigr)
 -\langle\mu_a,\mathbb S\mathsf D_t\psi_\epsilon\rangle\bigr|
 \leq Ca\epsilon ,
 \end{equation}
 and consequently, with $\Phi^{(w)}_t=\Omega S_{W(t)}S_{W(t)^\sharp}$ and
 the kernel $\Phi^{(w)}_{t,\epsilon/\sqrt2}$ of width $\epsilon/\sqrt2$,
 \begin{equation}\label{eq:ker-row-inequality}
 \bigl|\langle\mu_a,\mathsf D_t\psi_\epsilon\rangle\bigr|
 \leq16\,\epsilon^3\sum_j\Phi^{(w)}_{t,\epsilon/\sqrt2}(X_j^\sigma)
 +2Ca\epsilon^{-1}.
 \end{equation}
\end{enumerate}
Here the pairings with $\mu_a$ are the physical pairings
\eqref{eq:ker-physical-pairing}: the row is evaluated on the unshifted
weights, and the whole effect of the central shift is contained in
\eqref{eq:ker-row-shifts}.
\end{lemma}
\begin{proof}
(i) By the computation in the proof of Lemma~\ref{lem:kernel-fourier},
$\gamma_{\epsilon,x}=\mathbb Sf_{-x}$ with
$f_\xi(X)=e^{-2\pi\epsilon^2|X|^2}e^{2\pi iB(X,\xi)}$, and
$\mathbb S^2f(X)=f(-X)$; hence $\mathbb S\gamma_{\epsilon,x}(X)=f_{-x}(-X)
=e^{-2\pi\epsilon^2|X|^2}e^{2\pi iB(X,x)}$. Since
$\psi_{\epsilon,x}=\frac{\epsilon^4}{4\pi}\partial_{P_x}\gamma_{\epsilon,x}$
and the difference quotients in $P_x$ converge in the Schwartz space, on
which $\mathbb S$ is continuous, we get
$\mathbb S\psi_{\epsilon,x}=\frac{\epsilon^4}{4\pi}\partial_{P_x}
\bigl(e^{-2\pi\epsilon^2|X|^2}e^{2\pi iB(X,x)}\bigr)$, and
$\partial_{P_x}B(X,x)=2P$. For $x=(2,0)$, $B(X,x)=4P$.

(ii) A change of variables in \eqref{eq:S-transform} gives
$\mathbb S\bigl(f(\cdot+Y)\bigr)=e^{-2\pi iB(\cdot,Y)}\,\mathbb Sf$.
Hence $\mathbb S\mathsf D_tf$ is $\mathbb Sf$ times the product over
$Y\in\{C^\sharp,W(t),W(t)^\sharp\}$ of
$\sum_lb_le^{-2\pi ilB(X,Y)}=(e^{-2\pi iB(X,Y)}-1)^2$. On $\RR^2$,
$|e^{-2\pi i\theta}-1|^2=4\sin^2(\pi\theta)$, and
$S_{C^\sharp}=\sin^2(2\pi u)\leq\Omega$. Finally
$|\mathbb S\psi_\epsilon(X)|=\epsilon^4|P|e^{-2\pi\epsilon^2|X|^2}
\leq(2\pi e)^{-1/2}\epsilon^3e^{-\pi\epsilon^2|X|^2}$ and
$64(2\pi e)^{-1/2}\leq16$.

(iii) By (i) of Lemma~\ref{lem:row-preimages},
$\mathsf D_t\psi_\epsilon$ is a combination, with coefficients of total
modulus $64$, of functions $\psi_{\epsilon,x}$ with $|x|\leq\varrho_1$,
where $\varrho_1$ depends on $I$ and $w$. Write
$\psi_{\epsilon,x}(X)=\epsilon\,\varphi((X-x)/\epsilon)$ with
$\varphi(Y)=Y_1e^{-2\pi Y\cdot Y}$. For $|\alpha|\leq2$ we have
$|\partial^\alpha\varphi(Y)|\leq c(1+|Y|)^3
e^{-2\pi(|\operatorname{Re}Y|^2-|\operatorname{Im}Y|^2)}$. If
$|\operatorname{Im}P|,|\operatorname{Im}Q|\leq\sqrt{a/2}$, then
$|\operatorname{Im}(X-x)/\epsilon|^2\leq a/\epsilon^2\leq\frac14$, and
therefore
\[
 |\partial^\alpha\psi_{\epsilon,x}(X)|
 \leq c'\epsilon^{-1}e^{-\pi|\operatorname{Re}X-x|^2/\epsilon^2}
 \leq c'e^{\pi\varrho_1^2}\,\epsilon^{-1}\,e^{-|\operatorname{Re}X|^2},
\]
using $\epsilon\leq1$ and $|X-x|^2\geq\frac12|X|^2-|x|^2$.
Lemma~\ref{lem:thin-shift} with $\beta=1$ and $M=C\epsilon^{-1}$ bounds
the change of each evaluation under the central shift by
$Ca\epsilon^{-1}e^{-(h+\bar h)}$; summing over the states with
\eqref{eq:thermal-moment}, and over the four vacuum weights, gives the
first bound of \eqref{eq:ker-row-shifts}. For the second, by (i) and
(ii) the function $\mathbb S\mathsf D_t\psi_\epsilon$ is
$i\epsilon^4P\,e^{-2\pi\epsilon^2|X|^2}$ times a combination, with
coefficients of total modulus $64$, of exponentials
$e^{2\pi iB(X,\xi)}$ with $|\xi|\leq\varrho_1$. Arguing as for
\eqref{eq:ker-kernel-derivatives}, on the strip
$|\operatorname{Im}P|,|\operatorname{Im}Q|\leq1$ its derivatives of
order at most two are bounded by a constant times
\[
 \epsilon^4(1+|\operatorname{Re}X|)(1+\epsilon^2|\operatorname{Re}X|)^2
 e^{-2\pi\epsilon^2|\operatorname{Re}X|^2}
 \leq C\epsilon^3e^{-\pi\epsilon^2|\operatorname{Re}X|^2},
\]
and Corollary~\ref{cor:central-shift} with $\beta=\pi\epsilon^2$,
followed by \eqref{eq:thermal-moment}, gives the bound $Ca\epsilon$.

The function $\mathsf D_t\psi_\epsilon$ belongs to
$\mathcal G_{2\pi/\epsilon^2}$, so
$\mathcal L_a(\mathsf D_t\psi_\epsilon)
=\mathcal L_a(\mathbb S\mathsf D_t\psi_\epsilon)$ by
Lemma~\ref{lem:gaussian-identity}. In
$\langle\mu_a,\mathbb S\mathsf D_t\psi_\epsilon\rangle$ the vacuum terms
vanish because $\omega_t=0$ on $V$, and by
\eqref{eq:ker-point-evaluations} and \eqref{eq:ker-multiplier-bound} the
term of a state is at most
$16\epsilon^3e^{-\pi\epsilon^2\Delta_j}\Phi^{(w)}_t(X_j^\sigma)$ in
modulus, the function $\Phi^{(w)}_t$ being even. Combining this with
\eqref{eq:ker-row-shifts} gives \eqref{eq:ker-row-inequality}.
\end{proof}

\begin{proposition}[The scalar near dimension two]\label{prop:scalar-row}
Let $0<g\leq\frac12$, let sum data be given, and let $t_0$ be an
interior point of $I$ at which \textup{(S1)--(S5)} hold. Suppose that
an admissible sequence of gap $g$ converges to $\sigma(R,t_0)$. Then
there is $\varrho>0$ such that, for all sufficiently small $a$ in the
sequence, exactly one state has a physical point in $D((1,1),\varrho)$;
it has spin zero, and its dimension $2+z_a$ satisfies $z_a\to0$ and
\begin{equation}\label{eq:ker-scalar-bound}
 |z_a|\leq C\,a\,L^{5/2};\qquad\text{in particular}\quad
 |z_a|<a^{1/3}
\end{equation}
for all sufficiently small $a$ in the sequence. The constant $C$ depends
on $g$, the data and $t_0$.
\end{proposition}
\begin{proof}
Let $\rho_0=\sigma(R,t_0)$, $\mu_0=\nu_{\vac}+\rho_0$, and
$\varsigma_a=|z_a|$.

\emph{Step 0: the low clusters.} Since $R\in\{1,2\}$, both $2R$ and
$2/R$ are integers, so $C\in\Lambda_R\cap\Lambda_{1/R}$, while
$C\notin\Lambda_{t_0}\cup\Lambda_{1/t_0}$ by (S1). By
\eqref{eq:ker-limit-masses}, $\mu_0(\{C\})=\frac12$ and
$\rho_0(\{C\})=\frac14$, and the same holds at $-C$, $\pm C^\sharp$.
Lemma~\ref{lem:budget-hypotheses}(iii), applied to $\Phi^{(p)}_{t_0}$ and
its centre $C=(1,1)$, gives the first assertion, with spin zero and
$z_a\to0$. By (S1) and the remark after (S5),
$\mu_0(\{Y_n(t_0)\})=\rho_0(\{Y_n(t_0)\})=\frac14$ for $n\in\mathcal N$.
As in Step~1 of the proof of Proposition~\ref{prop:generic-localization},
exactly one state has a physical point near $B_0(t_0)$, and its
dimension $\Delta_{0,a}$ defines $t_a\in I$ by \eqref{eq:ker-t-a}, with
$t_a\to t_0$; for $n\in\{p_1,p_2,w\}$ exactly one state has a physical
point near $Y_n(t_0)$, it has spin $n$, and its dimension is
$E_n(t_a)+\delta_{n,a}$ with $\delta_{n,a}\to0$. Finally, the point
$[2,2]=(2,0)$ lies in $\Lambda_r$, and in $\Lambda_{1/r}$, if and only if
$2r$ and $2/r$ are both integers. Hence
$\rho_0(\{(\pm2,0)\})=\mu_0(\{(\pm2,0)\})=\frac12$, which is the measure
of one state of weights $(4,0)$, and likewise at $(0,\pm2)$. By
Corollary~\ref{cor:cluster-stabilization}, exactly one state of $\rho_a$
has physical points near $(\pm2,0)$; it has spin $4$ and dimension
$4+\delta_a^+$ with $\delta_a^+\to0$. Exactly one state has physical
points near $(0,\pm2)$; it has spin $-4$ and dimension $4+\delta_a^-$
with $\delta_a^-\to0$. Here $\delta^\pm_a>0$ because the weights of a
state are positive.

\emph{Step 1: the scale.} Fix $0<\varrho\leq\frac12\sqrt g$ as in
Lemma~\ref{lem:budget-hypotheses} for the four families
$\Phi^{(n)}_{t_a}$, $n\in\mathcal N$, and so small that the closed discs
of radius $2\varrho$ about the points $x_{l,k,j}(t_0)$ contain no point
of $V\cup\supp\rho_0$ other than possibly their centres; by (S5) the
centre itself is not in $V\cup\supp\rho_0$ when $(k,j)\neq(0,0)$. Put
\begin{equation}\label{eq:ker-scale-H}
 b_a=\varsigma_a+a,\qquad H=\log(1/b_a)\leq L,\qquad
 \beta_a=a+\varsigma_a^2,\qquad\epsilon^2=\frac{\pi\varrho^2}{16H}.
\end{equation}
Then $b_a\to0$, $e^{-\pi\varrho^2/(4\epsilon^2)}=b_a^4\leq8\beta_a$, and
$aH\leq b_a\log(1/b_a)\to0$, so that the range
\eqref{eq:ker-budget-range} holds for the widths $\epsilon$ and
$\epsilon/\sqrt2$ when $a$ is small.

\emph{Step 2: the budget of\/ $\Phi^{(p)}$.} We verify the hypotheses of
Lemma~\ref{lem:peak-budget} for $\Phi^{(a)}=\Phi^{(p)}_{t_a}$, using
Lemma~\ref{lem:budget-hypotheses} with
$m_i=\mu_0(\{\xi_i^0\})$ and the table of
Lemma~\ref{lem:kernel-fourier}(ii). The centres lying in $V$ at $t_0$
are the origin and $\pm C,\pm C^\sharp$, by (S2), (S3) and the remark
after (S5); they are fixed. The origin has coefficient $\frac14$ and
$\mu_0(\{0\})=1$. The centres $\pm B_0\pm B_0^\sharp$, $\zeta\pm B_0$
and $\zeta\pm B_0^\sharp$ with $\zeta\neq0$ have positive coefficients
and satisfy (B2) by (S3). The centres $\zeta\pm B_0\pm B_0^\sharp$ with
$\zeta\neq0$ satisfy (B3)(b) by (S2). At $\pm C$, $\pm C^\sharp$
condition (B3)(a) holds with $w_i=\frac14$, $n_i=1$, the scalar state of
Step~0, whose spin is zero and whose dimension differs from $|C|^2=2$ by
$\varsigma_a$; here $m_i=\frac12$. At $\pm B_0(t_a)$,
$\pm B_0(t_a)^\sharp$ it holds with $n_i=1$ and no displacement. With
$\varepsilon=\varsigma_a$, \eqref{eq:ker-peak-budget} gives
\begin{equation}\label{eq:ker-one-two-initial}
 \sum_j\Phi^{(p)}_{t_a,\epsilon}(X_j^\sigma)
 \leq C\bigl((a+\varsigma_a^2)H^2+b_a^4\bigr)\leq C\beta_aH^2 ,
\end{equation}
and, as in \eqref{eq:ker-initial-single},
$\Phi^{(p)}_{t_a}(X_j^\sigma)\leq C\beta_aH^2$ for every state with
$\Delta_j\leq E_*$.

\emph{Step 3: the state near $W$.} Its physical point with the signs of
$W(t_a)$ is $X(\delta_{w,a})$ for $X_0=W(t_a)$. We apply
Lemma~\ref{lem:local-zero}(iii) to
$\Phi^{(p)}_{t_a}\geq S_{C^\sharp}S_{B_0(t_a)}S_{B_0(t_a)^\sharp}$, with
the vanishing factor $S_{B_0(t_a)}$ and the nonvanishing factors
$S_{C^\sharp}$ and $S_{B_0(t_a)^\sharp}$. Indeed
$B(W(t),B_0(t))=p+w\in\ZZ$,
\[
 \lambda\bigl(W(t),B_0(t)\bigr)=\frac{p-w}{|t^2-w^2/t^2|}
\]
is bounded below near $t_0$ because $w<p$,
$S_{C^\sharp}(W(t_a))=\sin^2(2\pi t_a)\to\sin^2(2\pi t_0)>0$, and
$S_{B_0(t_a)^\sharp}(W(t_a))$ converges to the positive number of (S4).
With $k=1$ the lemma gives
\begin{equation}\label{eq:ker-anchor-W}
 |\delta_{w,a}|\leq C\,(\beta_aH^2)^{1/2}=C\beta_a^{1/2}H .
\end{equation}

\emph{Step 4: the axis states.} Let $X=[u,v]$, with $u,v>0$, be a
physical point of the state near $(\pm2,0)$. Then $uv=4$, $u,v\to2$, and
\[
 \delta_a^+=\tfrac12(u^2+v^2)-uv=\tfrac12(u-v)^2\leq(u-2)^2+(v-2)^2
 \leq\tfrac1{16}\,\Omega(X),
\]
by \eqref{eq:ker-sine-distance}, since $\dist(2u,\ZZ)=2|u-2|$ and
$\dist(2v,\ZZ)=2|v-2|$ for small $a$. The phases
$B([2,2],B_0(t))$ and $B([2,2],B_0(t)^\sharp)$ both equal $2(t+p/t)$, so
by (S4) the product $S_{B_0(t_a)}S_{B_0(t_a)^\sharp}$ at $X$ is bounded
below for small $a$. With Step~2 this gives
$\delta_a^+\leq C\beta_aH^2$. For the state near $(0,\pm2)$ take
$X=[u,v]$ with $u>0>v$; then $uv=-4$,
$\delta_a^-=\frac12(u+v)^2\leq(u-2)^2+(v+2)^2\leq\frac1{16}\Omega(X)$,
the phases at $[2,-2]$ are $\pm2(t-p/t)$, and (S4) gives in the same way
\begin{equation}\label{eq:ker-axis-bounds}
 0<\delta_a^\pm\leq C\beta_aH^2 .
\end{equation}

\emph{Step 5: the budget of\/ $\Phi^{(w)}$ at width
$\epsilon/\sqrt2$.} The hypotheses of Lemma~\ref{lem:peak-budget} for
$\Phi^{(w)}_{t_a}$ are verified as in Step~2, with $W$ in place of
$B_0$. The only difference is that the state at the centres
$\pm W(t_a)$, $\pm W(t_a)^\sharp$ is displaced by $\delta_{w,a}$. By
\eqref{eq:ker-anchor-W} we may take $\varepsilon=C\beta_a^{1/2}H$, which
also bounds $\varsigma_a$ and tends to zero. Applying
\eqref{eq:ker-peak-budget} with the width $\epsilon/\sqrt2$,
\begin{equation}\label{eq:ker-W-budget}
 \sum_j\Phi^{(w)}_{t_a,\epsilon/\sqrt2}(X_j^\sigma)
 \leq C\bigl((a+\beta_aH^2)H^2+b_a^8\bigr)\leq C\beta_aH^4 .
\end{equation}

\emph{Step 6: the row.} By \eqref{eq:ker-row-inequality} with $t=t_a$,
\eqref{eq:ker-W-budget} and $\epsilon^2=\pi\varrho^2/(16H)$,
\begin{equation}\label{eq:ker-row-upper}
 \bigl|\langle\mu_a,\mathsf D_{t_a}\psi_\epsilon\rangle\bigr|
 \leq C\epsilon^3\beta_aH^4+Ca\epsilon^{-1}\leq C\beta_aH^{5/2}.
\end{equation}
We now evaluate the left side by Lemma~\ref{lem:row-preimages}(i), one
preimage $x=x_{l,k,j}(t_a)$ at a time. Recall that
$\langle\mu_a,\psi_{\epsilon,x}\rangle$ is a sum over the physical
points of all states, with weights $\frac14$, and over the points of
$V$ with the weights \eqref{eq:ker-vacuum-masses}. By
Lemma~\ref{lem:row-preimages}(ii) and \eqref{eq:ker-narrow-tail}, the
points at distance at least $\varrho$ from $x$ contribute at most
$(C_1+4)e^{-\pi\varrho^2/(2\epsilon^2)}=(C_1+4)b_a^8$ in total. It
remains to find the points within $\varrho$ of $x$.

If $(k,j)\neq(0,0)$, there are none for small $a$: the disc
$D(x_{l,k,j}(t_a),\varrho)$ is contained in
$D'=D(x_{l,k,j}(t_0),\frac32\varrho)$, which contains no point of $V$,
and $\rho_a(D')\to\rho_0(D')=0$ by vague convergence, hence
$\rho_a(D')=0$.

For $x_{1,0,0}=(1,1)$ the points within $\varrho$ are the vacuum atom at
$(1,1)$, where $\psi_{\epsilon,(1,1)}$ vanishes, and the point
$(\sqrt h,\sqrt h)$, $h=1+\frac12z_a$, of the scalar state of Step~0,
which has weight $\frac14$. By Lemma~\ref{lem:row-preimages}(iii),
\[
 \langle\mu_a,\psi_{\epsilon,(1,1)}\rangle
 =\frac{z_a}{16}+O\bigl(\varsigma_a^2+\varsigma_a^3H+b_a^8\bigr).
\]
For $x_{0,0,0}=(2,0)$ the points within $\varrho$ are the two points
$(\sqrt h,\pm\sqrt{\bar h})$ of the state of dimension $4+\delta_a^+$,
each of weight $\frac14$; by Lemma~\ref{lem:row-preimages}(iv) and
\eqref{eq:ker-axis-bounds} they contribute at most
$\frac1{16}\delta_a^+\leq C\beta_aH^2$ in modulus. For
$x_{2,0,0}=(0,2)$ the points within $\varrho$ are the two points
$(\pm\sqrt h,\sqrt{\bar h})$ of the state of dimension $4+\delta_a^-$,
and their contributions cancel by
Lemma~\ref{lem:row-preimages}(iv). Since the coefficient of the middle
preimage is $b_1=-2$,
\begin{equation}\label{eq:ker-row-value}
 \langle\mu_a,\mathsf D_{t_a}\psi_\epsilon\rangle
 =-\frac{z_a}8+O\bigl(\beta_aH^2\bigr).
\end{equation}

\emph{Conclusion.} By \eqref{eq:ker-row-upper} and
\eqref{eq:ker-row-value},
$\frac18\varsigma_a\leq C(a+\varsigma_a^2)H^{5/2}$. Since
$\varsigma_aH^{5/2}\leq b_a\log^{5/2}(1/b_a)\to0$, the term
$C\varsigma_a^2H^{5/2}$ is at most $\frac1{16}\varsigma_a$ for small $a$,
and then $\varsigma_a\leq16CaH^{5/2}\leq16CaL^{5/2}$.
\end{proof}

\begin{proposition}[Localization and exclusion for sum data]
\label{prop:one-two-localization}
Let $0<g\leq\frac12$, let sum data be given, and let $t_0$ be an
interior point of $I$ at which \textup{(S1)--(S5)} hold. Then no
admissible sequence of gap $g$ converges to $\sigma(R,t_0)$.
\end{proposition}
\begin{proof}
Suppose that such a sequence exists, and keep the notation of the proof
of Proposition~\ref{prop:scalar-row}. We use only the bound
$\varsigma_a<a^{1/3}$ of \eqref{eq:ker-scalar-bound}. Choose the width
as in \eqref{eq:ker-width-L}, $\epsilon^2=\kappa/L$ with
$\kappa=\pi\varrho^2/4$.

\emph{Step 1.} The hypotheses of Lemma~\ref{lem:peak-budget} for
$\Phi^{(p)}_{t_a}$ were verified in Step~2 of the preceding proof, with
$\varepsilon=\varsigma_a<a^{1/3}$. Hence
\[
 \sum_j\Phi^{(p)}_{t_a,\epsilon}(X_j^\sigma)
 \leq C\bigl((a+a^{2/3})L^2+a\bigr)\leq C\,a^{2/3}L^2 ,
\]
and $\Phi^{(p)}_{t_a}(X_j^\sigma)\leq Ca^{2/3}L^2$ for states with
$\Delta_j\leq E_*$.

\emph{Step 2.} Let $k\in\{1,2\}$. For the state near $B_k(t_0)$ we apply
Lemma~\ref{lem:local-zero}(iii) at $X_0=B_k(t_a)$ to
$\Phi^{(p)}_{t_a}\geq S_{C^\sharp}S_{B_0(t_a)}S_{B_0(t_a)^\sharp}$. As in
Step~3 of the proof of Proposition~\ref{prop:generic-localization}, the
factor $S_{B_0(t_a)}$ vanishes at $B_k(t_a)$ with rate
$k\ell/(p_k^2/t_a^2-t_a^2)$; the factors $S_{C^\sharp}$ and
$S_{B_0(t_a)^\sharp}$ at $B_k(t_a)$ converge to $\sin^2(2\pi t_0)>0$ and
to the positive number of (S4). Therefore
\[
 |\delta_{p_k,a}|\leq C\,(a^{2/3}L^2)^{1/2}=C\,a^{1/3}L\qquad(k=1,2),
\]
and $\delta_{p_0,a}=0$.

\emph{Step 3.} For $k=0,1,2$ the hypotheses of
Lemma~\ref{lem:peak-budget} hold for $\Phi^{(p_k)}_{t_a}$, as in Step~2
of the preceding proof, with $\varepsilon=Ca^{1/3}L$, which bounds both
$\varsigma_a$ and $|\delta_{p_k,a}|$. Hence
\[
 \sum_j\Phi^{(p_k)}_{t_a,\epsilon}(X_j^\sigma)
 \leq C\bigl((a+a^{2/3}L^2)L^2+a\bigr)\leq C\,a^{2/3}L^4,\qquad k=0,1,2 .
\]

\emph{Step 4.} Let $j$ be a state with $\Delta_j\leq L$ and $X=[u,v]$ one
of its physical points. As in Step~5 of the proof of
Proposition~\ref{prop:generic-localization},
\[
 \Omega(X)\,S_{B_k(t_a)}(X)S_{B_k(t_a)^\sharp}(X)\leq\Gamma_a:=C\,a^{2/3}L^4
 \qquad(k=0,1,2),
\]
$uv=s_j\in\ZZ$ and $|u|,|v|\leq\Upsilon=\sqrt{2L}$.
Lemma~\ref{lem:three-projection}(d) and~(a), with
$\zeta=\frac12\Gamma_a^{1/6}=Ca^{1/9}L^{2/3}$, give a real point $X_j'$,
either in $\Lambda_{t_a}\cup\Lambda_{1/t_a}$ or of the form $[m/2,n/2]$,
whose spin is exactly $s_j$ and which satisfies
\begin{equation}\label{eq:ker-one-two-localization}
 \bigl|\Delta_j-|X_j'|^2\bigr|\leq C\,\zeta\,\Upsilon\leq C\,a^{1/9}L^{7/6}.
\end{equation}
In the second case
$X_j'\in\Sigma_2=\Lambda_{1/2}\cup\Lambda_1\cup\Lambda_2$ by
\eqref{eq:ker-grid-circles}.

\emph{Step 5.} As in Step~6 of the proof of
Proposition~\ref{prop:generic-localization}, after discarding finitely
many terms of the sequence this contradicts
Theorem~\ref{thm:moving-localization}, applied with the fixed union
$\Sigma_2$, the interval $I$, $u_*=1$, and the error bound
\eqref{eq:ker-one-two-localization}.
\end{proof}

\begin{remark}\label{rem:one-two-exponent}
If the full bound $|z_a|\leq CaL^{5/2}$ of \eqref{eq:ker-scalar-bound} is
used in Step~1, the same steps give budgets $O(aL^2)$ and $O(aL^4)$ and
the localization error $O(a^{1/6}L^{7/6})$ in
\eqref{eq:ker-one-two-localization}. Any positive power of $a$ suffices
for Theorem~\ref{thm:moving-localization}.
\end{remark}

\subsection{Choice of the integer data}

By Lemma~\ref{lem:exceptional-set}, fixed data leave finitely many
exceptional radii. We now show that for every radius $t_0>1$ which is
not a half-integer the data can be chosen, depending on $t_0$, so that
the finite hypotheses hold at $t_0$. All points involved have the form
\eqref{eq:ker-general-centre},
\[
 \xi=\bigl[a_1+b_1t_0+b_2n/t_0,\ a_2+b_2t_0+b_1n/t_0\bigr],
 \qquad a_1,a_2,b_1,b_2\in\ZZ,\quad n\geq1 ,
\]
and we recall that $\Lambda_{t_0}=\{[mt_0,n'/t_0]\}$ and
$\Lambda_{1/t_0}=\{[m/t_0,n't_0]\}$ with $m,n'\in\ZZ$.

\begin{lemma}[Incidences at an irrational radius]
\label{lem:irrational-incidences}
Let $t_0>0$ be irrational and let $\xi$ be as above.
\begin{enumerate}[(i)]
\item If $(b_1,b_2)\neq(0,0)$ and $\xi\in\QQ^2$, then $b_2=\mathsf s b_1$
 with a sign $\mathsf s\in\{\pm1\}$, and $t_0+\mathsf s n/t_0\in\QQ$.
 For each sign there is at most one integer $n\geq1$ with
 $t_0+\mathsf s n/t_0\in\QQ$; if $t_0^2\in\QQ$, this happens only for
 $\mathsf s=-1$ and $n=t_0^2$.
\item If $(a_1,a_2)\neq(0,0)$ and $\xi\in\Lambda_{t_0}\cup\Lambda_{1/t_0}$,
 then $t_0^2\notin\QQ$, $a_1a_2\neq0$, and $t_0$ satisfies a relation
 $t_0^2=e_1t_0+e_0$ with $e_0,e_1\in\QQ\setminus\{0\}$. Moreover
 $b_2\neq0$ and $n=a_1e_0/(e_1b_2)$ if $\xi\in\Lambda_{t_0}$, and
 $b_1\neq0$ and $n=a_2e_0/(e_1b_1)$ if $\xi\in\Lambda_{1/t_0}$. In
 particular, for given $t_0$, $a_1,a_2,b_1,b_2$ there are at most two
 such integers $n$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Both $b_1t_0+b_2n/t_0$ and $b_2t_0+b_1n/t_0$ are rational, hence so
is $(b_1^2-b_2^2)t_0$, and $b_1^2=b_2^2\neq0$. Then
$b_1(t_0+\mathsf s n/t_0)\in\QQ$. If this holds for $n\neq n'$ with
the same sign, then $(n-n')/t_0\in\QQ$, which is impossible. If
$t_0^2\in\QQ$, then $(t_0^2+\mathsf s n)/t_0\in\QQ$ forces
$t_0^2+\mathsf s n=0$.

(ii) Since $\xi\mapsto\xi^\sharp$ maps $\Lambda_{1/t_0}$ onto
$\Lambda_{t_0}$ and exchanges $(a_1,b_1)$ with $(a_2,b_2)$, it suffices
to treat $\xi\in\Lambda_{t_0}$. Multiplying the two coordinate equations
$\xi=[mt_0,n'/t_0]$ by $t_0$ gives
\begin{equation}\label{eq:ker-charge-equations}
 a_1t_0+(b_1-m)t_0^2+b_2n=0,\qquad a_2t_0+b_2t_0^2+b_1n-n'=0 .
\end{equation}
If $t_0^2\in\QQ$, these give $a_1t_0\in\QQ$ and $a_2t_0\in\QQ$, so
$a_1=a_2=0$, contrary to the hypothesis. If $1,t_0,t_0^2$ are linearly
independent over $\QQ$, the first equation gives $a_1=0$ and $b_2n=0$,
so $b_2=0$, and the second gives $a_2=0$; again a contradiction. Hence
$t_0^2=e_1t_0+e_0$ with unique rational $e_0,e_1$, and $e_1\neq0$.
Substituting and comparing the coefficients of $1$ and $t_0$,
\[
 a_1=-(b_1-m)e_1,\qquad b_2n=-(b_1-m)e_0,\qquad a_2=-b_2e_1 .
\]
If $b_2=0$, then $a_2=0$, hence $a_1\neq0$, $b_1\neq m$ and $e_0=0$,
which would make $t_0=e_1$ rational. So $b_2\neq0$, $a_2\neq0$, and
$n=a_1e_0/(e_1b_2)$; since $n\neq0$, also $a_1\neq0$ and $e_0\neq0$.
\end{proof}

\begin{lemma}[Data for an irrational radius]\label{lem:data-irrational}
Let $I\subset(0,\infty)$ be a compact interval and $t_0\in I$
irrational. Put $\ell=t_0^2$ if $t_0^2$ is an integer and $\ell=1$
otherwise.
\begin{enumerate}[(a)]
\item Let $R=K/2$ with $K\geq3$, $K\neq4$, and put $U=2K$,
 $V_j=2(2K+3+j)$ for $j=0,1,2$. These are product data for every $p$
 satisfying \eqref{eq:ker-p-conditions}, and for all but finitely many
 such $p$ the hypotheses \textup{(H1)--(H4)} hold at $t_0$.
\item Let $R\in\{1,2\}$. There is an integer $w\geq1$ such that, for all
 but finitely many $p>w$ satisfying \eqref{eq:ker-p-conditions}, the
 hypotheses \textup{(S1)--(S5)} hold at $t_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
The integers $p$ with $\gcd(p,2\ell)=1$ contain the progression
$1+2\ell\NN$, so infinitely many $p$ satisfy
\eqref{eq:ker-p-conditions}. If $t_0^2=\ell$ is an integer, then
$\ell\geq2$ and $\gcd(p_k,\ell)=\gcd(p,\ell)=1$ for $k=0,1,2$. Below,
``excluding $p$'' means discarding finitely many values of $p$. By
Lemma~\ref{lem:irrational-incidences}(i) we exclude the at most six $p$
for which
\begin{equation}\label{eq:ker-rational-sum}
 t_0+\mathsf s p_k/t_0\in\QQ\qquad\text{for some }\mathsf s\in\{\pm1\},
 \ k\in\{0,1,2\}.
\end{equation}
Three facts are used in both parts. First, neither $2t_0$ nor $2/t_0$ is
an integer. Secondly, $Y_n(t_0)=[t_0,n/t_0]\in\Lambda_{1/t_0}$ means
$t_0^2=m$ and $n=n't_0^2$ with integers $m,n'$, so it requires $t_0^2$
to be an integer dividing $n$; this fails for $n=p_k$. Thirdly, the
phase $t_0^2+pp_k/t_0^2$ of $S_{B_0(t_0)^\sharp}$ at $B_k(t_0)$ is, for
each $k$, an integer for at most one $p$: if $t_0^2\notin\QQ$ and two values
$p<p'$ gave integers, then, with $p'_k=p'+k\ell$, the number
$(p'p'_k-pp_k)/t_0^2$ would be a nonzero integer and $t_0^2$ rational; if $t_0^2=A/B$ in lowest terms with $B>1$,
integrality of $A/B+pp_kB/A$ gives $B\mid A^2$ after multiplication by
$AB$, which is impossible; and if $t_0^2=\ell$ is an integer,
integrality gives $\ell\mid pp_k$, contradicting
$\gcd(pp_k,\ell)=1$.

(a) The conditions \eqref{eq:ker-A-conditions} hold:
$A_j=[4R,\,K(2K+3+j)/R]\in\Lambda_R$, $U=2K\geq6$, and
$V_j-U=2K+6+2j\geq3$.

(H1): $B_k(t_0)$ has the irrational coordinate $t_0$, so it is not in
$\Lambda_R\cup\Lambda_{1/R}\subset\QQ^2$; the rest was shown above.

(H2): Let $|\eta|=3$. In the notation \eqref{eq:ker-general-centre},
$[a_1,a_2]=\eta_1Y+\eta_2Y^\sharp\neq0$ and
$(b_1,b_2)=(\eta_3,\eta_4)\neq(0,0)$. By
Lemma~\ref{lem:irrational-incidences}(i) and the exclusion
\eqref{eq:ker-rational-sum}, $\xi_\eta(t_0)\notin\QQ^2\supset
V\cup\Lambda_R\cup\Lambda_{1/R}$. By
Lemma~\ref{lem:irrational-incidences}(ii),
$\xi_\eta(t_0)\in\Lambda_{t_0}\cup\Lambda_{1/t_0}$ is possible only if
$p_k$ is one of at most two numbers determined by $t_0$ and
$(a_1,a_2,b_1,b_2)$. The latter range over a finite set which does not
depend on $p$, so we exclude finitely many $p$. In particular, if
$t_0^2\in\QQ$ no such incidence occurs: for the fixed vector $C$ or
$C^\sharp$, for instance, the two equations
\eqref{eq:ker-charge-equations} force $a_1t_0\in\QQ$ and
$a_2t_0\in\QQ$, while one of $a_1,a_2$ is $\pm2$.

(H3): Let $|\eta|\in\{2,4\}$. If $(\eta_3,\eta_4)=(0,0)$, the centre is
$\pm Y\pm Y^\sharp$ and is not in $V$, as in the proof of
Lemma~\ref{lem:exceptional-set}. Otherwise
$\xi_\eta(t_0)\notin\QQ^2\supset V$ by
Lemma~\ref{lem:irrational-incidences}(i) and \eqref{eq:ker-rational-sum}.

(H4): The phases at $A_j$ are $Up/t_0+V_jt_0$ and $Ut_0+V_jp/t_0$. If
one of them were an integer for two values $p\neq p'$, then
$U(p-p')/t_0$ or $V_j(p-p')/t_0$ would be an integer and $t_0$ rational;
so we exclude at most six $p$. At $B_k(t_0)$ the phases of $S_C$ and
$S_{C^\sharp}$ are $2p_k/t_0$ and $2t_0$, which are irrational, and the
phase of $S_{B_0(t_0)^\sharp}$ was treated above.

(b) We first choose $w$. Let $\mathfrak W$ be the finite set of integers
$n$ given by Lemma~\ref{lem:irrational-incidences}(ii) for
$[a_1,a_2]=[2,2-2l]$ and $(b_1,b_2)=(-k,-j)$ with $0\leq l,k,j\leq2$,
$(k,j)\neq(0,0)$. We require
\begin{equation}\label{eq:ker-w-conditions}
 t_0+w/t_0\notin\QQ,\qquad t_0-w/t_0\notin\QQ,\qquad
 w\notin\mathfrak W,\qquad\gcd(w,t_0^2)=1\ \text{ if }t_0^2\in\ZZ .
\end{equation}
By Lemma~\ref{lem:irrational-incidences}(i) the first two conditions
exclude at most two integers, and none other than $w=t_0^2$ when
$t_0^2\in\QQ$; so an integer $w\geq1$ with \eqref{eq:ker-w-conditions}
exists, for instance in the progression $1+t_0^2\NN$ when $t_0^2$ is an
integer. Fix it, and let $p>w$.

(S1): shown above for $n=p_k$; for $n=w$, $t_0^2$ would be an integer
dividing $w$, contrary to \eqref{eq:ker-w-conditions}.

(S2): Here $[a_1,a_2]=\zeta\in\{\pm[2,0],\pm[0,2]\}$, so $a_1a_2=0$ and
$(a_1,a_2)\neq0$, and Lemma~\ref{lem:irrational-incidences}(ii) shows
that the centre is not in $\Lambda_{t_0}\cup\Lambda_{1/t_0}$. It is not
in $\QQ^2\supset V\cup\Lambda_R\cup\Lambda_{1/R}$ by
Lemma~\ref{lem:irrational-incidences}(i), using
\eqref{eq:ker-w-conditions} for $n=w$ and \eqref{eq:ker-rational-sum}
for $n=p_k$.

(S3): The centres have $(b_1,b_2)\neq(0,0)$ and are not in $\QQ^2$, for
the same reason.

(S4): For $n=p_1,p_2$ the phase $t_0^2+pn/t_0^2$ was treated above. For
$n=w$ the same three cases apply: if $t_0^2\notin\QQ$, at most one $p$
gives an integer, since otherwise $(p'-p)w/t_0^2$ would be a nonzero
integer; if $t_0^2=A/B$ with $B>1$, integrality gives $B\mid A^2$; if
$t_0^2=\ell$, it gives $\ell\mid pw$, contradicting
$\gcd(pw,\ell)=1$. Finally $2(t_0\pm p/t_0)\in\ZZ$ holds for at most one
$p$ for each sign, because two such values would make $2(p-p')/t_0$ an
integer.

(S5): Let $(k,j)\neq(0,0)$. If $x_{l,k,j}(t_0)\in\QQ^2$, then by
Lemma~\ref{lem:irrational-incidences}(i) $j=\mathsf s k$, which for
$k,j\geq0$ means $j=k>0$ and $\mathsf s=1$, and
$t_0+w/t_0\in\QQ$, contrary to \eqref{eq:ker-w-conditions}. Since
$a_1=2\neq0$, Lemma~\ref{lem:irrational-incidences}(ii) shows that
$x_{l,k,j}(t_0)\in\Lambda_{t_0}\cup\Lambda_{1/t_0}$ would force
$w\in\mathfrak W$.
\end{proof}

For rational radii the incidences are decided by denominators. Let
$\alpha,\beta\geq1$ be coprime integers. For integers $c_1,c_2$,
\begin{equation}\label{eq:ker-denominators}
 \alpha\Bigl(c_1\frac\alpha\beta+c_2\frac\beta\alpha\Bigr)\in\ZZ
 \iff\beta\mid c_1,\qquad
 \beta\Bigl(c_1\frac\alpha\beta+c_2\frac\beta\alpha\Bigr)\in\ZZ
 \iff\alpha\mid c_2 ,
\end{equation}
because the two numbers are $c_1\alpha^2/\beta+c_2\beta$ and
$c_1\alpha+c_2\beta^2/\alpha$.

\begin{lemma}[Incidences at a rational radius]
\label{lem:rational-incidences}
Let $t_0=\alpha/\beta$ in lowest terms with $\beta\geq3$ and
$\alpha\geq4$, let $n\geq1$ be an integer coprime to $\alpha$, and let
$\xi$ be as in \eqref{eq:ker-general-centre} with $t=t_0$ and
$|b_1|,|b_2|\leq2$.
\begin{enumerate}[(i)]
\item If $|b_1|,|b_2|\leq1$ and one of $2\xi_1$, $2\xi_2$ is an integer,
 then $b_1=b_2=0$. Here $\xi=[\xi_1,\xi_2]$.
\item If $2\xi_1$ and $2\xi_2$ are both integers, then $b_1=b_2=0$.
\item If $\xi\in\Lambda_{t_0}$, then $b_2=0$ and $\alpha\mid a_1$. If
 $\xi\in\Lambda_{1/t_0}$, then $b_1=0$ and $\beta\mid a_1$,
 $\alpha\mid a_2$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $\xi_1=a_1+b_1\alpha/\beta+b_2n\beta/\alpha$ and
$\xi_2=a_2+b_2\alpha/\beta+b_1n\beta/\alpha$, and $\alpha\mid cn$ is
equivalent to $\alpha\mid c$. By \eqref{eq:ker-denominators}, if
$2\xi_1\in\ZZ$ then $\beta\mid2b_1$ and $\alpha\mid2b_2$, and if
$2\xi_2\in\ZZ$ then $\beta\mid2b_2$ and $\alpha\mid2b_1$. For
$|b_i|\leq1$ we have $|2b_i|\leq2<\beta,\alpha$, which gives (i). In
(ii), $\alpha\beta$ divides $2b_1$ and $2b_2$, and
$|2b_i|\leq4<12\leq\alpha\beta$. For (iii), let $\xi=[m\alpha/\beta,
n'\beta/\alpha]\in\Lambda_{t_0}$. The first coordinate gives
$(b_1-m)\alpha/\beta+b_2n\beta/\alpha=-a_1\in\ZZ$, so $\alpha\mid b_2$ and
$\beta\mid(b_1-m)$ by \eqref{eq:ker-denominators}; hence $b_2=0$,
because $|b_2|\leq2<\alpha$, and then $a_1=(m-b_1)\alpha/\beta$ is a
multiple of $\alpha$. If $\xi=[m\beta/\alpha,n'\alpha/\beta]
\in\Lambda_{1/t_0}$, the first coordinate gives
$b_1\alpha/\beta+(b_2n-m)\beta/\alpha=-a_1$, so $\beta\mid b_1$, hence
$b_1=0$, and $\alpha\mid(b_2n-m)$, hence $\beta\mid a_1$; the second
coordinate gives $(b_2-n')\alpha/\beta=-a_2$ with $\beta\mid(b_2-n')$,
hence $\alpha\mid a_2$.
\end{proof}

\begin{lemma}[Data for a rational radius]\label{lem:data-rational}
Let $t_0=\alpha/\beta>1$ in lowest terms with $\beta\geq3$, let
$I\subset(0,\infty)$ be a compact interval containing $t_0$, and put
$\ell=\alpha$. Let $p$ satisfy $p\equiv1\pmod{2\alpha}$ and
$p>\sup_It^2+2$; then \eqref{eq:ker-p-conditions} holds.
\begin{enumerate}[(a)]
\item Let $R=K/2$ with $K\geq3$, $K\neq4$, and put
 \[
 U=2K\alpha\beta,\qquad V_j=2+2\alpha\beta(K+2+j)\quad(j=0,1,2).
 \]
 These are product data, and \textup{(H1)--(H4)} hold at $t_0$.
\item Let $R\in\{1,2\}$ and $w=1$. Then \textup{(S1)--(S5)} hold at $t_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $\alpha>\beta\geq3$ we have $\alpha\geq4$, and the integers $p_k$
and $w=1$ are congruent to $1$ modulo $\alpha$, hence coprime to
$\alpha$; so Lemma~\ref{lem:rational-incidences} applies to all points
considered. Neither $2t_0=2\alpha/\beta$ nor $2/t_0=2\beta/\alpha$ is an
integer. By Lemma~\ref{lem:rational-incidences}(iii) with $a_1=a_2=0$
and $(b_1,b_2)=(1,0)$, $Y_n(t_0)\notin\Lambda_{1/t_0}$ for
$n\in\{p_0,p_1,p_2,1\}$. The phase $t_0^2+pn/t_0^2
=\alpha^2/\beta^2+pn\beta^2/\alpha^2$ is not an integer: otherwise
multiplication by $\alpha^2\beta^2$ would give $\beta^2\mid\alpha^4$.

(a) We have $A_j=[4\alpha\beta R,\,K(1+\alpha\beta(K+2+j))/R]
\in\Lambda_R$, $U,V_j\geq3$, and
$V_j-U=2+2\alpha\beta(2+j)\geq3$; so
\eqref{eq:ker-A-conditions} holds. Note that
\begin{equation}\label{eq:ker-rational-congruences}
 U\equiv0,\qquad V_j\equiv2\pmod{\alpha\beta}.
\end{equation}

(H1): By Lemma~\ref{lem:rational-incidences}(i) with $(b_1,b_2)=(1,0)$,
neither $2t_0$ nor $2p_k/t_0$ is an integer, whereas a point of
$\Lambda_R=\{[mK/2,2n'/K]\}$ has $2\xi_1\in\ZZ$ and a point of
$\Lambda_{1/R}$ has $2\xi_2\in\ZZ$. The rest was shown above.

(H2): Let $|\eta|=3$, so $(b_1,b_2)=(\eta_3,\eta_4)\neq(0,0)$. By
Lemma~\ref{lem:rational-incidences}(i), neither $2\xi_1$ nor $2\xi_2$
is an integer, so $\xi_\eta(t_0)\notin V\cup\Lambda_R\cup\Lambda_{1/R}$.
If $\xi_\eta(t_0)\in\Lambda_{t_0}$, then $\eta_4=0$ by
Lemma~\ref{lem:rational-incidences}(iii), hence $\eta_1\eta_2\neq0$, and
$\alpha$ divides $a_1=\eta_1u_Y+\eta_2v_Y$. For $Y=A_j$ this number is
congruent to $2\eta_2=\pm2$ modulo $\alpha$ by
\eqref{eq:ker-rational-congruences}, and for $Y=C$ it equals
$2\eta_1=\pm2$; both are impossible since $\alpha\geq4$. If
$\xi_\eta(t_0)\in\Lambda_{1/t_0}$, then $\eta_3=0$,
$\eta_1\eta_2\neq0$, and $\alpha$ divides $a_2=\eta_1v_Y+\eta_2u_Y$,
which is congruent to $2\eta_1$ for $Y=A_j$ and equals $2\eta_2$ for
$Y=C$; again impossible.

(H3): If $(\eta_3,\eta_4)\neq(0,0)$, then $\xi_\eta(t_0)\notin V$ by
Lemma~\ref{lem:rational-incidences}(i). Otherwise the centre is
$\pm Y\pm Y^\sharp\notin V$, as in the proof of
Lemma~\ref{lem:exceptional-set}.

(H4): By \eqref{eq:ker-rational-congruences},
\[
 B(A_j,B_0(t_0))=\frac{Up\beta}\alpha+\frac{V_j\alpha}\beta
 \equiv\frac{2\alpha}\beta,\qquad
 B(A_j,B_0(t_0)^\sharp)=\frac{U\alpha}\beta+\frac{V_jp\beta}\alpha
 \equiv\frac{2p\beta}\alpha\pmod{\ZZ},
\]
and neither is an integer, because $\beta\nmid2$ and $\alpha\nmid2$. At
$B_k(t_0)$ the phases of $S_C$ and $S_{C^\sharp}$ are
$2p_k\beta/\alpha$ and $2\alpha/\beta$, not integers, and the phase of
$S_{B_0(t_0)^\sharp}$ was treated above.

(b) (S1) and the first part of (S4) were shown above. If
$2(t_0\pm p/t_0)=2\alpha/\beta\pm2p\beta/\alpha$ were an integer,
\eqref{eq:ker-denominators} would give $\beta\mid2$. In (S2) and (S3)
the centres have $|b_1|,|b_2|\leq1$ and $(b_1,b_2)\neq(0,0)$, so by
Lemma~\ref{lem:rational-incidences}(i) they are not in $\frac12\ZZ^2
\supset V\cup\Lambda_R\cup\Lambda_{1/R}$; in (S2) moreover
$b_1b_2\neq0$, which excludes $\Lambda_{t_0}\cup\Lambda_{1/t_0}$ by
Lemma~\ref{lem:rational-incidences}(iii). In (S5),
$[a_1,a_2]=[2,2-2l]$ and $(b_1,b_2)=(-k,-j)\neq(0,0)$. By
Lemma~\ref{lem:rational-incidences}(ii) the point is not in
$\frac12\ZZ^2$. If it were in $\Lambda_{t_0}$, then $\alpha\mid a_1=2$;
if it were in $\Lambda_{1/t_0}$, then $\beta\mid a_1=2$. Both are
impossible.
\end{proof}

\begin{theorem}[Both limiting radii are half-integers]
\label{thm:half-integer-limits}
Let $0<g\leq\frac12$. Every limit of an admissible sequence of gap $g$
is of the form $\sigma(R,T)$ with
\[
 2R\in\ZZ,\qquad2T\in\ZZ,\qquad1\leq R,T\leq(2g)^{-1/2}.
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:classification} the limit is $\sigma(R,t_0)$ with
$1\leq R,t_0\leq R_{\max}=(2g)^{-1/2}$ and at least one half-integer
radius; since $\sigma(R,t_0)=\sigma(t_0,R)$ we may assume $2R\in\ZZ$.
Suppose that $2t_0\notin\ZZ$. Then $t_0>1$ is an interior point of
$I=[\frac12,R_{\max}+1]$. If $R\notin\{1,2\}$, then $R=K/2$ with
$K\geq3$ and $K\neq4$, and Lemma~\ref{lem:data-irrational}(a) or
Lemma~\ref{lem:data-rational}(a), according as $t_0$ is irrational or
rational (in which case its denominator is at least $3$), provides
product data for which (H1)--(H4) hold at $t_0$;
Proposition~\ref{prop:generic-localization} then shows that no
admissible sequence of gap $g$ converges to $\sigma(R,t_0)$. If
$R\in\{1,2\}$, parts (b) of the same lemmas provide sum data for which
(S1)--(S5) hold at $t_0$, and
Proposition~\ref{prop:one-two-localization} gives the same
contradiction.
\end{proof}

\subsection{The four-scalar anchor}

By Theorem~\ref{thm:half-integer-limits} only finitely many limits
remain for each gap, and all of them are supported on one rational
grid. Put
\begin{equation}\label{eq:ker-grid-denominator}
 N_g=\bigl\lfloor2(2g)^{-1/2}\bigr\rfloor,\qquad d=2\,N_g!,\qquad
 E_d=\tfrac12d^2,\qquad\eta_d=\frac1{8d^2}.
\end{equation}
Since $g\leq\frac12$ we have $N_g\geq2$ and $d\geq4$. If $R=K/2$ is a
half-integer with $1\leq R\leq(2g)^{-1/2}$, then $2\leq K\leq N_g$, so
$dR=N_g!\,K$ and $d/R=4N_g!/K$ are integers. Consequently, in light-cone
coordinates,
\begin{equation}\label{eq:ker-common-grid}
 \Lambda_R\cup\Lambda_{1/R}\subset d^{-1}\ZZ^2,\qquad
 [\pm d,0],\ [0,\pm d]\in\Lambda_R\cap\Lambda_{1/R}
\end{equation}
for every such $R$. The points $[\pm d,0]$, $[0,\pm d]$ are the four
points $(\pm\frac d2,\pm\frac d2)$; they have spin zero and squared norm
$E_d$.

\begin{lemma}[The common four-scalar cluster]
\label{lem:four-scalar-cluster}
Let $0<g\leq\frac12$. There is $a_1=a_1(g)>0$ such that every admissible
partition function of gap $g$ at $c=1+12a$ with $0<a<a_1$ has exactly
four states of spin zero with dimension in
$(E_d-\eta_d,E_d+\eta_d)$. Writing their dimensions as $E_d+z_{i,a}$,
$1\leq i\leq4$, and
\[
 \delta_a=\max_{1\leq i\leq4}|z_{i,a}| ,
\]
we have $\delta_a\to0$ uniformly: for every $\eta>0$ there is
$a(\eta)>0$ such that $\delta_a<\eta$ for every admissible partition
function of gap $g$ with $0<a<a(\eta)$.
\end{lemma}

The quantity $\delta_a$ depends on the partition function and not only
on $a$; we suppress this in the notation.

\begin{proof}
Let $\rho_0=\sigma(R,T)$ with half-integers $1\leq R,T\leq(2g)^{-1/2}$,
and $\mu_0=\nu_{\vac}+\rho_0$. By \eqref{eq:ker-common-grid} and
\eqref{eq:ker-limit-masses}, $\mu_0$ has mass
$\frac14\cdot4=1$ at each of the points $(\pm\frac d2,\pm\frac d2)$, and
these are outside $V$ because $\frac d2\geq2$. Hence $\rho_0$ has total
mass four on these points, that is, exactly four states of weights
$(\frac14d^2,\frac14d^2)$. Every point of $\supp\rho_0$ of spin zero is
of the form $[m/d,0]$ or $[0,n/d]$ and has dimension in
$\frac1{2d^2}\ZZ$; since $\eta_d<\frac1{2d^2}$, no state of $\rho_0$ of
spin zero other than these four has dimension in
$[E_d-\eta_d,E_d+\eta_d]$. Let
\[
 U_d=\bigl\{X\in\RR^2:\ |P^2-Q^2|<\tfrac12,\ \
 E_d-\eta_d<|X|^2<E_d+\eta_d\bigr\}.
\]
This set is bounded, open and invariant under the two reflections; its
boundary does not meet $\supp\rho_0$, because the points of
$\supp\rho_0$ have integral spin and those of spin zero have dimension
in $\frac1{2d^2}\ZZ$, which does not contain $E_d\pm\eta_d$;
and the states of $\rho_0$ supported in $U_d$ are the four states
above. A state of an admissible partition function has spin zero and
dimension in $(E_d-\eta_d,E_d+\eta_d)$ if and only if it is supported in
$U_d$.

Suppose that the lemma fails. Then there are $\eta>0$ and admissible
partition functions of gap $g$ at $c=1+12a_n$, $a_n\to0$, for each of
which the number of states supported in $U_d$ is not four, or is four
with $\delta_{a_n}\geq\eta$. By Theorem~\ref{thm:compactness} a
subsequence converges to some $\rho_0$, which is of the above form by
Theorem~\ref{thm:half-integer-limits}. By
Corollary~\ref{cor:cluster-stabilization}, along this subsequence the
number of states supported in $U_d$ is eventually four and their
dimensions converge to $E_d$, a contradiction.
\end{proof}

The kernel adapted to the grid is built from $\Omega_d$ alone,
\[
 \Omega_{d,\epsilon}(X)=e^{-2\pi\epsilon^2|X|^2}
 \bigl(\sin^2(\pi du)+\sin^2(\pi dv)\bigr).
\]

\begin{proposition}[The four-scalar budget]
\label{prop:four-scalar-budget}
Let $0<g\leq\frac12$. There are constants $C$, $\kappa>0$ and $a_0>0$,
depending only on $g$, such that for every admissible partition function
of gap $g$ at $c=1+12a$ with $0<a<a_0$, and every
$0<\epsilon\leq\frac12$ with $a\leq\frac14\epsilon^2$,
\begin{equation}\label{eq:ker-four-scalar-budget}
 \sum_je^{-2\pi\epsilon^2\Delta_j}
 \bigl(\sin^2(\pi du_j)+\sin^2(\pi dv_j)\bigr)
 \leq C\Bigl(\bigl(a+\delta_a^2\bigr)\epsilon^{-4}
 +e^{-\kappa/\epsilon^2}\Bigr),
\end{equation}
where $[u_j,v_j]$ is any physical point of the state $j$.
\end{proposition}
\begin{proof}
We apply Lemma~\ref{lem:peak-budget} to $\Phi=\Omega_d$, with
$\varrho=\min\{\frac14,\frac12\sqrt g\}$, $\varrho_*=d/\sqrt2$,
$c_*=2$ and $m_*=1$. By Lemma~\ref{lem:kernel-fourier}(iii) the centres
are the origin, with coefficient $1$, and the four points
$[\pm d,0]$, $[0,\pm d]$, with coefficient $-\frac14$. We take $m_i=1$
at all five centres, so that \eqref{eq:ker-mass-balance} reads
$1-4\cdot\frac14=0$. Condition (B0) holds because the points of $V$ have
integral light-cone coordinates, (B1) holds, and (B2) is empty. Let
$\xi=(\pm\frac d2,\pm\frac d2)$ be one of the negative centres. Its
coordinates have modulus $\frac d2\geq2\geq2\varrho$, the disc
$D(\xi,\varrho)$ contains no point of $V$, and $w_i=0$. For $a<a_1(g)$,
Lemma~\ref{lem:four-scalar-cluster} provides $n_i=4$ states of spin
$0=P_\xi^2-Q_\xi^2$ with $|\Delta_j-|\xi|^2|=|z_{i,a}|\leq\delta_a$, and
$w_i+\frac14n_i=1=m_i$. Thus (B3)(a) holds with
$\varepsilon=\delta_a$. By the uniform convergence in
Lemma~\ref{lem:four-scalar-cluster} there is $a_0\leq a_1$, depending
only on $g$, such that $\delta_a\leq\varrho^2$ and
$a\leq\min\{\frac14g^2,\frac14\varrho^2\}$ whenever $a<a_0$. Then
\eqref{eq:ker-budget-range} holds, and \eqref{eq:ker-peak-budget} is the
assertion, with $\kappa=\pi\varrho^2/4$ and a constant depending only on
$g$ and $d=d(g)$. The left side of \eqref{eq:ker-peak-budget} is the
left side of \eqref{eq:ker-four-scalar-budget} because
$\Omega_{d,\epsilon}$ is even.
\end{proof}

The constants in Proposition~\ref{prop:four-scalar-budget} do not depend
on a limiting measure: Lemma~\ref{lem:peak-budget} is applied to each
partition function separately, and the only input from compactness is
the threshold $a_0(g)$ of Lemma~\ref{lem:four-scalar-cluster}.

\begin{corollary}[Localization on the scale of the four scalars]
\label{cor:four-scalar-localization}
Let $0<g\leq\frac12$ and put
\[
 b_a=\sqrt a+\delta_a,\qquad H_a=\log(1/b_a).
\]
For every $M>0$ there are $C_M<\infty$ and $a_M>0$, depending only on
$g$ and $M$, such that for every admissible partition function of gap
$g$ with $0<a<a_M$ and every state with $\Delta_j\leq MH_a$, with
physical point $[u_j,v_j]$, there are unique integers $m,n$ with
\begin{equation}\label{eq:ker-four-scalar-association}
 \frac{mn}{d^2}=s_j,\qquad(m,n)\neq(0,0),\qquad
 \Bigl|u_j-\frac md\Bigr|+\Bigl|v_j-\frac nd\Bigr|\leq C_M\,b_aH_a .
\end{equation}
Moreover
$\bigl|\Delta_j-\frac{m^2+n^2}{2d^2}\bigr|\leq C_M\,b_aH_a^{3/2}$, and if
$|m|=|n|$, that is, if the associated point lies on a momentum axis, then
$0\leq\Delta_j-\frac{m^2+n^2}{2d^2}\leq C_M\,b_a^2H_a^2$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:four-scalar-cluster}, $b_a\to0$ uniformly over the
class as $a\to0$. Take $\epsilon^2=\kappa/(2H_a)$ in
Proposition~\ref{prop:four-scalar-budget}; this is admissible for small
$a$ because $aH_a\leq b_a^2\log(1/b_a)\to0$. Then
$e^{-\kappa/\epsilon^2}=b_a^2$ and $a+\delta_a^2\leq b_a^2$, so the right
side of \eqref{eq:ker-four-scalar-budget} is at most $Cb_a^2H_a^2$. For a
state with $\Delta_j\leq MH_a$ the broad Gaussian is at least
$e^{-\pi\kappa M}$, and all terms are nonnegative; hence
$\sin^2(\pi du_j)+\sin^2(\pi dv_j)\leq C_Mb_a^2H_a^2$, and by
\eqref{eq:ker-sine-distance} there are integers $m,n$ with
$|u_j-\frac md|,|v_j-\frac nd|\leq c:=C_Mb_aH_a$. For small $a$ we have
$c<1/(2d)$, so $m,n$ are unique. Since
$|u_j|,|v_j|\leq\sqrt{2MH_a}$,
\[
 \Bigl|s_j-\frac{mn}{d^2}\Bigr|\leq c\bigl(|u_j|+|v_j|\bigr)+c^2
 \leq C_M\,b_aH_a^{3/2},
\]
which is smaller than $d^{-2}$ for small $a$; as both numbers lie in
$d^{-2}\ZZ$, they are equal. The same computation bounds
$|\Delta_j-\frac{m^2+n^2}{2d^2}|$. If $(m,n)=(0,0)$, then
$\Delta_j=\frac12(u_j^2+v_j^2)\leq c^2<g$, which is impossible. If
$|m|=|n|$, then $|s_j|=m^2/d^2=\frac{m^2+n^2}{2d^2}$ and
\[
 0\leq\Delta_j-|s_j|=\tfrac12\bigl(|u_j|-|v_j|\bigr)^2
 \leq\tfrac12\Bigl(\Bigl||u_j|-\frac{|m|}d\Bigr|
 +\Bigl||v_j|-\frac{|n|}d\Bigr|\Bigr)^2\leq2c^2 .
\]
All thresholds depend only on $g$ and $M$, because the convergence
$b_a\to0$ is uniform.
\end{proof}

\begin{theorem}[The four scalars move slowly]\label{thm:four-scalar-slow}
Let $0<g\leq\frac12$ and $p>0$. For every $k\in\NN$ there is
$a(p,k)>0$ such that
\[
 \delta_a\geq k\,a^p
\]
for every admissible partition function of gap $g$ at $c=1+12a$ with
$0<a<a(p,k)$. In other words, $\delta_a/a^p\to\infty$ as $a\to0$,
uniformly over the admissible partition functions of gap $g$.
\end{theorem}
\begin{proof}
It suffices to treat $p\leq\frac12$. If the statement fails, there are
$k\in\NN$ and an admissible sequence of gap $g$ with $a\to0$ and
$\delta_a<ka^p$. Apply Proposition~\ref{prop:four-scalar-budget} with
$\epsilon^2=\kappa/(2L)$, so that $e^{-\kappa/\epsilon^2}=a^2$; the
condition $a\leq\frac14\epsilon^2$ holds for small $a$. The right side
of \eqref{eq:ker-four-scalar-budget} is then at most
$C(a+k^2a^{2p})L^2+Ca^2\leq C'a^{2p}L^2$. For a state with
$\Delta_j\leq L$ the broad Gaussian is at least $e^{-\pi\kappa}$, so
$\sin^2(\pi du_j)+\sin^2(\pi dv_j)\leq Ca^{2p}L^2$. As in the proof of
Corollary~\ref{cor:four-scalar-localization}, for small $a$ there are
integers $m,n$ with
\[
 \Bigl|u_j-\frac md\Bigr|,\ \Bigl|v_j-\frac nd\Bigr|\leq C\,a^pL,\qquad
 \frac{mn}{d^2}=s_j,\qquad
 \Bigl|\Delta_j-\frac{m^2+n^2}{2d^2}\Bigr|\leq C\,a^pL^{3/2},
\]
where the exactness of the spin uses $|u_j|,|v_j|\leq\sqrt{2L}$ and
$a^pL^{3/2}\to0$. The point $X_j'=[m/d,n/d]$ has integral spin, so by
Lemma~\ref{lem:grid-circles} it lies in the fixed finite union
$\Sigma_d$ of \eqref{eq:ker-grid-circles}, which contains $\Lambda_1$
and is invariant under $[u,v]\mapsto[v,u]$. Thus every state with
$\Delta_j\leq u_*L$, $u_*=1>1/(2\pi)$, has a real point
$X_j'\in\Sigma_d$ with spin exactly $s_j$ and
$|\Delta_j-|X_j'|^2|\leq Ca^pL^{3/2}$, for all sufficiently small $a$ in
the sequence. Discarding finitely many terms leaves an admissible
sequence of gap $g$, and for it this contradicts
Theorem~\ref{thm:fixed-localization}.
\end{proof}

Theorem~\ref{thm:four-scalar-slow} gives no upper bound for $\delta_a$
by a power of $a$; it is used below only in the form
$\delta_a^{-1}\leq a^{-p}$ for every fixed $p>0$ and small $a$.

\section{Limits with two half-integer radii and the proof of
Theorem~\ref{thm:main}}
\label{sec:collision}

By Theorem~\ref{thm:half-integer-limits}, every limit of an admissible
sequence of gap $g$ is a measure $\sigma(R,T)$ in which both radii are
half-integers. In this section we exclude these finitely many limits and
complete the proof of Theorem~\ref{thm:main}. The kernels of
Section~\ref{sec:kernels} cannot be used at the limiting pair $(R,T)$
itself, because their Fourier centres and their zeros collide there. The
argument has three parts.
\begin{enumerate}[(a)]
\item A quantitative form of the rigidity theorem on the common rational
 grid (Proposition~\ref{prop:grid-projection}) shows that the physical
 Fock measure $\mu_a$ agrees, on fixed compact sets and up to
 $a+b_a^{n+1}$ for every fixed $n$, times a power of $\log(1/b_a)$,
 with a combination of at most four
 circle measures reconstructed from finitely many of its own states
 (Lemma~\ref{lem:normal-form}).
\item Positivity, the vacuum term and a moment argument turn this
 combination into one comparison measure $\sigma(R,t_a)$ with an exact
 half-integer $R$ and a radius $t_a\to T$, which reproduces the states of
 every fixed cluster up to a power of $b_a$
 (Theorem~\ref{thm:comparison}); moreover $|t_a-T|$ is comparable to the
 four-scalar displacement $\delta_a$.
\item At the radius $t_a\neq T$ the kernels of
 Section~\ref{sec:kernels} are available again. Their centres and zeros
 are separated on the scale $|t_a-T|^2$
 (Lemma~\ref{lem:quadratic-collisions}), and Gaussians of this width give
 peak budgets that lose only powers of $|t_a-T|^{-1}$
 (Lemma~\ref{lem:resolved-budget}). By
 Theorem~\ref{thm:four-scalar-slow} such powers are smaller than every
 negative power of $a$, and the localization excluded by
 Theorem~\ref{thm:moving-localization} follows.
\end{enumerate}

\subsection{Conventions}\label{subsec:col-conventions}

Throughout this section $0<g\leq\frac12$ is fixed,
$R_{\max}=(2g)^{-1/2}$, and $d$, $E_d$, $\eta_d$ are the numbers of
\eqref{eq:ker-grid-denominator}. Points of $\RR^2$ are written $[u,v]$ in
light-cone coordinates and $(P,Q)$ in momentum coordinates, as in
Section~\ref{subsec:ker-conventions}. For an admissible partition
function of gap $g$ at $c=1+12a$ with $a<a_1(g)$,
\[
 \delta_a,\qquad b_a=\sqrt a+\delta_a,\qquad H_a=\log(1/b_a)
\]
are the quantities of Lemma~\ref{lem:four-scalar-cluster} and
Corollary~\ref{cor:four-scalar-localization}; thus $a\leq b_a^2$, and
$b_a\to0$ uniformly as $a\to0$.

\paragraph{The grid.}
We use the light-cone grid of denominator $d$, which is the hyperbolic
grid $d^{-1}\Lambda_1$ of Section~\ref{subsec:rig-conventions},
\begin{equation}\label{eq:col-grid}
\begin{gathered}
 \Gamma=d^{-1}\Lambda_1=\bigl\{[m/d,\,n/d]:m,n\in\ZZ\bigr\},\qquad
 \Gamma^\vee=d\Lambda_1=\bigl\{[md,\,nd]:m,n\in\ZZ\bigr\},\\
 \mathsf b_1=[d,0],\qquad\mathsf b_2=[0,d].
\end{gathered}
\end{equation}
The vectors $\mathsf b_1,\mathsf b_2$ form a basis of $\Gamma^\vee$. In
momentum coordinates $[m/d,n/d]=\bigl(\frac{m+n}{2d},\frac{m-n}{2d}\bigr)$,
so $\Gamma\subset(2d)^{-1}\ZZ^2$, and a nonzero momentum coordinate of a
point of $\Gamma$ has modulus at least $(2d)^{-1}$. The reflections
$P\mapsto-P$ and $Q\mapsto-Q$ are the maps $[u,v]\mapsto[-v,-u]$ and
$[u,v]\mapsto[v,u]$; they preserve $\Gamma$ and $\Gamma^\vee$. This is the
grid of Corollary~\ref{cor:four-scalar-localization}: the point
associated there with a state is $[m/d,n/d]\in\Gamma$. Let
\[
 \mathcal R_d=\{k/d:\ k\ \text{a positive divisor of}\ d^2\},\qquad
 \mathcal R_d^+=\{r\in\mathcal R_d:r\geq1\},\qquad
 \Sigma_d=\bigcup_{r\in\mathcal R_d}\Lambda_r\subset\Gamma
\]
be the radii and the union of circle lattices of
Lemma~\ref{lem:grid-circles} and \eqref{eq:ker-grid-circles}; we have
$\mathcal R_d\subset[1/d,d]$. Every half-integer $r$ with
$1\leq r\leq R_{\max}$ belongs to $\mathcal R_d^+$: if $r=K/2$, then
$2\leq K\leq N_g$ and $r=k/d$ with $k=KN_g!$, which divides
$d^2=4(N_g!)^2$ because $K$ divides $N_g!$.

\paragraph{States and windows.}
A \emph{state} is a pair $(\Delta,s)\in\RR\times\ZZ$ with
$\Delta\geq|s|$; its weights are $h=\frac12(\Delta+s)$ and
$\bar h=\frac12(\Delta-s)$, its \emph{state measure} is
$A_h\otimes A_{\bar h}$, and its physical points are
$(\pm\sqrt h,\pm\sqrt{\bar h})$. A \emph{family of states} is a
collection of states, with repetitions allowed, having finitely many
members below every dimension; its measure is the sum of the state
measures. Thus $\rho_a$ is the measure of the family
$(\Delta_j,s_j)_{j\in\mathcal J}$. For $(E_0,s_0)\in\RR\times\ZZ$ and
$\eta>0$ the \emph{window}
\begin{equation}\label{eq:col-window}
 \mathcal W_\eta(E_0,s_0)=\bigl\{X\in\RR^2:\ |P^2-Q^2-s_0|<\tfrac12,\ \
 \bigl||X|^2-E_0\bigr|<\eta\bigr\}
\end{equation}
is a bounded open set, invariant under the two reflections. A state is
supported in it if and only if its spin is $s_0$ and its dimension lies
in $(E_0-\eta,E_0+\eta)$. For a family of states $\mathfrak S$ we call
the window $\mathcal W_\eta(E_0,s_0)$ \emph{isolated} if no state of
$\mathfrak S$ with spin $s_0$ has dimension in
$[E_0-3\eta,E_0+3\eta]\setminus\{E_0\}$. Since a family has finitely many
states below every dimension, every pair $(E_0,s_0)$ has isolated
windows, and finitely many pairs have a common $\eta$.

\paragraph{Weight tests.}
A \emph{weight test} is a function on $\RR^2$ of the form
\begin{equation}\label{eq:col-weight-test}
 \phi(P,Q)=\Theta(P^2,Q^2),\qquad\Theta\in C_c^\infty(\RR^2).
\end{equation}
It is smooth, compactly supported and even, and
$\langle A_h\otimes A_{\bar h},\phi\rangle=\Theta(h,\bar h)$ for
$h,\bar h\geq0$. All compactly supported test functions used below are
of this form. We fix once and for all two cutoffs
\[
 \vartheta^{\rm sp}\in C_c^\infty\bigl((-\tfrac12,\tfrac12)\bigr),\quad
 \vartheta^{\rm sp}=1\ \text{on}\ [-\tfrac14,\tfrac14];\qquad
 \vartheta\in C_c^\infty\bigl((-2,2)\bigr),\quad\vartheta=1\ \text{on}\
 [-1,1].
\]
For $(E_0,s_0)\in\RR\times\ZZ$, $\eta>0$ and a smooth function
$\varphi$ on a neighbourhood of $[E_0-2\eta,E_0+2\eta]$, the function
\begin{equation}\label{eq:col-window-test}
 \phi(X)=\vartheta^{\rm sp}\bigl(P^2-Q^2-s_0\bigr)\,
 \vartheta\Bigl(\frac{|X|^2-E_0}{\eta}\Bigr)\,\varphi\bigl(|X|^2\bigr)
\end{equation}
is a weight test, with
$\Theta(h,\bar h)=\vartheta^{\rm sp}(h-\bar h-s_0)\,
\vartheta((h+\bar h-E_0)/\eta)\,\varphi(h+\bar h)$. For a state
$(\Delta,s)$,
\begin{equation}\label{eq:col-window-pairing}
 \bigl\langle A_h\otimes A_{\bar h},\phi\bigr\rangle
 =\one_{\{s=s_0\}}\,\vartheta\Bigl(\frac{\Delta-E_0}{\eta}\Bigr)\,
 \varphi(\Delta),
\end{equation}
because the spin is an integer. In particular the pairing equals
$\varphi(\Delta)$ if the state is supported in $\mathcal W_\eta(E_0,s_0)$
and vanishes if its spin differs from $s_0$ or
$|\Delta-E_0|\geq2\eta$.

\paragraph{The states of the comparison measures.}
For $t>0$ and $(m,n)\in\ZZ^2$ let
\[
 E_{m,n}(t)=\tfrac12\bigl(m^2t^2+n^2/t^2\bigr)
\]
be the squared norm of the point $[mt,n/t]\in\Lambda_t$, whose spin is
$mn$. A \emph{class} is a set $\{(m,n),(-m,-n)\}$ with $(m,n)\neq(0,0)$.

\begin{lemma}[States of $\sigma(R,t)$]\label{lem:col-states}
Let $t>0$.
\begin{enumerate}[(i)]
\item $\frac12\rhoF_t-\frac12\delta_0$ is the measure of the family that
 contains, for each class $\{\pm(m,n)\}$, one state of dimension
 $E_{m,n}(t)$ and spin $mn$.
\item Let $R\geq1$ be a half-integer. Then $\sigma(R,t)$ is the measure
 of the family $\mathfrak S(R,t)$ consisting of the following states.
 \emph{Fixed states:} one state $(E_{m,n}(R),mn)$ for each class other
 than the class of $(0,2R)$, and the two states $(1,1)$ and $(1,-1)$.
 \emph{Moving states:} one state $(E_{m,n}(t),mn)$ for each class.
 In particular $\sigma(R,t)$ is a positive measure, its states have
 integer spins, and $\sigma(R,t)(\{x\})$ is $\frac14$ times the number
 of pairs consisting of a state of $\mathfrak S(R,t)$ and one of its
 four sign patterns whose physical point is $x$.
\item Let $I\subset(0,\infty)$ be a compact interval and $E<\infty$.
 Only finitely many classes satisfy $E_{m,n}(t)\leq E$ for some
 $t\in I$, and there is $C=C(I,E)$ such that
 $|E_{m,n}(t)-E_{m,n}(t')|\leq C|t-t'|$ for these classes and all
 $t,t'\in I$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By \eqref{eq:circle-measures}, and since $[n/t,mt]$ runs over
$\Lambda_{1/t}$ when $(m,n)$ runs over $\ZZ^2$,
\[
 \tfrac12\rhoF_t=\tfrac14\sum_{(m,n)\in\ZZ^2}
 \bigl(\delta_{[mt,n/t]}+\delta_{[n/t,mt]}\bigr)
 =\tfrac12\delta_0+\sum_{\{\pm(m,n)\}}\tfrac14\bigl(\delta_{[mt,n/t]}
 +\delta_{-[mt,n/t]}+\delta_{[n/t,mt]}+\delta_{-[n/t,mt]}\bigr).
\]
If $[u,v]=(P,Q)$, the four points $\pm[u,v]$, $\pm[v,u]$ are the points
$(\pm P,\pm Q)$ with all combinations of signs. Hence the term of a class
is the state measure of the state with the weights of $[mt,n/t]$, that
is, with dimension $E_{m,n}(t)$ and spin $mn$.

(ii) By (i) and \eqref{eq:sigma-R-t}, $\frac12\rhoF_R+\frac12\rhoF_t$ is
$\delta_0$ plus the measure of the family of all states
$(E_{m,n}(R),mn)$ and $(E_{m,n}(t),mn)$. By
\eqref{eq:physical-measures}, $\nu_{\vac}$ is $\delta_0$ minus the state
measures of $(1,1)$ and $(1,-1)$ plus the state measure of $(2,0)$.
Since $2R$ is an integer, the class of $(0,2R)$ contributes the state
$(E_{0,2R}(R),0)=(2,0)$, which cancels the last term. The remaining
assertions are immediate.

(iii) If $E_{m,n}(t)\leq E$ with $t\in I$, then
$|m|\leq\sqrt{2E}/\min I$ and $|n|\leq\sqrt{2E}\max I$. For such classes
$\partial_tE_{m,n}(t)=m^2t-n^2/t^3$ is bounded on $I$.
\end{proof}

\begin{lemma}[Windows]\label{lem:col-windows}
Let $R,T\geq1$ be half-integers, let $(E_0,s_0)\in\RR\times\ZZ$, and let
$\mathcal W_\eta(E_0,s_0)$ be isolated for $\mathfrak S(R,T)$. Let $N_0$
be the number of states of $\mathfrak S(R,T)$ with dimension $E_0$ and
spin $s_0$.
\begin{enumerate}[(i)]
\item There is $\varepsilon_1>0$ such that for $|t-T|<\varepsilon_1$ the
 states of $\mathfrak S(R,t)$ with spin $s_0$ and dimension in
 $(E_0-2\eta,E_0+2\eta)$ are the fixed states equal to $(E_0,s_0)$ and
 the moving states of the classes with $mn=s_0$ and $E_{m,n}(T)=E_0$.
 Their number is $N_0$, and their dimensions lie in
 $(E_0-\eta,E_0+\eta)$.
\item If an admissible sequence of gap $g$ converges to $\sigma(R,T)$,
 then for all sufficiently small $a$ in the sequence exactly $N_0$
 states of $\rho_a$ have spin $s_0$ and dimension in
 $(E_0-2\eta,E_0+2\eta)$; their dimensions lie in
 $(E_0-\eta,E_0+\eta)$ and converge to $E_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By Lemma~\ref{lem:col-states}(ii) the family $\mathfrak S(R,T)$
consists of the fixed states and of the moving states at $t=T$, so $N_0$
is the number of states described in (i). The fixed states do not depend
on $t$; those with spin $s_0$ and dimension in $(E_0-2\eta,E_0+2\eta)$
are equal to $(E_0,s_0)$, by isolation. By
Lemma~\ref{lem:col-states}(iii), finitely many classes have $mn=s_0$ and
$E_{m,n}(t)\leq E_0+2\eta$ for some $t\in[\frac12T,2T]$, and for a
suitable $\varepsilon_1\leq\frac12T$ they satisfy $|E_{m,n}(t)-E_{m,n}(T)|<\eta$ when
$|t-T|<\varepsilon_1$. For such a class either $E_{m,n}(T)=E_0$, or
$|E_{m,n}(T)-E_0|>3\eta$ by isolation, and then
$|E_{m,n}(t)-E_0|>2\eta$.

(ii) The windows $\mathcal W_\eta(E_0,s_0)$ and
$\mathcal W_{2\eta}(E_0,s_0)$ are bounded, open and invariant under the
reflections. A boundary point has spin $s_0\pm\frac12$, or it has
integer spin $s_0$ and squared norm $E_0\pm\eta$, respectively
$E_0\pm2\eta$; by isolation and the integrality of the spins of
$\sigma(R,T)$, the boundaries do not meet $\supp\sigma(R,T)$. Both
windows contain the same $N_0$ states of $\sigma(R,T)$, and
Corollary~\ref{cor:cluster-stabilization} gives the claim.
\end{proof}

\begin{remark}\label{rem:col-parity}
The parity hypothesis (iv) of Definition~\ref{def:admissible} is not
used in this section. The only symmetries used are the two reflections
$P\mapsto-P$ and $Q\mapsto-Q$, under which $\rho_a$ and $\mu_a$ are
invariant by construction. In particular the spaces of
Section~\ref{subsec:col-projection} are defined by evenness alone, and
clusters of opposite spins are treated independently.
\end{remark}

\subsection{A quantitative projection onto the invariant distributions}
\label{subsec:col-projection}

Corollary~\ref{cor:rig-grid-invariants} describes the even tempered
distributions supported in $\Gamma$ that are invariant under $\mathbb S$
and $\mathcal C$. We need a stable version: a distribution on $\Gamma$
that is exactly invariant under $\mathcal C$ and almost invariant under
$\mathbb S$, as measured by finitely many tests per unit area in a
window of logarithmic size, is close to an invariant one on every fixed
compact set. In this subsection $d\geq1$ is an arbitrary integer and
$\Gamma$, $\mathsf b_1$, $\mathsf b_2$ are given by
\eqref{eq:col-grid}; $\mathsf T$ and $\mathsf U$ denote distributions.

\paragraph{Polynomial combs.}
Let $q\geq1$ be an integer. Let $\mathsf W_q$ be the space of
distributions
\begin{equation}\label{eq:col-comb}
 \mathsf U=\sum_{\mathfrak c\in\Gamma/\Gamma^\vee}\ \sum_{|\alpha|\leq q}\
 \sum_{z\in\mathfrak c}p_{\mathfrak c,\alpha}(z)\,\partial^\alpha\delta_z
\end{equation}
that are even, where each $p_{\mathfrak c,\alpha}$ is a polynomial on
$\RR^2$ of degree at most $q$ in each of the light-cone coordinates $u$
and $v$. Here $\partial^\alpha=\partial_P^{\alpha_1}\partial_Q^{\alpha_2}$
as in Section~\ref{sec:rigidity}. A polynomial is determined by its
values on a coset of $\Gamma^\vee$, so the polynomials in
\eqref{eq:col-comb} are determined by $\mathsf U$, and $\mathsf W_q$ is
a finite-dimensional space of tempered distributions of local order at
most $q$ supported in $\Gamma$. We write
$c^{\mathsf U}_\alpha(z)=p_{\mathfrak c,\alpha}(z)$, $z\in\mathfrak c$,
for the coefficients of $\mathsf U$ in \eqref{eq:rig-local-form}, fix a
norm $\|\cdot\|$ on $\mathsf W_q$, and put
\[
 \mathsf V_q=\{\mathsf U\in\mathsf W_q:\ \mathbb S\mathsf U=\mathsf U,\
 \mathcal C\mathsf U=\mathsf U\}.
\]
Neither $\mathbb S$ nor $\mathcal C$ maps $\mathsf W_q$ into itself.

\begin{lemma}[The invariant subspace]\label{lem:col-invariant-space}
The space $\mathsf V_q$ is the space of all even tempered distributions
of local order at most $q$ that are supported in $\Gamma$ and invariant
under $\mathbb S$ and $\mathcal C$. It has the basis
\eqref{eq:rig-grid-basis},
\[
 (r\partial_r)^j\rhoF_r,\qquad r\in\mathcal R_d^+,\quad0\leq j\leq q,\quad
 j\ \text{even if}\ r=1 .
\]
\end{lemma}
\begin{proof}
Every element of $\mathsf V_q$ is an even tempered distribution of local
order at most $q$, supported in $\Gamma=d^{-1}\Lambda_1$ and invariant,
so by Corollary~\ref{cor:rig-grid-invariants} it is a combination of the
displayed distributions, which are linearly independent. It remains to
show that each of them belongs to $\mathsf W_q$; it is even and
invariant by the same corollary. By \eqref{eq:rig-radius-derivative} it
suffices to show that $\mathcal K^je_r$ has the form \eqref{eq:col-comb}
for $r\in\mathcal R_d$ and $j\leq q$. The lattice $\Lambda_r$ is
contained in $\Gamma$ by Lemma~\ref{lem:grid-circles}, and it contains
$\Gamma^\vee$: for $r=k/d$ with $k\mid d^2$ we have
$[d,0]=[(d^2/k)\,r,0]$ and $[0,d]=[0,k/r]$. Hence $\Lambda_r$ is a union
of cosets of $\Gamma^\vee$. As operators on distributions,
$\mathcal K=u\partial_u-v\partial_v=\partial_u\circ u-\partial_v\circ v$,
and by induction on $j$, using
$u\circ\partial_u^i=\partial_u^i\circ u-i\,\partial_u^{i-1}$ and the
same relation for $v$, the operator $\mathcal K^j$ is a combination of
operators $\partial_u^{i}\partial_v^{l}\circ u^{i'}v^{l'}$ with
$i+l\leq j$, $i'\leq j$ and $l'\leq j$. Since $\partial_u$ and
$\partial_v$ are combinations of $\partial_P$ and $\partial_Q$,
\eqref{eq:rig-normal-action} shows that $\mathcal K^je_r$ is of the form
\eqref{eq:col-comb} with polynomials of degree at most $j\leq q$ in each
of $u$ and $v$.
\end{proof}

Thus $\mathsf V_q$ does not depend on the choice of the comb space
beyond its order: it consists of radius-derivative jets, of order at
most $q$, of the circle measures of \emph{all} radii in
$\mathcal R_d^+$, the self-dual radius included.

\begin{lemma}[A finite-dimensional projection]
\label{lem:col-finite-projection}
Let $q\geq1$. There are a finite family $\mathcal F_q$ of functions of
the form $X^\gamma e^{-2\pi|X|^2}$, a linear projection $\Pi_q$ of
$\mathsf W_q$ onto $\mathsf V_q$, and a constant $C$, all depending only
on $d$, $q$ and the norm, such that for every $\mathsf U\in\mathsf W_q$
\begin{equation}\label{eq:col-finite-projection}
 \|\mathsf U-\Pi_q\mathsf U\|\leq C\max_{f\in\mathcal F_q}
 \Bigl(\bigl|\langle(\mathbb S-I)\mathsf U,f\rangle\bigr|
 +\bigl|\langle(\mathcal C-I)\mathsf U,f\rangle\bigr|\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal D$ be the linear span of the functions
$X^\gamma e^{-2\pi|X|^2}$, $\gamma\in\NN^2$. It is the span of the
Hermite functions and is dense in the Schwartz space. We claim that for
every finite-dimensional subspace $\mathsf Y$ of the space of tempered
distributions there are finitely many monomial functions
$f_1,\dots,f_k\in\mathcal D$ such that
$\mathsf U\mapsto(\langle\mathsf U,f_i\rangle)_{i\leq k}$ is injective on
$\mathsf Y$. Indeed, the image of the linear map from $\mathcal D$ to
the dual space $\mathsf Y^*$, $f\mapsto\langle\,\cdot\,,f\rangle$, is a
subspace of $\mathsf Y^*$. If it were a proper subspace, some nonzero
$\mathsf U\in\mathsf Y$ would satisfy $\langle\mathsf U,f\rangle=0$ for
all $f\in\mathcal D$, and hence, by density and continuity,
$\mathsf U=0$. So the map is onto, and finitely many of the spanning
monomial functions are mapped onto a spanning set of $\mathsf Y^*$.

Apply the claim to the finite-dimensional spaces
$(\mathbb S-I)\mathsf W_q$ and $(\mathcal C-I)\mathsf W_q$, and let
$\mathcal F_q$ be the union of the two families obtained. The linear
map
\[
 \mathfrak D:\mathsf W_q\to\CC^{\mathcal F_q}\times\CC^{\mathcal F_q},\qquad
 \mathfrak D\mathsf U=\Bigl(\langle(\mathbb S-I)\mathsf U,f\rangle,\
 \langle(\mathcal C-I)\mathsf U,f\rangle\Bigr)_{f\in\mathcal F_q}
\]
then has kernel exactly $\mathsf V_q$. Choose a complement
$\mathsf W_q=\mathsf V_q\oplus\mathsf Y_q$ and let $\Pi_q$ be the
projection along $\mathsf Y_q$. The map $\mathfrak D$ is injective on
the finite-dimensional space $\mathsf Y_q$, so
$\|\mathsf Y\|\leq C\|\mathfrak D\mathsf Y\|_\infty$ for
$\mathsf Y\in\mathsf Y_q$. Applying this to
$\mathsf U-\Pi_q\mathsf U\in\mathsf Y_q$ and using
$\mathfrak D\Pi_q\mathsf U=0$ gives \eqref{eq:col-finite-projection}.
\end{proof}

The lemma bounds the distance to the whole invariant subspace, and not
only a linear functional that vanishes on it. The constant is not
explicit.

\paragraph{Probes.}
For $y\in\Gamma$ and $\beta\in\mathcal A_q$ let $\psi_{y,\beta}$ be the
function $\psi$ of Lemma~\ref{lem:rig-cardinal-tests} for the single
coset $\mathfrak c_1=\Gamma$, written with $x_1=0$ and the forms
$\ell_{1,1}(X)=du$, $\ell_{1,2}(X)=dv$, for the point $y$, the order $q$
and the index $\beta$. Thus $\psi_{y,\beta}=\mathsf t\,\psi_0$ with
\[
 \psi_0(X)=e^{-2\pi|X-y|^2}\Bigl[\sinc\bigl(\pi d(u-u_y)\bigr)
 \sinc\bigl(\pi d(v-v_y)\bigr)\Bigr]^{q+1}
\]
and $\mathsf t$ the Taylor polynomial of degree $q$ at $y$ of
$(-1)^{|\beta|}(X-y)^\beta/(\beta!\,\psi_0(X))$. This construction
depends on $X$ and $y$ only through $X-y$, so
\begin{equation}\label{eq:col-probe-translate}
 \psi_{y,\beta}(X)=\psi_{0,\beta}(X-y),\qquad y\in\Gamma .
\end{equation}
By Lemma~\ref{lem:rig-cardinal-tests}, $\psi_{0,\beta}$ is a finite sum
of functions $\mathfrak m[p,z]$ as in Lemma~\ref{lem:rig-mixture-family},
and for every tempered distribution $\mathsf U$ supported in $\Gamma$
and of local order at most $q$,
\begin{equation}\label{eq:col-probe-extraction}
 \langle\mathsf U,\psi_{y,\beta}\rangle
 =\text{the coefficient of }\partial^\beta\delta_y\text{ in }\mathsf U .
\end{equation}
With the characters $\chi_w(X)=e^{2\pi iB(w,X)}$ of
Section~\ref{subsec:rig-conventions} put
\begin{equation}\label{eq:col-probes}
 \begin{gathered}
 \omega_\iota=(\chi_{\mathsf b_\iota}-1)^{q+1}\quad(\iota=1,2),\\
 \mathcal P_q(\varrho)=\bigl\{\omega_\iota\,\mathbb S\psi_{y,\beta}:\
 \iota\in\{1,2\},\ \beta\in\mathcal A_q,\ y\in\Gamma,\
 |u_y|,|v_y|\leq\varrho\bigr\}.
 \end{gathered}
\end{equation}
Since $\chi_{\mathsf b_1}(X)=e^{2\pi idv}$ and
$\chi_{\mathsf b_2}(X)=e^{2\pi idu}$, the function $\omega_\iota$
vanishes to order $q+1$ at every point of $\Gamma$.

\begin{proposition}[Quantitative grid projection]
\label{prop:grid-projection}
Let $d,q\geq1$ be integers, let $A_0\geq0$ and $A_1>0$, and put
$D_0=4A_1/\pi$. Let $\mathcal F_q$ and $\Pi_q$ be as in
Lemma~\ref{lem:col-finite-projection}. For every compact set
$K\subset\RR^2$ there is a constant $C_K$, depending only on $d$, $q$,
$A_0$, $A_1$ and $K$, with the following property. Let $0<b<e^{-1}$,
$H=\log(1/b)$, $C_0<\infty$ and $\varepsilon\geq0$, and let
\[
 \mathsf T=\sum_{z\in\Gamma}\sum_{|\alpha|\leq q}c_\alpha(z)\,
 \partial^\alpha\delta_z
\]
be a distribution such that
\begin{enumerate}[(i)]
\item $|c_\alpha(z)|\leq C_0(1+|z|)^{A_0}$ for all $z\in\Gamma$ and
 $|\alpha|\leq q$;
\item $\mathsf T$ is even and $\mathcal C\mathsf T=\mathsf T$;
\item $|\langle(\mathbb S-I)\mathsf T,f\rangle|\leq\varepsilon$ for
 every $f\in\mathcal F_q$ and every
 $f\in\mathcal P_q\bigl(\sqrt{D_0H}+(q+3)d\bigr)$.
\end{enumerate}
Then there is $\mathsf V\in\mathsf V_q$ such that
\begin{equation}\label{eq:col-grid-projection}
 \max_{z\in\Gamma\cap K}\ \max_{|\alpha|\leq q}
 \bigl|c_\alpha(z)-c^{\mathsf V}_\alpha(z)\bigr|
 \leq C_K\Bigl(\varepsilon\,(1+H)^{q+1}+C_0\,b^{A_1}\Bigr).
\end{equation}
The maximum includes the coefficients of order zero.
\end{proposition}

No reference measure is subtracted from $\mathsf T$, the coefficients of
$\mathsf T$ need not be small anywhere, and the number $D_0$, which
fixes the window of the probes, depends only on $A_1$.

\begin{proof}
Constants called $C$ depend only on $d$, $q$, $A_0$ and $A_1$. By (i),
$\mathsf T$ is a tempered distribution of local order at most $q$
supported in $\Gamma$.

\emph{Step 1: differences.} Let
$\mathsf D_\iota=(\tau_{\mathsf b_\iota}-I)^{q+1}$. Since
$\tau_w\delta_x=\delta_{x-w}$, the distribution $\mathsf D_\iota\mathsf T$
is supported in $\Gamma$, has local order at most $q$, and its
coefficient at $\partial^\beta\delta_y$ is the forward difference
\begin{equation}\label{eq:col-forward-difference}
 (\Delta_\iota^{q+1}c_\beta)(y)=\sum_{k=0}^{q+1}(-1)^{q+1-k}
 \binom{q+1}k\,c_\beta(y+k\mathsf b_\iota).
\end{equation}
By \eqref{eq:rig-intertwine},
$\mathsf D_\iota=\mathbb S\,\omega_\iota\,\mathbb S^{-1}$. As
$\mathsf T$ is even, $\mathbb S^{-1}\mathsf T=\mathbb S\mathsf T$, and
$\omega_\iota\mathsf T=0$ by Lemma~\ref{lem:rig-local-pairing}(ii).
Hence, by \eqref{eq:col-probe-extraction},
\[
 (\Delta_\iota^{q+1}c_\beta)(y)
 =\langle\mathsf D_\iota\mathsf T,\psi_{y,\beta}\rangle
 =\bigl\langle\omega_\iota\,\mathbb S\mathsf T,\mathbb S\psi_{y,\beta}
 \bigr\rangle
 =\bigl\langle(\mathbb S-I)\mathsf T,\,
 \omega_\iota\,\mathbb S\psi_{y,\beta}\bigr\rangle ,
\]
and by (iii)
\begin{equation}\label{eq:col-small-differences}
 \bigl|(\Delta_\iota^{q+1}c_\beta)(y)\bigr|\leq\varepsilon\qquad
 \text{for }y\in\Gamma,\ |u_y|,|v_y|\leq\sqrt{D_0H}+(q+3)d,\
 \iota\in\{1,2\},\ |\beta|\leq q .
\end{equation}

\emph{Step 2: interpolation in one variable.} Let $N'\geq q$ be an
integer, let $c$ be a function on $\{-N',\dots,N'\}$ whose forward
differences satisfy $|\Delta^{q+1}c(i)|\leq\varepsilon$ for
$-N'\leq i\leq N'-q-1$, and let $\mathsf p$ be the polynomial of
degree at most $q$ with $\mathsf p(i)=c(i)$ for $0\leq i\leq q$. Then
\begin{equation}\label{eq:col-newton-one}
 |c(i)-\mathsf p(i)|\leq\varepsilon\,(q+|i|)^{q+1}\qquad(|i|\leq N').
\end{equation}
To see this, let $e=c-\mathsf p$, so that $e(0)=\dots=e(q)=0$ and
$\Delta^{q+1}e=\Delta^{q+1}c$. We show $|e(i)|\leq\varepsilon\binom i{q+1}$
for $0\leq i\leq N'$ by induction on $q\geq0$. For $q=0$,
$e(i)=\sum_{l<i}\Delta e(l)$ and $e(0)=0$. For $q\geq1$ the function
$\Delta e$ vanishes at $0,\dots,q-1$ and its differences of order $q$
are bounded by $\varepsilon$, so $|\Delta e(l)|\leq\varepsilon\binom lq$
by the induction hypothesis, and
$|e(i)|\leq\varepsilon\sum_{l<i}\binom lq=\varepsilon\binom i{q+1}$.
Only the differences $\Delta^{q+1}c(l)$ with $0\leq l\leq i-q-1$ are
used. For negative $i$ apply this to $\check e(i)=e(q-i)$, which
vanishes at $0,\dots,q$ and satisfies
$\Delta^{q+1}\check e(i)=(-1)^{q+1}\Delta^{q+1}e(-i-1)$; this gives
$|e(i)|\leq\varepsilon\binom{q-i}{q+1}$ for $-N'\leq i<0$ and uses the
differences at $i,\dots,-1$. Finally
$\binom{q+|i|}{q+1}\leq(q+|i|)^{q+1}$.

\emph{Step 3: interpolation on a coset.} Put
\[
 N'=\bigl\lceil\sqrt{D_0H}/d\bigr\rceil+q+1,\qquad
 \mathsf Q_H=\bigl\{[u,v]:|u|,|v|\leq\sqrt{D_0H}\bigr\}.
\]
Fix a coset $\mathfrak c$ of $\Gamma^\vee$ in $\Gamma$, let
$z_{\mathfrak c}$ be its point with $u,v\in[0,d)$, fix $\alpha$, and let
$c(n_1,n_2)=c_\alpha(z_{\mathfrak c}+n_1\mathsf b_1+n_2\mathsf b_2)$. The
point $z_{\mathfrak c}+n_1\mathsf b_1+n_2\mathsf b_2$ has light-cone
coordinates $u_{z_{\mathfrak c}}+n_1d$ and $v_{z_{\mathfrak c}}+n_2d$. If
it lies in $\mathsf Q_H$, then $|n_1|,|n_2|\leq N'$; and if
$|n_1|,|n_2|\leq N'$, its coordinates are bounded by
$d(N'+1)\leq\sqrt{D_0H}+(q+3)d$. By \eqref{eq:col-small-differences},
the differences of order $q+1$ of $c$ in each of the two variables are
therefore bounded by $\varepsilon$ whenever their stencil lies in
$\{-N',\dots,N'\}^2$. Let $p(n_1,n_2)$ be the polynomial of degree at
most $q$ in each variable with $p=c$ on $\{0,\dots,q\}^2$, and let
$\ell_0,\dots,\ell_q$ be the Lagrange polynomials of the nodes
$0,\dots,q$; they satisfy $|\ell_k(i)|\leq(q+|i|)^q$ for integers $i$,
because the denominators $\prod_{l\neq k}|k-l|$ are at least one. For
$0\leq k\leq q$ the function $p(\cdot,k)$ is the interpolating
polynomial of $c(\cdot,k)$, so \eqref{eq:col-newton-one} gives
$|c(n_1,k)-p(n_1,k)|\leq\varepsilon(q+|n_1|)^{q+1}$. For fixed $n_1$ the
interpolating polynomial of $c(n_1,\cdot)$ is
$\sum_k\ell_k(n_2)c(n_1,k)$, and $p(n_1,n_2)=\sum_k\ell_k(n_2)p(n_1,k)$.
Hence, for $|n_1|,|n_2|\leq N'$,
\begin{equation}\label{eq:col-newton-two}
\begin{aligned}
 |c(n_1,n_2)-p(n_1,n_2)|
 &\leq\varepsilon(q+|n_2|)^{q+1}
 +\sum_{k=0}^q|\ell_k(n_2)|\,\varepsilon\,(q+|n_1|)^{q+1}\\
 &\leq(q+2)\,(q+N')^{2q+1}\,\varepsilon\leq C\,(1+H)^{q+1}\varepsilon .
\end{aligned}
\end{equation}
Moreover, by (i) the $(q+1)^2$ initial values are bounded by $CC_0$, so
\begin{equation}\label{eq:col-comb-bound}
 |p(n_1,n_2)|\leq\sum_{i,k}|\ell_i(n_1)||\ell_k(n_2)||c(i,k)|
 \leq C\,C_0\,(q+|n_1|)^q(q+|n_2|)^q .
\end{equation}
Let $p_{\mathfrak c,\alpha}$ be the polynomial on $\RR^2$ with
$p_{\mathfrak c,\alpha}(z_{\mathfrak c}+n_1\mathsf b_1+n_2\mathsf b_2)
=p(n_1,n_2)$; it has degree at most $q$ in each of $u$ and $v$.

\emph{Step 4: a comb close to $\mathsf T$.} Let $\mathsf U^\circ$ be
the distribution \eqref{eq:col-comb} formed with the polynomials
$p_{\mathfrak c,\alpha}$ of Step~3, and let
$\widetilde{\mathsf U}=\frac14\sum_{\mathsf g}\mathsf g_*\mathsf U^\circ$
be its average over the group of the four maps
$(P,Q)\mapsto(\pm P,\pm Q)$. Each of these maps preserves $\Gamma$ and
$\Gamma^\vee$, maps $\partial^\alpha\delta_z$ to
$\pm\partial^\alpha\delta_{\mathsf gz}$, and permutes the light-cone
coordinates up to signs; hence $\mathsf g_*\mathsf U^\circ$ is again of
the form \eqref{eq:col-comb}, and
$\widetilde{\mathsf U}\in\mathsf W_q$. Since $\mathsf T$ is even,
$\mathsf T-\widetilde{\mathsf U}
=\frac14\sum_{\mathsf g}\mathsf g_*(\mathsf T-\mathsf U^\circ)$, and the
square $\mathsf Q_H$ is invariant under the four maps. Writing
$\tilde c_\alpha$ for the coefficients of $\widetilde{\mathsf U}$, we
obtain from \eqref{eq:col-newton-two} and \eqref{eq:col-comb-bound}
\begin{equation}\label{eq:col-comb-close}
 |c_\alpha(z)-\tilde c_\alpha(z)|\leq C(1+H)^{q+1}\varepsilon\quad
 (z\in\Gamma\cap\mathsf Q_H),\qquad
 |\tilde c_\alpha(z)|\leq C\,C_0\,(1+|z|)^{2q}\quad(z\in\Gamma).
\end{equation}

\emph{Step 5: the defects of $\widetilde{\mathsf U}$.} Let
$G$ be one of the functions $f$, $\mathbb Sf$,
$(e^{2\pi i(P^2-Q^2)}-1)f$ with $f\in\mathcal F_q$. Each of them is a
polynomial times $e^{-2\pi|X|^2}$, times a function all of whose
derivatives are polynomially bounded on $\RR^2$; for $\mathbb Sf$ this
follows from Lemma~\ref{lem:rig-mixture-family}(ii) with $z=0$. Hence
$|\partial^\alpha G(X)|\leq Ce^{-\pi|X|^2}$ for real $X$ and
$|\alpha|\leq q$. The pairing of the tempered distribution
$\mathsf T-\widetilde{\mathsf U}$ with $G$ is the absolutely
convergent sum of the terms
$(-1)^{|\alpha|}(c_\alpha-\tilde c_\alpha)(z)\,\partial^\alpha G(z)$.
A point $z\in\Gamma\setminus\mathsf Q_H$ has
$|z|^2=\frac12(u_z^2+v_z^2)>\frac12D_0H$, hence
$e^{-\pi|z|^2}\leq e^{-\pi D_0H/4}e^{-\pi|z|^2/2}=b^{A_1}e^{-\pi|z|^2/2}$.
By (i) and \eqref{eq:col-comb-close},
\begin{equation}\label{eq:col-defect-transfer}
\begin{aligned}
 \bigl|\langle\mathsf T-\widetilde{\mathsf U},G\rangle\bigr|
 &\leq C(1+H)^{q+1}\varepsilon\sum_{z\in\Gamma}e^{-\pi|z|^2}
 +C\,C_0\,b^{A_1}\sum_{z\in\Gamma}(1+|z|)^{A_0+2q}e^{-\pi|z|^2/2}\\
 &\leq C\bigl((1+H)^{q+1}\varepsilon+C_0\,b^{A_1}\bigr)=:\varepsilon' .
\end{aligned}
\end{equation}
For $f\in\mathcal F_q$ we have
$\langle(\mathbb S-I)\widetilde{\mathsf U},f\rangle
=\langle(\mathbb S-I)\mathsf T,f\rangle
-\langle\mathsf T-\widetilde{\mathsf U},\mathbb Sf-f\rangle$ and, by
(ii),
$\langle(\mathcal C-I)\widetilde{\mathsf U},f\rangle
=-\langle\mathsf T-\widetilde{\mathsf U},(e^{2\pi i(P^2-Q^2)}-1)f\rangle$.
By (iii) and \eqref{eq:col-defect-transfer} both are at most
$\varepsilon+2\varepsilon'$ in modulus.

\emph{Step 6: projection.} Put
$\mathsf V=\Pi_q\widetilde{\mathsf U}\in\mathsf V_q$. By
\eqref{eq:col-finite-projection},
$\|\widetilde{\mathsf U}-\mathsf V\|\leq C(\varepsilon+\varepsilon')$.
For fixed $z\in\Gamma$ and $\alpha$ the coefficient
$\mathsf U\mapsto c^{\mathsf U}_\alpha(z)$ is a linear functional on the
finite-dimensional space $\mathsf W_q$, so
$|\tilde c_\alpha(z)-c^{\mathsf V}_\alpha(z)|
\leq C_K'(\varepsilon+\varepsilon')$ for the finitely many
$z\in\Gamma\cap K$. If $K\subset\mathsf Q_H$, the first bound of
\eqref{eq:col-comb-close} gives \eqref{eq:col-grid-projection}. If
$K\not\subset\mathsf Q_H$, then $b$ is bounded below by a positive
number $b_K$ depending on $K$ and $D_0$, and (i) and the second bound of
\eqref{eq:col-comb-close} give
$|c_\alpha(z)-\tilde c_\alpha(z)|\leq C_K''C_0
\leq C_K''b_K^{-A_1}C_0\,b^{A_1}$ on $K$.
\end{proof}

\subsection{The reconstruction operator}
\label{subsec:col-reconstruction}

We now construct a linear operator, fixed once $g$ is given, which
recovers every element of every space $\mathsf V_q$ from finitely many
of its local coefficients, and which sends the Fock measure of a
partition function to a positive combination of at most four circle
measures. The grid is again \eqref{eq:col-grid} with the integer $d$ of
\eqref{eq:ker-grid-denominator}.

Fix a prime $\mathfrak p>d^2$ and put
\[
 \mathsf E(t)=E_{1,\mathfrak p}(t)=\tfrac12\bigl(t^2+\mathfrak p^2/t^2\bigr),
 \qquad\mathsf E(1/t)=E_{\mathfrak p,1}(t).
\]
Since $\mathsf E'(t)=t-\mathfrak p^2/t^3<0$ for $0<t<\sqrt{\mathfrak p}$,
the function $\mathsf E$ maps $(0,\sqrt{\mathfrak p})$ diffeomorphically
onto $(\mathfrak p,\infty)$; we write
$\mathsf E^{-1}:(\mathfrak p,\infty)\to(0,\sqrt{\mathfrak p})$ for the
inverse of this restriction. The classes with $mn=\mathfrak p$ are those
of $(1,\mathfrak p)$ and $(\mathfrak p,1)$. By
Lemma~\ref{lem:col-states}(i), for every $t>0$,
\begin{equation}\label{eq:col-private-states}
 \parbox{0.82\linewidth}{the family of\/ $\frac12\rhoF_t-\frac12\delta_0$
 has exactly two states of spin $\mathfrak p$; their dimensions are
 $\mathsf E(t)$ and $\mathsf E(1/t)$.}
\end{equation}
The radii of $\mathcal R_d$ lie in
$[1/d,d]\subset(\mathfrak p^{-1/2},\mathfrak p^{1/2})$, so the numbers
$\mathsf E(r)$, $r\in\mathcal R_d$, are distinct and greater than
$\mathfrak p$; let $g_0>0$ be the smallest distance between two of them.
Choose $\eta_*\in(0,1]$ such that
\begin{enumerate}[(a)]
\item $8\eta_*\leq g_0$ and $\mathsf E(d)-2\eta_*>\mathfrak p$;
\item for every $r\in\mathcal R_d^+$ with $r>1$ and every $E$ with
 $|E-\mathsf E(r)|\leq2\eta_*$ we have
 $\bigl|\mathsf E\bigl(1/\mathsf E^{-1}(E)\bigr)-\mathsf E(1/r)\bigr|
 \leq\frac12g_0$.
\end{enumerate}
Condition (b) holds for small $\eta_*$ by continuity. For
$r\in\mathcal R_d^+$ put
\[
 \vartheta_r(E)=\vartheta\Bigl(\frac{E-\mathsf E(r)}{\eta_*}\Bigr),\qquad
 \mathsf c_r=\begin{cases}\frac12,&r>1,\\[2pt]\frac14,&r=1.\end{cases}
\]
By (a) the supports of the functions $\vartheta_r$ are pairwise
disjoint and contained in $(\mathfrak p,\infty)$. For a weight test
$\phi$ let $\mathsf f_\phi(t)=\langle\rhoF_t,\phi\rangle$, $t>0$, and
define
\begin{equation}\label{eq:col-reconstruction}
 (P_*'\phi)(X)=\vartheta^{\rm sp}\bigl(P^2-Q^2-\mathfrak p\bigr)\,
 G_\phi\bigl(|X|^2\bigr),\qquad
 G_\phi(E)=\sum_{r\in\mathcal R_d^+}\mathsf c_r\,\vartheta_r(E)\,
 \mathsf f_\phi\bigl(\mathsf E^{-1}(E)\bigr),
\end{equation}
where the term with index $r$ is zero outside the support of
$\vartheta_r$. For a distribution $\mathsf U$ on $\RR^2$ we define
$P_*\mathsf U$ on weight tests by
$\langle P_*\mathsf U,\phi\rangle=\langle\mathsf U,P_*'\phi\rangle$.
The clusters of spin $\mathfrak p$ and dimension $\mathsf E(r)$ are the
\emph{private clusters}; there is one for every radius of
$\mathcal R_d^+$, whether or not it occurs in a limit.

\begin{lemma}[The reconstruction operator]
\label{lem:reconstruction-operator}
The map $P_*'$ is linear, depends only on $g$, and has the following
properties.
\begin{enumerate}[(i)]
\item $P_*'\phi$ is a weight test for every weight test $\phi$, and for
 every state $(\Delta,s)$ with weights $(h,\bar h)$
 \begin{equation}\label{eq:col-reconstruction-pairing}
 \bigl\langle A_h\otimes A_{\bar h},P_*'\phi\bigr\rangle
 =\one_{\{s=\mathfrak p\}}\,G_\phi(\Delta).
 \end{equation}
\item $P_*\nu_{\vac}=0$.
\item For every $r\in\mathcal R_d^+$ there is an open interval
 $I_r\ni r$ such that $P_*\rhoF_t=\rhoF_t$ for $t\in I_r$, that is,
 $\langle\rhoF_t,P_*'\phi\rangle=\langle\rhoF_t,\phi\rangle$ for every
 weight test $\phi$.
\item $P_*\mathsf V=\mathsf V$ for every $q\geq1$ and every
 $\mathsf V\in\mathsf V_q$.
\item Let an admissible sequence of gap $g$ converge to
 $\sigma(R_1,R_2)$ with half-integers $R_1,R_2$, and for
 $r\in\mathcal R_d^+$ put
 \[
 n_r=\#\{i\in\{1,2\}:R_i=r\}\cdot\bigl(1+\one_{\{r=1\}}\bigr).
 \]
 For all sufficiently small $a$ in the sequence and every
 $r\in\mathcal R_d^+$, exactly $n_r$ states of $\rho_a$ have spin
 $\mathfrak p$ and dimension in
 $(\mathsf E(r)-2\eta_*,\mathsf E(r)+2\eta_*)$; their dimensions
 $\Delta_{r,1}\leq\dots\leq\Delta_{r,n_r}$ lie in
 $(\mathsf E(r)-\eta_*,\mathsf E(r)+\eta_*)$, the radii
 $t_{r,i}=\mathsf E^{-1}(\Delta_{r,i})$ converge to $r$, and
 \begin{equation}\label{eq:col-reconstructed-measure}
 P_*\mu_a=\sum_{r\in\mathcal R_d^+}\mathsf c_r\sum_{i=1}^{n_r}
 \rhoF_{t_{r,i}},\qquad
 \sum_rn_r\leq4,\qquad\sum_r\mathsf c_rn_r=1 .
 \end{equation}
\end{enumerate}
\end{lemma}

In (v) only the radii $r\in\{R_1,R_2\}$ have $n_r\neq0$. The private
clusters of all other radii of $\mathcal R_d^+$ are needed for (iv), and
they are empty for small $a$.

\begin{proof}
(i) We have $\mathsf f_\phi(t)=\frac12\sum_{m,n}\bigl(\phi([mt,n/t])
+\phi([m/t,nt])\bigr)$. Since $\phi$ has compact support, for $t$ in a
compact subset of $(0,\infty)$ only finitely many terms are different
from zero, so $\mathsf f_\phi$ is smooth. Hence $G_\phi$ is smooth and
compactly supported on $\RR$, and $P_*'\phi$ is the weight test with
$\Theta(h,\bar h)=\vartheta^{\rm sp}(h-\bar h-\mathfrak p)\,
G_\phi(h+\bar h)$. Formula \eqref{eq:col-reconstruction-pairing} follows
as \eqref{eq:col-window-pairing}.

(ii) By \eqref{eq:physical-measures} the measure $\nu_{\vac}$ is a
combination of the state measures of $(0,0)$, $(1,\pm1)$ and $(2,0)$,
none of which has spin $\mathfrak p$.

(iii) By Lemma~\ref{lem:col-states}(i), \eqref{eq:col-private-states}
and \eqref{eq:col-reconstruction-pairing}, and since
$(P_*'\phi)(0)=0$,
\begin{equation}\label{eq:col-reconstruction-circle}
 \langle\rhoF_t,P_*'\phi\rangle
 =2\,G_\phi\bigl(\mathsf E(t)\bigr)+2\,G_\phi\bigl(\mathsf E(1/t)\bigr),
 \qquad t>0 .
\end{equation}
Let $r>1$ and
$I_r=\{t\in(0,\sqrt{\mathfrak p}):|\mathsf E(t)-\mathsf E(r)|<\eta_*\}$.
For $t\in I_r$ we have $\vartheta_r(\mathsf E(t))=1$,
$\vartheta_{r'}(\mathsf E(t))=0$ for $r'\neq r$, and
$\mathsf E^{-1}(\mathsf E(t))=t$, so
$G_\phi(\mathsf E(t))=\frac12\mathsf f_\phi(t)$. By (b),
$\mathsf E(1/t)$ is within $\frac12g_0$ of $\mathsf E(1/r)$. As
$1/r\in\mathcal R_d\setminus\mathcal R_d^+$, the number
$\mathsf E(1/r)$ is at distance at least $g_0$ from every
$\mathsf E(r')$, $r'\in\mathcal R_d^+$, so $\mathsf E(1/t)$ is at
distance at least $\frac12g_0\geq4\eta_*$ from them and
$G_\phi(\mathsf E(1/t))=0$. Thus
\eqref{eq:col-reconstruction-circle} equals $\mathsf f_\phi(t)$. For
$r=1$ let $I_1$ be the set of
$t\in(\mathfrak p^{-1/2},\mathfrak p^{1/2})$ with
$|\mathsf E(t)-\mathsf E(1)|<\eta_*$ and
$|\mathsf E(1/t)-\mathsf E(1)|<\eta_*$; it is an open interval
containing $1$. For $t\in I_1$ both $\mathsf E(t)$ and $\mathsf E(1/t)$
lie where $\vartheta_1=1$ and all other cutoffs vanish, and
$\mathsf E^{-1}(\mathsf E(t))=t$, $\mathsf E^{-1}(\mathsf E(1/t))=1/t$.
Hence \eqref{eq:col-reconstruction-circle} equals
$\frac12\mathsf f_\phi(t)+\frac12\mathsf f_\phi(1/t)=\mathsf f_\phi(t)$,
because $\rhoF_{1/t}=\rhoF_t$.

(iv) By Lemma~\ref{lem:col-invariant-space} it suffices to treat
$\mathsf V=(r\partial_r)^j\rhoF_r$ with $r\in\mathcal R_d^+$. By
Theorem~\ref{thm:circle-jets}(iii), $\mathsf V$ is the distribution
$f\mapsto(t\partial_t)^j\langle\rhoF_t,f\rangle|_{t=r}$ on Schwartz
functions, so we have for every weight test $\phi$
\[
 \langle\mathsf V,P_*'\phi\rangle
 =(t\partial_t)^j\langle\rhoF_t,P_*'\phi\rangle\big|_{t=r}
 =(t\partial_t)^j\langle\rhoF_t,\phi\rangle\big|_{t=r}
 =\langle\mathsf V,\phi\rangle ,
\]
since the two functions of $t$ coincide on the open interval $I_r$ by
(iii).

(v) By Lemma~\ref{lem:col-states}(ii) and
\eqref{eq:col-private-states}, the states of spin $\mathfrak p$ of
$\sigma(R_1,R_2)$ have the dimensions $\mathsf E(R_i)$ and
$\mathsf E(1/R_i)$, $i=1,2$. Since $1\leq R_i\leq R_{\max}$ by
Theorem~\ref{thm:classification}, all four radii belong to
$\mathcal R_d$.
By (a), such a state has dimension within $3\eta_*$ of $\mathsf E(r)$,
$r\in\mathcal R_d^+$, only if its radius equals $r$, in which case the
dimension is $\mathsf E(r)$; this happens for $R_i=r$, and for $1/R_i$
when $R_i=r=1$. Hence $\mathcal W_{\eta_*}(\mathsf E(r),\mathfrak p)$ is
isolated for $\mathfrak S(R_1,R_2)$ and contains $n_r$ of its states, and
Lemma~\ref{lem:col-windows}(ii) gives the statements about the states
of $\rho_a$; the convergence $t_{r,i}\to r$ follows from the continuity
of $\mathsf E^{-1}$. By (ii) and
\eqref{eq:col-reconstruction-pairing},
\[
 \langle\mu_a,P_*'\phi\rangle=\sum_{j:\,s_j=\mathfrak p}G_\phi(\Delta_j)
 =\sum_{r\in\mathcal R_d^+}\mathsf c_r\sum_{i=1}^{n_r}
 \mathsf f_\phi\bigl(\mathsf E^{-1}(\Delta_{r,i})\bigr),
\]
because a state of spin $\mathfrak p$ with
$\vartheta_r(\Delta_j)\neq0$ is one of the $n_r$ states above, for which
$\vartheta_r(\Delta_j)=1$. Finally
$\sum_rn_r=\sum_i(1+\one_{\{R_i=1\}})\leq4$ and
$\sum_r\mathsf c_rn_r=\sum_i\mathsf c_{R_i}(1+\one_{\{R_i=1\}})=1$.
\end{proof}

\subsection{The Taylor array of the spectrum and the normal form}
\label{subsec:col-normal-form}

We expand the spectrum of an admissible partition function to a finite
order about the grid points supplied by
Corollary~\ref{cor:four-scalar-localization}. The resulting distribution
satisfies the hypotheses of Proposition~\ref{prop:grid-projection}. The
estimates must be uniform for probes centred anywhere in a window of
radius of order $\sqrt{H_a}$, and for their Fourier transforms, which
oscillate with frequencies of that order. A Gaussian envelope centred
at the origin, as in Lemma~\ref{lem:weight-derivative-bound}, would lose
a factor exponential in $H_a$ for such functions. We therefore use the
following pointwise form of that lemma.

For real $x$ let $\mathsf J(x)\subset\CC$ be the set
$\{\tau\sqrt x:-1\leq\tau\leq1\}$ if $x\leq2$ and the set
$\{\pm\sqrt x\}$ if $x>2$, where $\sqrt x=i\sqrt{|x|}$ for $x<0$.

\begin{lemma}[Pointwise bounds for weight derivatives]
\label{lem:col-pointwise}
Let $F$ be an entire function on $\CC^2$ and $k\geq0$ an integer. For
all real $h,\bar h$ and all $i+l\leq k$,
\[
 \bigl|\partial_h^i\partial_{\bar h}^l\,\ev F(h,\bar h)\bigr|
 \leq C_k\,\max\bigl\{|\partial^\alpha F(P,Q)|:\ |\alpha|\leq2k,\
 P\in\mathsf J(h),\ Q\in\mathsf J(\bar h)\bigr\},
\]
where $C_k$ depends only on $k$.
\end{lemma}
\begin{proof}
First let $\phi$ be an entire function of one variable,
$\varphi(h)=\frac12(\phi(\sqrt h)+\phi(-\sqrt h))$ and $i\geq0$. We
claim that
$|\varphi^{(i)}(h)|\leq C_i\max\{|\phi^{(l)}(P)|:l\leq2i,\ P\in\mathsf J(h)\}$
for real $h$. For $i=0$ this is clear, since $\pm\sqrt h\in\mathsf J(h)$.
For $i\geq1$ and $h\leq2$ it follows from
\eqref{eq:sq-momentum-derivative}, in which the points $t\sqrt h$ lie in
$\mathsf J(h)$ and the weight $(1-t^2)^{i-1}/(4^i(i-1)!)$ has integral
at most one.
For $i\geq1$ and $h>2$ it follows from the second statement of
Lemma~\ref{lem:sq-momentum-derivative}, in which the coefficients
$h^{-(2i-l)/2}$ are at most one. Now fix a real $\bar h$ and let
$G(P)=\partial_{\bar h}^l\bigl[\frac12(F(P,\sqrt{\bar h})
+F(P,-\sqrt{\bar h}))\bigr]$, the derivative being taken in the
variable $\bar h$ of the even evaluation in $Q$. Then $G$ is entire,
$\partial_h^i\partial_{\bar h}^l\ev F(h,\bar h)$ is the $i$-th derivative
at $h$ of $\frac12(G(\sqrt h)+G(-\sqrt h))$, and $G^{(l')}(P)$ is the
same expression as $G(P)$ with $F$ replaced by $\partial_P^{l'}F$.
Applying the claim first in the variable $P$ and then, for each fixed
$P\in\mathsf J(h)$, in the variable $Q$ gives the lemma.
\end{proof}

\begin{lemma}[Jets and weight tests]\label{lem:col-jets}
Let $X=(P,Q)$ be a real point, $k\geq0$, and let
$\phi(P,Q)=\Theta(P^2,Q^2)$ be a weight test. With the distributions
$\Upsilon^{(k)}_X$ of \eqref{eq:rig-fixed-spin-jet},
\[
 \bigl\langle\Upsilon_X^{(k)},\phi\bigr\rangle
 =\frac{d^k}{d\zeta^k}\Big|_{\zeta=0}
 \Theta\bigl(P^2+\tfrac\zeta2,\,Q^2+\tfrac\zeta2\bigr).
\]
\end{lemma}
\begin{proof}
By \eqref{eq:rig-fixed-spin-jet} and the chain rule it suffices to show
that $\langle A_h^{(i)}\otimes A_{\bar h}^{(l)},\phi\rangle
=\partial_h^i\partial_{\bar h}^l\Theta(h,\bar h)$ for $h,\bar h\geq0$,
and for this it suffices to show that
$\langle A_h^{(i)},\phi_1\rangle=\theta^{(i)}(h)$ for $h\geq0$, when
$\theta$ is smooth on $\RR$ and $\phi_1(P)=\theta(P^2)$. For $h>0$ this
is the definition of $A_h^{(i)}$, because
$\langle A_h,\phi_1\rangle=\theta(h)$. For $h=0$, Taylor's formula for
$\theta$ at $0$ gives
$\phi_1(P)=\sum_{l\leq i}\theta^{(l)}(0)P^{2l}/l!+O(P^{2i+2})$, hence
$\phi_1^{(2i)}(0)=\frac{(2i)!}{i!}\theta^{(i)}(0)$, and
$A_0^{(i)}=\frac{i!}{(2i)!}\delta_0^{(2i)}$.
\end{proof}

\paragraph{The Taylor array.}
Let $Z$ be an admissible partition function of gap $g$ at $c=1+12a$,
let $n\geq1$ be an integer and $M>0$, and suppose that
$a<a_M$, the threshold of Corollary~\ref{cor:four-scalar-localization}.
For every state with $\Delta_j\leq MH_a$ let $x_j=(P_j,Q_j)\in\Gamma$ be
the grid point $[m/d,n'/d]$ which that corollary associates with the
physical point $(\sqrt{h_j},\sqrt{\bar h_j})$, and put
\begin{equation}\label{eq:col-association}
 \zeta_j=\Delta_j-|x_j|^2;\qquad\text{thus}\qquad
 P_j^2-Q_j^2=s_j,\qquad|\zeta_j|\leq C_M\,b_aH_a^{3/2}.
\end{equation}
The \emph{Taylor array of order $n$} is the distribution
\begin{equation}\label{eq:col-array}
 \mathsf T_a=\nu_{\vac}+\sum_{j:\,\Delta_j\leq MH_a}\ \sum_{l=0}^n
 \frac{\zeta_j^l}{l!}\,\Upsilon^{(l)}_{x_j}.
\end{equation}
It differs from the distribution of
Lemma~\ref{lem:rig-taylor-distribution} in that the expansion is about
the physical weights: the central shift is not included in $\zeta_j$,
and the vacuum is the physical measure $\nu_{\vac}$. The terms with
$l=0$ are the state measures of the states $(|x_j|^2,s_j)$, so the
coefficients of order zero of $\mathsf T_a$ count the states associated
with each grid point; no comparison measure is subtracted.

\begin{lemma}[The Taylor array]\label{lem:col-array}
Let $n\geq1$, $q=2n$ and $D_0>0$, and let
\begin{equation}\label{eq:col-M-condition}
 M\geq\max\Bigl\{8D_0+8(2q+4)^2d^2+1,\ \frac{8(n+3)}\pi\Bigr\}.
\end{equation}
There are $a_0>0$ and $C<\infty$, depending only on $g$, $n$, $D_0$ and
$M$, such that for every admissible partition function of gap $g$ at
$c=1+12a$ with $0<a<a_0$ the Taylor array \eqref{eq:col-array} has the
following properties, where $b=b_a$ and $H=H_a$.
\begin{enumerate}[(i)]
\item $\mathsf T_a$ is an even distribution with finite support
 contained in $\Gamma$, of local order at most $q$, and
 $\mathcal C\mathsf T_a=\mathsf T_a$.
\item Its coefficients satisfy $|c_\alpha(z)|\leq C_0(1+|z|)^2$ for
 $z\in\Gamma$ and $|\alpha|\leq q$, with a constant $C_0$ depending only
 on $g$ and $n$.
\item For every $f\in\mathcal F_q$ and every
 $f\in\mathcal P_q\bigl(\sqrt{D_0H}+(q+3)d\bigr)$,
 \begin{equation}\label{eq:col-array-defect}
 \bigl|\langle(\mathbb S-I)\mathsf T_a,f\rangle\bigr|
 \leq C\,(a+b^{n+1})\,(1+H)^{3n+4}.
 \end{equation}
\item For every weight test $\phi$ there are $C_\phi$ and $a_\phi>0$,
 depending in addition on $\phi$, with
 $|\langle\mu_a,\phi\rangle-\langle\mathsf T_a,\phi\rangle|
 \leq C_\phi\,b^{n+1}(1+H)^{3(n+1)/2}$ for $a<a_\phi$.
\end{enumerate}
\end{lemma}
\begin{proof}
Throughout, $a<a_M$ is so small that
$a\leq\min\{\frac1{16},\frac14g^2\}$, $b<e^{-1}$ (so that $H\geq1$ and
$b^2H\leq1$), $MH\geq1$, $C_MbH^{3/2}\leq1$ and $2\pi a(MH+2)\leq1$;
this is possible because
$a\leq b^2$ and $b\to0$ uniformly. By \eqref{eq:count-bound} the number
of states with $\Delta_j\leq E$ is then at most $eA_gE$ for
$1\leq E\leq MH+2$.

(i) The sum is finite. Each $\Upsilon^{(l)}_{x_j}$ with $l\leq n$ is
even, supported in the set of the reflections of $x_j$, which is
contained in $\Gamma$, and of local order at most $2n$; the measure
$\nu_{\vac}$ is even and supported in $V\subset\Lambda_1\subset\Gamma$.
For the phase, let $X=(P,Q)$ be real with $P^2-Q^2\in\ZZ$ and let $f$ be
a polynomial. The even evaluation of $e^{2\pi i(P^2-Q^2)}f$ is
$e^{2\pi i(h-\bar h)}\ev f(h,\bar h)$, and along
$(h,\bar h)=(P^2+\frac\zeta2,Q^2+\frac\zeta2)$ the first factor is
identically one; by \eqref{eq:rig-jet-derivative},
$\langle\mathcal C\Upsilon^{(l)}_X,f\rangle
=\langle\Upsilon^{(l)}_X,f\rangle$. Both sides are distributions of
finite order with the same finite support, and polynomials realize
arbitrary jets at finitely many points; hence
$\mathcal C\Upsilon^{(l)}_X=\Upsilon^{(l)}_X$. This applies to the points
$x_j$ and to the terms of $\nu_{\vac}$, all of which have integral
spin.

(ii) For $h>0$ and $k\geq1$ the distribution $A_h^{(k)}$ is a
combination, with coefficients depending only on $k$ and $l$, of
$h^{-(2k-l)/2}\bigl(\delta^{(l)}_{\sqrt h}+(-1)^l\delta^{(l)}_{-\sqrt h}
\bigr)$, $1\leq l\leq k$, up to signs, by the second statement of
Lemma~\ref{lem:sq-momentum-derivative}; and
$A_0^{(k)}=\frac{k!}{(2k)!}\delta_0^{(2k)}$. A nonzero momentum
coordinate of a point of $\Gamma$ has square at least $(2d)^{-2}$.
Hence the coefficients of $\Upsilon^{(l)}_{x_j}$, $l\leq n$, are bounded
by a constant depending only on $d$ and $n$, and so are those of the
contribution of the state $j$ to \eqref{eq:col-array}, because
$|\zeta_j|\leq1$. A state contributes at a point $z\in\Gamma$ only if
$z$ is a reflection of $x_j$; then $|z|^2\leq\Delta_j+1\leq MH+1$ and
$\Delta_j\leq|z|^2+1\leq MH+2$, and there are at most
$eA_g(|z|^2+1)$ such states. Adding the coefficients of $\nu_{\vac}$
gives (ii).

(iii) \emph{The tests.} Let $\mathsf g$ range over the finitely many
functions $\psi_{0,\beta}$, $\mathbb S\psi_{0,\beta}$
($\beta\in\mathcal A_q$) and $f$, $\mathbb Sf$ ($f\in\mathcal F_q$).
Each is a finite sum of functions $\mathfrak m[p,z]$, by
Lemmas~\ref{lem:rig-cardinal-tests}(ii)
and~\ref{lem:rig-mixture-family}(ii), and
Lemma~\ref{lem:rig-mixture-family}(iii) gives a constant $C_1$ with
\begin{equation}\label{eq:col-fixed-envelope}
 |\partial^\alpha\mathsf g(X)|\leq C_1\,e^{-\pi|\operatorname{Re}X|^2}
 \qquad\text{for }|\alpha|\leq2n+2,\
 |\operatorname{Im}P|,|\operatorname{Im}Q|\leq1 .
\end{equation}
Let $f=\omega_\iota\mathbb S\psi_{y,\beta}$ be an element of
$\mathcal P_q(\sqrt{D_0H}+(q+3)d)$. By \eqref{eq:col-probe-translate},
$\psi_{y,\beta}=\tau_{-y}\psi_{0,\beta}$, and by the rules
$\mathbb S(\tau_{-w}f)=\chi_w\mathbb Sf$,
$\mathbb S(\chi_wf)=\tau_w\mathbb Sf$ and $\mathbb S^2f(X)=f(-X)$ of
Section~\ref{subsec:rig-conventions},
\begin{align*}
 f&=\sum_{k=0}^{q+1}(-1)^{q+1-k}\binom{q+1}k\,
 \chi_{y+k\mathsf b_\iota}\,\mathbb S\psi_{0,\beta},\\
 (\mathbb Sf)(X)&=\sum_{k=0}^{q+1}(-1)^{q+1-k}\binom{q+1}k\,
 \psi_{0,\beta}\bigl(-X-y-k\mathsf b_\iota\bigr).
\end{align*}
Thus, for every $f$ in $\mathcal F_q$ or in
$\mathcal P_q(\sqrt{D_0H}+(q+3)d)$, both $f$ and $\mathbb Sf$ are
combinations, with coefficients of total modulus at most $2^{q+1}$, of
functions $F$ of the following two types, where $\mathsf g$ is as above
and $y',\xi\in\RR^2$ satisfy
\begin{equation}\label{eq:col-centre-bound}
 |y'|,\ |\xi|\leq\varrho_H:=\sqrt{D_0H}+(2q+4)d :
\end{equation}
\begin{enumerate}[(I)]
\item real translates and reflections,
 $F(X)=\mathsf g(X-y')$ or $F(X)=\mathsf g(-X-y')$;
\item modulations, $F(X)=\chi_\xi(X)\,\mathsf g(X)
 =e^{2\pi iB(X,\xi)}\mathsf g(X)$.
\end{enumerate}
Indeed the light-cone coordinates of $y+k\mathsf b_\iota$ are bounded by
$\sqrt{D_0H}+(2q+4)d$, and $|x|^2=\frac12(u_x^2+v_x^2)
\leq\max\{u_x^2,v_x^2\}$. For type (I),
\eqref{eq:col-fixed-envelope} gives
$|\partial^\alpha F(X)|\leq C_1e^{-\pi|\operatorname{Re}X\mp y'|^2}$ on
the strip $|\operatorname{Im}P|,|\operatorname{Im}Q|\leq1$, uniformly
in $y'$. For type (II), the derivatives of order $k$ of
$e^{2\pi iB(X,\xi)}$ are bounded by
$(4\pi|\xi|)^ke^{4\pi|\operatorname{Im}X||\xi|}$, since
$B(X,\xi)=2(PP_\xi-QQ_\xi)$. On the thin strip
$|\operatorname{Im}P|,|\operatorname{Im}Q|\leq\sqrt{a/2}$ we have
$|\operatorname{Im}X||\xi|\leq\sqrt a\,\varrho_H\leq C$, because
$aH\leq b^2H\leq1$. Altogether, for both types and $|\alpha|\leq2n+2$,
\begin{equation}\label{eq:col-probe-sup}
 |\partial^\alpha F(X)|\leq C_2\,(1+H)^{n+1}\times
 \begin{cases}e^{-\pi|\operatorname{Re}X\mp y'|^2}&\text{(type I)},\\
 e^{-\pi|\operatorname{Re}X|^2}&\text{(type II)},\end{cases}
 \qquad|\operatorname{Im}P|,|\operatorname{Im}Q|\leq\sqrt{a/2}.
\end{equation}
The loss is polynomial in $H$ and uniform in $y'$ and $\xi$. All these
functions belong to $\mathcal G_{2\pi}$, which is stable under real
translations, reflections and multiplication by exponentials. By
Lemma~\ref{lem:gaussian-identity},
$\mathcal L_a(f)=\mathcal L_a(\mathbb Sf)$, and therefore
\begin{equation}\label{eq:col-defect-split}
 \langle(\mathbb S-I)\mathsf T_a,f\rangle
 =\bigl[\mathcal L_a(f)-\langle\mathsf T_a,f\rangle\bigr]
 -\bigl[\mathcal L_a(\mathbb Sf)-\langle\mathsf T_a,\mathbb Sf\rangle
 \bigr].
\end{equation}
It suffices to bound $\mathcal L_a(F)-\langle\mathsf T_a,F\rangle$ for
$F$ of type (I) or (II).

\emph{The decomposition.} For a state with $\Delta_j\leq MH$ let
$\Phi_j(\zeta)=\ev F(P_j^2+\frac\zeta2,Q_j^2+\frac\zeta2)$. Since
$P_j^2=\frac12(|x_j|^2+s_j)$ and $h_j=\frac12(\Delta_j+s_j)$, and
likewise for $Q_j^2$ and $\bar h_j$, we have
$\Phi_j(\zeta_j)=\ev F(h_j,\bar h_j)$, and by
\eqref{eq:rig-jet-derivative} the pairing of the terms of the state $j$
in \eqref{eq:col-array} with $F$ is the Taylor polynomial of degree $n$
of $\Phi_j$ at $0$, evaluated at $\zeta_j$. Hence
\begin{equation}\label{eq:col-array-split}
\begin{aligned}
 \mathcal L_a(F)-\langle\mathsf T_a,F\rangle
 ={}&\sum_{k,l\in\{0,1\}}(-1)^{k+l}\Bigl[\ev F\bigl(k-\tfrac a2,
 l-\tfrac a2\bigr)-\ev F(k,l)\Bigr]\\
 &+\sum_{j:\,\Delta_j\leq MH}\Bigl[\ev F\bigl(h_j-\tfrac a2,
 \bar h_j-\tfrac a2\bigr)-\ev F(h_j,\bar h_j)\Bigr]\\
 &+\sum_{j:\,\Delta_j\leq MH}\mathrm{Rem}_n[\Phi_j](\zeta_j)
 +\sum_{j:\,\Delta_j>MH}\ev F\bigl(h_j-\tfrac a2,\bar h_j-\tfrac a2\bigr),
\end{aligned}
\end{equation}
where $\mathrm{Rem}_n$ is the Taylor remainder of order $n$ at $0$.

\emph{Taylor remainders.} For $\zeta'$ between $0$ and $\zeta_j$ the
point $(P_j^2+\frac{\zeta'}2,Q_j^2+\frac{\zeta'}2)$ lies on the segment
from $(P_j^2,Q_j^2)$ to $(h_j,\bar h_j)$, so both its coordinates are
nonnegative, and the sets $\mathsf J$ of
Lemma~\ref{lem:col-pointwise} at these coordinates are real. The
derivative $\Phi_j^{(n+1)}(\zeta')$ is an average of the derivatives
$\partial_h^i\partial_{\bar h}^{n+1-i}\ev F$ at this point. By
Lemma~\ref{lem:col-pointwise} with $k=n+1$ and
\eqref{eq:col-probe-sup}, $|\Phi_j^{(n+1)}(\zeta')|\leq C(1+H)^{n+1}$.
With \eqref{eq:col-association} and the bound $eA_gMH$ for the number
of states,
\[
 \sum_{j:\,\Delta_j\leq MH}\bigl|\mathrm{Rem}_n[\Phi_j](\zeta_j)\bigr|
 \leq C\,H\,(1+H)^{n+1}\bigl(C_MbH^{3/2}\bigr)^{n+1}
 \leq C\,b^{n+1}(1+H)^{3n+4}.
\]

\emph{Central shifts.} For real $h,\bar h\geq0$,
\[
 \ev F\bigl(h-\tfrac a2,\bar h-\tfrac a2\bigr)-\ev F(h,\bar h)
 =-\frac a2\int_0^1(\partial_h+\partial_{\bar h})\ev F
 \bigl(h-\tfrac{\tau a}2,\bar h-\tfrac{\tau a}2\bigr)\dd\tau .
\]
The arguments are real and at least $-\frac a2$, so the points of the
sets $\mathsf J$ at these arguments have imaginary parts of modulus at
most $\sqrt{a/2}$. By Lemma~\ref{lem:col-pointwise} with $k=1$ and
\eqref{eq:col-probe-sup} the difference is at most $Ca(1+H)^{n+1}$ in
modulus. Summing over the states with $\Delta_j\leq MH$ and the four
vacuum weights, the first two sums of \eqref{eq:col-array-split} are
bounded by $Ca(1+H)^{n+2}$.

\emph{Tails.} Let $\Delta_j>MH$ and let $X=X^\sigma_{j,a}$ be a shifted
point of the state. By \eqref{eq:strip},
$|\operatorname{Im}P|,|\operatorname{Im}Q|\leq\sqrt{a/2}$ and
$|\operatorname{Re}X|^2\geq\Delta_j-a\geq MH-1$. By
\eqref{eq:col-centre-bound} and \eqref{eq:col-M-condition},
$4\varrho_H^2\leq8D_0H+8(2q+4)^2d^2\leq(M-1)H\leq MH-1$, so
$|y'|\leq\frac12|\operatorname{Re}X|$. Hence
$|\operatorname{Re}X\mp y'|\geq\frac12|\operatorname{Re}X|$, and
\eqref{eq:col-probe-sup} gives, for both types,
$|F(X)|\leq C(1+H)^{n+1}e^{-\frac\pi4(\Delta_j-a)}$. By
\eqref{eq:ker-point-evaluations} the same bound holds for
$\ev F(h_j-\frac a2,\bar h_j-\frac a2)$. By \eqref{eq:thermal-tail} with
$\beta=\frac\pi4$ and $E_0=MH$, where $\beta-2\pi a\geq\frac\pi8$,
\[
 \sum_{j:\,\Delta_j>MH}e^{-\frac\pi4\Delta_j}
 \leq C\,H\,e^{-\frac\pi8MH}=C\,H\,b^{\pi M/8}\leq C\,H\,b^{n+3},
\]
by \eqref{eq:col-M-condition}. The last sum of
\eqref{eq:col-array-split} is therefore at most $Cb^{n+2}$.

Adding the three bounds and using \eqref{eq:col-defect-split} gives
\eqref{eq:col-array-defect}.

(iv) Let $\phi(P,Q)=\Theta(P^2,Q^2)$ and let $E_\phi$ be an upper bound
for $h+\bar h$ on the support of $\Theta$. For a state with
$\Delta_j\leq MH$ put
$\Phi_j(\zeta)=\Theta(P_j^2+\frac\zeta2,Q_j^2+\frac\zeta2)$. By
Lemma~\ref{lem:col-jets} and \eqref{eq:col-array},
\[
 \langle\mu_a,\phi\rangle-\langle\mathsf T_a,\phi\rangle
 =\sum_{j:\,\Delta_j\leq MH}\mathrm{Rem}_n[\Phi_j](\zeta_j)
 +\sum_{j:\,\Delta_j>MH}\Theta(h_j,\bar h_j).
\]
Let $a$ be so small that $MH>E_\phi+1$. Then the second sum vanishes.
Since $|\zeta_j|\leq1$, a term of the first sum can be different from
zero only if $\Delta_j\leq E_\phi+1$, which holds for at most
$eA_g(E_\phi+1)$ states, and each term is at most
$|\zeta_j|^{n+1}$ times a bound for the derivatives of order $n+1$ of
$\Theta$. The claim follows from \eqref{eq:col-association}.
\end{proof}

\begin{lemma}[Normal form]\label{lem:normal-form}
Let $0<g\leq\frac12$ and let $P_*$ be the operator of
Lemma~\ref{lem:reconstruction-operator}. For every integer $n\geq1$ and
every finite set $\mathcal K$ of weight tests there are constants
$C_n$, $K_n$ and $a_n>0$, depending only on $g$, $n$ and $\mathcal K$,
such that every admissible partition function of gap $g$ at $c=1+12a$
with $0<a<a_n$ satisfies
\begin{equation}\label{eq:col-normal-form}
 \bigl|\langle\mu_a-P_*\mu_a,\phi\rangle\bigr|
 \leq C_n\,\bigl(a+b_a^{n+1}\bigr)\,(1+H_a)^{K_n}\qquad
 (\phi\in\mathcal K).
\end{equation}
One may take $K_n=5n+5$. Along an admissible sequence converging to
$\sigma(R_1,R_2)$ with half-integers $R_1,R_2$, the measure $P_*\mu_a$
is, for small $a$, the positive combination
\eqref{eq:col-reconstructed-measure} of at most four circle measures
with total weight one.
\end{lemma}
\begin{proof}
The choices are made in the following order. First, $g$ determines $d$,
the grid $\Gamma$, the prime $\mathfrak p$, the cutoffs and $P_*'$.
Secondly, $n$ determines $q=2n$ and, by
Lemma~\ref{lem:col-finite-projection}, the family $\mathcal F_q$ and the
projection $\Pi_q$. Thirdly, we apply
Proposition~\ref{prop:grid-projection} with this $q$, with $A_0=2$ and
$A_1=n+2$; this fixes $D_0=4(n+2)/\pi$. Fourthly, we fix $M$ satisfying
\eqref{eq:col-M-condition} for this $D_0$. Only then do we invoke
Corollary~\ref{cor:four-scalar-localization} with this $M$, which
provides $C_M$ and $a_M$, and Lemma~\ref{lem:col-array}. No earlier
choice depends on a later one: $\mathcal F_q$, $\Pi_q$ and $D_0$ do not
depend on $M$, and by Lemma~\ref{lem:col-array}(ii) neither do the
exponent $A_0=2$ and the constant $C_0$.

Let $a$ be small and let $\mathsf T_a$ be the Taylor array
\eqref{eq:col-array} for these $n$ and $M$. By
Lemma~\ref{lem:col-array}(i)--(iii) the hypotheses of
Proposition~\ref{prop:grid-projection} hold for $\mathsf T=\mathsf T_a$
with $b=b_a$ and $\varepsilon=C(a+b_a^{n+1})(1+H_a)^{3n+4}$. Hence there
is $\mathsf V_a\in\mathsf V_q$ such that, for every compact $K$,
\begin{equation}\label{eq:col-array-close}
 \max_{z\in\Gamma\cap K}\ \max_{|\alpha|\leq q}
 \bigl|c^{\mathsf T_a}_\alpha(z)-c^{\mathsf V_a}_\alpha(z)\bigr|
 \leq C_K\Bigl((a+b_a^{n+1})(1+H_a)^{5n+5}+b_a^{n+2}\Bigr).
\end{equation}
Let $\phi\in\mathcal K$ and $\chi=\phi-P_*'\phi$, a weight test by
Lemma~\ref{lem:reconstruction-operator}(i). Then
\[
 \langle\mu_a-P_*\mu_a,\phi\rangle=\langle\mu_a,\chi\rangle
 =\bigl[\langle\mu_a,\chi\rangle-\langle\mathsf T_a,\chi\rangle\bigr]
 +\langle\mathsf T_a-\mathsf V_a,\chi\rangle
 +\langle\mathsf V_a,\chi\rangle .
\]
The last term vanishes by Lemma~\ref{lem:reconstruction-operator}(iv).
The first is at most $C_\chi b_a^{n+1}(1+H_a)^{3(n+1)/2}$ by
Lemma~\ref{lem:col-array}(iv). The second is the finite sum of the
terms $(-1)^{|\alpha|}(c^{\mathsf T_a}_\alpha-c^{\mathsf V_a}_\alpha)(z)\,
\partial^\alpha\chi(z)$ over $z\in\Gamma\cap\supp\chi$ and
$|\alpha|\leq q$, and is bounded by \eqref{eq:col-array-close} with
$K=\supp\chi$. This proves \eqref{eq:col-normal-form}. The last
assertion is Lemma~\ref{lem:reconstruction-operator}(v).
\end{proof}

The bound \eqref{eq:col-normal-form} holds for each fixed $n$ and each
fixed finite set of tests; it is not uniform in a window growing with
$H_a$. The operator $P_*$ does not depend on $n$ or on the tests.

\subsection{Pairing, pinning and the comparison measure}
\label{subsec:col-comparison}

The combination \eqref{eq:col-reconstructed-measure} is not yet of the
form $\frac12\rhoF_R+\frac12\rhoF_t$: at the self-dual radius it
consists of circles of weight $\frac14$, and none of its radii is an
exact half-integer. Both defects are removed by comparing finitely many
moments of clusters. The moments are converted into positions by the
following elementary lemma, which requires no separation between the
points.

\begin{lemma}[Moment matching]\label{lem:moment-matching}
Let $k\geq1$ be an integer.
\begin{enumerate}[(i)]
\item There is a constant $C_k$ with the following property. Let
 $y_1\leq\dots\leq y_k$ and $y_1'\leq\dots\leq y_k'$ be real numbers in
 $[-1,1]$, let $0\leq e\leq1$, and suppose that
 \[
 \Bigl|\sum_{i=1}^ky_i^l-\sum_{i=1}^k(y_i')^l\Bigr|\leq e\qquad
 \text{for }1\leq l\leq2k-1 .
 \]
 Then $|y_i-y_i'|\leq C_k\,e^{1/(2k-1)}$ for all $i$.
\item Let $y_1\leq\dots\leq y_k$ and $y_1'\leq\dots\leq y_k'$ be real,
 let $e\geq0$, and suppose that $|y_i-y'_{\pi(i)}|\leq e$ for all $i$
 and some permutation $\pi$. Then $|y_i-y_i'|\leq e$ for all $i$.
\end{enumerate}
For $k\leq4$ the exponent in \textup{(i)} is at least $\frac17$.
\end{lemma}
\begin{proof}
(i) Suppose that $\varrho=|y_i-y_i'|>0$ for some $i$; exchanging the two
families we may assume $y_i<y_i'$. For $x\in[y_i,y_i')$ at least $i$ of
the numbers $y_l$ and at most $i-1$ of the numbers $y_l'$ are at most
$x$. At most $2k-2$ of the $2k$ numbers $y_l,y_l'$ lie in the open
interval $(y_i,y_i')$, and they divide it into at most $2k-1$ intervals.
Hence there is an interval $(\alpha,\beta)\subset(y_i,y_i')$ of length
at least $\varrho/(2k-1)$ that contains none of the $2k$ numbers. Fix a
smooth function $\mathsf s_0$ on $\RR$ with $\mathsf s_0=1$ on
$(-\infty,0]$ and $\mathsf s_0=0$ on $[1,\infty)$, and let
$\mathsf s(x)=\mathsf s_0((x-\alpha)/(\beta-\alpha))$, so that
$\|\mathsf s^{(l)}\|_\infty\leq C(\beta-\alpha)^{-l}$ for
$l\leq2k-1$. Let $\xi_1<\dots<\xi_m$, $m\leq2k$, be the distinct values
among the $2k$ numbers, and let $\mathsf q$ be the polynomial of degree
at most $m-1$ that agrees with $\mathsf s$ at these points. In Newton
form
$\mathsf q(x)=\sum_{l=0}^{m-1}\mathsf s[\xi_1,\dots,\xi_{l+1}]
\prod_{l'\leq l}(x-\xi_{l'})$, where the divided difference
$\mathsf s[\xi_1,\dots,\xi_{l+1}]$ equals $\mathsf s^{(l)}/l!$ at some
point and is therefore at most $C(\beta-\alpha)^{-l}$ in modulus. All
$\xi_{l'}$ lie in $[-1,1]$ and $\beta-\alpha\leq2$, so the coefficients
of $\mathsf q(x)=\sum_{l<2k}\mathsf q_lx^l$ satisfy
$|\mathsf q_l|\leq C_k'(\beta-\alpha)^{-(2k-1)}
\leq C_k'(2k-1)^{2k-1}\varrho^{-(2k-1)}$. Now
$\sum_l\mathsf q(y_l)-\sum_l\mathsf q(y_l')$ is the number of $y_l$ that
are at most $\alpha$ minus the number of $y_l'$ that are at most
$\alpha$, which is at least one. On the other hand it equals
$\sum_{l=1}^{2k-1}\mathsf q_l\bigl(\sum_iy_i^l-\sum_i(y_i')^l\bigr)$,
the terms with $l=0$ cancelling, and is at most
$(2k-1)C_k'(2k-1)^{2k-1}\varrho^{-(2k-1)}e$. Hence
$\varrho^{2k-1}\leq C_k^{2k-1}e$.

(ii) Suppose that $y_i>y_i'+e$ for some $i$. For $l\geq i$ we have
$y'_{\pi(l)}\geq y_l-e\geq y_i-e>y_i'$, hence $\pi(l)>i$. Thus $\pi$
maps the $k-i+1$ indices $l\geq i$ injectively into the $k-i$ indices
greater than $i$, which is impossible. The case $y_i'>y_i+e$ is
symmetric, with $\pi^{-1}$ in place of $\pi$.
\end{proof}

In the following theorem $m_r=1+\one_{\{r\in\{1,2\}\}}$ for a
half-integer $r\geq1$, as in \eqref{eq:cls-m-r}, and the windows are
those of \eqref{eq:col-window}. Recall from
Lemma~\ref{lem:col-states} that the states of the limit
$\sigma(R_1,R_2)$ are those of the family
$\mathfrak S(R_1,R_2)$. A family of states is determined by its
measure, so $\mathfrak S(R_1,R_2)$ and $\mathfrak S(R_2,R_1)$ consist of
the same states with the same multiplicities.

\begin{theorem}[One comparison measure]\label{thm:comparison}
Let $0<g\leq\frac12$ and let an admissible sequence of gap $g$ converge
to $\sigma(R_1,R_2)$, where $R_1\leq R_2$ are half-integers. For all
sufficiently small $a$ in the sequence there are an index
$\iota_a\in\{1,2\}$ and a radius $t_a\geq1$, defined in
\eqref{eq:col-pairing} and \eqref{eq:col-pin} below from the dimensions
of the states of $\rho_a$ in the private clusters, with the following
properties. Write $R=R_{\iota_a}$ and $T=R_{3-\iota_a}$; these depend on
$a$ only through $\iota_a$.
\begin{enumerate}[(i)]
\item $t_a-T\to0$ as $a\to0$ in the sequence.
\item For every weight test $\phi$ and every integer $n\geq1$ there are
 constants $C$, $K$ such that, for all sufficiently small $a$,
 \begin{equation}\label{eq:col-comparison-tests}
 \bigl|\langle\rho_a-\sigma(R,t_a),\phi\rangle\bigr|
 \leq C\,\bigl(a+b_a^{n+1}\bigr)^{1/12}(1+H_a)^{K}.
 \end{equation}
\item Let $(E_0,s_0)\in\RR\times\ZZ$, let
 $\mathcal W_\eta(E_0,s_0)$ be isolated for $\mathfrak S(R_1,R_2)$, and
 let $N_0$ be the number of states of $\sigma(R_1,R_2)$ with dimension
 $E_0$ and spin $s_0$. For all sufficiently small $a$, each of the
 families $(\Delta_j,s_j)_j$ and $\mathfrak S(R,t_a)$ has exactly $N_0$
 states with spin $s_0$ and dimension in $(E_0-2\eta,E_0+2\eta)$. If
 $y_1\leq\dots\leq y_{N_0}$ and $y_1'\leq\dots\leq y_{N_0}'$ are their
 dimensions, then for every $n\geq1$ there are $C$, $K$ with
 \begin{equation}\label{eq:col-comparison-matching}
 \max_{1\leq i\leq N_0}|y_i-y_i'|
 \leq C\,\bigl(a+b_a^{n+1}\bigr)^{1/84}(1+H_a)^{K}.
 \end{equation}
\item Let $\tilde t_a$ be radii with $|\tilde t_a-t_a|\leq e_a$, where
 $e_a\to0$. Then \textup{(iii)} holds for
 $\mathfrak S(R,\tilde t_a)$ in place of $\mathfrak S(R,t_a)$, with
 the right side of \eqref{eq:col-comparison-matching} increased by
 $Ce_a$.
\end{enumerate}
The index $\iota_a$ and the radius $t_a$ do not depend on $n$, on
$\phi$, or on the window; only the constants do.
\end{theorem}

Thus a single measure $\sigma(R,t_a)$, with an exact half-integer $R$,
matches the states of every fixed cluster up to
$(a+b_a^{n+1})^{1/84}$ and logarithms, for every $n$; once
$a\leq\delta_a^m$ is known for every $m$
(Theorem~\ref{thm:four-scalar-slow}), this is every order in $b_a$. No
statement is made that is uniform in a window growing with $H_a$.

\begin{proof}
Fix $n\geq1$. We use Lemma~\ref{lem:normal-form} for a finite set
$\mathcal K$ of weight tests consisting of the tests $\phi^{(1)}$,
$\phi^{(3)}$ and $\phi_1,\dots,\phi_4$ introduced below, the test
$\phi$ of (ii), and the tests \eqref{eq:col-moment-tests} of the
window considered in (iii). We write
\[
 \varepsilon_a=C_n(a+b_a^{n+1})(1+H_a)^{K_n}
\]
for the right side of \eqref{eq:col-normal-form}; it tends to zero. All
statements hold for sufficiently small $a$ in the sequence. For a weight
test $\phi$ the function $\mathsf f_\phi(t)=\langle\rhoF_t,\phi\rangle$
is smooth, so
\begin{equation}\label{eq:col-lipschitz}
 |\mathsf f_\phi(t)-\mathsf f_\phi(t')|\leq C_\phi\,|\log t-\log t'|
 \qquad\bigl(t,t'\in[\tfrac1{2d},2d]\bigr).
\end{equation}

\emph{Step 1: the reconstructed radii.} By
Lemma~\ref{lem:reconstruction-operator}(v),
$P_*\mu_a=\sum_r\mathsf c_r\sum_{i\leq n_r}\rhoF_{t_{r,i}}$ with
$t_{r,i}=\mathsf E^{-1}(\Delta_{r,i})\to r$, where only
$r\in\{R_1,R_2\}$ occur. If $R_1=1$, let
$\ell_1\leq\dots\leq\ell_{n_1}$ be the numbers $\log t_{1,i}$ in
increasing order; here $n_1=2$ if $R_2>1$ and $n_1=4$ if $R_2=1$. We
define two radii $\tau_1,\tau_2$ by
\begin{equation}\label{eq:col-pairing}
 (\tau_1,\tau_2)=\begin{cases}
 (t_{R_1,1},\,t_{R_2,1}),&1<R_1<R_2,\\
 (t_{R_1,1},\,t_{R_1,2}),&1<R_1=R_2,\\
 \bigl(e^{(\ell_2-\ell_1)/2},\,t_{R_2,1}\bigr),&1=R_1<R_2,\\
 \bigl(e^{(\ell_3-\ell_2)/2},\,e^{(\ell_4-\ell_1)/2}\bigr),&1=R_1=R_2.
 \end{cases}
\end{equation}
Then $\tau_i\to R_i$ for $i=1,2$, and $\tau_i\geq1$ if $R_i=1$. Put
$\mu_a^{\rm p}=\frac12\rhoF_{\tau_1}+\frac12\rhoF_{\tau_2}$.

\emph{Step 2: pairing at the self-dual radius.} We claim that for every
weight test $\phi$
\begin{equation}\label{eq:col-paired}
 \bigl|\langle P_*\mu_a-\mu_a^{\rm p},\phi\rangle\bigr|
 \leq C_\phi\,\varepsilon_a^{1/3}.
\end{equation}
If $R_1>1$ the two measures coincide, since $\mathsf c_r=\frac12$ for
$r>1$. Let $R_1=1$. For $k\in\{1,3\}$ let $\phi^{(k)}$ be the weight
test \eqref{eq:col-window-test} for $(E_0,s_0)=(\mathsf E(1),\mathfrak p)$,
$\eta=\eta_*$ and $\varphi(E)=(\log\mathsf E^{-1}(E))^k$; in the notation
of Section~\ref{subsec:col-reconstruction},
\[
 \phi^{(k)}(X)=\vartheta^{\rm sp}\bigl(P^2-Q^2-\mathfrak p\bigr)\,
 \vartheta_1\bigl(|X|^2\bigr)\,\bigl(\log\mathsf E^{-1}(|X|^2)\bigr)^k .
\]
It is smooth and compactly supported. By
Lemma~\ref{lem:reconstruction-operator}(v) and
\eqref{eq:col-window-pairing},
$\langle\mu_a,\phi^{(k)}\rangle=\sum_{i=1}^{n_1}\ell_i^k$. By
\eqref{eq:col-private-states} and \eqref{eq:col-window-pairing},
\[
 \langle\rhoF_t,\phi^{(k)}\rangle
 =2\,\vartheta_1(\mathsf E(t))\bigl(\log\mathsf E^{-1}(\mathsf E(t))\bigr)^k
 +2\,\vartheta_1(\mathsf E(1/t))
 \bigl(\log\mathsf E^{-1}(\mathsf E(1/t))\bigr)^k .
\]
For $t=t_{1,i}$, which lies in the interval $I_1$ of
Lemma~\ref{lem:reconstruction-operator}(iii) when $a$ is small, this is
$2(\log t)^k+2(-\log t)^k=0$, because $k$ is odd. For $t=t_{R_2,i}$ with
$R_2>1$, which lies in $I_{R_2}$, both cutoffs vanish, as shown in the
proof of Lemma~\ref{lem:reconstruction-operator}(iii). Hence
$\langle P_*\mu_a,\phi^{(k)}\rangle=0$, and
\eqref{eq:col-normal-form} gives
\begin{equation}\label{eq:col-odd-moments}
 \Bigl|\sum_{i=1}^{n_1}\ell_i\Bigr|\leq\varepsilon_a,\qquad
 \Bigl|\sum_{i=1}^{n_1}\ell_i^3\Bigr|\leq\varepsilon_a .
\end{equation}
Let $n_1=2$ and $x=\frac12(\ell_2-\ell_1)\geq0$. Then
$|\ell_1+x|=|\ell_2-x|=\frac12|\ell_1+\ell_2|\leq\varepsilon_a$. Since
$\rhoF_{e^{-x}}=\rhoF_{e^x}$, the part of $P_*\mu_a$ belonging to $r=1$
is $\frac14(\rhoF_{e^{\ell_1}}+\rhoF_{e^{\ell_2}})$ and the
corresponding part of $\mu_a^{\rm p}$ is
$\frac12\rhoF_{e^x}=\frac14(\rhoF_{e^{-x}}+\rhoF_{e^x})$; the other
parts coincide, and \eqref{eq:col-lipschitz} gives
\eqref{eq:col-paired}. Let $n_1=4$ and put
\[
 \alpha=\tfrac12(\ell_1+\ell_4),\quad\lambda=\tfrac12(\ell_4-\ell_1),
 \qquad
 \alpha'=\tfrac12(\ell_2+\ell_3),\quad\lambda'=\tfrac12(\ell_3-\ell_2).
\]
Then $\lambda\geq\lambda'\geq0$, and $\ell_1\leq\ell_2$,
$\ell_3\leq\ell_4$ give $\lambda-\lambda'\geq|\alpha-\alpha'|$. Let
$e=\alpha+\alpha'$; by \eqref{eq:col-odd-moments},
$|e|=\frac12|\sum_i\ell_i|\leq\varepsilon_a$. Since
$(\alpha-\lambda)^3+(\alpha+\lambda)^3=2\alpha^3+6\alpha\lambda^2$,
\[
 \sum_i\ell_i^3=2\alpha^3+6\alpha\lambda^2+2\alpha'^3+6\alpha'\lambda'^2
 =6\alpha(\lambda^2-\lambda'^2)+O(|e|),
\]
where we inserted $\alpha'=e-\alpha$ and used that all numbers are
bounded by one. Hence $|\alpha|(\lambda^2-\lambda'^2)\leq C\varepsilon_a$.
If $|\alpha|\geq\varepsilon_a$, then
$\lambda-\lambda'\geq|2\alpha-e|\geq|\alpha|$ and
$\lambda+\lambda'\geq\lambda-\lambda'$, so
$\lambda^2-\lambda'^2\geq\alpha^2$ and $|\alpha|^3\leq C\varepsilon_a$.
In either case $|\alpha|\leq C\varepsilon_a^{1/3}$, and
$|\alpha'|\leq|\alpha|+|e|\leq C\varepsilon_a^{1/3}$. Thus the numbers
$\ell_1,\ell_4,\ell_2,\ell_3$ are within $C\varepsilon_a^{1/3}$ of
$-\lambda,\lambda,-\lambda',\lambda'$, and
\[
 \tfrac14\bigl(\rhoF_{e^{-\lambda}}+\rhoF_{e^{\lambda}}
 +\rhoF_{e^{-\lambda'}}+\rhoF_{e^{\lambda'}}\bigr)
 =\tfrac12\rhoF_{e^{\lambda'}}+\tfrac12\rhoF_{e^{\lambda}}
 =\mu_a^{\rm p}.
\]
With \eqref{eq:col-lipschitz} this gives \eqref{eq:col-paired}.

\emph{Step 3: the scalar at dimension two pins one radius.} Put
\[
 x_i=\log(\tau_i/R_i)\to0\quad(i=1,2),\qquad k=m_{R_1}+m_{R_2}\in\{2,3,4\}.
\]
Choose $\eta_{\rm s}\in(0,\frac14]$ such that
$\mathcal W_{\eta_{\rm s}}(2,0)$ is isolated for $\mathfrak S(R_1,R_2)$.
By Lemma~\ref{lem:boundary-clusters}(iv) the limit has $k-1$ states of
dimension two and spin zero, so by Lemma~\ref{lem:col-windows}(ii)
exactly $k-1$ states of $\rho_a$ have spin zero and dimension in
$(2-2\eta_{\rm s},2+2\eta_{\rm s})$; we write their dimensions as
$2+z_i$, $1\leq i\leq k-1$, with $|z_i|<\eta_{\rm s}$. For
$1\leq l\leq4$ let $\phi_l$ be the weight test
\eqref{eq:col-window-test} for $(E_0,s_0)=(2,0)$, $\eta=\eta_{\rm s}$
and $\varphi(E)=(E-2)^l$. Among the terms of $\nu_{\vac}$, the state
$(0,0)$ lies outside the support of $\phi_l$, the states $(1,\pm1)$
have nonzero spin, and the state $(2,0)$ has $\varphi(2)=0$. Hence
\begin{equation}\label{eq:col-scalar-actual}
 \langle\mu_a,\phi_l\rangle=\sum_{i=1}^{k-1}z_i^l
 =\mathsf p_l(0,z_1,\dots,z_{k-1}),
\end{equation}
where $\mathsf p_l$ denotes the power sum of degree $l$ of $k$ numbers:
the fixed vacuum state at dimension two contributes the node $0$. By
Lemma~\ref{lem:col-states}(i), $\mu_a^{\rm p}$ is $\delta_0$ plus the
measure of the family of the states $(E_{m,n}(\tau_i),mn)$, $i=1,2$. A
class with $mn=0$ is the class of $(m,0)$ or of $(0,n)$, with
$E_{m,0}(\tau)=\frac12m^2\tau^2$ and $E_{0,n}(\tau)=\frac12n^2/\tau^2$.
At $\tau=R_i$ these equal two exactly for $n=\pm2R_i$ and, if
$R_i\in\{1,2\}$, for $m=\pm2/R_i$; this gives $m_{R_i}$ classes. Their
states have the dimensions
\[
 E_{0,2R_i}(\tau_i)=2e^{-2x_i},\qquad
 E_{2/R_i,0}(\tau_i)=2e^{2x_i}\quad(\text{if }R_i\in\{1,2\}).
\]
By Lemma~\ref{lem:col-states}(iii) and isolation, all other states of
spin zero of the family have dimension outside
$(2-2\eta_{\rm s},2+2\eta_{\rm s})$ when $a$ is small. Therefore
$\langle\mu_a^{\rm p},\phi_l\rangle=\mathsf p_l(w_1,\dots,w_k)$, where
$w_1,\dots,w_k$ are the numbers $2(e^{-2x_i}-1)$, $i=1,2$, together
with $2(e^{2x_i}-1)$ for those $i$ with $R_i\in\{1,2\}$. By
\eqref{eq:col-normal-form}, \eqref{eq:col-paired} and
\eqref{eq:col-scalar-actual},
\[
 \bigl|\mathsf p_l(w_1,\dots,w_k)-\mathsf p_l(0,z_1,\dots,z_{k-1})\bigr|
 \leq C\varepsilon_a^{1/3}\qquad(1\leq l\leq k).
\]
By Newton's identities the product of $k$ numbers is a polynomial with
rational coefficients in their power sums of degrees $1,\dots,k$. All
numbers involved are bounded by one, and the product of
$0,z_1,\dots,z_{k-1}$ vanishes. Hence
$|w_1\cdots w_k|\leq C\varepsilon_a^{1/3}$. Since
$|2(e^{\pm2x}-1)|\geq|x|$ for $|x|\leq\frac12$,
\begin{equation}\label{eq:col-pin-product}
 |x_1|^{m_{R_1}}|x_2|^{m_{R_2}}\leq C\varepsilon_a^{1/3},\qquad
 \text{hence}\qquad
 \min\{|x_1|,|x_2|\}\leq\bigl(C\varepsilon_a^{1/3}\bigr)^{1/k}
 \leq C\varepsilon_a^{1/12}.
\end{equation}
We define
\begin{equation}\label{eq:col-pin}
 \iota_a=\begin{cases}1,&|x_1|\leq|x_2|,\\2,&|x_1|>|x_2|,\end{cases}
 \qquad t_a=\tau_{3-\iota_a},\qquad R=R_{\iota_a},\quad T=R_{3-\iota_a},
\end{equation}
and $\mu_a^{\rm c}=\frac12\rhoF_R+\frac12\rhoF_{t_a}$. Thus the radius
with the smaller logarithmic displacement is replaced by its exact
limit. By \eqref{eq:col-lipschitz} and \eqref{eq:col-pin-product},
$|\langle\mu_a^{\rm p}-\mu_a^{\rm c},\phi\rangle|
=\frac12|\mathsf f_\phi(\tau_{\iota_a})-\mathsf f_\phi(R)|
\leq C_\phi\varepsilon_a^{1/12}$ for every weight test $\phi$.
Assertion (i) holds because $\tau_i\to R_i$, and $t_a\geq1$ for small
$a$: if $T>1$ this follows from (i), and if $T=1$ from Step~1.

\emph{Step 4: proof of \textup{(ii)}.} By \eqref{eq:sigma-R-t},
$\rho_a-\sigma(R,t_a)=\mu_a-\mu_a^{\rm c}$. By
\eqref{eq:col-normal-form}, \eqref{eq:col-paired} and Step~3,
\[
 \bigl|\langle\mu_a-\mu_a^{\rm c},\phi\rangle\bigr|
 \leq\varepsilon_a+C_\phi\varepsilon_a^{1/3}+C_\phi\varepsilon_a^{1/12}
 \leq C\,\varepsilon_a^{1/12},
\]
which is \eqref{eq:col-comparison-tests} with $K=K_n/12$.

\emph{Step 5: proof of \textup{(iii)}.} The statement about
$(\Delta_j,s_j)_j$ is Lemma~\ref{lem:col-windows}(ii). The statement
about $\mathfrak S(R,t_a)$ follows from Lemma~\ref{lem:col-windows}(i),
applied to the pair $(R,T)$ for each of the two possible values of
$\iota_a$, and from (i); note that
$\sigma(R,T)=\sigma(R_1,R_2)$. If $N_0=0$ there is nothing more to
prove. Otherwise $N_0\leq4$ by Lemma~\ref{lem:boundary-clusters}(iii).
For $1\leq l\leq2N_0-1$ let $\phi_{l}^{\mathcal W}$ be the weight test
\begin{equation}\label{eq:col-moment-tests}
 \phi_l^{\mathcal W}(X)=\vartheta^{\rm sp}\bigl(P^2-Q^2-s_0\bigr)\,
 \vartheta\Bigl(\frac{|X|^2-E_0}{\eta}\Bigr)
 \Bigl(\frac{|X|^2-E_0}{\eta}\Bigr)^l ,
\end{equation}
which is of the form \eqref{eq:col-window-test}. By
\eqref{eq:col-window-pairing} and the first part of (iii),
$\langle\rho_a,\phi_l^{\mathcal W}\rangle=\sum_iu_i^l$ and
$\langle\sigma(R,t_a),\phi_l^{\mathcal W}\rangle=\sum_i(u_i')^l$ with
$u_i=(y_i-E_0)/\eta$ and $u_i'=(y_i'-E_0)/\eta$, which lie in $(-1,1)$.
By (ii) these power sums differ by at most $C\varepsilon_a^{1/12}$, and
Lemma~\ref{lem:moment-matching}(i) with $k=N_0\leq4$ gives
$|y_i-y_i'|\leq C(\varepsilon_a^{1/12})^{1/7}=C\varepsilon_a^{1/84}$.
This is \eqref{eq:col-comparison-matching} with $K=K_n/84$.

\emph{Step 6: proof of \textup{(iv)}.} By
Lemma~\ref{lem:col-windows}(i), for $t$ close to $T$ the states of
$\mathfrak S(R,t)$ in the window are fixed states, which do not depend
on $t$, and the moving states of finitely many classes that do not
depend on $t$. By Lemma~\ref{lem:col-states}(iii) the dimension of a
moving state changes by at most $C|\tilde t_a-t_a|\leq Ce_a$ when $t_a$
is replaced by $\tilde t_a$. Lemma~\ref{lem:moment-matching}(ii) shows
that the ordered dimensions change by at most $Ce_a$.
\end{proof}

The exponent $\frac1{84}=\frac13\cdot\frac14\cdot\frac17$ is the product
of the losses in the pairing of four self-dual nodes, in the pinning,
where at most four scalar branches meet, and in the matching of at most
four states. The bound four in the last step is
Lemma~\ref{lem:boundary-clusters}(iii); it includes the clusters at the
points of the vacuum support, where the limit has at most three long
states.

\begin{corollary}[Matching of the low states]\label{cor:col-matching}
In the situation of Theorem~\ref{thm:comparison}, let $E_*\geq2$ and
$n\geq1$. There are constants $C$, $K$ and, for all sufficiently small
$a$ in the sequence, an injective map $j\mapsto j'$ from the set of
states of $\rho_a$ with $\Delta_j\leq E_*$ into the family
$\mathfrak S(R,t_a)$, whose image contains every state of
$\mathfrak S(R,t_a)$ of dimension at most $E_*-1$, such that $j'$ has
the spin of $j$ and the dimensions satisfy
\begin{equation}\label{eq:col-matching}
 |\Delta_j-\Delta'_{j'}|\leq C\,\bigl(a+b_a^{n+1}\bigr)^{1/84}(1+H_a)^{K}.
\end{equation}
The same holds for $\mathfrak S(R,\tilde t_a)$ when
$|\tilde t_a-t_a|\leq e_a\to0$, with the right side increased by
$Ce_a$.
\end{corollary}
\begin{proof}
Let $\mathfrak C$ be the finite set of pairs $(E_0,s_0)$ that occur as
states of $\sigma(R_1,R_2)$ with $E_0\leq E_*+1$, and choose
$\eta\in(0,\frac14]$ such that all windows $\mathcal W_\eta(E_0,s_0)$,
$(E_0,s_0)\in\mathfrak C$, are isolated for $\mathfrak S(R_1,R_2)$.
These windows are pairwise disjoint. Choose $E'\in(E_*,E_*+1)$ that is
not the dimension of a state of $\sigma(R_1,R_2)$, and let $U$ be the
set of $X$ with $|X|^2<E'$ that lie in the closure of none of the
windows $\mathcal W_{\eta/2}(E_0,s_0)$, $(E_0,s_0)\in\mathfrak C$. This
is a bounded open set, invariant under the reflections, its boundary
does not meet $\supp\sigma(R_1,R_2)$, and no state of
$\sigma(R_1,R_2)$ is supported in it. By
Corollary~\ref{cor:cluster-stabilization}, for small $a$ no state of
$\rho_a$ is supported in $U$. The four physical points of a state have
the same squared norm and the same spin, so a state with
$\Delta_j<E'$ is either supported in $U$ or supported in the closure of
one of the windows $\mathcal W_{\eta/2}(E_0,s_0)$. Hence every state of
$\rho_a$ with $\Delta_j\leq E_*$ is supported in one of the windows
$\mathcal W_\eta(E_0,s_0)$, $(E_0,s_0)\in\mathfrak C$. The same holds
for every state of $\mathfrak S(R,t_a)$ of dimension at most $E_*-1$: a
fixed state is a state of $\sigma(R_1,R_2)$, and a moving state of a
class $\{\pm(m,n)\}$ satisfies $|E_{m,n}(t_a)-E_{m,n}(T)|<\eta$ for
small $a$, by Lemma~\ref{lem:col-states}(iii), while
$(E_{m,n}(T),mn)$ is a state of $\sigma(R_1,R_2)$ of dimension at most
$E_*$. In each window, Theorem~\ref{thm:comparison}(iii) provides the
same number of states of the two families and the bound
\eqref{eq:col-comparison-matching} for their ordered dimensions. We let
$j'$ be the state of $\mathfrak S(R,t_a)$ in the window of $j$ with the
same position in the order by dimension, ties being resolved by a fixed
enumeration. The last assertion follows in the same way from
Theorem~\ref{thm:comparison}(iv).
\end{proof}

\subsection{Kernel data at a pair of half-integers and their collisions}
\label{subsec:col-data}

We now fix the kernels that will be used at the moving radius. Since the
radius is not a limit of the sequence, the hypotheses
\textup{(H1)--(H4)} and \textup{(S1)--(S5)} of
Section~\ref{subsec:ker-families} are replaced by quantitative
statements on a punctured neighbourhood of $T$.

\paragraph{Collision data.}
Let $R,T$ be half-integers with $1\leq R,T\leq R_{\max}$. We put
\begin{equation}\label{eq:col-data}
 I=\bigl[\tfrac12,\,R_{\max}+1\bigr],\qquad\ell=1,\qquad
 p=\text{the smallest odd integer greater than }(R_{\max}+1)^2+2,
\end{equation}
so that \eqref{eq:ker-p-conditions} holds, $T$ is an interior point of
$I$ also when $T=1$, and $p\geq7$. As in
Section~\ref{subsec:ker-families}, $p_k=p+k$,
$Y_\nu(t)=[t,\nu/t]$, $B_k(t)=Y_{p_k}(t)$ and
$E_\nu(t)=\frac12(t^2+\nu^2/t^2)=E_{1,\nu}(t)$; the function $E_p$ is
strictly decreasing on $I$, with $E_p'(t)=t-p^2/t^3\leq-4/t$ there.
\begin{itemize}
\item If $R\notin\{1,2\}$, the \emph{product data} are
 \[
 U=4R,\qquad V_j=2(4R+3+j),\qquad A_j=[U,V_j]\quad(j=0,1,2).
 \]
 Then $A_j=[4\cdot R,\,2R(4R+3+j)/R]\in\Lambda_R$, $U\geq6$,
 $V_j\geq18$ and $V_j-U=4R+6+2j\geq3$, so
 \eqref{eq:ker-A-conditions} holds, with $\Delta V=2$. The polynomials
 are the ten functions $\Phi^*_t$, $\Phi^{j,k}_t$ of
 \eqref{eq:ker-product-family}.
\item If $R\in\{1,2\}$, the \emph{sum data} are $w=3$, so that
 $W(t)=Y_3(t)=[t,3/t]$ and $\mathcal N=\{p_0,p_1,p_2,3\}$. The
 polynomials are the four functions
 $\Phi^{(\nu)}_t=\Omega\,S_{Y_\nu(t)}S_{Y_\nu(t)^\sharp}$,
 $\nu\in\mathcal N$. Since $T^2\neq3$ and $T^2<p$, the points
 $Y_\nu(T)$, $\nu\in\mathcal N$, are off both axes.
\end{itemize}
In both cases the polynomials vanish on the set $\Sigma(t)$ of
\eqref{eq:ker-Sigma-t} for every $t>0$, as shown in
Section~\ref{subsec:ker-families}. Their centres are written as in
\eqref{eq:ker-product-centres} and Lemma~\ref{lem:kernel-fourier}(ii),
\begin{align*}
 \xi&=\eta_1Y+\eta_2Y^\sharp+\eta_3B_k(t)+\eta_4B_k(t)^\sharp
 &&(Y\in\{C,A_0,A_1,A_2\}),\\
 \xi&=\zeta+\eta_1Y_\nu(t)+\eta_2Y_\nu(t)^\sharp
 &&(\zeta\in\{0,\pm C,\pm C^\sharp\}),
\end{align*}
with signs $\eta_i\in\{-1,0,1\}$; the number $|\eta|$ of nonzero signs
is the \emph{length} of the centre. By
Lemma~\ref{lem:kernel-fourier}, the coefficient of a centre of length
$|\eta|$ is $\frac1{16}(-\frac12)^{|\eta|}$ for the product
polynomials; for the sum polynomials it is positive for
$(\zeta=0,|\eta|\in\{0,2\})$ and $(\zeta\neq0,|\eta|=1)$ and negative
for $(\zeta=0,|\eta|=1)$ and $(\zeta\neq0,|\eta|\in\{0,2\})$.

All these centres, and the row preimages $x_{l,k,j}(t)$ of
\eqref{eq:ker-row-preimages} in the case of sum data, have the form
\eqref{eq:ker-general-centre},
\begin{equation}\label{eq:col-laurent-point}
 \xi(t)=\bigl[a_1+b_1t+b_2\nu/t,\ a_2+b_2t+b_1\nu/t\bigr],\qquad
 a_1,a_2,b_1,b_2\in\ZZ,\quad\nu\geq1,
\end{equation}
with
\begin{equation}\label{eq:col-ab}
\begin{aligned}
 &[a_1,a_2]=\eta_1Y+\eta_2Y^\sharp,\quad(b_1,b_2)=(\eta_3,\eta_4),\quad
 \nu=p_k&&\text{(product centres)},\\
 &[a_1,a_2]=\zeta,\quad(b_1,b_2)=(\eta_1,\eta_2)&&\text{(sum centres)},\\
 &[a_1,a_2]=[2,\,2-2l],\quad(b_1,b_2)=(-k,-j),\quad\nu=3
 &&\text{(row preimages)}.
\end{aligned}
\end{equation}
We call these finitely many maps $t\mapsto\xi(t)$ the \emph{objects} of
the data and denote their set by $\mathfrak O$. Let $\varrho_1\geq2$ be
a bound for $|\xi(t)|$, $\xi\in\mathfrak O$, $t\in I$, and let
\begin{equation}\label{eq:col-E-star}
 E_*=(\varrho_1+3)^2 .
\end{equation}
The \emph{reference branches} are the constant maps with value in
$(V\cup\Lambda_R\cup\Lambda_{1/R})\cap\overline{D(0,\varrho_1+2)}$ and
the maps $t\mapsto[mt,n/t]$ and $t\mapsto[m/t,nt]$ with integers
$|m|,|n|\leq N_1$, where $N_1$ is so large that every point of
$\Lambda_t\cup\Lambda_{1/t}$ of norm at most $\varrho_1+2$, for some
$t\in I$, is the value at $t$ of one of them. Their set $\mathfrak B$ is
finite, and
\begin{equation}\label{eq:col-branches}
 \Sigma(t)\cap\overline{D(0,\varrho_1+2)}
 \subset\{\lambda(t):\lambda\in\mathfrak B\}\subset\Sigma(t)
 \qquad(t\in I).
\end{equation}

\begin{lemma}[Zeros of order at most two]\label{lem:col-laurent}
Let $T>0$ and let $\mathfrak F$ be a finite set of real functions on
$(0,\infty)$, each of one of the two forms
\[
 f(t)=\alpha t+\beta+\gamma/t\qquad\text{or}\qquad
 f(t)=\alpha t^2+\beta+\gamma/t^2,\qquad\alpha,\beta,\gamma\in\RR .
\]
There are $\varepsilon_0\in(0,\frac12T]$ and $c>0$ such that for every
$f\in\mathfrak F$ and every $t$ with $0<|t-T|\leq\varepsilon_0$:
\begin{enumerate}[(i)]
\item either $f$ vanishes identically, or $|f(t)|\geq c\,|t-T|^2$;
\item either $f$ is constant with an integer value, or
 $|\sin(\pi f(t))|\geq c\,|t-T|^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $f\not\equiv0$. In the first case $tf(t)=\alpha t^2+\beta t+\gamma$
is a nonzero polynomial of degree at most two in $t$; in the second,
$t^2f(t)=\alpha s^2+\beta s+\gamma$ is a nonzero polynomial of degree at
most two in $s=t^2$. Such a polynomial vanishes at $T$, respectively at
$s=T^2$, to an order $k\in\{0,1,2\}$, so its quotient by $(t-T)^k$,
respectively $(s-T^2)^k$, is continuous and nonzero at that point, and
bounded below in modulus on a neighbourhood. Since
$|s-T^2|=|t-T|(t+T)\geq T|t-T|$ and $|t-T|\leq1$ may be assumed, this
gives $|f(t)|\geq c|t-T|^k\geq c|t-T|^2$ near $T$.

(ii) If $f(T)\notin\ZZ$, then $\dist(f(t),\ZZ)$ is bounded below near
$T$. If $f(T)=N\in\ZZ$, then $f-N$ is of the same form and does not
vanish identically unless $f$ is the constant $N$; by (i),
$|f(t)-N|\geq c|t-T|^2$, and $|f(t)-N|=\dist(f(t),\ZZ)$ near $T$. In
both cases \eqref{eq:ker-sine-distance} gives the claim.
\end{proof}

The exponent two cannot be improved for functions of the first form:
\begin{equation}\label{eq:col-double-zero}
 2-t-\frac1t=-\frac{(t-1)^2}{t} .
\end{equation}
Differences of this kind occur for the data above when $T=1$. For
instance, the first light-cone coordinate of the centre
$C-Y_\nu(t)-Y_\nu(t)^\sharp=[2-t-\nu/t,\,-t-\nu/t]$ differs from that of
the point $[(1-\nu)/t,\,-(1+\nu)t]\in\Lambda_{1/t}$ by
\eqref{eq:col-double-zero}. We do not decide in which cases the distance
between two points is in fact of first order, and use the quadratic
bound throughout.

\begin{lemma}[Quadratic bounds for collisions]
\label{lem:quadratic-collisions}
Let collision data be given. There are $\varepsilon_0\in(0,\frac14]$,
$c_0\in(0,1]$, $\varpi_0\in(0,1]$ and $\lambda_0>0$ such that
$[T-\varepsilon_0,T+\varepsilon_0]$ is contained in the interior of $I$
and the following hold for every $t$ with
$0<\theta:=|t-T|\leq\varepsilon_0$.
\begin{enumerate}[(i)]
\item \emph{Separations.} For every object $\xi\in\mathfrak O$ and every
 $\lambda\in\mathfrak O\cup\mathfrak B$, either $\xi$ and $\lambda$
 coincide identically on $I$, or
 $|\xi(t)-\lambda(t)|\geq c_0\,\theta^2$. Consequently
 \begin{equation}\label{eq:col-separation}
 \dist\bigl(\xi(t),\,\Sigma(t)\setminus\{\xi(t)\}\bigr)
 \geq c_0\,\theta^2\qquad(\xi\in\mathfrak O),
 \end{equation}
 and $\xi(t)\in\Sigma(t)$ if and only if $\xi$ coincides identically
 with a reference branch.
\item \emph{Sines.} For each of the phases $f$ listed in
 Table~\ref{tab:col-phases},
 $|\sin(\pi f(t))|\geq c_0\,\theta^2$; that is, the factor $S_Y$ in the
 second column satisfies
 \begin{equation}\label{eq:col-sine-bound}
 S_Y(X_0)\geq c_0^2\,\theta^4
 \end{equation}
 at the target $X_0$ in the first column.
\item \emph{Anchors.} The points $(\pm1,\pm1)$, $A_j$, $B_k(t)$ and
 $Y_\nu(t)$, $\nu\in\mathcal N$, that occur in the data have momentum
 coordinates of modulus at least $\varpi_0$, and the rates
 \eqref{eq:ker-rate} of the intended zeros satisfy
 \[
 \lambda(A_j,C),\ \lambda(A_j,C^\sharp),\
 \lambda\bigl(B_k(t),B_0(t)\bigr)\ (k=1,2),\
 \lambda\bigl(Y_\nu(t),B_0(t)\bigr)\ (\nu\in\{p_1,p_2,3\})
 \ \geq\lambda_0 .
 \]
\end{enumerate}
\end{lemma}

\begin{table}[ht]
\centering
\begin{tabular}{llll}
\toprule
data & target $X_0$ & factor $S_Y$ & phase $f(t)=B(X_0,Y)$\\
\midrule
product & $A_j$\ \ $(j=0,1,2)$ & $S_{B_0(t)}$ & $pU/t+V_jt$\\
product & $A_j$\ \ $(j=0,1,2)$ & $S_{B_0(t)^\sharp}$ & $Ut+pV_j/t$\\
product & $B_k(t)$\ \ $(k=1,2)$ & $S_C$ & $2p_k/t$\\
product & $B_k(t)$\ \ $(k=1,2)$ & $S_{C^\sharp}$ & $2t$\\
product & $B_k(t)$\ \ $(k=1,2)$ & $S_{B_0(t)^\sharp}$ & $t^2+pp_k/t^2$\\
sum & $Y_\nu(t)$\ \ $(\nu\in\{p_1,p_2,3\})$ & $S_{C^\sharp}$ & $2t$\\
sum & $Y_\nu(t)$\ \ $(\nu\in\{p_1,p_2,3\})$ & $S_{B_0(t)^\sharp}$
 & $t^2+p\nu/t^2$\\
sum & $[2,2]$ & $S_{B_0(t)}$ and $S_{B_0(t)^\sharp}$ & $2(t+p/t)$\\
\bottomrule
\end{tabular}
\caption{The factors that are required to be different from zero at the
targets of the local-zero arguments, and their phases. The intended
zeros are not listed: they are $B(A_j,C)=2V_j$, $B(A_j,C^\sharp)=2U$,
$B(B_k(t),B_0(t))=p+p_k$ and $B(Y_\nu(t),B_0(t))=p+\nu$, which are
integers for all $t$.}
\label{tab:col-phases}
\end{table}

\begin{proof}
(i) The light-cone coordinates of the elements of
$\mathfrak O\cup\mathfrak B$ are functions of the first form in
Lemma~\ref{lem:col-laurent}. We apply that lemma to the finitely many
coordinate differences of pairs $(\xi,\lambda)$. If $\xi\not\equiv\lambda$,
one coordinate difference $f$ does not vanish identically, and
$|\xi(t)-\lambda(t)|\geq|f(t)|/\sqrt2\geq c\theta^2/\sqrt2$, because
$|x|^2=\frac12(u_x^2+v_x^2)$. For \eqref{eq:col-separation}, let
$y\in\Sigma(t)$, $y\neq\xi(t)$. If $|y|>\varrho_1+2$, then
$|y-\xi(t)|>2\geq c_0\theta^2$. Otherwise $y=\lambda(t)$ for some
$\lambda\in\mathfrak B$ by \eqref{eq:col-branches}, and
$\lambda\not\equiv\xi$. The last assertion follows from
\eqref{eq:col-branches} in the same way.

(ii) The phases are computed from $B(X,Y)=u_Xv_Y+v_Xu_Y$ with
$B_0(t)=[t,p/t]$, $B_0(t)^\sharp=[p/t,t]$, $C=[2,0]$,
$C^\sharp=[0,2]$. Each is of one of the two forms of
Lemma~\ref{lem:col-laurent} and is not constant, since its coefficients
of $t$, $1/t$, respectively $t^2$, $1/t^2$, are positive integers or
vanish, and not all of them vanish. Lemma~\ref{lem:col-laurent}(ii)
applies.

(iii) The points $(\pm1,\pm1)$ and $A_j$ are fixed and off both axes,
because $U\neq V_j$. For $t\in I$ the momentum coordinates of
$B_k(t)=[t,p_k/t]$ are $\frac12(p_k/t\pm t)$, of modulus at least
$1/t$, because $p_k>t^2+2$. For $\nu=3$ the coordinates of $Y_3(t)$
are $\frac12(t\pm3/t)$, which do not vanish at $t=T$ because
$T^2\neq3$, hence are bounded away from zero near $T$. The rates are
\[
 \frac{2V_j}{|U^2-V_j^2|},\qquad\frac{2U}{|U^2-V_j^2|},\qquad
 \frac{k}{p_k^2/t^2-t^2},\qquad\frac{|p-\nu|}{|t^2-\nu^2/t^2|},
\]
by \eqref{eq:ker-rate}; they are positive and continuous near $T$,
since $p\neq\nu$ for $\nu\in\{p_1,p_2,3\}$. We choose $\varepsilon_0$
so small that all the statements hold.
\end{proof}

Two of these factors are bounded below by a positive constant near a
radius that is not a half-integer, as in Section~\ref{sec:kernels}, but
vanish at $t=T$ in the present situation. First, the phase $2t$ of
$S_{C^\sharp}$ is an integer at every half-integer $T$, so
$\sin^2(2\pi t)$ vanishes at $t=T$. Secondly, if $A_j\in\Lambda_T$ or
$A_j\in\Lambda_{1/T}$, then the phase of $S_{B_0(t)}$, respectively of
$S_{B_0(t)^\sharp}$, at $A_j$ is an integer at $t=T$, because
$B_0(T)\in\Lambda_T$, $B_0(T)^\sharp\in\Lambda_{1/T}$ and these lattices
are integral for $B$. Neither factor is bounded below by a constant near
$T$; both are covered by the bound $c_0^2\theta^4$.

The next lemma determines which incidences between the centres and the
reference lattices hold at a radius close to $T$ and different from
$T$. By Lemma~\ref{lem:quadratic-collisions}(i) these are exactly the
incidences that hold identically in $t$, and those are read off from
the integers \eqref{eq:col-ab}. We write
\[
 \mu^{\rm c}_t=\tfrac12\rhoF_R+\tfrac12\rhoF_t
 =\tfrac14\bigl(e_R+e_{1/R}+e_t+e_{1/t}\bigr),\qquad
 \sigma(R,t)=\mu^{\rm c}_t-\nu_{\vac}.
\]

\begin{lemma}[Incidences at the moving radius]
\label{lem:col-incidences}
Let collision data be given and let $0<|t-T|\leq\varepsilon_0$. Let
$\xi\in\mathfrak O$ be given by \eqref{eq:col-laurent-point}.
\begin{enumerate}[(i)]
\item $\xi(t)\in\Lambda_t$ if and only if $a_1=a_2=0$ and $b_2=0$;
 $\xi(t)\in\Lambda_{1/t}$ if and only if $a_1=a_2=0$ and $b_1=0$;
 $\xi(t)\in V\cup\Lambda_R\cup\Lambda_{1/R}$ if and only if
 $b_1=b_2=0$ and $[a_1,a_2]\in V\cup\Lambda_R\cup\Lambda_{1/R}$.
 Consequently
 \begin{equation}\label{eq:col-generic-mass}
 \mu^{\rm c}_t(\{\xi(t)\})=\tfrac14\Bigl(\one_{\{a=0,\,b_2=0\}}
 +\one_{\{a=0,\,b_1=0\}}
 +\one_{\{b=0\}}\,(e_R+e_{1/R})(\{[a_1,a_2]\})\Bigr).
 \end{equation}
\item The centres of the polynomials have the positions and masses
 listed in Table~\ref{tab:col-centres}. In particular: the only centre
 at the origin is the one of length zero; every other centre with a
 positive coefficient lies outside $V$; every centre with a negative
 coefficient either lies outside $\Sigma(t)$ and has mass zero, or is
 one of the points $\pm C$, $\pm C^\sharp$, $\pm A_j$, $\pm A_j^\sharp$,
 $\pm Y_\nu(t)$, $\pm Y_\nu(t)^\sharp$, with the mass given in the
 table.
\item The row preimages $x_{l,k,j}(t)$ with $(k,j)\neq(0,0)$ lie outside
 $\Sigma(t)$. The three others are $[2,2]=(2,0)$, $[2,0]=(1,1)$ and
 $[2,-2]=(0,2)$; for $R\in\{1,2\}$ they have
 $\mu^{\rm c}_t$-mass $\frac12$.
\end{enumerate}
\end{lemma}

\begin{table}[ht]
\centering\small
\begin{tabular}{lllll}
\toprule
centres & sign & $[a_1,a_2]$, $(b_1,b_2)$ & position at $t$
 & $\mu^{\rm c}_t$-mass\\
\midrule
\multicolumn{5}{l}{\emph{Product data}, $Y\in\{C,A_0,A_1,A_2\}$,
 $B=B_k(t)$}\\
$0$ & $+$ & $a=0$, $b=0$ & origin & $1$\\
$\pm C$, $\pm C^\sharp$ & $-$ & $a\neq0$, $b=0$
 & in $V$, off both axes & $\frac14$\\
$\pm A_j$, $\pm A_j^\sharp$ & $-$ & $a\neq0$, $b=0$
 & in $\Lambda_R\cup\Lambda_{1/R}$, not in $V$ & $\frac14n_j^0$\\
$\pm B$ & $-$ & $a=0$, $b=(\pm1,0)$ & in $\Lambda_t$ only
 & $\frac14$\\
$\pm B^\sharp$ & $-$ & $a=0$, $b=(0,\pm1)$ & in $\Lambda_{1/t}$ only
 & $\frac14$\\
$\pm Y\pm Y^\sharp$ & $+$ & $a\neq0$, $b=0$ & fixed, not in $V$
 & $\frac14(e_R+e_{1/R})$\\
$\pm B\pm B^\sharp$ & $+$ & $a=0$, $b_1b_2\neq0$
 & not in $\Sigma(t)$ & $0$\\
other centres of length $2$ & $+$ & $a\neq0$, $b\neq0$
 & not in $\Sigma(t)$ & $0$\\
length $3$ & $-$ & $a\neq0$, $b\neq0$ & not in $\Sigma(t)$ & $0$\\
length $4$ & $+$ & $a\neq0$, $b\neq0$ & not in $\Sigma(t)$ & $0$\\
\midrule
\multicolumn{5}{l}{\emph{Sum data}, $\nu\in\mathcal N$}\\
$0$ & $+$ & $a=0$, $b=0$ & origin & $1$\\
$\pm Y_\nu$ & $-$ & $a=0$, $b=(\pm1,0)$ & in $\Lambda_t$ only
 & $\frac14$\\
$\pm Y_\nu^\sharp$ & $-$ & $a=0$, $b=(0,\pm1)$ & in $\Lambda_{1/t}$ only
 & $\frac14$\\
$\pm Y_\nu\pm Y_\nu^\sharp$ & $+$ & $a=0$, $b_1b_2\neq0$
 & not in $\Sigma(t)$ & $0$\\
$\pm C$, $\pm C^\sharp$ & $-$ & $a\neq0$, $b=0$
 & in $V\cap\Lambda_R\cap\Lambda_{1/R}$ & $\frac12$\\
$\zeta\neq0$, $|\eta|=1$ & $+$ & $a\neq0$, $b\neq0$
 & not in $\Sigma(t)$ & $0$\\
$\zeta\neq0$, $|\eta|=2$ & $-$ & $a\neq0$, $b\neq0$
 & not in $\Sigma(t)$ & $0$\\
\bottomrule
\end{tabular}
\caption{The centres of the collision kernels at a radius $t$ with
$0<|t-T|\leq\varepsilon_0$. Here $n_j^0=1$ if $A_j\notin\Lambda_{1/R}$
and $n_j^0=2$ if $A_j\in\Lambda_{1/R}$, and $a=[a_1,a_2]$,
$b=(b_1,b_2)$ are the integers of \eqref{eq:col-ab}.}
\label{tab:col-centres}
\end{table}

\begin{proof}
(i) Suppose that $\xi(t)=[mt,n/t]\in\Lambda_t$. Since
$|\xi(t)|\leq\varrho_1$, the map $\lambda(t')=[mt',n/t']$ is a
reference branch with $\lambda(t)=\xi(t)$, and
Lemma~\ref{lem:quadratic-collisions}(i) shows that $\xi\equiv\lambda$
on $I$. By the first line of \eqref{eq:ker-identities}, whose proof
uses only that the two coordinate equations hold identically and that
$\nu\neq0$, this implies $a_1=a_2=0$ and $b_2=0$. Conversely, if
$a=0$ and $b_2=0$, then $\xi(t)=[b_1t,\,b_1\nu/t]\in\Lambda_t$. The
statement for $\Lambda_{1/t}$ follows in the same way from the second
line of \eqref{eq:ker-identities}, with
$\xi(t)=[b_2\nu/t,\,b_2t]$ in the converse, and the statement for fixed
points from the third line. Formula \eqref{eq:col-generic-mass}
follows, because each of the four combs gives mass one to each of its
points.

(ii) For a product centre, $[a_1,a_2]=\eta_1Y+\eta_2Y^\sharp
=[\eta_1u_Y+\eta_2v_Y,\ \eta_1v_Y+\eta_2u_Y]$ with $Y=[u_Y,v_Y]$ equal
to $[2,0]$ or to $[U,V_j]$. Since $u_Y^2\neq v_Y^2$, this vector
vanishes only for $\eta_1=\eta_2=0$; for $\eta_1\eta_2\neq0$ its
coordinates are $\pm(u_Y+v_Y)$ twice or $\pm(u_Y-v_Y)$ with opposite
signs. The columns of the table for $[a_1,a_2]$ and $(b_1,b_2)$ follow
from \eqref{eq:col-ab}, and the positions and masses from (i), as
follows.

\emph{Length one, fixed.} The point $C=[2,0]$ lies in $\Lambda_r$ if and
only if $2/r\in\ZZ$ and in $\Lambda_{1/r}$ if and only if $2r\in\ZZ$.
For product data $2R\in\ZZ$ and $2/R\notin\ZZ$, because
$R\notin\{1,2\}$; so $(e_R+e_{1/R})(\{C\})=1$ and the mass is
$\frac14=\nu_{\vac}(\{C\})$. For sum data both numbers are integers and
the mass is $\frac12$. The same holds at $-C$ and $\pm C^\sharp$ by the
invariance of $\mu^{\rm c}_t$ under the reflections. The points
$A_j$ belong to $\Lambda_R$ by construction, so
$(e_R+e_{1/R})(\{A_j\})=n_j^0\in\{1,2\}$, and they are not in $V$
because $U,V_j\geq3$. By (i) none of these fixed points lies in
$\Lambda_t\cup\Lambda_{1/t}$, since $a\neq0$.

\emph{Length one, moving.} For $\pm B_k(t)$ and $\pm Y_\nu(t)$ we have
$a=0$ and $b=(\pm1,0)$, and for their images under $\sharp$,
$b=(0,\pm1)$. By (i) the first lie in $\Lambda_t$ and not in
$\Lambda_{1/t}\cup V\cup\Lambda_R\cup\Lambda_{1/R}$, the second in
$\Lambda_{1/t}$ only, and the mass is $\frac14$.

\emph{Fixed centres of length two.} For $\pm Y\pm Y^\sharp$ the
coordinates are $\pm2$ for $Y=C$, so the point is $\pm(2,0)$ or
$\pm(0,2)$ in momentum coordinates, and they have modulus at least $3$
for $Y=A_j$, by \eqref{eq:ker-A-conditions}; in both cases the point is
not in $V$. Its mass may be positive.

\emph{All other centres.} If $a=0$ and $b_1b_2\neq0$, or if $a\neq0$ and
$b\neq0$, none of the three conditions of (i) holds, so
$\xi(t)\notin\Sigma(t)$ and the mass vanishes. This applies to the
centres $\pm B\pm B^\sharp$ and $\pm Y_\nu\pm Y_\nu^\sharp$, to the
product centres of length two with one fixed and one moving vector, to
those of length three and four, in which at least one of
$\eta_1,\eta_2$ and at least one of $\eta_3,\eta_4$ is different from
zero, and to the sum centres with $\zeta\neq0$ and $\eta\neq0$.

The summary in (ii) follows by inspection of the table and of the signs
of the coefficients recalled before \eqref{eq:col-laurent-point}.

(iii) For $(k,j)\neq(0,0)$ we have $a=[2,2-2l]\neq0$ and $b\neq0$, so
(i) applies. For $k=j=0$ the points are fixed, and for $R\in\{1,2\}$
each of $[2,2]$, $[2,0]$, $[2,-2]$ lies in $\Lambda_R$ and in
$\Lambda_{1/R}$, because $2R$ and $2/R$ are integers.
\end{proof}

The hypotheses on the integer data that enter this analysis are that
$R\neq2$ and $R\neq1$ for product data (so that $C\notin\Lambda_R$),
that $U\neq V_j$, and that the integers $\nu$ are different from zero;
the parity of $p$ is used only in
Lemma~\ref{lem:three-projection}. In the limit $t\to T$ further
incidences appear: $B_k(T)$ lies in $\Lambda_R$ when $R=T$, the centres
$\pm C$ lie in $\Lambda_{1/T}$, and $\pm C^\sharp$ in $\Lambda_T$, for
every half-integer $T$ (and in both lattices when $T\in\{1,2\}$), and
$A_j$ may lie in $\Lambda_T\cup\Lambda_{1/T}$. These are the collisions.
The masses in Table~\ref{tab:col-centres} are those at the moving
radius, not the larger limiting ones.

\begin{lemma}[Mass balance at an arbitrary radius]
\label{lem:col-mass-balance}
Let $r_1,\dots,r_k>0$ and let
$\Phi=\sum_{i\in\Xi}c_ie^{2\pi iB(\cdot,\xi_i)}$ be a trigonometric
polynomial as in \eqref{eq:ker-trig-polynomial} that vanishes on
$\Lambda_{r_1}\cup\dots\cup\Lambda_{r_k}$. Then
$\sum_{i\in\Xi}c_i\,e_{r_l}(\{\xi_i\})=0$ for every $l$. In particular,
for collision data, every polynomial $\Phi_t$ of the data and every
$t>0$,
\begin{equation}\label{eq:col-mass-balance}
 \sum_{i\in\Xi}c_i\,\mu^{\rm c}_t(\{\xi_i(t)\})=0 .
\end{equation}
\end{lemma}
\begin{proof}
Let $r=r_l$ and $0<\epsilon\leq1$. The function $\Phi_\epsilon$ of
\eqref{eq:ker-broad-narrow} is a Schwartz function vanishing on
$\Lambda_r$, and $\mathbb Se_r=e_r$ by \eqref{eq:circle-invariance}.
By \eqref{eq:ker-fourier},
\[
 0=\epsilon^2\langle e_r,\Phi_\epsilon\rangle
 =\epsilon^2\langle e_r,\mathbb S\Phi_\epsilon\rangle
 =\sum_{i\in\Xi}c_i\sum_{\lambda\in\Lambda_r}
 e^{-2\pi|\lambda-\xi_i|^2/\epsilon^2}.
\]
The inner sums are dominated by the convergent sums
$\sum_\lambda e^{-2\pi|\lambda-\xi_i|^2}$ and converge to
$e_r(\{\xi_i\})$ as $\epsilon\to0$. For collision data the polynomials
vanish on $\Sigma(t)\supset\Lambda_R\cup\Lambda_{1/R}\cup\Lambda_t
\cup\Lambda_{1/t}$.
\end{proof}

\subsection{The resolved peak budget}
\label{subsec:col-budget}

The kernel estimates at the moving radius use the following three
properties of a sequence. The exponents $1000$ and $60$ are convenient
fixed numbers; what is needed of them is recorded in
Remark~\ref{rem:col-exponents}.

\begin{definition}[Resolved sequences]\label{def:col-resolved}
Let collision data be given, with $\varepsilon_0$ as in
Lemma~\ref{lem:quadratic-collisions} and $E_*$ as in
\eqref{eq:col-E-star}. A \emph{resolved sequence} for these data is an
admissible sequence of gap $g$ converging to $\sigma(R,T)$, together
with radii $t_a\in I$, such that for all sufficiently small $a$ in the
sequence, with $\theta_a=|t_a-T|$:
\begin{enumerate}[(K1)]
\item $0<\theta_a\leq\varepsilon_0$, $\theta_a\to0$, and
 $a\leq\theta_a^{1000}$;
\item there is an injective map $j\mapsto j'$ from the set of states of
 $\rho_a$ with $\Delta_j\leq E_*$ into the family
 $\mathfrak S(R,t_a)$, whose image contains every state of
 $\mathfrak S(R,t_a)$ of dimension at most $E_*-1$, such that $j'$ has
 the spin of $j$ and $|\Delta_j-\Delta'_{j'}|\leq\theta_a^{60}$;
\item some state of $\rho_a$ has spin $p$ and dimension exactly
 $E_p(t_a)$.
\end{enumerate}
We call $\theta_a$ the \emph{collision scale}, and put
\begin{equation}\label{eq:col-resolving-radius}
 \varrho_a=c_\varrho\,\theta_a^2,\qquad c_\varrho=\tfrac14c_0,\qquad
 \kappa_a=c_0^2\,\theta_a^4 ,
\end{equation}
with $c_0$ as in Lemma~\ref{lem:quadratic-collisions}.
\end{definition}

In (K2), if a state $j$ has weights $(h,\bar h)$ and $j'$ has weights
$(h',\bar h')$, then $|h-h'|=|\bar h-\bar h'|
=\frac12|\Delta_j-\Delta'_{j'}|$, and $|\sqrt x-\sqrt{x'}|\leq
\sqrt{|x-x'|}$ for $x,x'\geq0$. Hence, for each of the four sign
patterns $\sigma$,
\begin{equation}\label{eq:col-momentum-matching}
 \bigl|X_j^\sigma-X_{j'}^{\prime\,\sigma}\bigr|\leq\theta_a^{30},
\end{equation}
where $X^{\prime\,\sigma}_{j'}$ denotes the physical point of $j'$ with
the sign pattern $\sigma$. This holds also when a weight of $j'$
vanishes.

\begin{lemma}[Exact counts on the resolving scale]
\label{lem:col-counts}
Let a resolved sequence be given. For all sufficiently small $a$, every
object $\xi\in\mathfrak O$, and $x=\xi(t_a)$:
\begin{enumerate}[(i)]
\item a pair $(j,\sigma)$ satisfies $X_j^\sigma\in D(x,\varrho_a)$ if
 and only if $\Delta_j\leq E_*$ and
 $X_{j'}^{\prime\,\sigma}=x$; in this case
 $|X_j^\sigma-x|\leq\theta_a^{30}$. Consequently
 \begin{equation}\label{eq:col-exact-count}
 \rho_a\bigl(D(x,\varrho_a)\bigr)=\sigma(R,t_a)(\{x\})
 =\mu^{\rm c}_{t_a}(\{x\})-\nu_{\vac}(\{x\}),
 \end{equation}
 and $D(x,2\varrho_a)$ contains no point of $V$ other than possibly
 $x$.
\item If $x$ is off both axes, then exactly
 $N_x=4\sigma(R,t_a)(\{x\})$ states of $\rho_a$ have a physical point
 in $D(x,\varrho_a)$. They have the spin $P_x^2-Q_x^2$ of $x$, and
 their dimensions satisfy $|\Delta_j-|x|^2|\leq\theta_a^{60}$. We call
 them the \emph{states at $x$}.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $a$ be so small that (K1) and (K2) hold and
$\theta_a^{30}<\varrho_a\leq\frac12$. By \eqref{eq:col-separation} and
the choice of $c_\varrho$,
\begin{equation}\label{eq:col-buffer}
 D(x,4\varrho_a)\cap\Sigma(t_a)\subset\{x\},
\end{equation}
and $V\cup\supp\sigma(R,t_a)\subset\Sigma(t_a)$ by
\eqref{eq:ker-limit-masses}.

(i) Let $X_j^\sigma\in D(x,\varrho_a)$. Then
$\Delta_j=|X_j^\sigma|^2\leq(\varrho_1+1)^2\leq E_*$, so $j'$ is
defined, and by \eqref{eq:col-momentum-matching} the point
$X_{j'}^{\prime\,\sigma}$ of $\supp\sigma(R,t_a)$ lies in
$D(x,2\varrho_a)$; by \eqref{eq:col-buffer} it equals $x$. Conversely,
let $\mathsf s$ be a state of $\mathfrak S(R,t_a)$ with a physical point
at $x$. Its dimension is $|x|^2\leq\varrho_1^2\leq E_*-1$, so
$\mathsf s=j'$ for a unique state $j$ with $\Delta_j\leq E_*$, and
$|X_j^\sigma-x|\leq\theta_a^{30}<\varrho_a$ for the corresponding sign
pattern. Thus $(j,\sigma)\mapsto(j',\sigma)$ is a bijection between the
pairs with $X_j^\sigma\in D(x,\varrho_a)$ and the pairs consisting of a
state of $\mathfrak S(R,t_a)$ and a sign pattern with physical point
$x$. Each pair carries mass $\frac14$ in $\rho_a$, respectively in
$\sigma(R,t_a)$ by Lemma~\ref{lem:col-states}(ii), which gives
\eqref{eq:col-exact-count}. The statement about $V$ is contained in
\eqref{eq:col-buffer}.

(ii) If $x$ is off both axes, the four physical points of a state with
a physical point at $x$ are distinct, so exactly one sign pattern of
such a state gives $x$, its weights are $(P_x^2,Q_x^2)$, and there are
$N_x$ such states in $\mathfrak S(R,t_a)$. By the bijection in (i), the
states of $\rho_a$ with a physical point in $D(x,\varrho_a)$ are the
preimages of these $N_x$ states under $j\mapsto j'$, and each of them
has exactly one physical point in the disc. They have the spin of $x$,
and the dimension bound is (K2).
\end{proof}

\begin{lemma}[Resolved peak budget]\label{lem:resolved-budget}
Let a resolved sequence be given, and let $\Phi_t$ be one of the
polynomials of the data, with centres $\xi_i(t)$ and coefficients
$c_i$, $i\in\Xi$. For $a$ in the sequence put
\[
 \Phi=\Phi_{t_a},\qquad\varrho=\varrho_a,\qquad
 m_i=\mu^{\rm c}_{t_a}\bigl(\{\xi_i(t_a)\}\bigr).
\]
For all sufficiently small $a$ the following hold.
\begin{enumerate}[(i)]
\item The numbers $m_i$ lie in $[0,1]$ and satisfy the balance
 \eqref{eq:ker-mass-balance}. Conditions \textup{(B0)}, \textup{(B1)}
 and \textup{(B2)} of Lemma~\ref{lem:peak-budget} hold, with equality
 $\rho_a(D(\xi_i(t_a),\varrho_a))=m_i$ in \textup{(B2)}, and condition
 \textup{(B3)(b)} holds at every index with $c_i<0$ and $m_i=0$.
\item At every index with $c_i<0$ and $m_i>0$ the point
 $x=\xi_i(t_a)$ is one of $\pm C$, $\pm C^\sharp$, $\pm A_j$,
 $\pm A_j^\sharp$, $\pm Y_\nu(t_a)$, $\pm Y_\nu(t_a)^\sharp$. The
 geometric requirements of \textup{(B3)(a)} hold at $x$, and with
 $w_i=\nu_{\vac}(\{x\})$ and $n_i=N_x$ the number of states at $x$ in
 the sense of Lemma~\ref{lem:col-counts}(ii),
 \[
 w_i+\tfrac14n_i=m_i,\qquad
 n_i=\begin{cases}
 0&\text{at }\pm C,\pm C^\sharp\text{ for product data},\\
 1&\text{at }\pm C,\pm C^\sharp\text{ for sum data},\\
 n_j^0&\text{at }\pm A_j,\pm A_j^\sharp,\\
 1&\text{at }\pm Y_\nu(t_a),\ \pm Y_\nu(t_a)^\sharp .
 \end{cases}
 \]
\item Let $\varepsilon\geq0$ be such that every state $j$ at a centre
 $x$ of \textup{(ii)} satisfies $|\Delta_j-|x|^2|\leq\varepsilon$, and
 suppose that $\varepsilon\leq\varrho_a^2$. Then for every $\epsilon$
 with $0<\epsilon\leq\frac12$ and $a\leq\frac14\epsilon^2$,
 \begin{equation}\label{eq:col-resolved-budget}
 \sum_j\ev{\Phi_{t_a,\epsilon}}(h_j,\bar h_j)
 \leq\frac{C_{\rm B}}{\theta_a^{4}}\Bigl(\bigl(a+\varepsilon^2\bigr)
 \epsilon^{-4}+e^{-\pi\varrho_a^2/(4\epsilon^2)}\Bigr),
 \end{equation}
 where $C_{\rm B}$ depends only on $g$ and the data. All terms on the
 left are nonnegative.
\end{enumerate}
\end{lemma}

The masses and their cancellation are taken at the moving radius $t_a$.
At the limiting radius $T$ the masses at some centres are larger. The
additional states of $\rho_a$ are, by \eqref{eq:col-momentum-matching}
and \eqref{eq:col-buffer}, within $\theta_a^{30}$ of points of
$\Sigma(t_a)$ at distance at least $4\varrho_a$ from the centre, and
they are counted at no centre. The atoms of
$\nu_{\vac}$ enter only at the origin and at the centres $\pm C$,
$\pm C^\sharp$, where they are positive; no centre comes within
$4\varrho_a$ of a negative atom. Lemma~\ref{lem:peak-budget} has no
separate hypothesis on the points outside the discs
$D(\xi_i,\varrho)$: they are estimated by
Lemma~\ref{lem:narrow-tail} in its proof, where the displacement of
the shifted vacuum point near $(1,1)$, which is of order $a$, is
accounted for as well.

\begin{proof}
Let $a$ be so small that Lemma~\ref{lem:col-counts} applies,
$\varrho_a\leq\min\{\frac14,\frac12\sqrt g,\frac12\varpi_0\}$ and
$a\leq\min\{\frac14g^2,\frac14\varrho_a^2\}$; the last condition holds
by (K1).

(i) Each of the four combs gives mass at most one to a point, so
$0\leq m_i\leq1$, and \eqref{eq:ker-mass-balance} is
\eqref{eq:col-mass-balance} at $t=t_a$. (B0) holds because the
polynomials vanish on $\Sigma(t)\supset V$. By
Lemma~\ref{lem:col-incidences}(ii) the only centre at the origin has
length zero, a positive coefficient and mass one, which is (B1). Let
$c_i>0$ and $x=\xi_i(t_a)\neq0$. Then $x\notin V$ by
Lemma~\ref{lem:col-incidences}(ii), hence
$\dist(x,V)\geq4\varrho_a$ by \eqref{eq:col-buffer}, and
$\rho_a(D(x,\varrho_a))=\mu^{\rm c}_{t_a}(\{x\})=m_i$ by
\eqref{eq:col-exact-count}; this is (B2). Let $c_i<0$ and $m_i=0$. By
Lemma~\ref{lem:col-incidences}(ii), $x=\xi_i(t_a)\notin\Sigma(t_a)$, so
$\dist(x,V)\geq4\varrho_a$ by \eqref{eq:col-buffer} and
$\rho_a(D(x,\varrho_a))=0$ by \eqref{eq:col-exact-count}; this is
(B3)(b).

(ii) The list of points is that of
Lemma~\ref{lem:col-incidences}(ii). By
Lemma~\ref{lem:quadratic-collisions}(iii) their momentum coordinates
have modulus at least $\varpi_0\geq2\varrho_a$. By
Lemma~\ref{lem:col-counts}(i) the disc $D(x,\varrho_a)$ contains no
point of $V$ other than possibly $x$, and $x\in V$ only for
$x\in\{\pm C,\pm C^\sharp\}=\{(\pm1,\pm1)\}$, where
$w_i=\frac14$ by \eqref{eq:ker-vacuum-masses}; otherwise $w_i=0$. By
\eqref{eq:col-exact-count},
$\frac14N_x=\sigma(R,t_a)(\{x\})=m_i-w_i$, and the values of $n_i=N_x$
follow from Table~\ref{tab:col-centres}. By
Lemma~\ref{lem:col-counts}(ii) the $n_i$ states at $x$ are distinct and
have the spin of $x$.

(iii) By (ii) and the hypothesis on $\varepsilon$, condition (B3)(a)
holds at every index with $c_i<0$ and $m_i>0$, with the states at
$\xi_i(t_a)$. Together with (i), all hypotheses of
Lemma~\ref{lem:peak-budget} hold for $\Phi=\Phi_{t_a}$, with
$\varrho=\varrho_a$, the bound $\varrho_1$ for the centres, $m_*=1$ and
the fixed coefficients. The range \eqref{eq:ker-budget-range} holds by
the choice of $a$ and the hypotheses on $\epsilon$ and $\varepsilon$.
Hence \eqref{eq:ker-peak-budget} holds with a constant independent of
$\varrho$, and $\varrho_a^{-2}=c_\varrho^{-2}\theta_a^{-4}$. The terms
are nonnegative by Lemma~\ref{lem:kernel-positivity}(ii) and (iii).
\end{proof}

The local-zero arguments below use Lemma~\ref{lem:local-zero}(iii) in
the following form.

\begin{lemma}[Anchoring at the moving radius]\label{lem:col-anchor}
Let a resolved sequence be given. Let $X_0(t)$ be one of the maps
$t\mapsto A_j$, $t\mapsto B_k(t)$ $(k=1,2)$, $t\mapsto Y_\nu(t)$
$(\nu\in\{p_1,p_2,3\})$, and let $\Psi_t$ be a function on $\RR^2$ with
\[
 \Psi_t\geq\prod_{i=1}^kS_{Y_i}\prod_{i=1}^{k'}S_{Y_i'},
\]
where $k\geq1$, the factors $S_{Y_i}$ are intended zeros at $X_0(t)$
listed in the caption of Table~\ref{tab:col-phases}, and the factors
$S_{Y_i'}$ are factors listed in that table for the target $X_0(t)$.
There is a constant $C$ such that, for all sufficiently small $a$,
every state $j$ at $X_0(t_a)$, with dimension
$|X_0(t_a)|^2+\delta$ and physical point $X$ in
$D(X_0(t_a),\varrho_a)$, satisfies
\begin{equation}\label{eq:col-anchor}
 |\delta|\leq C\,\theta_a^{-2k'/k}\,\Psi_{t_a}(X)^{1/(2k)} .
\end{equation}
\end{lemma}
\begin{proof}
We apply Lemma~\ref{lem:local-zero}(iii) with $X_0=X_0(t_a)$,
$\varrho_*=\varrho_1$, which bounds $X_0$ and the vectors $C$,
$C^\sharp$, $B_0(t_a)$, $B_0(t_a)^\sharp$ because these are centres of
the data, the constant $\varpi=\varpi_0$ and the rate
$\lambda=\lambda_0$ of Lemma~\ref{lem:quadratic-collisions}(iii), and
the lower bound $\varkappa=\kappa_a=c_0^2\theta_a^4$ of
\eqref{eq:col-sine-bound} for the factors $S_{Y_i'}$ at $X_0$. The
number $\delta_1$ of that lemma is then at least $c\,\theta_a^4$ with a
constant $c>0$. By Lemma~\ref{lem:col-counts}(ii) the state has the spin
of $X_0$ and $|\delta|\leq\theta_a^{60}\leq\delta_1$ for small $a$, and
its physical point in $D(X_0,\varrho_a)$ has the signs of $X_0$, so
that it is the point $X(\delta)$ of \eqref{eq:ker-fixed-spin-curve}.
The lemma gives
$|\delta|\leq\lambda_0^{-1}\bigl((2/\kappa_a)^{k'}\Psi_{t_a}(X)
\bigr)^{1/(2k)}$, which is \eqref{eq:col-anchor}.
\end{proof}

\begin{remark}[The exponents]\label{rem:col-exponents}
The geometric input is the exponent two of
Lemma~\ref{lem:quadratic-collisions}: discs of radius
$\varrho_a\asymp\theta_a^2$ and factors bounded below by
$\kappa_a\asymp\theta_a^4$. All further losses are derived from it:
the prefactor $\theta_a^{-4}$ in \eqref{eq:col-resolved-budget}, the
factor $\epsilon^{-4}\asymp\theta_a^{-8}H^2$ for a resolving width
$\epsilon^2\asymp\varrho_a^2/H$, and the powers of $\kappa_a^{-1}$ in
\eqref{eq:col-anchor}. In the proofs of
Propositions~\ref{prop:col-product} and~\ref{prop:col-sum} the largest
loss is $\theta_a^{-36}$. Of the exponents in
Definition~\ref{def:col-resolved}, the arguments use that the matching
accuracy $\theta_a^{60}$ is smaller than $\varrho_a^2$, than the radius
$\delta_1\asymp\theta_a^4$ of validity of the local-zero estimate, and
than $\theta_a^{52}$, which is needed in the scalar row; and that
$a\leq\theta_a^{1000}$ makes $a^{1/16}\theta_a^{-9/2}$ and
$a^{1/9}\theta_a^{-16/3}$ positive powers of $a$.
\end{remark}

\subsection{Exclusion of resolved sequences}
\label{subsec:col-exclusion}

In the two propositions of this subsection a resolved sequence is given,
$L=\log(1/a)$, constants called $C$ depend only on $g$ and the data, and
all statements hold for sufficiently small $a$ in the sequence. By
(K1),
\begin{equation}\label{eq:col-a-theta}
 \theta_a^{-1}\leq a^{-1/1000},\qquad aL\leq a^{1/2}\leq\theta_a^{500}.
\end{equation}
For a logarithmic scale $H\geq1$ we shall use resolving widths
$\epsilon$ with $\epsilon^2$ a fixed multiple of $\varrho_a^2/H$. For
such a width and a state with $\Delta_j\leq E_*$ the broad Gaussian
$e^{-2\pi\epsilon^2\Delta_j}$ is at least $\frac12$ when $a$ is small,
because $\epsilon\to0$. All kernels of the data are even, so their value
at a physical point $X_j^\sigma$ of a state does not depend on $\sigma$
and equals the even evaluation at $(h_j,\bar h_j)$; the left side of
\eqref{eq:col-resolved-budget} is written
$\sum_j\Phi_{t_a,\epsilon}(X_j^\sigma)$ below.

\begin{proposition}[Pinned radius different from one and two]
\label{prop:col-product}
Let collision data with $R\notin\{1,2\}$ be given. There is no resolved
sequence for these data.
\end{proposition}
\begin{proof}
Suppose that a resolved sequence exists. We use the width
\begin{equation}\label{eq:col-width-L}
 \epsilon^2=\frac{\pi\varrho_a^2}{4L},\qquad\text{so that}\qquad
 e^{-\pi\varrho_a^2/(4\epsilon^2)}=a,\qquad
 \epsilon^{-4}=\frac{16L^2}{\pi^2c_\varrho^4\,\theta_a^{8}} .
\end{equation}
By \eqref{eq:col-a-theta}, $\epsilon\leq\frac12$ and
$a\leq\frac14\epsilon^2$ for small $a$.

\emph{Step 1: the budget of $\Phi^*$.} By
Lemma~\ref{lem:resolved-budget}(ii) the centres of $\Phi^*_{t_a}$ with
negative coefficient and positive mass are $\pm C$, $\pm C^\sharp$, at
which there are no states, and $\pm B_0(t_a)$, $\pm B_0(t_a)^\sharp$, at
which there is exactly one state. The state of (K3) has spin $p$ and
dimension $E_p(t_a)=|B_0(t_a)|^2$, so one of its physical points is
$B_0(t_a)$; it is therefore the state at $B_0(t_a)$, and its
displacement is zero. Lemma~\ref{lem:resolved-budget}(iii) with
$\varepsilon=0$ and \eqref{eq:col-width-L} give
\[
 \sum_j\Phi^*_{t_a,\epsilon}(X_j^\sigma)
 \leq C\theta_a^{-4}\bigl(a\,\theta_a^{-8}L^2+a\bigr),
\]
and hence, all terms being nonnegative,
\begin{equation}\label{eq:col-product-initial}
 \Phi^*_{t_a}(X_j^\sigma)\leq\Gamma_0:=C\,a\,\theta_a^{-12}L^2
 \qquad(\Delta_j\leq E_*).
\end{equation}

\emph{Step 2: anchoring.} Let $j$ be one of the $n_i^0$ states at
$A_i$, $i\in\{0,1,2\}$, with dimension $|A_i|^2+\delta$. We apply
Lemma~\ref{lem:col-anchor} to $\Psi_t=\Phi^*_t
=S_CS_{C^\sharp}S_{B_0(t)}S_{B_0(t)^\sharp}$ with the two intended zeros
$S_C$, $S_{C^\sharp}$ and the two factors $S_{B_0(t)}$,
$S_{B_0(t)^\sharp}$ of Table~\ref{tab:col-phases}; thus $k=k'=2$. By
\eqref{eq:col-anchor} and \eqref{eq:col-product-initial},
\begin{equation}\label{eq:col-anchor-A}
 |\delta|\leq C\,\theta_a^{-2}\,\Gamma_0^{1/4}
 \leq C\,a^{1/4}\theta_a^{-5}L^{1/2}\qquad\text{for every state at }A_i .
\end{equation}
Let $k\in\{1,2\}$ and let $E_{p_k}(t_a)+\delta_{k,a}$ be the dimension
of the state at $B_k(t_a)$. We apply Lemma~\ref{lem:col-anchor} to the
same function with the intended zero $S_{B_0(t)}$ and the three factors
$S_C$, $S_{C^\sharp}$, $S_{B_0(t)^\sharp}$ of
Table~\ref{tab:col-phases}: one intended zero and three factors, so the
exponents in \eqref{eq:col-anchor} are $6$ and $\frac12$, and
\begin{equation}\label{eq:col-anchor-B}
 |\delta_{k,a}|\leq C\,\theta_a^{-6}\,\Gamma_0^{1/2}
 \leq C\,a^{1/2}\theta_a^{-12}L\qquad(k=1,2).
\end{equation}
Put $\varepsilon_a=C\,a^{1/4}\theta_a^{-12}L$, which bounds the right
sides of \eqref{eq:col-anchor-A} and \eqref{eq:col-anchor-B}. By
\eqref{eq:col-a-theta},
$\varepsilon_a\leq Ca^{1/4-12/1000}L\leq\varrho_a^2$ for small $a$.

\emph{Step 3: the nine budgets.} Fix $i,k\in\{0,1,2\}$. By
Lemma~\ref{lem:resolved-budget}(ii) the centres of
$\Phi^{i,k}_{t_a}$ with negative coefficient and positive mass are
$\pm A_i$, $\pm A_i^\sharp$, $\pm B_k(t_a)$,
$\pm B_k(t_a)^\sharp$, and by Steps~1 and~2 the states at these centres
have displacements at most $\varepsilon_a$.
Lemma~\ref{lem:resolved-budget}(iii) with
$\varepsilon=\varepsilon_a$ gives
\begin{equation}\label{eq:col-nine-budgets}
 \sum_j\Phi^{i,k}_{t_a,\epsilon}(X_j^\sigma)
 \leq C\theta_a^{-4}\Bigl(\bigl(a+a^{1/2}\theta_a^{-24}L^2\bigr)
 \theta_a^{-8}L^2+a\Bigr)\leq C\,a^{1/2}\theta_a^{-36}L^4 .
\end{equation}

\emph{Step 4: localization.} Let $j$ be a state with $\Delta_j\leq L$
and $X=[u,v]$ one of its physical points. By \eqref{eq:col-width-L},
$2\pi\epsilon^2\Delta_j\leq\frac12\pi^2\varrho_a^2\leq1$, so the broad
Gaussian at $X$ is at least $e^{-1}$, and by
\eqref{eq:col-nine-budgets}
\[
 S_{A_i}(X)S_{A_i^\sharp}(X)\,S_{B_k(t_a)}(X)S_{B_k(t_a)^\sharp}(X)
 \leq\Gamma_a:=C\,a^{1/2}\theta_a^{-36}L^4\qquad(0\leq i,k\leq2).
\]
By \eqref{eq:col-a-theta}, $\Gamma_a\leq Ca^{1/2-36/1000}L^4\leq1$.
Moreover $uv=s_j\in\ZZ$ and $|u|,|v|\leq\Upsilon:=\sqrt{2L}$. We apply
Lemma~\ref{lem:three-projection}(c) with $t=t_a$, $t_-=\frac12$,
$t_+=R_{\max}+1$, $\ell=1$, the integer $p$ of \eqref{eq:col-data},
$\Delta V=2$, $D=2U\Delta V=16R$, and
\[
 \zeta=\tfrac12\Gamma_a^{1/8}=C\,a^{1/16}\theta_a^{-9/2}L^{1/2},
 \qquad\zeta\,\Upsilon\leq C\,a^{1/16}\theta_a^{-9/2}L
 \leq C\,a^{29/500}L ,
\]
where the last inequality is \eqref{eq:col-a-theta}. Since
$\zeta\Upsilon\to0$, the smallness conditions of parts (a) and (b) of
that lemma hold. Hence there is a real point $X_j'$, equal either to a
point of $\Lambda_{t_a}\cup\Lambda_{1/t_a}$ or to a point $[m/D,n/D]$,
whose spin is exactly $s_j$, with
\begin{equation}\label{eq:col-product-localization}
 \bigl|\Delta_j-|X_j'|^2\bigr|\leq C\,\zeta\,\Upsilon
 \leq C\,a^{1/16}\theta_a^{-9/2}L\leq C\,a^{29/500}L .
\end{equation}
In the second case $X_j'$ lies in the set $\Sigma_D$ of
\eqref{eq:ker-grid-circles}.

\emph{Step 5: contradiction.} The set $\Sigma_D$ is the union of the
circle lattices with radii in $\{k/D:k\mid D^2\}$, which contains $1$
and is closed under inversion by Lemma~\ref{lem:grid-circles}; the radii
$t_a$ lie in the compact interval $I$; and by Step~4 every state with
$\Delta_j\leq L$ has a real point
$X_j'\in\Sigma_D\cup\Lambda_{t_a}\cup\Lambda_{1/t_a}$ of spin exactly
$s_j$ satisfying \eqref{eq:col-product-localization}, for all
sufficiently small $a$ in the sequence. This contradicts
Theorem~\ref{thm:moving-localization}, applied with $u_*=1$ to the
elements of the sequence below a suitable threshold.
\end{proof}

Theorem~\ref{thm:moving-localization} makes no assumption on the limit
of the radii $t_a$. Here $t_a\to T$ is a half-integer, so that
$\Lambda_{t_a}$ approaches a lattice contained in the rational grid,
and for $T=1$ the squared transverse momenta of points of
$\Lambda_{t_a}$ near the momentum axes tend to zero. Both situations are
covered by that theorem, whose statement and proof place no restriction
on the limit $t_0$ of the radii: if $|t_a-T|\geq a^\eta$ along a
subsequence it uses the moving certificate of
Proposition~\ref{prop:moving-certificate} at $t_0=T$, and otherwise it
transports the points to the radius $T$. For the sequences produced in
the proof of Theorem~\ref{thm:main} the first alternative occurs,
because $|t_a-T|$ is comparable to $\delta_a$.

\begin{proposition}[Pinned radius one or two]
\label{prop:col-sum}
Let collision data with $R\in\{1,2\}$ be given. There is no resolved
sequence for these data.
\end{proposition}
\begin{proof}
Suppose that a resolved sequence exists.

\emph{Step 0: the states used.} We apply
Lemmas~\ref{lem:col-incidences} and~\ref{lem:col-counts} to several
objects. At $C=(1,1)$ the measure $\mu^{\rm c}_{t_a}$ has mass
$\frac12$ and $\nu_{\vac}$ has mass $\frac14$, so there is exactly one
state at $(1,1)$; it has spin zero and dimension $2+z_a$ with
\[
 \varsigma_a:=|z_a|\leq\theta_a^{60}.
\]
We call it the \emph{long scalar}; its physical point in
$D((1,1),\varrho_a)$ is $(\sqrt h,\sqrt h)$ with $h=1+\frac12z_a$, and
this is the only physical point of a state in that disc. For
$\nu\in\mathcal N$ there is exactly one state at $Y_\nu(t_a)$; it has
spin $\nu$ and dimension $E_\nu(t_a)+\delta_{\nu,a}$, and
$\delta_{p,a}=0$ as in Step~1 of the proof of
Proposition~\ref{prop:col-product}. The row preimage
$x_{0,0,0}=[2,2]=(2,0)$ lies on the $P$-axis and outside $V$, and
$\sigma(R,t_a)(\{(2,0)\})=\frac12$ by
Lemma~\ref{lem:col-incidences}(iii). A state with a physical point at
$(2,0)$ has weights $(4,0)$ and gives mass $\frac12$ to this point, so
$\mathfrak S(R,t_a)$ contains exactly one such state, whose sign
patterns $(+,+)$ and $(+,-)$ give the point $(2,0)$. By
Lemma~\ref{lem:col-counts}(i) there is one state $j_+$ of $\rho_a$ such
that the physical points of states in $D((2,0),\varrho_a)$ are exactly
the two points $(\sqrt h,\pm\sqrt{\bar h})$ of $j_+$; it has spin $4$
and dimension $4+\delta_a^+$, where $0<\delta_a^+\leq\theta_a^{60}$,
the lower bound because $\bar h>0$. In the same way there is one state
$j_-$, of spin $-4$ and dimension $4+\delta_a^-$, such that the
physical points of states in $D((0,2),\varrho_a)$ are the two points
$(\pm\sqrt h,\sqrt{\bar h})$ of $j_-$. Finally, for $(k,j)\neq(0,0)$
the preimage $x_{l,k,j}(t_a)$ is not in $\Sigma(t_a)$, and by
Lemma~\ref{lem:col-counts}(i) the disc
$D(x_{l,k,j}(t_a),\varrho_a)$ contains no physical point of a state and
no point of $V$.

\emph{Step 1: the scale.} Put
\begin{equation}\label{eq:col-scale-H}
 b=\varsigma_a+a,\qquad H=\log(1/b)\leq L,\qquad\beta=a+\varsigma_a^2,
 \qquad\epsilon^2=\frac{\pi\varrho_a^2}{16H}.
\end{equation}
Then $b\leq2\theta_a^{60}\to0$,
\[
 e^{-\pi\varrho_a^2/(4\epsilon^2)}=b^4\leq8\beta,\qquad
 e^{-\pi\varrho_a^2/(2\epsilon^2)}=b^8,\qquad
 \epsilon^{-4}=\frac{256H^2}{\pi^2c_\varrho^4\,\theta_a^8},
\]
and, since $x\log^{5/2}(1/x)\leq C\sqrt x$ for $0<x\leq1$,
\begin{equation}\label{eq:col-flat}
 \varsigma_aH^{5/2}\leq b\log^{5/2}(1/b)\leq C\,b^{1/2}
 \leq C\,\theta_a^{30}.
\end{equation}
By \eqref{eq:col-a-theta}, $aH\leq aL\leq\theta_a^{500}$, so
$\epsilon\leq\frac12$ and $a\leq\frac18\epsilon^2$ for small $a$; thus
Lemma~\ref{lem:resolved-budget}(iii) and
Lemma~\ref{lem:row-multiplier}(iii) apply with the widths $\epsilon$
and $\epsilon/\sqrt2$.

\emph{Step 2: the budget of $\Phi^{(p)}$.} By
Lemma~\ref{lem:resolved-budget}(ii) the centres of
$\Phi^{(p)}_{t_a}$ with negative coefficient and positive mass are
$\pm C$, $\pm C^\sharp$, at which the only state is the long scalar,
with displacement $\varsigma_a\leq\varrho_a^2$, and $\pm B_0(t_a)$,
$\pm B_0(t_a)^\sharp$, at which the state has displacement zero.
Lemma~\ref{lem:resolved-budget}(iii) with
$\varepsilon=\varsigma_a$ gives
\[
 \sum_j\Phi^{(p)}_{t_a,\epsilon}(X_j^\sigma)
 \leq C\theta_a^{-4}\bigl((a+\varsigma_a^2)\,\theta_a^{-8}H^2+b^4\bigr)
 \leq C\,\beta\,\theta_a^{-12}H^2 ,
\]
and therefore
\begin{equation}\label{eq:col-sum-initial}
 \Phi^{(p)}_{t_a}(X_j^\sigma)\leq\Gamma_0:=C\,\beta\,\theta_a^{-12}H^2
 \qquad(\Delta_j\leq E_*).
\end{equation}

\emph{Step 3: the state at $W(t_a)$.} Since $\Omega\geq S_{C^\sharp}$,
we have $\Phi^{(p)}_t\geq S_{C^\sharp}S_{B_0(t)}S_{B_0(t)^\sharp}$. We
apply Lemma~\ref{lem:col-anchor} at $X_0(t)=Y_3(t)=W(t)$ with the
intended zero $S_{B_0(t)}$ and the two factors $S_{C^\sharp}$,
$S_{B_0(t)^\sharp}$ of Table~\ref{tab:col-phases}; thus $k=1$, $k'=2$,
and by \eqref{eq:col-sum-initial}
\begin{equation}\label{eq:col-anchor-W}
 |\delta_{3,a}|\leq C\,\theta_a^{-4}\,\Gamma_0^{1/2}
 \leq C\,\beta^{1/2}\theta_a^{-10}H .
\end{equation}

\emph{Step 4: the state near $(2,0)$.} Let $X=[u,v]$ be the physical
point $(\sqrt h,\sqrt{\bar h})$ of $j_+$, so that $u,v>0$, $uv=4$ and
$|X-(2,0)|\leq\theta_a^{30}$ by Lemma~\ref{lem:col-counts}(i). Then, as
$|u-2|,|v-2|\leq\frac14$,
\[
 \delta_a^+=\tfrac12(u^2+v^2)-uv=\tfrac12(u-v)^2\leq(u-2)^2+(v-2)^2
 \leq\tfrac1{16}\,\Omega(X),
\]
by \eqref{eq:ker-sine-distance}. By \eqref{eq:col-sine-bound} for the
target $[2,2]$, both $S_{B_0(t_a)}$ and $S_{B_0(t_a)^\sharp}$ are at
least $\kappa_a$ at $(2,0)$. For real $Y$ the function $S_Y$ has
gradient bounded by $2\pi|Y|$, since $|B(Z,Y)|\leq2|Z||Y|$; hence these
two factors are at least
$\kappa_a-2\pi\varrho_1\theta_a^{30}\geq\frac12\kappa_a$ at $X$. With
\eqref{eq:col-sum-initial},
\begin{equation}\label{eq:col-axis-bound}
 0<\delta_a^+\leq\frac1{16}\,\frac{4\,\Gamma_0}{\kappa_a^2}
 \leq C\,\beta\,\theta_a^{-20}H^2 .
\end{equation}

\emph{Step 5: the budget of $\Phi^{(3)}$ at the width
$\epsilon/\sqrt2$.} By Lemma~\ref{lem:resolved-budget}(ii) the centres
of $\Phi^{(3)}_{t_a}=\Omega\,S_{W(t_a)}S_{W(t_a)^\sharp}$ with negative
coefficient and positive mass are $\pm C$, $\pm C^\sharp$ and
$\pm W(t_a)$, $\pm W(t_a)^\sharp$. Put
$\varepsilon=C\beta^{1/2}\theta_a^{-10}H$ with the constant of
\eqref{eq:col-anchor-W}, enlarged so that $C\geq1$. It bounds
$|\delta_{3,a}|$ and $\varsigma_a\leq\beta^{1/2}$, and
$\beta^{1/2}H\leq a^{1/2}L+bH\leq a^{1/4}+Cb^{1/2}\leq C\theta_a^{25}$
by (K1) and the inequality used in \eqref{eq:col-flat}, so
$\varepsilon\leq\varrho_a^2$ for small $a$.
Lemma~\ref{lem:resolved-budget}(iii) with the width $\epsilon/\sqrt2$
gives
\begin{equation}\label{eq:col-W-budget}
 \sum_j\Phi^{(3)}_{t_a,\epsilon/\sqrt2}(X_j^\sigma)
 \leq C\theta_a^{-4}\Bigl(\bigl(a+\beta\,\theta_a^{-20}H^2\bigr)
 \theta_a^{-8}H^2+b^8\Bigr)\leq C\,\beta\,\theta_a^{-32}H^4 .
\end{equation}

\emph{Step 6: the row from above.} By
\eqref{eq:ker-row-inequality} with $t=t_a$ and $w=3$,
\eqref{eq:col-W-budget}, and
$\epsilon^2=\pi c_\varrho^2\theta_a^4/(16H)$,
\begin{equation}\label{eq:col-row-upper}
 \bigl|\langle\mu_a,\mathsf D_{t_a}\psi_\epsilon\rangle\bigr|
 \leq C\,\epsilon^3\beta\,\theta_a^{-32}H^4+C\,a\,\epsilon^{-1}
 \leq C\,\beta\,\theta_a^{-26}H^{5/2}.
\end{equation}

\emph{Step 7: the row from below.} By
Lemma~\ref{lem:row-preimages}(i),
$\langle\mu_a,\mathsf D_{t_a}\psi_\epsilon\rangle$ is the combination,
with coefficients $b_lb_kb_j$ of total modulus $64$, of the numbers
$\langle\mu_a,\psi_{\epsilon,x}\rangle$, $x=x_{l,k,j}(t_a)$. Each of
these is the sum of $\psi_{\epsilon,x}$ over the physical points of all
states, with weights $\frac14$, and over the points of $V$, with the
weights \eqref{eq:ker-vacuum-masses}. By
Lemma~\ref{lem:row-preimages}(ii) and \eqref{eq:ker-narrow-tail}, the
points at distance at least $\varrho_a$ from $x$ contribute at most
$(C_1+4)e^{-\pi\varrho_a^2/(2\epsilon^2)}=(C_1+4)b^8$. The points within
$\varrho_a$ of $x$ were determined in Step~0. For $(k,j)\neq(0,0)$
there are none. For $x_{1,0,0}=(1,1)$ they are the atom of $\nu_{\vac}$
at $(1,1)$, at which $\psi_{\epsilon,(1,1)}$ vanishes, and the point
$(\sqrt h,\sqrt h)$ of the long scalar, with weight $\frac14$; by
Lemma~\ref{lem:row-preimages}(iii),
\[
 \Bigl|\langle\mu_a,\psi_{\epsilon,(1,1)}\rangle-\frac{z_a}{16}\Bigr|
 \leq\frac{\varsigma_a^2}{32}+\frac{\varsigma_a^3}{2\epsilon^2}
 +(C_1+4)b^8\leq C\,\beta ,
\]
where $\varsigma_a^3\epsilon^{-2}\leq C\varsigma_a^2\,
\varsigma_aH\theta_a^{-4}\leq C\varsigma_a^2$ by \eqref{eq:col-flat};
the expansion of that lemma is valid for all $|z_a|\leq1$ and requires
no comparison between $\varsigma_a$ and $\epsilon$. For
$x_{0,0,0}=(2,0)$ they are the two points of $j_+$, each with weight
$\frac14$, and by Lemma~\ref{lem:row-preimages}(iv) and
\eqref{eq:col-axis-bound} they contribute at most
$\frac1{16}\delta_a^+\leq C\beta\theta_a^{-20}H^2$ in modulus. For
$x_{2,0,0}=(0,2)$ they are the two points of $j_-$, whose contributions
cancel by Lemma~\ref{lem:row-preimages}(iv). The coefficients of the
three preimages with $k=j=0$ are $1,-2,1$. Hence
\begin{equation}\label{eq:col-row-value}
 \Bigl|\langle\mu_a,\mathsf D_{t_a}\psi_\epsilon\rangle
 +\frac{z_a}8\Bigr|\leq C\,\beta\,\theta_a^{-20}H^2 .
\end{equation}
The pairing here is the physical one \eqref{eq:ker-physical-pairing},
in which the vacuum atom at $(1,1)$ is not shifted; the central shift
is contained in \eqref{eq:ker-row-inequality}.

\emph{Step 8: the long scalar.} By \eqref{eq:col-row-upper} and
\eqref{eq:col-row-value},
\[
 \tfrac18\varsigma_a\leq C\,(a+\varsigma_a^2)\,\theta_a^{-26}H^{5/2}.
\]
By \eqref{eq:col-flat},
$C\varsigma_a\theta_a^{-26}H^{5/2}\leq C\theta_a^{4}\leq\frac1{16}$ for
small $a$, so the quadratic term is at most $\frac1{16}\varsigma_a$,
and with \eqref{eq:col-a-theta}
\begin{equation}\label{eq:col-scalar-bound}
 \varsigma_a\leq C\,a\,\theta_a^{-26}L^{5/2}\leq C\,a^{974/1000}L^{5/2}
 <a^{1/3}.
\end{equation}

\emph{Step 9: the final budgets.} We now use the width
\eqref{eq:col-width-L}. As in Step~2, with
$\varepsilon=\varsigma_a<a^{1/3}\leq\varrho_a^2$,
Lemma~\ref{lem:resolved-budget}(iii) gives
\[
 \sum_j\Phi^{(p)}_{t_a,\epsilon}(X_j^\sigma)
 \leq C\theta_a^{-4}\bigl((a+a^{2/3})\theta_a^{-8}L^2+a\bigr)
 \leq C\,a^{2/3}\theta_a^{-12}L^2 ,
\]
so that $\Phi^{(p)}_{t_a}(X_j^\sigma)\leq Ca^{2/3}\theta_a^{-12}L^2$ for
$\Delta_j\leq E_*$. For $k\in\{1,2\}$ we apply
Lemma~\ref{lem:col-anchor} at $X_0(t)=B_k(t)=Y_{p_k}(t)$ to
$\Phi^{(p)}_t\geq S_{C^\sharp}S_{B_0(t)}S_{B_0(t)^\sharp}$, with the
intended zero $S_{B_0(t)}$ and the two factors of
Table~\ref{tab:col-phases}:
\[
 |\delta_{p_k,a}|\leq C\,\theta_a^{-4}\bigl(a^{2/3}\theta_a^{-12}L^2
 \bigr)^{1/2}=C\,a^{1/3}\theta_a^{-10}L\qquad(k=1,2).
\]
Put $\varepsilon_a=C\,a^{1/3}\theta_a^{-10}L$ with $C\geq1$; it bounds
$\varsigma_a$ and $|\delta_{p_k,a}|$, and
$\varepsilon_a\leq\varrho_a^2$ for small $a$ by
\eqref{eq:col-a-theta}. For $k=0,1,2$ the centres of
$\Phi^{(p_k)}_{t_a}$ with negative coefficient and positive mass are
$\pm C$, $\pm C^\sharp$, $\pm B_k(t_a)$, $\pm B_k(t_a)^\sharp$, and
Lemma~\ref{lem:resolved-budget}(iii) with
$\varepsilon=\varepsilon_a$ gives
\begin{equation}\label{eq:col-three-budgets}
 \sum_j\Phi^{(p_k)}_{t_a,\epsilon}(X_j^\sigma)
 \leq C\theta_a^{-4}\Bigl(\bigl(a+a^{2/3}\theta_a^{-20}L^2\bigr)
 \theta_a^{-8}L^2+a\Bigr)\leq C\,a^{2/3}\theta_a^{-32}L^4 .
\end{equation}

\emph{Step 10: localization.} Let $j$ be a state with $\Delta_j\leq L$
and $X=[u,v]$ one of its physical points. As in Step~4 of the proof of
Proposition~\ref{prop:col-product}, the broad Gaussian at $X$ is at
least $e^{-1}$, so by \eqref{eq:col-three-budgets}
\[
 \Omega(X)\,S_{B_k(t_a)}(X)S_{B_k(t_a)^\sharp}(X)
 \leq\Gamma_a:=C\,a^{2/3}\theta_a^{-32}L^4\leq1\qquad(k=0,1,2),
\]
and $uv=s_j\in\ZZ$, $|u|,|v|\leq\Upsilon=\sqrt{2L}$. We apply
Lemma~\ref{lem:three-projection}(d) and (a) with $t=t_a$,
$t_-=\frac12$, $t_+=R_{\max}+1$, $\ell=1$ and
\[
 \zeta=\tfrac12\Gamma_a^{1/6}=C\,a^{1/9}\theta_a^{-16/3}L^{2/3},
 \qquad\zeta\,\Upsilon\leq C\,a^{1/9}\theta_a^{-16/3}L^{7/6}
 \leq C\,a^{119/1125}L^{7/6},
\]
by \eqref{eq:col-a-theta}. Since $\zeta\Upsilon\to0$, the smallness
conditions hold, and there is a real point $X_j'$, either in
$\Lambda_{t_a}\cup\Lambda_{1/t_a}$ or of the form $[m/2,n/2]$, whose
spin is exactly $s_j$, with
\begin{equation}\label{eq:col-sum-localization}
 \bigl|\Delta_j-|X_j'|^2\bigr|\leq C\,\zeta\,\Upsilon
 \leq C\,a^{1/9}\theta_a^{-16/3}L^{7/6}\leq C\,a^{119/1125}L^{7/6}.
\end{equation}
In the second case
$X_j'\in\Sigma_2=\Lambda_{1/2}\cup\Lambda_1\cup\Lambda_2$ by
\eqref{eq:ker-grid-circles}.

\emph{Step 11: contradiction.} As in Step~5 of the proof of
Proposition~\ref{prop:col-product}, the localization
\eqref{eq:col-sum-localization} of all states with $\Delta_j\leq L$
contradicts Theorem~\ref{thm:moving-localization}, applied with the
radii $\{\frac12,1,2\}$, the interval $I$, the radii $t_a$ and $u_*=1$.
\end{proof}

In Step~8 the quadratic term is absorbed because the comparison theorem
already gives $\varsigma_a\leq\theta_a^{60}$, which is much smaller
than the loss $\theta_a^{-26}$. The case $\varsigma_a=0$ needs no
separate treatment, since the scale $b=\varsigma_a+a$ is positive.

\subsection{Proof of Theorem~\ref{thm:main}}
\label{subsec:col-main-proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The two formulations in the theorem are equivalent, and by
Remark~\ref{rem:gap-range} it suffices to consider
$0<g\leq\frac12$. Suppose that the theorem fails for such a $g$. Then
there are admissible partition functions of gap $g$ at central charges
$c=1+12a$ with $a$ arbitrarily small, hence an admissible sequence of
gap $g$ with $a\to0$. By Theorem~\ref{thm:compactness} a subsequence
converges, and by Theorem~\ref{thm:half-integer-limits} its limit is
$\sigma(R_1,R_2)$ with half-integers
$1\leq R_1\leq R_2\leq R_{\max}$. We show that a further subsequence,
with suitable radii, is a resolved sequence for collision data
$(R,T)$, $\{R,T\}=\{R_1,R_2\}$. This contradicts
Proposition~\ref{prop:col-product} if $R\notin\{1,2\}$ and
Proposition~\ref{prop:col-sum} if $R\in\{1,2\}$. Subsequences of
admissible sequences are admissible sequences, and all statements below
hold for sufficiently small $a$ in the sequence under consideration.

\emph{Step 1: the comparison measure.}
Theorem~\ref{thm:comparison} provides the indices $\iota_a$ and the
radii $t_a\geq1$. Passing to a subsequence we may assume that
$\iota_a$ is constant. Then $R=R_{\iota_a}$ and $T=R_{3-\iota_a}$ are
fixed half-integers, $\sigma(R,T)=\sigma(R_1,R_2)$, and $t_a\to T$. We
fix the collision data of Section~\ref{subsec:col-data} for $(R,T)$,
and with them the interval $I$, the integer $p$, the constants
$\varepsilon_0$, $c_0$ of Lemma~\ref{lem:quadratic-collisions}, and
$E_*$.

\emph{Step 2: the finite orders.} Put
\[
 m=20000,\qquad n=20000 .
\]
These integers are chosen after the data of Step~1, on which they do
not depend, and before any estimate involving $a$. By
Theorem~\ref{thm:four-scalar-slow} with the exponent $1/m$ and $k=1$,
\begin{equation}\label{eq:col-slow}
 a\leq\delta_a^{m}
\end{equation}
for all sufficiently small $a$. (The alternative
$\delta_a<a^{1/m}$ along a subsequence is the case excluded in the proof
of that theorem by Proposition~\ref{prop:four-scalar-budget} and
Theorem~\ref{thm:fixed-localization}.) Since $\delta_a\to0$, it follows
that
$\sqrt a\leq\delta_a$, hence
\[
 \delta_a\leq b_a\leq2\delta_a,\qquad H_a\leq\log(1/\delta_a),\qquad
 \bigl(a+b_a^{n+1}\bigr)^{1/84}
 \leq\bigl(\delta_a^{20000}+(2\delta_a)^{20001}\bigr)^{1/84}
 \leq2\,\delta_a^{20000/84}.
\]
As $20000/84>238$, for every pair of constants $C$, $K$ we have
\begin{equation}\label{eq:col-accuracy}
 C\,\bigl(a+b_a^{n+1}\bigr)^{1/84}(1+H_a)^{K}
 \leq2C\,\delta_a^{238}\bigl(1+\log(1/\delta_a)\bigr)^K
 \leq\delta_a^{200}
\end{equation}
for small $a$. Thus the bounds \eqref{eq:col-comparison-matching} and
\eqref{eq:col-matching}, for this $n$ and for the finitely many windows
and the number $E_*$ used below, are at most $\delta_a^{200}$.

\emph{Step 3: the collision scale.} Consider the window
$\mathcal W_{\eta_d}(E_d,0)$. A point of spin zero of
$\supp\sigma(R_1,R_2)\subset\Gamma$ has dimension in
$\frac1{2d^2}\ZZ$, and $3\eta_d<\frac1{2d^2}$, so the window is
isolated for $\mathfrak S(R_1,R_2)$. By
Lemma~\ref{lem:four-scalar-cluster} the states of $\rho_a$ in it have
the dimensions $E_d+z_{i,a}$, $1\leq i\leq4$, and
$\delta_a=\max_i|z_{i,a}|$. By \eqref{eq:ker-common-grid} the numbers
$d/R$, $dR$, $d/T$, $dT$ are integers. The classes with $mn=0$ and
$E_{m,n}(R)=E_d$ are those of $(d/R,0)$ and $(0,dR)$, neither of which
is the class of $(0,2R)$, since $d\geq4$; the classes with $mn=0$ and
$E_{m,n}(T)=E_d$ are those of $(d/T,0)$ and $(0,dT)$. By
Lemma~\ref{lem:col-windows}(i) the states of $\mathfrak S(R,t_a)$ in
the window have the dimensions
\[
 E_d,\qquad E_d,\qquad E_{d/T,0}(t_a)=E_d\,(t_a/T)^2,\qquad
 E_{0,dT}(t_a)=E_d\,(T/t_a)^2 .
\]
For two ordered quadruples the largest distances to $E_d$ differ by at
most the largest distance between corresponding entries. Hence, by
Theorem~\ref{thm:comparison}(iii) and \eqref{eq:col-accuracy},
\[
 \bigl|\delta_a-E_d\,\mathfrak d(t_a)\bigr|\leq\delta_a^{200},\qquad
 \mathfrak d(t)=\max\bigl\{|(t/T)^2-1|,\ |(T/t)^2-1|\bigr\}.
\]
For $|t-T|\leq\frac12T$ we have
$|t-T|/T\leq\mathfrak d(t)\leq10\,|t-T|/T$. Since
$\delta_a^{200}\leq\frac12\delta_a$, we get
$\frac12\delta_a\leq E_d\,\mathfrak d(t_a)\leq2\delta_a$ and
\begin{equation}\label{eq:col-theta-delta}
 \frac{T}{20E_d}\,\delta_a\leq|t_a-T|\leq\frac{2T}{E_d}\,\delta_a .
\end{equation}
In particular $t_a\neq T$, because $\delta_a>0$ by
\eqref{eq:col-slow}.

\emph{Step 4: anchoring the radius on an actual state.} By
Corollary~\ref{cor:col-matching} and \eqref{eq:col-accuracy} there is,
for small $a$, a map $j\mapsto j'$ from the states of $\rho_a$ with
$\Delta_j\leq E_*$ into $\mathfrak S(R,t_a)$ as described there, with
$|\Delta_j-\Delta'_{j'}|\leq\delta_a^{200}$. The moving state of the
class of $(1,p)$ has spin $p$ and dimension
$E_{1,p}(t_a)=E_p(t_a)\leq\varrho_1^2\leq E_*-1$, so it is the image of
a state $j_0$ of $\rho_a$, which has spin $p$ and
\begin{equation}\label{eq:col-anchor-state}
 |\Delta_{j_0}-E_p(t_a)|\leq\delta_a^{200}.
\end{equation}
This state does not depend on the choices made in
Corollary~\ref{cor:col-matching}: it is the only state of $\rho_a$ of
spin $p$ whose dimension is within $c\,\delta_a$ of $E_p(t_a)$, for a
suitable constant $c>0$. Indeed, the states of spin $p$ of
$\mathfrak S(R,t)$ are, by Lemma~\ref{lem:col-states}(ii), the moving
states of the classes of $(1,p)$ and $(p,1)$, of dimensions $E_p(t)$
and $E_p(1/t)$, and the fixed states of the same two classes, of
dimensions $E_p(R)$ and $E_p(1/R)$. The equation $E_p(x)=E_p(T)$,
$x>0$, holds only for $x=T$ and $x=p/T$, and $p/T>R_{\max}$. Hence the
dimensions other than $E_p(t)$ that tend to $E_p(T)$ as $t\to T$ are
$E_p(1/t)$ when $T=1$, and the constants $E_p(R)=E_p(T)$ when $R=T$
and $E_p(1/R)=E_p(T)$ when $R=T=1$. Since
$|E_p'|\geq4/(R_{\max}+1)$ on $I$ and
$E_p(1/t)-E_p(t)=\frac12(p^2-1)(t^2-t^{-2})$, each of them differs
from $E_p(t)$ by at least a constant multiple of $|t-T|$ near $T$; so
$E_p(t_a)$ is a simple node of the comparison and is separated from
the other nodes of spin $p$ by at least $c'|t_a-T|\geq2c\,\delta_a$,
by \eqref{eq:col-theta-delta}. As every state of $\rho_a$ of spin $p$
with dimension near $E_p(T)$ is within $\delta_a^{200}$ of the node to
which it is mapped, the claim follows.

Since $E_p$ is strictly decreasing on $I$, $T$ is interior to $I$ and
$\Delta_{j_0}\to E_p(T)$, there is a unique $\tilde t_a\in I$ with
\begin{equation}\label{eq:col-reanchor}
 E_p(\tilde t_a)=\Delta_{j_0},\qquad
 |\tilde t_a-t_a|\leq\tfrac14(R_{\max}+1)\,\delta_a^{200},
\end{equation}
by \eqref{eq:col-anchor-state} and the lower bound for $|E_p'|$. Let
$\tilde\theta_a=|\tilde t_a-T|$. By \eqref{eq:col-theta-delta} and
\eqref{eq:col-reanchor},
\begin{equation}\label{eq:col-theta-tilde}
 \frac{T}{40E_d}\,\delta_a\leq\tilde\theta_a\leq\frac{4T}{E_d}\,\delta_a .
\end{equation}

\emph{Step 5: the sequence with the radii $\tilde t_a$ is resolved.}
(K1): by \eqref{eq:col-theta-tilde}, $0<\tilde\theta_a\to0$, and by
\eqref{eq:col-slow} and \eqref{eq:col-theta-tilde},
$a\leq\delta_a^{20000}\leq(40E_d\tilde\theta_a/T)^{20000}
\leq\tilde\theta_a^{1000}$ for small $a$. (K2): by the last assertion of
Corollary~\ref{cor:col-matching}, with
$e_a=\frac14(R_{\max}+1)\delta_a^{200}$, and by
\eqref{eq:col-accuracy}, there is a map $j\mapsto j'$ into
$\mathfrak S(R,\tilde t_a)$ with the required properties and
\[
 |\Delta_j-\Delta'_{j'}|\leq C\,\delta_a^{200}
 \leq C\,(40E_d\tilde\theta_a/T)^{200}\leq\tilde\theta_a^{60}.
\]
(K3): the state $j_0$ has spin $p$ and dimension
$E_p(\tilde t_a)$ by \eqref{eq:col-reanchor}. Hence the sequence,
with the radii $\tilde t_a$, is a resolved sequence for the collision
data $(R,T)$, which is excluded by
Propositions~\ref{prop:col-product} and~\ref{prop:col-sum}.
\end{proof}

\begin{remark}[The order of the choices]\label{rem:col-quantifiers}
The proof uses the following finite quantities, fixed in this order.
\begin{enumerate}[(1)]
\item The gap $g$ determines $d$, the grid $\Gamma$, the prime
 $\mathfrak p$ and the reconstruction operator $P_*$.
\item The limit of the sequence and the rule \eqref{eq:col-pin}, which
 involve no Taylor order, determine the pinned radius $R$ and the limit
 $T$ of the free radius. The pair $(R,T)$ determines the collision data
 and the constants of Lemma~\ref{lem:quadratic-collisions}. The
 collision exponent is two, the losses in
 Propositions~\ref{prop:col-product} and~\ref{prop:col-sum} are at most
 $\theta_a^{-36}$, and Definition~\ref{def:col-resolved} requires the
 accuracy $\theta_a^{60}$ and the bound $a\leq\theta_a^{1000}$. These
 exponents do not depend on $g$ or on the data.
\item The exponent $m=20000$ of the comparison between $a$ and
 $\delta_a$ and the Taylor order $n=20000$ are chosen so that
 $\min\{m,n+1\}/84>200\geq60$ and $m>1000$.
\item The order $n$ determines the local order $q=2n$, the tests
 $\mathcal F_q$ and the projection $\Pi_q$, then the number
 $D_0=4(n+2)/\pi$, then the window constant $M$ of
 \eqref{eq:col-M-condition}, as explained in the proof of
 Lemma~\ref{lem:normal-form}.
\item Finally $a$ is taken small. The certificates of
 Theorem~\ref{thm:moving-localization}, which are used for the
 exponents $\frac{29}{500}$ and $\frac{119}{1125}$ of
 \eqref{eq:col-product-localization} and
 \eqref{eq:col-sum-localization}, are fixed inside the proof of that
 theorem.
\end{enumerate}
No quantity depends on one that is chosen later, and no Taylor order
depends on $a$. With $a\leq\tilde\theta_a^{\,m'}$ for a larger exponent
$m'$ in place of $1000$, the same proofs give the localization exponents
$\frac1{16}-\frac9{2m'}$ and $\frac19-\frac{16}{3m'}$; the proof of
Theorem~\ref{thm:main} provides every $m'<20000$. The only input from
Theorem~\ref{thm:four-scalar-slow} is the inequality
\eqref{eq:col-slow}; no upper bound for $\delta_a$ by a power of $a$
is used, and none is available.
\end{remark}

\section{Remarks on effectivity}
\label{sec:effective}

Theorem~\ref{thm:main} asserts that a threshold $\epsilon(g)$ exists, and its
proof gives no value for it. In this section we locate the non-effective
steps of that proof, show that those of a structural nature can be replaced
by terminating searches, and state precisely which quantitative information
is missing. The outcome is a conditional statement,
Theorem~\ref{thm:conditional-threshold}; it is not an effective form of
Theorem~\ref{thm:main}.

The proof of Theorem~\ref{thm:main} is non-effective in four places.
\begin{enumerate}[(a)]
\item \emph{Approach to the boundary family.}
 Theorems~\ref{thm:compactness} and~\ref{thm:classification} show that along
 a sequence $a\downarrow0$ the long measures accumulate only on
 $\mathcal B_g$. This is a compactness statement and comes without a modulus.
\item \emph{Stabilization.} The arguments of Sections~\ref{sec:kernels}
 and~\ref{sec:collision} begin by fixing the numbers of states in finitely
 many windows by Corollary~\ref{cor:cluster-stabilization}, which holds for
 all sufficiently small $a$ in a given sequence, below an unspecified
 threshold.
\item \emph{Finite certificates.} The tests of
 Theorem~\ref{thm:origin-certificate} and
 Proposition~\ref{prop:moving-certificate} are built from a linear identity
 supplied by Lemma~\ref{lem:finite-rows}, which asserts that a row lies in a
 span without exhibiting the combination. The finite-dimensional estimate of
 Proposition~\ref{prop:grid-projection} likewise comes with a constant that
 is not exhibited.
\item \emph{Constants.} The analytic estimates carry unnamed constants $C$,
 $c$, $\kappa$.
\end{enumerate}
We remove (a) in the sense of recursion theory
(Proposition~\ref{prop:eff-coarse-modulus}), turn (b) into an explicit
hypothesis (Definition~\ref{def:eff-local-exclusion}), and remove (c) for the
origin certificates (Propositions~\ref{prop:eff-row-search}
and~\ref{prop:eff-algebraic-rows}). Source (d) is not addressed;
Subsection~\ref{subsec:eff-remains} lists the estimates concerned.

Throughout this section an \emph{algorithm} is a Turing machine acting on
finite data: integers, rational numbers, and real algebraic numbers, the
latter given by their minimal polynomial over $\QQ$ and an isolating interval
with rational endpoints. ``Computable'' is meant in this sense only, and no
bound on the running time of any search below is implied.

\subsection{Observables and certified local exclusions}
\label{subsec:eff-observables}

Let $\mathcal Y=\{(\Delta,s)\in\RR\times\ZZ:\Delta\geq|s|\}$. By a
\emph{state measure} we mean a positive measure
$\rho=\sum_jA_{h_j}\otimes A_{\bar h_j}$ on $\RR^2$ with
$h_j,\bar h_j\geq0$, integer spins, and finitely many states below every
dimension; its states are points $(\Delta_j,s_j)\in\mathcal Y$, repeated
according to multiplicity. The long measure $\rho_a$ of an admissible
partition function is a state measure, and so is $\sigma(R,t)$ for every
half-integer $R\geq1$ and every real $t\geq1$, by
Theorem~\ref{thm:classification}(ii) applied with a sufficiently small gap.

\begin{definition}[Rational tests and observables]\label{def:eff-test}
A \emph{rational test} is a function $\varphi:\RR\times\ZZ\to\RR$ such that
$\varphi(\cdot,s)=0$ for all but finitely many $s$ and each
$\varphi(\cdot,s)$ is continuous, compactly supported and piecewise
polynomial, with rational breakpoints and rational coefficients. For a state
measure $\rho$ we put
$\langle\rho,\varphi\rangle=\sum_j\varphi(\Delta_j,s_j)$, and for a finite
family $\Phi$ of rational tests we write
$\Phi(\rho)=(\langle\rho,\varphi\rangle)_{\varphi\in\Phi}\in\RR^\Phi$, with
the norm $\|\cdot\|_\infty$ on $\RR^\Phi$.
\end{definition}

The number $\langle\rho,\varphi\rangle$ is the integral against $\rho$ of the
continuous, compactly supported, even function
$X\mapsto\sum_s\varphi(|X|^2,s)\max\{0,1-2|P^2-Q^2-s|\}$, so the observables
are continuous for the vague convergence of
Theorem~\ref{thm:compactness}(a). A rational test is a finite rational
datum, from which one computes a rational $E_\varphi\geq1$ with
$\varphi(\Delta,s)=0$ for $\Delta>E_\varphi$ and a rational Lipschitz
constant for $\varphi$ in $\Delta$; we put
$E_\Phi=\max_{\varphi\in\Phi}E_\varphi$. Any class of continuous compactly
supported tests with computable values and computable moduli of continuity
would serve equally well.

For the boundary measures, \eqref{eq:circle-measures},
\eqref{eq:physical-measures} and \eqref{eq:sigma-R-t} give
\begin{equation}\label{eq:eff-reference-pairing}
 \langle\sigma(R,t),\varphi\rangle
 =\tfrac12\!\!\sum_{(m,n)\in\ZZ^2\setminus\{0\}}\!\!
 \bigl[\varphi(E_{m,n}(R),mn)+\varphi(E_{m,n}(t),mn)\bigr]
 +\varphi(1,1)+\varphi(1,-1)-\varphi(2,0),
\end{equation}
where $E_{m,n}(r)=\frac12(m^2r^2+n^2r^{-2})$; the lattices $\Lambda_r$ and
$\Lambda_{1/r}$ contribute equally. Only charges with $m^2\leq2E_\varphi$ and
$n^2\leq2E_\varphi r^2$ contribute. Hence, for a half-integer $R$, the map
$t\mapsto\Phi(\sigma(R,t))$ is continuous on $[1,\infty)$, has a computable
Lipschitz constant on every interval $[1,\bar r]$ with $\bar r$ rational, and
takes rational, exactly computable values at rational $t$. We put
$r_g=(2g)^{-1/2}$ and
\[
 \Pi_g=\{(R,t):2R\in\ZZ,\ 1\leq R\leq r_g,\ 1\leq t\leq r_g\},
\]
so that $\mathcal B_g=\{\sigma(R,t):(R,t)\in\Pi_g\}$, because
$\sigma(R,t)=\sigma(t,R)$.

Sharp cluster counts are not continuous observables, but they are determined
by open conditions on continuous ones.

\begin{lemma}[Cluster counts from continuous tests]
\label{lem:eff-cluster-counts}
Let $s\in\ZZ$, let $I\subset\RR$ be a bounded open interval, and let
$\chi^-,\chi^+$ be rational tests vanishing off the spin $s$ with
\[
 0\leq\chi^-(\cdot,s)\leq\one_I\leq\one_{\overline I}\leq\chi^+(\cdot,s).
\]
Let $\rho$ be a state measure and $n_0\geq0$ an integer. If
$|\langle\rho,\chi^-\rangle-n_0|<\frac14$ and
$|\langle\rho,\chi^+\rangle-n_0|<\frac14$, then $\rho$ has exactly $n_0$
states of spin $s$ with dimension in $I$, and no further state of spin $s$
with dimension in $\overline I$. For $n_0=0$ the condition on $\chi^+$ alone
suffices.
\end{lemma}
\begin{proof}
Let $n^-$ and $n^+$ be the numbers of states of spin $s$ with dimension in
$I$ and in $\overline I$. Then
$n^-\geq\langle\rho,\chi^-\rangle>n_0-\frac14$ and
$n^+\leq\langle\rho,\chi^+\rangle<n_0+\frac14$, while $n^-\leq n^+$ are
integers. Hence $n^-=n^+=n_0$.
\end{proof}

\begin{definition}[Certified local exclusions]
\label{def:eff-local-exclusion}
Let $g\in(0,\frac12]$ be rational. A \emph{local exclusion datum} is a triple
$(\Phi,O,\alpha)$ consisting of a finite family $\Phi$ of rational tests, an
open box $O=\prod_{\varphi\in\Phi}(o^-_\varphi,o^+_\varphi)\subset\RR^\Phi$
with $o^-_\varphi<o^+_\varphi$ in $\QQ\cup\{\pm\infty\}$, and a rational
$\alpha>0$. It is a \emph{certified local exclusion for the gap $g$} if no
admissible partition function of gap $g$ at $c=1+12a$ with $0<a<\alpha$
satisfies $\Phi(\rho_a)\in O$. It \emph{covers} $\sigma\in\mathcal B_g$ if
$\Phi(\sigma)\in O$.
\end{definition}

``Certified'' refers to the truth of the exclusion, which is a statement
about all admissible partition functions; it cannot be read off from the
finite datum. By Lemma~\ref{lem:eff-cluster-counts}, a box can prescribe the
number of states in each of finitely many windows and the emptiness of
others. Such a box contains $\Phi(\sigma)$, with $n_0$ the number of states
of $\sigma$ in the window, whenever no state of $\sigma$ of the spin in
question lies in the support of $\chi^+-\chi^-$; for then both pairings
equal $n_0$. In this way the conclusions of
Corollary~\ref{cor:cluster-stabilization}, available along a sequence below
an unknown threshold, become hypotheses on a single partition function.

\subsection{A computable modulus for the approach to the boundary}

The following elementary fact is the only verification device used by the
searches of this section.

\begin{lemma}[Certifying strict positivity]\label{lem:eff-positivity}
Let $\mathsf Q$ be a finite union of closed boxes $\prod_i[p_i,p_i']$ with
rational $p_i\leq p_i'$, possibly of different dimensions, and let
$G:\mathsf Q\to\RR$. Suppose we are given a rational $\lambda$ with
$|G(w)-G(w')|\leq\lambda\|w-w'\|_\infty$ whenever $w,w'$ lie in the same box,
and an algorithm which, for a rational point $w\in\mathsf Q$ and an integer
$n\geq1$, returns a rational $G_n(w)$ with $|G_n(w)-G(w)|\leq2^{-n}$.
Then there is a procedure, uniform in these data, which halts if and only if
$G>0$ everywhere on $\mathsf Q$.
\end{lemma}
\begin{proof}
Let $\ell$ be the largest side length of the boxes. At stage $n$, consider
in each box the finitely many points whose coordinates are
$p_i+k2^{-n}(p_i'-p_i)$, $0\leq k\leq2^n$; every point of the box is
within $2^{-n}\ell$ of one of them. The procedure halts at stage $n$ if
$G_n(w)>(1+\lambda\ell)2^{-n}$ at all these points $w$. If it halts,
then for $w'$ in a box and $w$ a nearest such point,
$G(w')\geq G_n(w)-2^{-n}-\lambda\ell2^{-n}>0$. Conversely $G$ is
continuous, so if $G>0$ on $\mathsf Q$ then $G\geq\mu$ for some $\mu>0$, and
the procedure halts as soon as $(2+\lambda\ell)2^{-n}<\mu$.
\end{proof}

\begin{proposition}[A computable modulus]\label{prop:eff-coarse-modulus}
There is an algorithm which, given a rational $g\in(0,\frac12]$, a finite
family $\Phi$ of rational tests and a rational $\gamma>0$, halts and returns
a rational $a_\gamma\in(0,g^2/4]$ with the following property: for every
admissible partition function of gap $g$ at $c=1+12a$ with
$0<a\leq a_\gamma$ there is $\sigma\in\mathcal B_g$ with
$\|\Phi(\rho_a)-\Phi(\sigma)\|_\infty<\gamma$.
\end{proposition}
\begin{proof}
Put $a_0=g^2/4$ and $\mathsf c_g=3^8(1+\lceil18g^{-2}\rceil)$. For $j\geq1$ let
$k_j$ be the largest integer $k\geq0$ with $\mathsf c_g2^k\leq j$, or $k_j=0$ if
$j<\mathsf c_g$, and let $\lambda_j=\max\{g,k_j^2/256\}$. At most
$\mathsf c_g2^{k+1}$ indices $j$ have $k_j=k$.

\smallskip\noindent\emph{Step 1: a compact container.}
Let $Z$ be admissible of gap $g$ with $0<a\leq a_0$, and number its states so
that $\Delta_1\leq\Delta_2\leq\cdots$. We claim that
$\Delta_j\geq\lambda_j$. For $E\geq1$, \eqref{eq:thermal-high} with
$y=E^{-1/2}$ gives
\[
 N_a(E)\leq e^{2\pi yE}P_a(y)
 \leq(1+C_g)\sqrt E\,e^{2\pi(1+a)\sqrt E}\leq(1+C_g)\,e^{8\sqrt E},
\]
because $a\leq\frac1{16}$, $2\pi\cdot\frac{17}{16}<7$ and
$\sqrt E\leq e^{\sqrt E}$; for $E<1$ we use $N_a(E)\leq N_a(1)$. Since
$e^8<3^8$ and $C_g=2e^{\pi/2}g^{-2}<18g^{-2}$, we get
$N_a(E)\leq\mathsf c_ge^{8\sqrt E}$ for all $E\geq0$. Now $j\leq N_a(\Delta_j)$,
so $\mathsf c_g2^k\leq j$ implies $8\sqrt{\Delta_j}\geq k\log2\geq k/2$, that
is, $\Delta_j\geq k^2/256$. Together with $\Delta_j\geq g$ this proves the
claim.

Let $Y_j=\{\infty\}\cup\{(\Delta,s)\in\mathcal Y:\Delta\geq\lambda_j\}$, the
one-point compactification of a closed subset of $\RR\times\ZZ$, and let
\[
 \mathfrak K_g=[0,a_0]\times\prod_{j\geq1}Y_j ,
\]
a compact metrizable space. We write its points as $\xi=(a,(w_j)_{j\geq1})$
and call the entries $w_j\neq\infty$ the states of $\xi$. By the claim,
every admissible $Z$ of gap $g$ with $0<a\leq a_0$ defines a point
$\xi_Z\in\mathfrak K_g$, by listing its states in nondecreasing order of
dimension and filling up with $\infty$ if there are finitely many. For a
rational test $\varphi$ put
$\langle\xi,\varphi\rangle=\sum_{w_j\neq\infty}\varphi(w_j)$; only the
finitely many $j$ with $\lambda_j\leq E_\varphi$ contribute, so this is a
continuous function on $\mathfrak K_g$, and $\Phi(\xi_Z)=\Phi(\rho_a)$. For
$\tau=x+iy\in\HH$ put
\[
 \widehat Z(\tau;\xi)=\sqrt y\,e^{2\pi ay}\Bigl(
 \bigl|1-e^{2\pi i\tau}\bigr|^2
 +\sum_{w_j=(\Delta_j,s_j)\neq\infty}e^{2\pi ixs_j-2\pi y\Delta_j}\Bigr),
 \qquad
 \mathsf F_\tau(\xi)=\widehat Z(\tau;\xi)-\widehat Z(-1/\tau;\xi).
\]
The $j$th term is continuous on $Y_j$, with value $0$ at $\infty$, and is
bounded by $e^{-2\pi y\lambda_j}$; since
$\sum_je^{-\beta\lambda_j}\leq\mathsf c_g\sum_{k\geq0}2^{k+1}e^{-\beta k^2/256}
<\infty$ for every $\beta>0$, the series converges uniformly on
$\mathfrak K_g$, locally uniformly in $\tau$. Thus $\mathsf F_\tau$ is
continuous on $\mathfrak K_g$, and $\tau\mapsto\mathsf F_\tau(\xi)$ is
continuous on $\HH$. By \eqref{eq:reduced-trace},
$\widehat Z(\tau;\xi_Z)=\widehat Z_a(\tau)$, so that
\begin{equation}\label{eq:eff-defect-zero}
 \mathsf F_\tau(\xi_Z)=0\qquad\text{for all }\tau\in\HH .
\end{equation}

\smallskip\noindent\emph{Step 2: truncation.}
Let $k\geq12$ be an integer, $E_k=k^2/256\geq g$ and
$J_k=\mathsf c_g2^{k+1}-1$, so that $\lambda_j\leq E_k$ exactly for
$j\leq J_k$. Put
\[
 \mathfrak K_{g,k}=\prod_{j=1}^{J_k}Y_{j,k},\qquad
 Y_{j,k}=\{\ast\}\cup\{(\Delta,s)\in\mathcal Y:
 \lambda_j\leq\Delta\leq E_k\}.
\]
Each $Y_{j,k}$ is the union of an isolated point and finitely many closed
intervals with rational endpoints, one for each admissible spin, so
$[0,a_0]\times\mathfrak K_{g,k}$ is a finite union of boxes with rational
vertices. Let $\iota_k:[0,a_0]\times\mathfrak K_{g,k}\to\mathfrak K_g$
replace $\ast$ by $\infty$ and put $w_j=\infty$ for $j>J_k$, and let
$\pi_k:\mathfrak K_g\to[0,a_0]\times\mathfrak K_{g,k}$ keep $a$ and the
states $w_j$, $j\leq J_k$, with $\Delta_j\leq E_k$, replacing the other
entries by $\ast$. A state of $\xi$ with $\Delta_j\leq E_k$ has
$\lambda_j\leq E_k$, hence $j\leq J_k$; so $\iota_k\pi_k\xi$ is obtained
from $\xi$ by deleting exactly the states with $\Delta_j>E_k$. Consequently,
if $E_k\geq E_\Phi$ then
\begin{equation}\label{eq:eff-truncation-tests}
 \Phi(\iota_k\pi_k\xi)=\Phi(\xi).
\end{equation}
Among the deleted states, fewer than $\mathsf c_g2^{k+1}$ have $j\leq J_k$,
each with $\Delta_j>k^2/256$, and those with $j>J_k$ have
$\Delta_j\geq k_j^2/256$ with $k_j>k$. Therefore, with
$\vartheta(\beta,k)=\sum_{k'\geq k}2^{k'+1}e^{-\beta k'^2/256}$ and
$y'=\operatorname{Im}(-1/\tau)$,
\begin{equation}\label{eq:eff-truncation-defect}
 |\mathsf F_\tau(\xi)-\mathsf F_\tau(\iota_k\pi_k\xi)|
 \leq\mathsf c_g\Bigl(\sqrt y\,e^{2\pi a_0y}\vartheta(2\pi y,k)
 +\sqrt{y'}\,e^{2\pi a_0y'}\vartheta(2\pi y',k)\Bigr).
\end{equation}
The right side is a computable real number which tends to zero as
$k\to\infty$.

\smallskip\noindent\emph{Step 3: certificates.}
Fix enumerations $\tau_1,\tau_2,\dots$ of $\QQ(i)\cap\HH$ and
$t_1,t_2,\dots$ of $\QQ\cap[1,r_g]$; membership in the latter set is the
decidable condition $t\geq1$, $2gt^2\leq1$. For $i\leq k$ compute a rational
$\varepsilon_{i,k}$ which is at least the right side of
\eqref{eq:eff-truncation-defect} at $\tau=\tau_i$ and exceeds it by at most
$2^{-k}$; thus $\varepsilon_{i,k}\to0$ as $k\to\infty$. Let
$k_\Phi=\max\{12,\lceil16\sqrt{E_\Phi}\,\rceil\}$, so that $E_k\geq E_\Phi$
for $k\geq k_\Phi$. For integers $k\geq k_\Phi$ and $l$ with
$2^{-l}\leq a_0$ define, on
$\mathsf Q_{l,k}=[0,2^{-l}]\times\mathfrak K_{g,k}$,
\[
 G_{l,k}(a,w)=\max\Bigl\{\gamma-\min_{R,\,i\leq k}
 \|\Phi(\iota_k(a,w))-\Phi(\sigma(R,t_i))\|_\infty,\
 \max_{i\leq k}\bigl(|\mathsf F_{\tau_i}(\iota_k(a,w))|
 -\varepsilon_{i,k}\bigr)\Bigr\},
\]
where $R$ ranges over the half-integers in $[1,r_g]$. We claim: \emph{if
$G_{l,k}>0$ on $\mathsf Q_{l,k}$, then $a_\gamma=2^{-l}$ has the property
stated in the proposition.} Indeed, let $Z$ be admissible of gap $g$ with
$0<a\leq2^{-l}$ and put $(a,w)=\pi_k\xi_Z\in\mathsf Q_{l,k}$. By
\eqref{eq:eff-defect-zero} and \eqref{eq:eff-truncation-defect},
$|\mathsf F_{\tau_i}(\iota_k(a,w))|\leq\varepsilon_{i,k}$ for all $i\leq k$,
so the first entry of the maximum is positive: there are $R$ and $i$ with
$\|\Phi(\iota_k(a,w))-\Phi(\sigma(R,t_i))\|_\infty<\gamma$. By
\eqref{eq:eff-truncation-tests} the first vector is $\Phi(\rho_a)$, and
$\sigma(R,t_i)\in\mathcal B_g$.

\smallskip\noindent\emph{Step 4: a certificate exists.}
Fix $l_0$ with $2^{-l_0}\leq a_0$. We show that $G_{l_0+k,k}>0$ on
$\mathsf Q_{l_0+k,k}$ for some $k\geq k_\Phi$. Suppose not, and choose for
every $k\geq k_\Phi$ a point $(a_k,w_k)$ with $G_{l_0+k,k}(a_k,w_k)\leq0$.
Let $\xi_k=\iota_k(a_k,w_k)$. By compactness of $\mathfrak K_g$ a
subsequence converges to some $\xi_\infty=(a_\infty,(w_j))$. Since
$a_k\leq2^{-l_0-k}$, we have $a_\infty=0$. Since
$|\mathsf F_{\tau_i}(\xi_k)|\leq\varepsilon_{i,k}$ for $k\geq i$ and
$\varepsilon_{i,k}\to0$, continuity gives $\mathsf F_{\tau_i}(\xi_\infty)=0$
for every $i$, hence $\mathsf F_\tau(\xi_\infty)=0$ for all $\tau\in\HH$.
Since $\|\Phi(\xi_k)-\Phi(\sigma(R,t_i))\|_\infty\geq\gamma$ for $k\geq i$,
continuity in $\xi$ and in $t$ and density of the $t_i$ give
\begin{equation}\label{eq:eff-limit-far}
 \|\Phi(\xi_\infty)-\Phi(\sigma(R,t))\|_\infty\geq\gamma
 \qquad\text{for all }(R,t)\in\Pi_g .
\end{equation}
On the other hand, let $(h_j,\bar h_j)$ be the weights of the states of
$\xi_\infty$ and $H_0=(1-q)(1-\bar q)+\sum_jq^{h_j}\bar q^{\bar h_j}$. Then
$h_j,\bar h_j\geq0$, the spins are integers,
$\Delta_j\geq\lambda_j\geq g$, and the sum converges on $\HH$, so $H_0$ has
the form \eqref{eq:cls-boundary-long}. The function $Z_0=H_0/|\eta|^2$ is
invariant under $\tau\mapsto\tau+1$ because the spins are integers, and
under $\tau\mapsto-1/\tau$ because
$\sqrt y\,H_0(\tau)=\widehat Z(\tau;\xi_\infty)$ and
$\mathsf F_\tau(\xi_\infty)=0$. The proofs of
Lemma~\ref{lem:gaussian-identity} at $a=0$, of Lemmas~\ref{lem:cls-growth}
and~\ref{lem:cls-mixture}, and of Theorem~\ref{thm:classification}(i) use no
property of a limit other than these. Hence the state measure of
$\xi_\infty$ equals $\sigma(R,t)$ for some $(R,t)\in\Pi_g$, which
contradicts \eqref{eq:eff-limit-far}.

\smallskip\noindent\emph{Step 5: the search.}
On each box of $\mathsf Q_{l,k}$ the function $G_{l,k}$ is obtained by
finitely many operations $\max$, $\min$, $|\cdot|$ from rational constants,
from the piecewise polynomial functions
$\langle\iota_k(a,w),\varphi\rangle$, from the rational numbers
$\langle\sigma(R,t_i),\varphi\rangle$ given by
\eqref{eq:eff-reference-pairing}, and from the finite sums
$\mathsf F_{\tau_i}(\iota_k(a,w))$ of exponentials. A Lipschitz constant and
approximate values at rational points are therefore computable, and
Lemma~\ref{lem:eff-positivity} applies. The algorithm runs the procedures of
that lemma for all pairs $(l,k)$ with $2^{-l}\leq a_0$ and $k\geq k_\Phi$ in
an interleaved fashion and returns $a_\gamma=2^{-l}$ for the first pair at
which one of them halts. It halts by Step~4 and its output is correct by
Step~3.
\end{proof}

\begin{remark}\label{rem:eff-modulus}
The algorithm of Proposition~\ref{prop:eff-coarse-modulus} is an unbounded
search, and ``computable'' has only its recursion-theoretic meaning. The
correctness of the output (Step~3) is elementary. That the search halts
(Step~4) is proved by compactness together with
Theorem~\ref{thm:classification}, and therefore rests on the reduction
quoted from \cite{EL} in Proposition~\ref{prop:cls-reduction}. The proof
provides no bound for the halting time and no lower bound for $a_\gamma$ in
terms of $g$, $\Phi$ and $\gamma$; the dimension of $\mathsf Q_{l,k}$ is of
order $\mathsf c_g2^k$. The proposition concerns the approach to the whole of
$\mathcal B_g$ and cannot be improved in this respect by the same method:
every element of $\mathcal B_g$ is a common zero of the functions
$\mathsf F_\tau$ at $a=0$.
\end{remark}

\subsection{Gluing certified local exclusions}

\begin{theorem}[Conditional threshold]\label{thm:conditional-threshold}
There is an algorithm $\mathcal A$ with the following property. Its input
is a rational $g\in(0,\frac12]$ together with a sequence
$(\Phi_i,O_i,\alpha_i)_{i\geq1}$ of local exclusion data, presented by a
program, or an oracle, that returns the $i$th datum on input $i$. Suppose
that
\begin{enumerate}[(i)]
\item every $(\Phi_i,O_i,\alpha_i)$ is a certified local exclusion for the
 gap $g$, and
\item every $\sigma\in\mathcal B_g$ is covered by at least one of them:
 there is $i$ with $\Phi_i(\sigma)\in O_i$.
\end{enumerate}
Then $\mathcal A$ halts, and its output is a rational $\epsilon(g)>0$ such
that no admissible partition function of gap $g$ has central charge in
$(1,1+\epsilon(g))$.
\end{theorem}
\begin{proof}
For a box $O$ as in Definition~\ref{def:eff-local-exclusion} and
$v\in\RR^\Phi$ let
\[
 \operatorname{depth}_O(v)=\min\bigl\{1,\
 \min_{\varphi}(v_\varphi-o^-_\varphi),\
 \min_{\varphi}(o^+_\varphi-v_\varphi)\bigr\}.
\]
This function is $1$-Lipschitz for $\|\cdot\|_\infty$, and $v\in O$ if and
only if $\operatorname{depth}_O(v)>0$.

\smallskip\noindent\emph{First search.} For an integer $i_0\geq1$, a
rational $\gamma\in(0,1)$ and a rational $\bar r$ with $2g\bar r^2>1$, that
is, $\bar r>r_g$, consider the function
\[
 G(R,t)=\max_{i\leq i_0}
 \operatorname{depth}_{O_i}\bigl(\Phi_i(\sigma(R,t))\bigr)-\gamma
\]
on the finite union of the intervals $\{R\}\times[1,\bar r]$, $R$ a
half-integer in $[1,r_g]$. By the discussion following
\eqref{eq:eff-reference-pairing} it has a computable Lipschitz constant and
computable values at rational $t$. The algorithm interleaves the procedures
of Lemma~\ref{lem:eff-positivity} for all triples $(i_0,\gamma,\bar r)$ and
stops at the first triple for which $G>0$ is certified. Such a triple
exists. Indeed, by (ii) the open sets
$\{(R,t)\in\Pi_g:\Phi_i(\sigma(R,t))\in O_i\}$ cover the compact set
$\Pi_g$; hence for some $i_0$ the continuous function
$\max_{i\leq i_0}\operatorname{depth}_{O_i}(\Phi_i(\sigma(R,t)))$ is
positive on $\Pi_g$, so it exceeds some rational $2\gamma$ there, and by
uniform continuity it exceeds $\gamma$ on $\{R\}\times[1,\bar r]$ for every
$R$ once $\bar r$ is close enough to $r_g$.

\smallskip\noindent\emph{Second search.} Let $\Phi$ be the disjoint union of
$\Phi_1,\dots,\Phi_{i_0}$, apply the algorithm of
Proposition~\ref{prop:eff-coarse-modulus} to $(g,\Phi,\gamma)$, and let
$a_\gamma$ be its output. The algorithm $\mathcal A$ returns
\[
 \epsilon(g)=12\min\{a_\gamma,\alpha_1,\dots,\alpha_{i_0}\}.
\]

\smallskip\noindent\emph{Correctness.} Suppose $Z$ is admissible of gap $g$
at $c=1+12a$ with $0<12a<\epsilon(g)$. Since $a\leq a_\gamma$, there is
$\sigma=\sigma(R,t)$ with $(R,t)\in\Pi_g$ and
$\|\Phi(\rho_a)-\Phi(\sigma)\|_\infty<\gamma$. By the first search there is
$i\leq i_0$ with $\operatorname{depth}_{O_i}(\Phi_i(\sigma))>\gamma$. As
$\|\Phi_i(\rho_a)-\Phi_i(\sigma)\|_\infty<\gamma$ and the depth is
$1$-Lipschitz, $\operatorname{depth}_{O_i}(\Phi_i(\rho_a))>0$, that is,
$\Phi_i(\rho_a)\in O_i$. Since $a<\alpha_i$, this contradicts (i).
\end{proof}

\begin{remark}\label{rem:eff-real-gap}
For an arbitrary real $g>0$ one applies the theorem to a rational
$g'<\min\{g,\frac12\}$: an admissible partition function of gap $g$ is
admissible of gap $g'$ (compare Remark~\ref{rem:gap-range}). Rationality of
the gap is used only so that the input and the conditions $2gR^2\leq1$,
$2gt^2\leq1$ are handled exactly.
\end{remark}

\begin{remark}\label{rem:eff-content}
For a single fixed $g$, the existence of an algorithm that prints a valid
threshold is a trivial consequence of Theorem~\ref{thm:main}; likewise (i)
and (ii) can be met trivially once a valid threshold is known, by a single
datum whose box is all of $\RR^\Phi$. The content of
Theorem~\ref{thm:conditional-threshold} is that one explicitly described
algorithm, with $g$ as input, converts local information near each point of
$\mathcal B_g$ into a threshold, and that the validity of its output is
established without Theorem~\ref{thm:main}: it uses hypothesis (i) and
Step~3 of the proof of Proposition~\ref{prop:eff-coarse-modulus}, while the
classification enters only in the proof that $\mathcal A$ halts. The
algorithm verifies (ii) for the data it uses, with a margin; it does not
and cannot verify (i). If (ii) fails it does not halt. If (ii) holds and
(i) fails it halts, and its output need not be valid.
\end{remark}

\subsection{A smallness cutoff}

Once an estimate has an explicit constant, the absorption of logarithms
into a power can be made explicit as well.

\begin{lemma}[A rational smallness cutoff]\label{lem:eff-cutoff}
Let $p>0$, $C\geq1$ and $0<\gamma\leq1$ be rational, let $b\geq0$ be an
integer, and let $k$ be an integer with
\[
 k\geq\max\Bigl\{2,\ \frac{8b^2}{p^2},\ \frac{4C2^b}{p\gamma}\Bigr\}.
\]
Then $C\,x^p\,(1+\log(1/x))^b<\gamma$ for every $0<x\leq2^{-k}$.
\end{lemma}
\begin{proof}
Let $\ell=\log(1/x)\geq k\log2\geq k/2\geq1$. Since $\log\ell\leq\sqrt\ell$
and $\ell\geq4b^2/p^2$,
\[
 (1+\ell)^b\leq(2\ell)^b\leq2^b e^{b\sqrt\ell}
 \leq2^b e^{p\ell/2}.
\]
With $\zeta=C2^b/\gamma$ we have $p\ell/2\geq pk/4\geq\zeta$, so
\[
 C\,x^p(1+\ell)^b=C\,e^{-p\ell}(1+\ell)^b\leq C2^b e^{-p\ell/2}
 \leq C2^b e^{-\zeta}=\gamma\,\zeta e^{-\zeta}<\gamma .
\qedhere
\]
\end{proof}

A finite list of such inequalities is satisfied below $2^{-k}$ for the
largest of the corresponding integers $k$. The third entry of the maximum
is wasteful: the proof shows that any integer exceeding
$(4/p)\log(C2^b/\gamma)$ may take its place. The form stated avoids
logarithms of the data.

\subsection{Computable origin certificates}
\label{subsec:eff-certificates}

We turn to source (c). Fix integers $d,q\geq1$. Let $\mathcal R_d$ be the
set of radii of Lemma~\ref{lem:grid-circles},
$\Sigma_0=\bigcup_{r\in\mathcal R_d}\Lambda_r\subset d^{-1}\Lambda_1$, and
\[
 \Sigma_d(t)=d^{-1}\Lambda_1\cup\Lambda_t\cup\Lambda_{1/t}
 \supset\Sigma_0\cup\Lambda_t\cup\Lambda_{1/t},\qquad t>0 ;
\]
in light-cone coordinates $d^{-1}\Lambda_1=d^{-1}\ZZ^2$. The single grid
$d^{-1}\Lambda_1$ is a transverse family adapted to $\mathcal R_d$, with
phase exponent $\nu=d^2$ (Definition~\ref{def:rig-transverse-family}). We
use the conventions of Section~\ref{sec:rigidity} for translations $\tau_w$,
multi-indices and the sets $\mathcal A_q$, write $s(X)=P^2-Q^2$,
$e_P=(1,0)$, $e_Q=(0,1)$, and denote multi-indices by
$\beta=(\beta_P,\beta_Q)$ and distributions by $\mathsf T$.

The phase rows \eqref{eq:rig-phase-row} used in
Section~\ref{sec:rigidity} have coefficients involving powers of $\pi i$.
They can be replaced by equations with rational coefficients.

\begin{lemma}[The local phase equation]\label{lem:eff-local-phase}
Let $x=(x_P,x_Q)\in\RR^2$, let
$\mathsf T_x=\sum_{|\beta|\leq q}c_\beta\,\partial^\beta\delta_x$, and put
$\varpi_x=s-s(x)$. If $\nu$ is a nonzero integer with $\nu s(x)\in\ZZ$, then
$\mathcal C^\nu\mathsf T_x=\mathsf T_x$ if and only if
$\varpi_x\mathsf T_x=0$. Moreover, with $c_{\beta'}=0$ for $|\beta'|>q$,
\begin{equation}\label{eq:eff-phase-row}
\begin{aligned}
 \varpi_x\mathsf T_x=\sum_{|\beta|\leq q-1}\bigl[
 &-2x_P(\beta_P+1)c_{\beta+e_P}+(\beta_P+2)(\beta_P+1)c_{\beta+2e_P}\\
 &+2x_Q(\beta_Q+1)c_{\beta+e_Q}-(\beta_Q+2)(\beta_Q+1)c_{\beta+2e_Q}
 \bigr]\partial^\beta\delta_x .
\end{aligned}
\end{equation}
The coefficients of this equation are polynomials over $\QQ$ in the
coordinates of $x$; no power of $\pi$ occurs.
\end{lemma}
\begin{proof}
Let $V_q$ be the space of distributions supported at $x$ of order at most
$q$. For a smooth function $f$,
$f\,\partial^\beta\delta_x=\sum_{\beta'\leq\beta}(-1)^{|\beta-\beta'|}
\binom{\beta}{\beta'}(\partial^{\beta-\beta'}f)(x)\,
\partial^{\beta'}\delta_x$. Hence multiplication by $f$ on $V_q$ depends
only on the Taylor polynomial of $f$ of degree $q$ at $x$, and
multiplication by a function vanishing at $x$ lowers the order. In
particular the operator $\mathsf m$ of multiplication by $\varpi_x$
satisfies $\mathsf m^{q+1}=0$ on $V_q$. Write
$e^{2\pi i\nu z}-1=2\pi i\nu z\,\mathsf E(z)$ with $\mathsf E$ entire and
$\mathsf E(0)=1$. Since $e^{2\pi i\nu s(x)}=1$, on $V_q$
\[
 \mathcal C^\nu-1=e^{2\pi i\nu\varpi_x}-1
 =2\pi i\nu\,\mathsf m\,\mathsf E(\mathsf m),\qquad
 \mathsf E(\mathsf m)=\sum_{k\leq q}\frac{\mathsf E^{(k)}(0)}{k!}\,
 \mathsf m^k ,
\]
and $\mathsf E(\mathsf m)$ is the identity plus a nilpotent operator, hence
invertible, and commutes with $\mathsf m$. This proves the equivalence. For
the formula, write
$\varpi_x=2x_P(P-x_P)+(P-x_P)^2-2x_Q(Q-x_Q)-(Q-x_Q)^2$ and use
$(P-x_P)^k\partial^\beta\delta_x=(-1)^k\frac{\beta_P!}{(\beta_P-k)!}\,
\partial^{\beta-ke_P}\delta_x$ for $k\leq\beta_P$, and zero otherwise,
together with the same identity in $Q$.
\end{proof}

\paragraph{Labels and rows.}
We recall the set-up of Steps~1--3 of the proof of
Proposition~\ref{prop:moving-certificate} in the present case, in which all
data are rational. The classes are $\{0,+,-\}$, with
$\Gamma_0(t)=d^{-1}\Lambda_1$, $\Gamma_+(t)=\Lambda_t$,
$\Gamma_-(t)=\Lambda_{1/t}$. A \emph{Laurent vector} is an element of
$\QQ[t,t^{-1}]^2$, regarded as a map $(0,\infty)\to\RR^2$. The labels are
$\mathfrak L=\{0\}\sqcup\bigl(\{0,+,-\}\times(\ZZ^2\setminus\{0\})\bigr)$,
with the Laurent vectors, in light-cone coordinates,
\[
 x_0=0,\qquad x_{0,m,n}=(m/d,\,n/d),\qquad x_{+,m,n}=(mt,\,n/t),\qquad
 x_{-,m,n}=(m/t,\,nt).
\]
For every $t>0$ the map $\lambda\mapsto x_\lambda(t)$ sends $\mathfrak L$
onto $\Sigma_d(t)$. A \emph{dual vector} of the class $i$ is a Laurent
vector $x_{i,m,n}$ with $(m,n)\neq0$ and, for $i=0$, $m,n\in d^2\ZZ$; its
values lie in $\Gamma_i(t)^\vee\setminus\{0\}$. A \emph{label array} is an
element $\hat c\in\CC^{\mathfrak L\times\mathcal A_q}$, and a \emph{row} is
a finitely supported function on $\mathfrak L\times\mathcal A_q$ with
values in $\QQ[t,t^{-1}]$; for each $t>0$ it acts on label arrays. We
consider two kinds of rows.
\begin{enumerate}[(1)]
\item \emph{Translation rows.} Let $\mathbf w=(w_0,w_+,w_-)$ consist of
 dual vectors of the three classes, let $k\geq q+1$ be an integer, $Y$ a
 Laurent vector and $\beta\in\mathcal A_q$. Put
 \begin{equation}\label{eq:eff-translation-row}
 \mathsf r_{\mathbf w,k,Y,\beta}(\hat c)
 =\sum_{\kappa\in\{0,\dots,k\}^3}\ \prod_{i}
 (-1)^{k-\kappa_i}\binom k{\kappa_i}
 \sum_{\substack{\lambda\in\mathfrak L\\
 x_\lambda\equiv Y+\kappa_0w_0+\kappa_+w_++\kappa_-w_-}}
 \hat c_\beta(\lambda),
 \end{equation}
 where $\equiv$ is equality of Laurent vectors; the inner sum has at most
 one term. This is the generic row of Step~3 of the proof of
 Proposition~\ref{prop:moving-certificate} for the operator
 $\mathsf D_{\mathbf w,k}(t)=\prod_i(\tau_{w_i(t)}-I)^k$.
\item \emph{Rational phase rows.} For $\lambda\in\mathfrak L$ and
 $|\beta|\leq q-1$, the bracket in \eqref{eq:eff-phase-row}, formed with
 $c_{\beta'}=\hat c_{\beta'}(\lambda)$ and $x=x_\lambda$.
\end{enumerate}
Let $\mathcal R_{d,q}$ be the set of all these rows. Equality in
$\QQ[t,t^{-1}]$ is decidable, so each row is computable from its
parameters, and $\mathcal R_{d,q}$ can be enumerated as
$\mathsf r_1,\mathsf r_2,\dots$.

\begin{proposition}[A terminating search for the row identities]
\label{prop:eff-row-search}
For every $\beta$ with $1\leq|\beta|\leq q$ the coordinate row
$\hat c\mapsto\hat c_\beta(0)$ is a $\QQ(t)$-linear combination of finitely
many rows of $\mathcal R_{d,q}$. Consequently the search which, for
$i=1,2,\dots$, decides by exact elimination over $\QQ(t)$ whether all
these coordinate rows lie in the span of $\mathsf r_1,\dots,\mathsf r_i$
halts, and returns $i_0$ and $a_{\beta,i}\in\QQ(t)$ such that
\begin{equation}\label{eq:eff-row-identity}
 \hat c_\beta(0)=\sum_{i\leq i_0}a_{\beta,i}(t)\,\mathsf r_i(\hat c)
 \qquad(1\leq|\beta|\leq q)
\end{equation}
for all label arrays $\hat c$ and all $t>0$ that are not poles of the
$a_{\beta,i}$.
\end{proposition}
\begin{proof}
Fix a real $t_*>0$ transcendental over $\QQ$. Evaluation at $t_*$ is
injective on $\QQ[t,t^{-1}]$, so two Laurent vectors that agree at $t_*$
agree identically. Hence $\lambda\mapsto x_\lambda(t_*)$ is a bijection of
$\mathfrak L$ onto $\Sigma_d(t_*)$, and label arrays are the same as arrays
on $\Sigma_d(t_*)\times\mathcal A_q$. The radii $1$, $t_*$, $1/t_*$ are
pairwise incommensurable, so the three lattices $\Gamma_i(t_*)$ form a
transverse family of hyperbolic grids with support $\Sigma_d(t_*)$ and
phase exponent $d^2$. Lemma~\ref{lem:formal-rigidity} provides finitely
many operators $\mathsf D_l=\prod_i(\tau_{w_{i,l}(t_*)}-I)^{m_l}$, with
dual vectors $w_{i,l}$ and $m_l\geq q+1$, such that every array $c$ on
$\Sigma_d(t_*)$, of arbitrary growth, whose distribution $\mathsf T_c$
satisfies $\mathsf D_l\mathsf T_c=0$ for all $l$ and
$\mathcal C^{d^2}\mathsf T_c=\mathsf T_c$ has $c_\beta(0)=0$ for
$1\leq|\beta|\leq q$. As in Step~4 of the proof of
Proposition~\ref{prop:moving-certificate}, the coefficient
\eqref{eq:rig-translation-row} of $\partial^\beta\delta_y$ in
$\mathsf D_l\mathsf T_c$ is either zero for all $c$ or the value at $t_*$
of a row \eqref{eq:eff-translation-row} with $Y(t_*)=y$. Since $d^2s$ is
integer valued on $\Sigma_d(t_*)$, Lemma~\ref{lem:eff-local-phase} shows
that $\mathcal C^{d^2}\mathsf T_c=\mathsf T_c$ is equivalent to the
vanishing on $c$ of all rational phase rows at $t_*$. So
$c\mapsto c_\beta(0)$ vanishes on every array annihilated by all rows of
$\mathcal R_{d,q}$ evaluated at $t_*$, and by
Lemma~\ref{lem:finite-rows} it is a complex linear combination of
finitely many of them, say of the values at $t_*$ of
$\mathsf r_1,\dots,\mathsf r_i$.

Let $\mathsf M$ be the matrix of $\mathsf r_1,\dots,\mathsf r_i$ in the
finitely many columns in which these rows or the coordinate row have a
nonzero entry, and $\mathsf M'$ the matrix with the coordinate row
adjoined. Their entries lie in $\QQ[t,t^{-1}]$, so a minor vanishes if and
only if its value at $t_*$ does. Hence the ranks of $\mathsf M$ and
$\mathsf M'$ over $\QQ(t)$ equal the ranks over $\CC$ of their values at
$t_*$, which coincide. Therefore the coordinate row lies in the
$\QQ(t)$-span of $\mathsf r_1,\dots,\mathsf r_i$, and the search halts at
the first index for which this holds for all $\beta$. An identity between
rows with coefficients in $\QQ(t)$ may be evaluated at every $t>0$ that is
not a pole of a coefficient.
\end{proof}

The number $t_*$ occurs only in the proof that the search halts; the search
itself is exact linear algebra over $\QQ(t)$. The identity
\eqref{eq:eff-row-identity} can take the place of
\eqref{eq:rig-moving-row-identity} in the proof of
Proposition~\ref{prop:moving-certificate}: by
Lemma~\ref{lem:eff-local-phase} the rational phase rows vanish, like the
rows $\mathsf p^t_{\lambda,\beta}$ used there, on the label array
\eqref{eq:rig-label-array} of every distribution $\mathsf T$ supported in
$\Sigma_d(t)$, of local order at most $q$, with
$\mathcal C^{d^2}\mathsf T=\mathsf T$. The next proposition makes the
remaining data of that proof computable at an algebraic parameter.

\begin{proposition}[Algebraic parameters]\label{prop:eff-algebraic-rows}
Let $t_0>0$ be a real algebraic number.
\begin{enumerate}[(i)]
\item One can compute a transverse family
 $\Gamma_i=d_i^{-1}\Lambda_{r_i}$, with $r_i\in\QQ(t_0)$, whose support
 $S_0$ contains $\Sigma_d(t_0)$. The search analogous to that of
 Proposition~\ref{prop:eff-row-search}, over the translation rows
 \eqref{eq:rig-translation-row} of all operators
 $\prod_i(\tau_{w_i}-I)^k$ with $w_i\in\Gamma_i^\vee\setminus\{0\}$ and
 $k\geq q+1$, and the rational phase rows at the points of $S_0$, with
 exact arithmetic in $\QQ(t_0)$, halts and returns a row identity
 \eqref{eq:rig-row-identity} for $S_0$ with coefficients in $\QQ(t_0)$,
 in which the phase rows are the rational ones.
\item Given \eqref{eq:eff-row-identity}, one can compute a rational
 $\varrho\in(0,t_0/2)$, an integer $K\geq0$ and a rational $C_1$ with the
 following properties. Let $\mathsf r_\mu$ range over the translation rows
 occurring in \eqref{eq:eff-row-identity}, with coefficients $a_\mu$, and
 let $\mathfrak d_\mu$ be the function defined for $\mathsf r_\mu$ in Step~6
 of the proof of Proposition~\ref{prop:moving-certificate}. For
 $0<|t-t_0|<\varrho$ the number $t$ is neither a pole of a coefficient of
 \eqref{eq:eff-row-identity} nor a zero of a function $\mathfrak d_\mu$, and
 \[
 |a_\mu(t)|\,|\mathfrak d_\mu(t)|^{-(q+1)^2}\leq C_1\,|t-t_0|^{-K}.
 \]
 Consequently assertions (ii) and (iii) of
 Proposition~\ref{prop:moving-certificate} hold, for distributions
 supported in $\Sigma_d(t)$, with $\varepsilon_0=\varrho$, with this $K$,
 and with the tests $f_{\mu,t}=a_\mu(t)\,\omega_\mu(t)\,\mathbb S\psi_{\mu,t}$
 formed from \eqref{eq:eff-row-identity} as in Step~7 of that proof,
 $\omega_\mu(t)$ being the multiplier of the translation operator of
 $\mathsf r_\mu$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Equality and integrality of elements of $\QQ(t_0)$ are decidable, hence
so are the rationality of $t_0$ and of $t_0^2$ and the membership of a
point with coordinates in $\QQ(t_0)$ in a lattice $d_i^{-1}\Lambda_{r_i}$.
If $t_0=p_1/p_2$ is rational, take the single grid
$\operatorname{lcm}(d,p_1p_2)^{-1}\Lambda_1$. If $t_0$ is irrational and
$t_0^2=p_1/p_2$, take $d^{-1}\Lambda_1$ and $(p_1p_2)^{-1}\Lambda_{t_0}$;
the latter contains $\Lambda_{1/t_0}$ because
$(m/t_0,nt_0)=\bigl(mp_2^2\,t_0/(p_1p_2),\,np_1^2/(p_1p_2t_0)\bigr)$. If
$t_0^2$ is irrational, take $d^{-1}\Lambda_1$, $\Lambda_{t_0}$ and
$\Lambda_{1/t_0}$. In each case the radii are pairwise incommensurable.
The rows have entries in $\QQ(t_0)$ and are computable. As in the proof of
Proposition~\ref{prop:eff-row-search},
Lemmas~\ref{lem:formal-rigidity}, \ref{lem:eff-local-phase}
and~\ref{lem:finite-rows} show that each coordinate row is a complex
combination of finitely many of them, and the rank of a matrix with
entries in $\QQ(t_0)$ is the same over $\QQ(t_0)$ and over $\CC$.

(ii) Let $\mathsf r_\mu=\mathsf r_{\mathbf w,k,Y,\beta}$ be one of the
finitely many translation rows in \eqref{eq:eff-row-identity}. In Step~6
of the proof of Proposition~\ref{prop:moving-certificate} the function
$\mathfrak d_\mu(t)$ is the product of the factors $e^{2\pi ig(t)}-1$ over
the functions $g=\mathsf v^\star_{i,\mathbf k}$ attached to the pairs
$(i,\mathbf k)$ of type two; each $g$ is the value of one of the
coordinate forms $(du,dv)$, $(u/t,tv)$, $(tu,v/t)$ on the Laurent vector
$Y+\sum_ik_iw_i$. Thus $g\in\QQ[t,t^{-1}]$, and $g$ is not an integer
constant. Types and the choices $\iota(i,\mathbf k)$ are decided by exact
computation in $\QQ[t,t^{-1}]$. On $[t_0/2,2t_0]$ each $g$ is bounded by a
computable constant, so $g(t)\in\ZZ$ holds there only at the roots of the
finitely many nonzero polynomial equations $g(t)=m$, $m$ an integer below
that bound. These roots, together with the poles of the $a_{\beta,i}$,
form a finite set of real algebraic numbers whose isolating intervals can
be computed and whose equality with $t_0$ can be decided. Choose $\varrho$
smaller than the distance from $t_0$ to the other elements of this set.
For each factor of $\mathfrak d_\mu$, either $g(t_0)\notin\ZZ$, and then
$|e^{2\pi ig(t)}-1|\geq4\dist(g(t),\ZZ)$ has a computable positive lower
bound near $t_0$; or $g(t_0)=m\in\ZZ$, and then
$g(t)-m=(t-t_0)^{k'}e(t)$ with a computable $k'\geq1$ and a rational
function $e$ over $\QQ(t_0)$ with $e(t_0)\neq0$, so that
$|e^{2\pi ig(t)}-1|\geq4|g(t)-m|\geq2|e(t_0)|\,|t-t_0|^{k'}$ after
decreasing $\varrho$ by means of a bound for $e'$. The poles of the
$a_\mu$ at $t_0$ are treated in the same way. This gives the displayed
bound, with $K$ computed from the orders of vanishing as in Step~9 of that
proof. For $0<|t-t_0|<\varrho$ the number $t$ avoids the sets
$\mathsf E'$ and $\mathsf E''$ of Steps~5 and~6, and Steps~6--9 apply without change, with
\eqref{eq:eff-row-identity} in place of \eqref{eq:rig-moving-row-identity};
they use only that the translation vectors are dual vectors, that the
exponents are at least $q+1$, and that the phase rows vanish on the label
arrays of the distributions considered.
\end{proof}

With these data the obstruction of
Theorem~\ref{thm:moving-localization} acquires a computable threshold,
relative to bounds for three families of constants that are fixed by
their proofs but are not displayed in this paper: the constants $C_k$ of
Lemma~\ref{lem:weight-derivative-bound}, the constants of
Lemma~\ref{lem:rig-mixture-family}(ii) and~(iii), and the constant of
Lemma~\ref{lem:rig-cardinal-tests}(ii). Each is a function of finitely
many integer and rational arguments. By a \emph{system of bounds}
$\mathfrak b$ we mean computable functions of these arguments that are
upper bounds for the three families.

\begin{proposition}[A computable obstruction to localization]
\label{prop:eff-obstruction}
Let $\mathfrak b$ be a system of bounds. There is an algorithm, using
$\mathfrak b$, which, given a rational $g\in(0,\frac12]$, an integer
$d\geq1$, a real algebraic $t_0>0$, a rational $p>0$, a rational $C\geq1$
and an integer $A\geq0$, returns rationals $\varrho>0$ and $\alpha>0$ with
the following property. There do not exist an admissible partition
function of gap $g$ at $c=1+12a$ with $0<a<\alpha$ and a real $t$ with
$|t-t_0|<\varrho$ such that every state with $\Delta_j\leq2L$,
$L=\log(1/a)$, admits a real point $X_j\in\Sigma_d(t)$ with
\begin{equation}\label{eq:eff-localization}
 s(X_j)=s_j,\qquad
 \bigl|\Delta_j-|X_j|^2\bigr|\leq C\,a^p(1+L)^A .
\end{equation}
\end{proposition}
\begin{proof}
\emph{Certificates.} Let $p'=\min\{p,1\}$, let $N$ be the least integer
with $(N+1)p'>2$, and $q=2N$. Run the search of
Proposition~\ref{prop:eff-row-search} and compute $\varrho$ and $K$ by
Proposition~\ref{prop:eff-algebraic-rows}(ii). By Step~9 of the proof of
Proposition~\ref{prop:moving-certificate}, the bounds of
Proposition~\ref{prop:eff-algebraic-rows}(ii) and $\mathfrak b$, one
computes a rational $M_1$ such that the tests $f_{\mu,t}$, say $n$ in
number, satisfy
\eqref{eq:rig-test-envelope} with $2N+2$ derivatives, $b=1$ and
$M=M_1|t-t_0|^{-K}$, for $0<|t-t_0|<\varrho$. Put
$\vartheta=\min\{p,1,1/(8(K+1))\}$, let $N_0$ be the least integer with
$(N_0+1)\vartheta>2$, and apply
Proposition~\ref{prop:eff-algebraic-rows}(i) with $q_0=2N_0$ in place of
$q$. As in the proof of Theorem~\ref{thm:origin-certificate}, its row
identity yields finitely many tests $f^0_l$ and a constant $C_0$ such that
\eqref{eq:rig-certificate} holds for the even tempered distributions
supported in $S_0\supset\Sigma_d(t_0)$, of local order at most $q_0$, that
are fixed by $\mathcal C$; here $C_0$ is a rational bound for the sums of
the absolute values of the coefficients, and by $\mathfrak b$ one computes
a rational $M_0$ such that the $f^0_l$ satisfy
\eqref{eq:rig-test-envelope} with $2N_0+2$ derivatives, $b=1$ and
$M=M_0$. The denominators that occur are numbers $e^{2\pi ig}-1$ with
$g\in\QQ(t_0)\setminus\ZZ$, and are bounded below by $4\dist(g,\ZZ)$.

\emph{Preliminary bounds.} Let $Z$, $a$, $t$ and the points $X_j$ be as
in the statement, with $a\leq\min\{g^2/4,1/64\}$, put
$\vartheta_a=Ca^p(1+L)^A$, and assume $\vartheta_a<g$. Since
$aL\leq\frac12$ and $2L\geq1$,
\eqref{eq:count-bound} gives
$\#\{j:\Delta_j\leq2L\}\leq2e^{2\pi}A_g(1+L)$. Since
$2\pi a\leq\frac18$, \eqref{eq:thermal-tail} with $\beta=1$ and $E_0=2L$
gives
\[
 \sum_{\Delta_j>2L}e^{-\Delta_j}\leq A_g\Bigl(\frac{16L}7+\frac{64}{49}
 \Bigr)a^{2-4\pi a}\leq3A_g(1+L)\,a^{7/4}.
\]
The set $\Sigma_d(t)$ is invariant under both reflections and contains
$\Lambda_1$.

\emph{First regime: $|t-t_0|\geq a^\vartheta$.}
Let $\mathsf T_a$ be the distribution \eqref{eq:rig-taylor-distribution}
for $\Sigma=\Sigma_d(t)$, $E_*=2L$, $\varepsilon=\vartheta_a$ and the order
$N$. By Lemma~\ref{lem:rig-taylor-distribution}(i),(ii), by
\eqref{eq:rig-moving-certificate} and by \eqref{eq:rig-defect-bound} with
$M=M_1|t-t_0|^{-K}\leq M_1a^{-K\vartheta}$,
\[
 \frac a4\leq n\,C_Ne^5M_1\,a^{-K\vartheta}\Bigl[
 2e^{2\pi}A_g(1+L)\bigl((C+1)a^{p'}(1+L)^A\bigr)^{N+1}+a^{N+1}
 +3A_g(1+L)a^{7/4}\Bigr],
\]
where $C_N$ is the constant of Lemma~\ref{lem:rig-taylor-distribution},
bounded through $\mathfrak b$. As $(N+1)p'>2$ and $K\vartheta<\frac18$,
every power of $a$ on the right is at most $a^{13/8}$. Hence
$1\leq C_1'\,a^{5/8}(1+L)^{1+A(N+1)}$ with a computable rational $C_1'$.

\emph{Second regime: $|t-t_0|<a^\vartheta$.} As in the second case of the
proof of Theorem~\ref{thm:moving-localization}, replace each $X_j$ on
$\Lambda_t\cup\Lambda_{1/t}$ by the point $X_j'$ of
$\Lambda_{t_0}\cup\Lambda_{1/t_0}$ with the same charges, and put
$X_j'=X_j$ otherwise. The spin is unchanged, and since
$t,t_0\geq t_0/2$ and $|X_j|^2\leq\Delta_j+\vartheta_a\leq2L+1$, the
estimate given there yields
$\bigl||X_j'|^2-|X_j|^2\bigr|\leq(2L+1)\bigl(e^{4a^\vartheta/t_0}-1\bigr)
\leq C_2(1+L)a^\vartheta$ with a computable $C_2$, provided
$4a^\vartheta\leq t_0$. Thus \eqref{eq:eff-localization} holds for the
points $X_j'\in\Sigma_d(t_0)$ with the right side
$\vartheta_a'=(C+C_2)a^\vartheta(1+L)^{\max\{A,1\}}$, because
$\vartheta\leq p$. Assume $\vartheta_a'<g$ and let $\mathsf T_a'$ be the
distribution \eqref{eq:rig-taylor-distribution} for
$\Sigma=\Sigma_d(t_0)$, $E_*=2L$, $\varepsilon=\vartheta_a'$ and the order
$N_0$. By Lemma~\ref{lem:rig-taylor-distribution} and
\eqref{eq:rig-certificate},
\[
 \frac a4\leq C_0C_{N_0}e^5M_0\Bigl[
 2e^{2\pi}A_g(1+L)\bigl(\vartheta_a'+a\bigr)^{N_0+1}+a^{N_0+1}
 +3A_g(1+L)a^{7/4}\Bigr].
\]
As $(N_0+1)\vartheta>2$, every power of $a$ on the right is at most
$a^{7/4}$, and $1\leq C_3'\,a^{3/4}(1+L)^{1+\max\{A,1\}(N_0+1)}$ with a
computable rational $C_3'$.

\emph{The threshold.} The requirements $\vartheta_a<g$,
$4a^\vartheta\leq t_0$, $\vartheta_a'<g$ and the negations of the two
final inequalities are finitely many conditions of the form treated in
Lemma~\ref{lem:eff-cutoff}, after the constants have been enlarged to
rational numbers. Let
$2^{-k}$ be the resulting cutoff and put
$\alpha=\min\{g^2/4,1/64,2^{-k}\}$. For $0<a<\alpha$ both regimes lead to
a contradiction; the case $t=t_0$ belongs to the second.
\end{proof}

A system of bounds exists, since the proofs of the three lemmas consist
of finitely many explicit estimates; but none is written down here, so
the algorithm of Proposition~\ref{prop:eff-obstruction} is specified only
up to this choice. By Lemma~\ref{lem:grid-circles} a point of
$d^{-1}\Lambda_1$ of integer spin lies in $\Sigma_0$, so the proposition
is a counterpart, effective relative to $\mathfrak b$, of
Corollary~\ref{cor:rig-threshold}, and thus of
Theorems~\ref{thm:fixed-localization} and~\ref{thm:moving-localization},
for $\mathcal R_0=\mathcal R_d$, $u_*=2$ and $t$ near $t_0$.

\subsection{What remains}
\label{subsec:eff-remains}

To derive an effective form of Theorem~\ref{thm:main} from
Theorem~\ref{thm:conditional-threshold} one must exhibit, for rational $g$,
an effective enumeration of local exclusion data covering $\mathcal B_g$,
together with a proof that each datum is certified. The proof of
Theorem~\ref{thm:main} indicates how this might be done. It excludes a
limit $\sigma(R,t_0)$ by three different arguments.
\begin{enumerate}[(1)]
\item If $t_0$ is not a half-integer and lies outside the finite
 exceptional set of Lemma~\ref{lem:exceptional-set}, the fixed kernel
 families of Propositions~\ref{prop:generic-localization} (for $R>1$,
 $R\neq2$) and~\ref{prop:one-two-localization} (for $R\in\{1,2\}$) apply.
 Here one box would have to serve a whole interval of values of $t_0$,
 with constants uniform on the interval.
\item At the remaining non-half-integer values of $t_0$, which are
 algebraic, the kernels are adapted to the arithmetic of $t_0$ as in the
 proof of Theorem~\ref{thm:half-integer-limits}.
\item At the finitely many pairs of half-integers, the argument of
 Section~\ref{sec:collision} applies, with its case distinctions.
\end{enumerate}
In each case the proof considers a sequence converging to $\sigma(R,t_0)$,
fixes finitely many cluster counts by
Corollary~\ref{cor:cluster-stabilization}, derives a localization of all
states with $\Delta\leq\log(1/a)$ within a power of $a$, and concludes by
Theorem~\ref{thm:moving-localization}. Three changes would turn such a
proof into a certified local exclusion covering $\sigma(R,t_0)$. First, the
stabilized counts are imposed as a box by
Lemma~\ref{lem:eff-cluster-counts}; this is unproblematic, since only
finitely many windows occur and the reference clusters are located by
rational functions of the radii. Secondly,
Theorem~\ref{thm:moving-localization} is replaced by
Proposition~\ref{prop:eff-obstruction}; since that proposition is
formulated for the window $\Delta_j\leq2L$, whereas
Sections~\ref{sec:kernels} and~\ref{sec:collision} localize the states
with $\Delta_j\leq L$, the localization steps must first be repeated in
the window $2L$, which changes only constants. Thirdly, every intermediate
estimate is proved with an explicit constant, valid for all admissible
partition functions whose observables lie in the box, after which the
finitely many smallness conditions are met by Lemma~\ref{lem:eff-cutoff}.

The third change has not been carried out. The estimates concerned are the
following.
\begin{enumerate}[(i)]
\item \emph{Peak budgets.} In Lemmas~\ref{lem:peak-budget}
 and~\ref{lem:resolved-budget}: the constants $C$ of
 \eqref{eq:ker-peak-budget} and $C_{\rm B}$ of
 \eqref{eq:col-resolved-budget} (the exponent $\pi\varrho^2/4$ and the
 restriction $a\leq\frac14\epsilon^2$ on the Gaussian width $\epsilon$
 are explicit), and the radii $\varrho$, $\varrho_a$ of the
 neighbourhoods of the Fourier centres in which states are counted or
 excluded.
\item \emph{Local zeros.} The lower bounds for the kernels near the states
 that anchor their negative peaks, in terms of the displacement of the
 state, and the radii on which these bounds hold; in the collision case,
 the constant in the lower bound $c\,|t-T|^2$ of
 Lemma~\ref{lem:quadratic-collisions} for separations and sine factors.
\item \emph{Taylor remainders and central shifts.} The constants of
 Lemma~\ref{lem:weight-derivative-bound} and
 Corollary~\ref{cor:central-shift}, and the envelope constants of each
 test function to which they are applied. The lemma makes these explicit
 in principle, since all tests are explicit Gaussian mixtures; this
 includes the system of bounds assumed in
 Proposition~\ref{prop:eff-obstruction}.
\item \emph{Row estimates.} The constants of the scalar-row estimate of
 Proposition~\ref{prop:scalar-row}; the constants and smallness
 conditions of Lemma~\ref{lem:three-projection} are already explicit.
\item \emph{The normal form.} The constants of
 Proposition~\ref{prop:grid-projection}, Lemmas~\ref{lem:normal-form}
 and~\ref{lem:moment-matching} and Theorem~\ref{thm:comparison} at the
 fixed Taylor order $n$ used, including the power of the logarithm.
 Source (c) was removed above only for the origin certificates; the
 finite-dimensional estimate of Proposition~\ref{prop:grid-projection}
 would require a certified search of its own.
\item \emph{The collision scale.} The two constants in the comparison
 $c\,\delta_a\leq\theta_a\leq C\delta_a$ between the collision scale and
 the four-scalar displacement, and the threshold in $\delta_a$ below which
 Theorem~\ref{thm:comparison} places the selected states in the
 neighbourhoods of (i) and (ii).
\end{enumerate}
Apart from the explicit ones just noted, none of these constants is
derived in this paper. Consequently no certified
local exclusion has been exhibited at any point of $\mathcal B_g$,
hypothesis (i) of Theorem~\ref{thm:conditional-threshold} has not been
verified for any $g$, and no value of $\epsilon(g)$ has been computed.
Deriving the constants is a finite task, but until it is done the
effectivity of $\epsilon(g)$ is open.

Even with these constants the output of the algorithm of
Theorem~\ref{thm:conditional-threshold} would not be self-certifying. The
searches of Propositions~\ref{prop:eff-coarse-modulus},
\ref{prop:eff-row-search} and~\ref{prop:eff-algebraic-rows} and the first
search of Theorem~\ref{thm:conditional-threshold} verify what they find: a
cover with a margin, or an exact linear identity. The thresholds
$\alpha_i$, by contrast, enter as data, and their validity rests on the
proofs of the local exclusions; an error in one of those proofs would not
be detected by the algorithm (Remark~\ref{rem:eff-content}).

Two features of the bookkeeping are sound independently of the missing
constants. First, no step of the procedures compares transcendental
quantities for exact equality. Exact decisions are made only in $\QQ$,
$\QQ(t)$ and $\QQ(t_0)$; real numbers such as values of the functions
$\mathsf F_\tau$ enter only through strict inequalities verified with a
margin by Lemma~\ref{lem:eff-positivity}, and a verification that does not
succeed is never read as an equality. Secondly, no step requires deciding
the order of the dimensions of states of an unknown partition function.
The boxes are open conditions on continuous observables. The ordering of
the states in Step~1 of the proof of
Proposition~\ref{prop:eff-coarse-modulus}, and the case distinctions of
Sections~\ref{sec:kernels} and~\ref{sec:collision} (for instance which of
the two radii is pinned, or whether $\delta_a$ is below a fixed power of
$a$), occur only in correctness proofs, where the exclusion must be established in every case; they are
not branches of an algorithm.

Finally, the finite orders involved indicate that no practical bound should
be expected from this route. The argument of Section~\ref{sec:collision}
is run with the following fixed choices
(Remark~\ref{rem:col-quantifiers}): separations bounded below by
$c\,\theta_a^2$ (Lemma~\ref{lem:quadratic-collisions}); losses of at most
$\theta_a^{-36}$ in the resolved estimates; matching of the selected
clusters to accuracy $\theta_a^{60}$ and the bound $a\leq\theta_a^{1000}$
(Definition~\ref{def:col-resolved}); the inequality
$a\leq\delta_a^{20000}$ from Theorem~\ref{thm:four-scalar-slow}; and
Taylor order $n=20000$ in the normal form, the matching bound
\eqref{eq:col-comparison-matching} of Theorem~\ref{thm:comparison}
carrying the exponent $\frac1{84}=\frac13\cdot\frac14\cdot\frac17$ (the
last factor being the loss in Lemma~\ref{lem:moment-matching}), and
$20000/84$ exceeding $200$. The final localization exponents are then
$\frac{29}{500}$ and $\frac{119}{1125}$, so that
Proposition~\ref{prop:eff-obstruction} would be used with
$p=\frac{29}{500}$, that is, with Taylor order $N=34$ and moving
certificates of local order $68$, and with certificates at $t_0$ of
local order $2N_0$, where
$(N_0+1)\min\{\frac{29}{500},\frac1{8(K+1)}\}>2$. The normal form at $n=20000$ concerns distributions of
local order $40000$ on the rational grid. These orders are fixed before
$a$ and serve an existence proof; they were not chosen with a view to
computation.

\section*{Statement on the use of AI}
\addcontentsline{toc}{section}{Statement on the use of AI}

The proof presented here was developed by GPT-6 Astra under the
direction of the author. The writeup was examined and edited
by Claude Fable 5.2: five independent referee passes, one for each
part of the proof, checked the arguments line by line, and a further
pass adjudicated their findings.

\end{document}